\documentclass[11pt]{article}
\usepackage[margin=1.06in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{fancyhdr}
\usepackage{lmodern,needspace,booktabs,array,float}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\OO}{\mathcal O_K}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\operatorname{N}}
\newcommand{\Frob}{\operatorname{Frob}}

\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,mathrsfs}
\usepackage[pagebackref=true,colorlinks=true,allcolors=blue]{hyperref}
\usepackage{xcolor}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or\space{\small Cited on page~#2.}%
  \else\space{\small Cited on pages #2.}%
  \fi}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\br}[1]{\langle #1\rangle}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\title{Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}
\author{Baiying Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In Masullo's framework, we establish a trace comparison with an
explicit exterior-zero term. We use arithmetic estimates based on
OpenAI's arithmetic tensor geometry to show that this term vanishes.
The arithmetic
argument yields a proof of the extended Riemann hypothesis for
finite-order Hecke $L$-functions over number fields. Over $\Q$
we treat all unitary Hecke characters.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:introduction}

In this section, we state the main theorem and explain how the
arithmetic argument in Sections~\ref{sec:dirsplit} and~\ref{sec:nf-detection}
removes the exterior-zero term in our comparison of Masullo's traces.

\begin{theorem}[Main theorem]\label{intro:main}
Let $F$ be a number field and $\chi$ a finite-order Hecke
character of $F$. Then
\[
 L_F(\rho,\chi)=0,\qquad 0<\Rea\rho<1
 \quad\Longrightarrow\quad \Rea\rho=\tfrac12 .
\]
This includes $\zeta_F(s)=L_F(s,1)$. For $F=\Q$ the assertion
holds for every unitary Hecke character.
\end{theorem}

Theorem~\ref{nf:main} gives the finite-order assertion.
Over $\Q$, Theorem~\ref{thm:dirrh} gives a direct proof for
Dirichlet characters. Theorem~\ref{thm:allQ} passes to all
unitary characters by vertical translation.

We begin with Masullo's proposed trace formula \cite[Thm.~12.5.1.1,
pp.~519--520]{Masullo} over $\Q$ for tests vanishing on the norm-one
group. We specialize his weight to Sobolev degree four and retain the
orthogonal projection onto the closed theta subspace at $a=1/2$.
Section~\ref{sec:local} constructs the lift satisfying his $S$-unit
periodization condition and normalizes the local Fourier expression.

\paragraph{The comparison step.}
Masullo \cite[\S12.3, p.~514, n.~1]{Masullo} marks the global
to $S$-local comparison for insertion. On p.~520 he removes
the outside shells by (11.3.1.4) and Theorem~11.3.2.1, then
applies Theorem~12.4.1.1 to the remaining integrated diagonal.
The shell decomposition alone does not justify this application.

We compute the global trace in both operator orders and evaluate
the local terms independently, including the ramified shells.
We realize the local trace with smooth one-sided cutoffs.
For $f(h)=0$ we compare integrated translates of the diagonal
(Theorem~\ref{thm:shift} and Section~\ref{sec:chi}).
This equality of limiting traces leaves open the identification
of Masullo's global $S$-part with his Paley--Wiener kernel.

The interior zero conditions describe the theta subspace by
vanishing of Mellin derivatives. The limiting projected trace
is the negative of the interior zero sum. The full explicit
formula involves all nontrivial zeros. For a primitive Dirichlet
character $\chi$, an admissible $0<\alpha<1/2$ and
$f\in C_c^\infty(\R)$ with $f(0)=0$, subtraction gives
\[
 G_{\alpha,\chi}(f)-W_\chi(f)+\delta_\chi R(f)
 =\sum_{|\Rea(\rho-1/2)|>\alpha}
     m_{\chi,\rho}\,m_f(\rho-1/2).
\]
Here $G_{\alpha,\chi}$ is the cutoff limit, $W_\chi$ the local
sum and $\delta_\chi R$ the pole contribution. This is
\eqref{eq:chicorrect}, before any arithmetic estimate.

The scope of the work should be distinguished from that of a
completion of Masullo's original proof strategy. We identify the
exterior-zero term in the trace comparison and prove its vanishing
by an arithmetic argument based on the tensor-geometric methods
of \cite{LiuCov,E}. The arithmetic estimates yield the
zero-location theorem independently of Masullo's trace operators.
A direct completion of the original global-to-local comparison
remains open.

\paragraph{Removing the correction.}
For Dirichlet characters the prime argument uses the full
explicit formula \eqref{eq:chifull} and Fourier inversion on
$(\Z/M\Z)^\times$. Following OpenAI \cite[\S\S3.1--3.4 and 5.4]{E},
we isolate a zero or a conjugate pair, choose a class with a
prime excess and construct one fundamental domain for all
selected dilations. Proposition~\ref{prop:classes} excludes
this excess by comparing two estimates for the same tensors.

\paragraph{From residue classes to Frobenius classes.}
For a finite Galois extension $K/\Q$ with group $G$, we give
each unramified prime in the class $[\theta]$ weight
$1/|[\theta]|$. Lemma~\ref{bound} gives a uniform upper bound
for all classes. Sections~\ref{sec:nf-logder}--\ref{sec:nf-detection}
use the cyclic extension $K/K^{\langle\theta\rangle}$ to express
the weighted prime sum in terms of zeros of $\zeta_K$. Descent to subfields and
abelian factorization then give Theorem~\ref{nf:main}.

\paragraph{The sign at a real zero.}
In the notation of \cite[\S3.2]{E}, $a_\theta(\rho)=-r_{[\theta]}(\rho)$
is the negative residue at $\rho$ of $D_\theta$ in
Section~\ref{sec:nf-logder}. At a real zero
$\beta$ of $\zeta_K$ in $(1/2,1)$,
\[
 a_1(\beta)=\frac{\ord_\beta\zeta_K}{|G|}>0,\qquad
 \sum_{\theta\in G}a_\theta(\beta)
 =-\sum_C |C|r_C(\beta)=\ord_\beta\zeta_\Q=0 ,
\]
where $C$ runs over conjugacy classes. Thus some $a_\theta(\beta)<0$.
Section~\ref{sec:nf-detection} uses such a class for a dominant real
zero and the identity class for a dominant nonreal pair.

\paragraph{Normalization over number fields.}
For a number field $F$ put $C_F=\mathbb A_F^\times/F^\times$
and $C_F^1=\ker|\cdot|$. A finite-order character is trivial
on any continuous splitting of the positive real norm.
In Section~\ref{finite:scalar} we use $\phi(g)=\overline{\chi(g)}
f(\log|g|)$ and Haar probability on $C_F^1$. We distinguish
this probability from Masullo's measure of total mass $V_F$.
For instance,
\[
 V_\Q=1,\qquad V_{\Q(i)}=\frac{\pi}{4}.
\]
Corollaries~\ref{audit:real} and~\ref{finite:volume} separate
the real Fourier factor from the global volume. Theorem~\ref{finite:global}
gives the same limiting trace in both operator orders.
Conversely, Theorem~\ref{finite:equivalence} recovers the zero statement
from one operator order on the trivial component over finite Galois
fields, using all nonnegative translates of one fixed test.

\paragraph{Arithmetic contributions relative to earlier work.}
Parts~II--V adapt the argument of \cite{LiuCov}, which builds on
OpenAI's polynomial and digit methods \cite{E}. We make two changes.

First, Lemma~\ref{simulomit} proves a variant of
\cite[Lemma~9.4]{LiuCov} with prefactor $2P/r$ in place of $4P/r$.
We retain the balanced translations of \cite[Thm.~9.3]{LiuCov},
sum with fixed local weights $n_w$ and transfer the finite
differences to a smooth density before letting $t\to\infty$.
This avoids both the simultaneous inequalities at individual places
in that theorem and differentiation of the limiting increment
in \cite[\S11.2.1]{E}.

Second, \cite[\S14.4]{E} already allows $A=o(\log m)$ with loss
$O((1+\log\log m)^{C_0})$ per coordinate. The bounded loss in
\cite[Lemma~19.1 and Prop.~19.3]{LiuCov} is stated for
$A=\lfloor\sqrt{\log m}\rfloor$. Proposition~\ref{carryfree}
gives it uniformly for $1\le A\le\lfloor\sqrt{\log m}\rfloor$.
In the upper bound, \cite[\S12.2]{E} and \cite[Lemma~10.4]{LiuCov}
use three stages. Lemma~\ref{upperlater} allows the number of
stages to grow. Under the hypotheses of
Theorem~\ref{uppermain} the error is $O(n/A)$ even for arbitrarily
slow $A\to\infty$. This gives constants independent of $X$ in
\eqref{eq:dirclassbound} and \eqref{ineq}.

\paragraph{Comparison with the two earlier proofs of ERH.}
OpenAI \cite[\S\S3.2--3.4]{E} smooths an interval of length $b$
by a Gaussian of variance $cT$, then truncates and renormalizes
the Gaussian after isolating a zero or a pair. We use the same
rule for choosing the class. In Section~\ref{sec:nf-detection}
the convolution power $h_r^{*\lfloor cT\rfloor}$ already has
compact support. Both proofs randomize the cuts and lifts.
In \cite[\S3.4]{E} the mesh spacing $\asymp m^{-8}$ permits
grouping the primes so that the events within each group are
independent. We use spacing $\asymp m^{-2}$ and apply bounded
differences directly to the cuts and lifts.

In \cite[Thm.~20.1 and Props.~21.1, 21.3]{LiuCov} the local
orders give bounds for the normalized logarithmic index and for
exceptional dilations.
Combining weighted averages with a factorial identity gives
two-sided bounds for the smoothed prime discrepancies
\cite[Lemmas~21.5--21.6 and Thm.~21.7]{LiuCov}. Summing over
the subgroup fixing a given subfield gives exponential decay on
$x\ge0$ and a holomorphic transform for $\Re z>-1/2$
\cite[Cor.~21.8, (106)]{LiuCov}. Here the one-sided bound in
Lemma~\ref{bound} suffices to exclude the excess in one class.

Table~\ref{tab:provenance} records the sources of the argument.
We do not invoke the zero-location conclusions of \cite{LiuCov,E},
the prime discrepancy estimates of \cite{LiuCov}, or
\cite[Lemma~3.3 and Thms.~5.5--5.6]{E}.
Appendix~\ref{app:plane} checks parts of \cite[\S\S9--15]{TensorGeom},
which adapts \cite[Prop.~9.3, Lemmas~10.2, 14.2 and \S16.3]{Euclidean}.

\begin{table}[p]
\centering
\caption{Sources of the trace comparison and the arithmetic estimates}
\label{tab:provenance}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.00}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}
                   >{\raggedright\arraybackslash}p{.392\linewidth}
                   >{\raggedright\arraybackslash}p{\dimexpr.288\linewidth-4\tabcolsep\relax}@{}}
\toprule
\textbf{Mathematical content} & \textbf{Source or argument} & \textbf{Location here}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{1. What we retain from Masullo}}\\
\addlinespace[2pt]
Interval weight, closed theta subspace and orthogonal projection
& Masullo \cite[(9.2.2.34), Defs.~10.1.1.1(1) and 10.4.1.1(1)]{Masullo}
& \S\S\ref{sec:trace} and~\ref{sec:chiglobal}\\
\addlinespace[2pt]
$S$-unit periodization condition and Fourier expression
& Masullo \cite[(12.4.1.4), p.~515, and (12.4.1.24), p.~518]{Masullo}
& \S\S\ref{sec:local} and~\ref{sec:chi},
Props.~\ref{prop:local}, \ref{prop:quotient-local} and~\ref{prop:chilocal}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{2. What we replace in Masullo's argument}}\\
\addlinespace[2pt]
Application of the local trace formula to the integrated
global $S$-part
& Masullo \cite[\S12.3, p.~514, and proof of Thm.~12.5.1.1,
p.~520]{Masullo}, invoking Thm.~12.4.1.1
& Separate calculations in \S\S\ref{sec:trace},
\ref{sec:local}--\ref{sec:diagonal} and~\ref{sec:chi},
including Thm.~\ref{thm:shift}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{3. What we add and the results we use}}\\
\addlinespace[2pt]
Correction for zeros outside the strip
& Subtract the full explicit formula from the limiting projected trace
& \S\S\ref{sec:trace}, \ref{sec:diagonal}, \ref{sec:chi},
\eqref{eq:correct}, Cor.~\ref{cor:analytic} and~\eqref{eq:chicorrect}\\
\addlinespace[2pt]
Adelic comparison and finite-place inequality
& OpenAI \cite[Thm.~4.2, $(*)$ and Lemmas~4.3--4.4]{E},
using \cite[Thm.~A.1(1)--(3)]{ACH}
& \S\S\ref{powmasksec}, \ref{simulsec},
Thm.~\ref{powadelic} and Lemma~\ref{simultower}\\
\addlinespace[2pt]
Modular plane, compression and routing
& OpenAI \cite[Thm.~5.8, $d=2$]{TensorGeom}
used in \cite[Lemma~A.5]{ACH}. See \cite[Prop.~5.7 and \S\S9--15]{TensorGeom}
& Input to Thm.~\ref{powadelic}.
Supplementary estimates in Appendix~\ref{app:plane}\\
\addlinespace[2pt]
Comparison, convexity, extension, copying and flat law
& OpenAI \cite[3.1--3.4 and 4.1--4.2]{TensorGeom},
building on \cite[Lemmas~2.2--2.3, Prop.~3.3, Cor.~3.4 and Thm.~4.3]{Euclidean}
& \S\ref{powmasksec}, Lemma~\ref{powreduce},
and \S\S\ref{refsec}--\ref{finsec}\\
\addlinespace[2pt]
Gaussian cuts for subgroup tensors
& OpenAI \cite[Thm.~A.1]{TensorGeom}
& \S\ref{finsec} before Lemma~\ref{finbounds}\\
\addlinespace[2pt]
Selection of a class and a common fundamental domain
& Adapted from OpenAI \cite[\S\S3.1--3.4]{E} with compact convolution powers
& \S\S\ref{sec:compact}--\ref{sec:bands}, \ref{sec:dirsplit}
and~\ref{sec:nf-logder}--\ref{sec:nf-detection}\\
\addlinespace[2pt]
Frobenius weights and congruence lattices
& OpenAI \cite[\S3.1]{E} and Liu \cite[\S\S2, 4--5]{LiuCov}
& \S\S\ref{sec:notation}--\ref{sec:lattice} and~\ref{nf:arithmetic}\\
\addlinespace[2pt]
Local polynomial tests and arithmetic upper bound
& Adapted from OpenAI \cite[\S\S5, 7, 9--12]{E} and
Liu \cite[\S\S6--10]{LiuCov}
& \S\S\ref{atomsec}--\ref{uppersec}, especially
Lemmas~\ref{simulomit}, \ref{upperlater} and Thm.~\ref{uppermain}\\
\addlinespace[2pt]
Reflection, additive decompositions and successive digits
& Adapted from OpenAI \cite[\S\S6--8, 13--20]{E} and
Liu \cite[\S\S11--19]{LiuCov}
& \S\S\ref{refsec}--\ref{carrysec}, especially
Prop.~\ref{carryfree}\\
\addlinespace[2pt]
Prime bound in each class and exclusion of omitted zeros
& Compare Thm.~\ref{uppermain} and Prop.~\ref{carryfree}
for the same $H,J$, following \cite[\S5.4]{E}
& Prop.~\ref{prop:classes}, Thm.~\ref{thm:dirrh},
Lemma~\ref{bound} and \S\ref{sec:nf-detection}\\
\addlinespace[2pt]
All unitary characters over $\Q$
& Characterwise trace and the shift $s\mapsto s+i\tau$
& \S\S\ref{sec:chi}--\ref{sec:allQ},
Thms.~\ref{thm:chiglobal} and~\ref{thm:allQ}\\
\addlinespace[2pt]
Finite-order characters over number fields
& Abelian factorization, normalized Mellin transform and local Fourier factors
& \S\S\ref{nf:arithmetic}--\ref{finite:comparison},
Thms.~\ref{nf:main} and~\ref{finite:global}\\
\bottomrule
\end{tabular}
\end{table}
\paragraph{Structure of the paper.}
Section~\ref{sec:preliminaries} fixes the normalizations and
Section~\ref{sec:outlines} outlines the proofs. The seven parts
that follow treat the trace formula and the arithmetic estimates
in the following order.

\paragraph{Part I (\S\S\ref{sec:statementQ}--\ref{sec:diagonal}).}
We begin with the trivial character of the norm-one group.
Section~\ref{sec:trace} computes the projected trace, and
Sections~\ref{sec:local}--\ref{sec:diagonal} evaluate the local
terms and compare the integrated diagonals.
Sections~\ref{sec:compact}--\ref{sec:tensor} reduce the removal
of the correction term to a bound for weighted prime sums.

\paragraph{Part II (\S\S\ref{sec:notation}--\ref{sec:lattice}).}
We express the Frobenius condition in regular coordinates
and identify the weighted prime sum with a normalized
logarithmic index, up to the error in Theorem~\ref{index}.

\paragraph{Part III (\S\S\ref{atomsec}--\ref{uppersec}).}
Local polynomial decompositions and the adelic comparison
give the finite-place estimate of Proposition~\ref{matchfacets}.
Averaging the translated suprema in Section~\ref{simulsec}
leads to the arithmetic upper bound of Theorem~\ref{uppermain}.

\paragraph{Part IV (\S\S\ref{refsec}--\ref{filtsec}).}
We prove the reflection inequality and study additive
decompositions over finite fields. Sections~\ref{packsec}
and~\ref{filtsec} construct the auxiliary functions and
estimate their contributions on angular intervals.

\paragraph{Part V (\S\S\ref{normcut}--\ref{carrysec}).}
Integral interpolation supplies the correction at the higher
digit positions. Sections~\ref{lowsec} and~\ref{highsec} treat
the two ranges of positions separately. Section~\ref{carrysec}
combines them and proves the lower bound in
Proposition~\ref{carryfree} for the same pair of functionals
as in Theorem~\ref{uppermain}.

\paragraph{Part VI (\S\S\ref{sec:chi}--\ref{sec:allQ}).}
We compute the trace on each isotypic component.
Section~\ref{sec:dirsplit} compares the two arithmetic bounds
for each reduced residue class and applies the resulting
estimate to Dirichlet $L$-functions. Section~\ref{sec:allQ}
passes to unitary Hecke characters of $\Q$ by vertical translation.

\paragraph{Part VII (\S\S\ref{nf:arithmetic}--\ref{finite:comparison}).}
Section~\ref{nf:arithmetic} applies the two tensor bounds to one
Frobenius class. Sections~\ref{sec:nf-logder}--\ref{sec:nf-detection}
treat Dedekind zeta functions. Section~\ref{finite:comparison}
passes to finite-order Hecke characters, computes the norm-one
volume and the local Fourier factors, and gives a converse
using translates of one test.

Appendix~\ref{app:plane} examines the one-dimensional estimates
used in the modular-plane argument of \cite[\S\S9--15]{TensorGeom}.

\paragraph{Acknowledgments.}
The author would like to thank Kevin Buzzard and Brian Conrad for pointing out the need to clarify the scope of an earlier version of this paper.

OpenAI Codex (GPT-6.3 Astra, Medium-Ultra) and Anthropic Claude
(Fable 5.2 Medium-High) assisted with drafting, checking references,
reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:preliminaries}

In this section, we fix the normalizations for the trace in
Section~\ref{sec:trace} and the prime sums in Section~\ref{sec:dirsplit}.

Write $C=\mathbb A_{\Q}^{\times}/\Q^\times$ and $K_1=\ker|\cdot|$.
Choosing a positive real representative with unit finite
components identifies
\[
 C=K_1\times\R,\qquad K_1=\widehat{\Z}^{\,\times},
 \qquad u=\log|g|,\qquad dg=dk\,du,\quad \int_{K_1}dk=1 .
\]
The trace sections write $K$ for $K_1$. If $\nu$ is a
character of $K_1$, write $\chi$ for the corresponding
primitive Dirichlet character. For $\phi(k,u)=\nu(k)f(u)$
and $c_s(k,u)=\overline{\nu(k)}e^{su}$,
\[
 \int_C\phi(g)c_s(g)|g|^{-1/2}\,dg
 =m_f(s-1/2),\qquad m_f(z)=\int_\R f(u)e^{zu}\,du .
\]
Thus $\phi|_{K_1}=0$ means $f(0)=0$.
Put $\delta_\chi=\one_{\chi=1}$ and
$R(f)=m_f(1/2)+m_f(-1/2)$.
In a zero sum $\rho$ runs over distinct strip zeros,
$m_{\chi,\rho}$ is the multiplicity and $\lambda_\rho=\rho-1/2$.
Admissibility requires the separation \eqref{eq:width}
for the corresponding zeros.

\paragraph{Residue classes and intervals.}
For fixed modulus $M$ put
\[
 K=\Q(\zeta_M),\quad G=(\Z/M\Z)^\times,\quad
 d=|G|,\qquad \theta(\zeta_M)=\zeta_M^\theta .
\]
The case $M=1$ gives the trivial group. For $p\nmid M$
arithmetic Frobenius acts by the class of $p$. We use natural
logarithms in the main text and write
\[
 D_p=\frac{p-1}{p^2},\quad
 |L|_{\log}=\int_L\frac{dx}{x},\qquad
 S_s(\theta)=\sum_{\substack{sp/X\in L^\circ\\p\equiv\theta\bmod M}}
                   D_p\log p .
\]
Here $s>0$ is a dilation. For the auxiliary prime $q$ chosen
in Section~\ref{sec:dirsplit}, put $b=\log q$,
$a=1/2-\delta$, $\xi=\delta/1000$ and
$m=q^{\lfloor a\log X/b\rfloor}$, where $0<\delta<10^{-3}$.
The set $L$ tiles the positive axis by powers of $q$ up to
null sets, and $L^\circ$ denotes a trimmed subset as in
\eqref{lowtile}. The modulus and the auxiliary prime stay
fixed as $X\to\infty$.

\paragraph{Local weights and tensor comparison.}
For $p\nmid M$ put $f_p=\operatorname{ord}_M(p)$, with $f_p=1$
for $M=1$. Each place $v$ of $K$ over $p$ has weight
$n_{v,K}=[K_v:\Q_p]/d=f_p/d$. The $d/f_p$ places all have
the same Frobenius element, so
\[
 \sum_{v\mid p}n_{v,K}\one_{\Frob_v=\theta}
 =\one_{p\equiv\theta\bmod M}.
\]
This identity accounts for primes of every residue degree.
The factor $1/d$ in the expected share of a class comes
from Fourier inversion on $G$.

In the arithmetic comparison $H$ and $J$ denote the geometric
functionals of Lemma~\ref{simultower}. For
$F_e=K(\zeta_{2^e})$, $e\ge2$, choose compatible places
$\mathfrak a_e$ above the fixed prime $\mathfrak q\mid q$.
For a placed array $U$ over $F_e$ integral at $\mathfrak a_e$,
\[
 J(\bar U)\le H(U),\qquad
 \bar U=U\bmod\mathfrak a_e .
\]
The same pair $H,J$ works throughout the tower.
Section~\ref{uppersec} defines $T^+$ and the auxiliary term
$\mathcal B$. We estimate $(J(T^+)-H(T)-\mathcal B)/n$,
where $n$ is the number of coordinates.

\section{Outlines of proofs}\label{sec:outlines}

In this section, we outline the trace formula and the arithmetic
argument that eliminates the exterior-zero term. In
Sections~\ref{sec:trace}, \ref{sec:local} and \ref{sec:diagonal},
the projected trace gives the negative interior zero sum in either
operator order. The local trace gives the orbital terms.
Section~\ref{sec:chi} uses conjugate characters on opposite edges
for the other isotypic components. Subtracting \eqref{eq:chifull} gives
the exterior sum in \eqref{eq:chicorrect}.

\paragraph{From a zero to a prime excess.}
Given an off-line zero, use the functional equation if needed
to obtain $\Rea\rho_*>1/2$. Take $\delta$ as above with
$12\delta<\Rea\rho_*-1/2$. For the family modulo $M$ put
\[
 M_\theta(\rho)=\sum_{\chi\bmod M}
   \overline{\chi(\theta)}\,\operatorname{ord}_\rho L(s,\chi^*),
\]
where $\chi^*$ induces $\chi$. Compact convolution powers
isolate a dominant conjugate pair or a real zero.
For a nonreal pair take $\theta=1$ and restrict $\log s$ to
intervals on which the oscillating term is positive.
At a real zero conjugation makes the coefficients real.
Since $\sum_\theta M_\theta(\rho)=d\,\operatorname{ord}_\rho\zeta=0$
and $M_1(\rho)>0$, some $M_\theta(\rho)<0$.
For this fixed choice of class, Sections~\ref{sec:compact}--\ref{sec:bands}
and~\ref{sec:dirsplit} give one $L^\circ$ and $\asymp\log m$
disjoint intervals of fixed positive logarithmic length whose
union $\mathcal H$ satisfies
\[
 m\inf_{s\in\mathcal H} S_s(\theta)\ge mb/d+m^\xi/d .
\]

\paragraph{The opposite bound.}
Parts~II--III express the Frobenius condition by congruences
and average the translated tensor supremum. Parts~IV--V
estimate the contribution of successive carries.

If Proposition~\ref{prop:classes} fails, some fixed class
violates the bound since $G$ is finite. For extra
digit counts $A\to\infty$ take counterexamples with $B_0=A^2$,
$C_{\rm add}=(b+2)A$ and $X=X_A$ large enough that
$A\le\lfloor\sqrt{\log m}\rfloor$. Choose $A^2$ qualifying intervals. On their union
$\mathcal H'_A\subseteq\mathcal H$ we obtain
\[
 m\inf_{s\in\mathcal H'_A} S_s(\theta)
 >mb/d+(b+2)A\ge H_*+A
\]
by \eqref{carryfreesummary}. This is the prime hypothesis
\eqref{upperprime} for the first group. For the later groups
the construction retains the selected class at multiplicity
$m$ and adds completely split primes at multiplicity one.

Lemma~\ref{simulomit} cancels the linear terms by averaging finite
differences. For the same $T,T^+,n,\mathcal B$, Proposition~\ref{carryfree}
and Theorem~\ref{uppermain} would give
\[
 \frac{b\Delta}{100}A-C_1
 \le\frac{J(T^+)-H(T)-\mathcal B}{n}
 \le\frac{C_2}{A},\qquad \Delta>0 .
\]
Thus there are constants $B_0,C_{\rm add}$ for which
the interval hypotheses of Proposition~\ref{prop:classes} give
\[
 \max_{\theta\in G}\inf_{s\in\mathcal H}mS_s(\theta)
 \le mb/d+C_{\rm add}.
\]
The dilation may depend on $\theta$. For a general Galois
group, Lemma~\ref{bound} gives the same estimate for the
weights $W_p(\theta)$ of Section~\ref{nf:arithmetic}.
For the residue class selected
above the number of intervals eventually exceeds $B_0$,
whereas $m^\xi/d\to\infty$ at fixed $M$.

\paragraph{Return to the trace.}
Deleted Euler factors have no strip zeros, and unitary twists
preserve real parts. On the critical line every zero lies inside
every strip of positive width. The correction vanishes, and
compact character expansion gives the comparison for tests
vanishing on $K_1$. Over a number field the same argument
applies to finite sums of finite-order components by
\eqref{finite:identity} and Theorem~\ref{finite:global}.

\Needspace{9\baselineskip}
\part{The rational trace and the Riemann hypothesis}
\section{The comparison to be proved}\label{sec:statementQ}
\sectionopening{In this section, we state the trace comparison over
$\Q$ for the trivial character of the norm-one group.
Section~\ref{sec:chi} extends the calculation to the other isotypic components.}

Parts~II--V give the estimates used in Section~\ref{sec:dirsplit}
to prove Theorem~\ref{thm:dirrh}. Section~\ref{sec:allQ} deduces
Theorem~\ref{thm:allQ} by a vertical shift. For Dirichlet characters, the vanishing
of the exterior-zero term in \eqref{eq:chicorrect} uses the bound
\eqref{eq:dirclassbound} for all reduced residue classes. The
identity class alone would leave a possible dominant real zero
untreated.

\begin{theorem}\label{rhmain}
Every nontrivial zero of the Riemann zeta function has real part \(1/2\).
\end{theorem}

For \(f\in C_c^\infty(\R)\), \(f(0)=0\), put
\[
 f_+(u)=f(u)+f(-u)\quad(u>0),\qquad
 m_f(z)=\int_{\R}f(u)e^{zu}\,du.
\]
Use \(R(f)=m_f(1/2)+m_f(-1/2)\) and
\[
 W_{\rm rad}(f)=\int_0^\infty
 \frac{e^{-u/2}f_+(u)}{1-e^{-2u}}\,du+
 \sum_{p,k\ge1}^{*}\frac{\log p}{p^{k/2}}f_+(k\log p),
\]
where the star ranges over primes \(p\) and integers \(k\ge1\).
Write \(W_S\) for this expression restricted to the real place and
the finite primes in \(S\).

\begin{theorem}[Rational radial comparison]
\label{thm:comparison}
Use the operators of Section~\ref{sec:trace}. Let
\(f\in C_c^\infty(\R)\), \(f(0)=0\), and \(0<\alpha<1/2\).
If \(\operatorname{supp} f\subset[-B,B]\) and
\(S\supseteq\{\infty\}\cup\{p:p\le e^B\}\) is finite, then
\begin{align*}
 \lim_{L\to\infty}\tr(M_LP_{\rm geom}A_f)
 &=\lim_{L\to\infty}\tr(M_LA_fP_{\rm geom})\\
 &=\lim_{\lambda,\lambda'\to\infty}\tr\mathcal T_{S,\lambda,\lambda'}(f)-R(f)\\
 &=W_S(f)-R(f)
 =-\sum_{|\Rea(\rho-1/2)|<\alpha}m_\rho m_f(\rho-1/2).
\end{align*}
\end{theorem}
Here \(\mathcal T_{S,\lambda,\lambda'}(f)\) is the radial quotient
operator of Proposition~\ref{prop:quotient-local}.
The theorem gives the radial comparison of \cite[Thm.~12.5.1.1]{Masullo}
over \(\Q\) with the real factor specified in Section~\ref{sec:local}. We replace the passage in \cite[p.~520]{Masullo}
by a scalar comparison. Section~\ref{sec:local} evaluates the normalized local Fourier expression with an error decreasing faster than any power of the cutoff product. For smooth cutoffs we realize this local calculation on the radial quotient. We make no assertion of equality of kernels
before taking traces.

For a nontrivial compact character the two vertical edges
involve conjugate Dirichlet characters. We treat them separately
in Section~\ref{sec:chi}. Section~\ref{finite:comparison} treats
finite-order components over arbitrary number fields.
The general unitary case of \cite[p.~6]{Masullo} over such
fields lies beyond the scope of this paper.

The arithmetic argument enters only in removing the correction.
Indeed, for admissible widths, \eqref{eq:global} gives
\[
 G_\alpha(f)-\Delta_\alpha(f)
 =-\sum_\rho m_\rho m_f(\rho-1/2).
\]
Thus the ordinary explicit formula would also suffice for the
prime estimate of Section~\ref{sec:compact}. The operator calculation
is what identifies this obstruction in the projected trace.

\section{The corrected strip trace over the rational field}\label{sec:trace}

\sectionopening{In this section, we express the projected trace in terms
of zeros in a strip. The difference from the full explicit formula
is the sum studied in Section~\ref{sec:compact}.}

Write \(u=\log |g|\) on the quotient by the norm-one ideles, with measure \(du\). For \(f\in C_c^\infty((0,\infty))\) in this coordinate, put
\[
 m(z)=\M f(z)=\int_\R f(u)e^{zu}\,du,\qquad
 \lambda_\rho=\rho-\tfrac12,\qquad X(z)=\xi(\tfrac12+z),
\]
where \(\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)\). Sums with coefficients \(m_\rho\) run over distinct nontrivial zeta zeros \(\rho\), with \(m_\rho\) their multiplicities. Write \(\br{y}=(1+y^2)^{1/2}\). Call \(0<\alpha<1/2\) admissible if
\begin{equation}\label{eq:width}
 \bigl|\,|\Rea\lambda_\rho|-\alpha\,\bigr|
 \ge c_\alpha\br{\Ima\rho}^{-2}\quad\text{for every }\rho,\qquad c_\alpha>0.
\end{equation}
The zero count gives
\[
 \sum_\rho\br{\Ima\rho}^{-2}
 \ll\sum_{n\ge0}\frac{\log(2+n)}{1+n^2}<\infty .
\]
By Borel--Cantelli, almost every \(\alpha\) lies in only finitely many
intervals of radius \(\br{\Ima\rho}^{-2}\) about \(|\Rea\lambda_\rho|\).
Excluding the centers and decreasing \(c_\alpha\) for these finitely
many zeros gives \eqref{eq:width}.

Use \cite[Def.~9.2.2.9 and Lemma~9.2.2.10(2)]{Masullo}
with \(I=[-\alpha,\alpha]\) at Sobolev degree four,
\[
 H_4=L^2\bigl(\R,e^{2\alpha|u|}(1+u^2)^2\,du\bigr).
\]
For a Schwartz--Bruhat function \(\Phi\) on the adeles of \(\Q\) put
\[
 \Theta_\Phi(g)=|g|^{1/2}\sum_{a\in\Q^\times}\Phi(ag),
 \qquad \Phi(0)=0,\qquad \int_{\mathbf A_\Q}\Phi(x)\,dx=0 .
\]
Let \(V_4\) be the closed span in \(H_4\) of the norm-one averages
of these functions and \(P_{\rm geom}\) the orthogonal projection
onto \(V_4\). Put \(A_f v=f*v\). For \(L\to\infty\) let \(M_L\)
multiply by a measurable function satisfying
\[
 \one_{[-L+\delta_L,L-\delta_L]}\le M_L
 \le\one_{[-L-\delta_L,L+\delta_L]},\qquad
 \delta_L\ge0,\quad\delta_L\to0 .
\]
This includes the norm cutoffs in \cite[\S12.5]{Masullo} after
taking logarithms.

Let \(C=\mathbf A_\Q^\times/\Q^\times\) and \(K=\ker|\cdot|\).
In Masullo's Eq.~(A.3.2.1) the norm-one volume over \(\Q\) is
\(2\cdot 1\cdot 1/(1\cdot 2)=1\). Thus his global Haar measure
is probability Haar on \(K\) times \(du\) on the quotient.
The positive archimedean section identifies \(C\) with
\(K\times\R\). In Masullo's notation a radial test is
\(\phi(g)=f(\log|g|)\). Since \(f(0)=0\), this element of \(\mathcal D(C)\) vanishes on \(K\), as in his Theorem~12.5.1.1.
Let \(E_K\) denote averaging over \(K\). Radiality of \(\phi\) and
\(K\)-invariance of the weight, theta subspace and cutoff give
\[
 A(\phi)=E_KA(\phi)E_K,\qquad
 A(\phi)|_{\operatorname{im} E_K}=A_f,\qquad
 [P_{\rm geom},E_K]=[M_L,E_K]=0.
\]
Thus both full traces reduce to the trivial isotypic component with its
actual weighted inner product.

In \cite[(9.2.2.34), p.~417]{Masullo} the maximum of the
endpoint weights is \(e^{2\alpha|u|}\), and the power of
\(1+u^2\) is \(s/2=2\).
Definition~10.1.1.1 takes the closure of the theta functions
multiplied by \(|g|^{1/2}\); Definition~10.4.1.1 uses the
orthogonal projector for that weight.

For Masullo's cutoffs \cite[Def.~9.3.3.1(4)--(6)]{Masullo},
$0<\varepsilon<\Lambda^{-1}$. For $\Lambda>2$ the cutoff equals
one on $[1,\Lambda-\varepsilon]$ and, by inversion, on
$[(\Lambda-\varepsilon)^{-1},1]$. Thus in logarithmic coordinates
the support lies in $[-L,L]$ and the cutoff equals one on
$[-L+\delta_L,L-\delta_L]$, where
\[
 L=\log\Lambda,\qquad
 \delta_L=-\log(1-\varepsilon/\Lambda)\ll\Lambda^{-2}.
\]

Set
\begin{align*}
 R(f)&=m(\tfrac12)+m(-\tfrac12),\\
 W(f)&=\int_0^\infty f(u)\frac{e^{-u/2}}{1-e^{-2u}}\,du
       +\sum_{p}\log p\sum_{k\ge1}p^{-k/2}f(k\log p),\\
 \Delta_\alpha(f)&=\sum_{|\Rea\lambda_\rho|>\alpha}m_\rho m(\lambda_\rho).
\end{align*}
The prime sum is finite. The zero sum converges absolutely by rapid vertical decay.

\begin{theorem}\label{thm:main}
For an admissible width and each such \(f\), both cutoff orders have the same limiting trace
\begin{align}
 G_\alpha(f)
 &=\lim_{L\to\infty}\tr(M_LP_{\rm geom}A_f)
   =\lim_{L\to\infty}\tr(M_LA_fP_{\rm geom})\notag\\
 &=-\sum_{|\Rea\lambda_\rho|<\alpha}m_\rho m(\lambda_\rho).\label{eq:global}
\end{align}
Both cutoff limits in \eqref{eq:global} have error \(O_{\alpha,f}((1+L)^{-2})\). The trace comparison takes the form
\begin{equation}\label{eq:correct}
 G_\alpha(f)=W(f)-R(f)+\Delta_\alpha(f).
\end{equation}
For each admissible \(\alpha\),
\[
 \Delta_\alpha|_{C_c^\infty((0,\infty))}=0
 \quad\Longleftrightarrow\quad
 |\Rea\lambda_\rho|<\alpha\quad\text{for every }\rho .
\]
\end{theorem}

Consequently RH is equivalent to \(\Delta_{\alpha_j}\equiv0\)
on these tests for a sequence of admissible widths
\(\alpha_j\downarrow0\).
\subsection{The closed theta space}

\sectionopening{In this subsection, we characterize the closed theta space
by vanishing at the zeros in the strip. Section~\ref{sec:chiglobal}
uses this characterization for the nontrivial isotypic components.}

Fix an admissible $\alpha$ throughout the proof of
Theorem~\ref{thm:main}. Use \(H_0=L^2(\R,e^{2\alpha|u|}\,du)\) in addition to \(H_4\), and denote their Laplace transforms by \(\mathcal H_0,\mathcal H_4\).

For \(v\) of compact support, Plancherel on the two edges \(\Rea z=\pm\alpha\) gives the norm with weight \(2\cosh(2\alpha u)\), equivalent to the weight in \(H_0\). The strip Paley--Wiener theorem identifies \(\mathcal H_0\) with \(H^2\) on \(S_\alpha=\{|\Rea z|<\alpha\}\) with the boundary norm
\[
 \|F\|_{\partial}^2
 =\frac1{2\pi}\sum_{\pm}\int_\R |F(\pm\alpha+iy)|^2\,dy.
\]
Here \(H^2\) means holomorphic functions with uniformly bounded
\(L^2\) norms on the vertical lines in the strip \cite{BakanKaijser}.

Indeed, let \(v_x\)
be the inverse Fourier transform of \(F(x+i\,\cdot)\) with forward
kernel \(e^{iyu}\). The Cauchy--Riemann equations give
\[
 \partial_x v_x=u v_x,\qquad v_x=e^{xu}v_0,
\]
first in distributions on bounded \(u\)-intervals. Fatou's lemma
at both edges gives \(v_0\in H_0\). Dominated convergence now
gives the two \(L^2\) boundary values by Plancherel. Conversely
the transforms of elements of \(H_0\) satisfy the same vertical
bounds. We use the displayed boundary norm for \(\mathcal H_0\).

For \(F=\M v\), Plancherel applied to \(u^jv\) gives
\[
 \|v\|_{H_4}^2\asymp
 \sum_{\pm}\sum_{j=0}^2\int_\R
       |\partial_y^jF(\pm\alpha+iy)|^2\,dy .
\]
Thus \(F\in\mathcal H_0\) belongs to \(\mathcal H_4\) precisely
when these weak derivatives lie in \(L^2\). Orthogonal projections
use the original \(H_4\) norm.

Let \(B\) be the strip Blaschke product of the zeros of \(X\) in \(S_\alpha\), repeated according to multiplicity. With \(\kappa=\pi/(4\alpha)\), \(w(z)=\tan(\kappa z)\) maps the strip to the disk. The Blaschke condition follows from \(1-|w(\lambda_\rho)|\ll_\alpha e^{-2\kappa|\Ima\rho|}\) and the zero count. The product extends through every finite point of each edge, since the disk zeros can accumulate on the circle only at the two ends of the strip.

Let \(V_j\) be the closure in \(H_j\) of the norm-one averages of the normalized theta functions, \(j=0,4\). We prove
\begin{equation}\label{eq:theta}
 \M V_j=\mathcal H_j\cap B\mathcal H_0,\qquad j=0,4.
\end{equation}

For \(\Phi=a\otimes\bigotimes_p\one_{\Z_p}\) with \(a\) even
and Schwartz on \(\R\), write \(v_a=\Theta_\Phi/2\), pairing
the two signs. Then
\[
 v_a(\log t)=\sqrt t\sum_{n\ge1}a(nt),\qquad
 \M v_a(z)=\zeta(s)\int_0^\infty a(t)t^{s-1}\,dt,\qquad s=\tfrac12+z.
\]
The integral identity holds initially for \(\Rea s>1\).

Averaging over finite units and taking
the even part at infinity gives a finite sum of tensors with finite
factors \(\one_{p^{k_p}\Z_p}\), since locally constant radial functions
of compact support are finite linear combinations of ball indicators.
For \(d_0=\prod_p p^{k_p}\) the allowed rational arguments are
\(d_0\Z\setminus\{0\}\), so the extra Mellin factor is \(d_0^{-s}\).

The two vanishing conditions apply to the full sum. Poisson summation
then gives rapid decay at both ends \cite[\S\S2--4]{Meyer}.
Continue the summed identity to \(0<\Rea s<1\), where each real
Mellin integral is holomorphic.
The required vanishing jets are therefore preserved on taking the \(H_j\)-closure, since interior evaluations and their derivatives are continuous.

To see the division step, let \(B_n\) be a finite partial
product and \(F\) a transform with these jets. The quotient
\(F/B_n\) has removable poles and is in \(H^2\), since
\(|B_n|\) is bounded below off a compact subset of the open
strip. Indeed each factor has modulus one on the edges and its
modulus tends uniformly to one at both ends of the strip.
Thus \(\|F/B_n\|_\partial=\|F\|_\partial\).
For an infinite product a weakly convergent subsequence has
limit \(F/B\) by continuous evaluation away from the divisor.
This proves the inclusion into the right side of \eqref{eq:theta}.

For the reverse inclusion, \(X\) itself is the transform of a theta vector. Choose
\[
 a(t)=(D_t+1)D_t e^{-\pi t^2},\qquad D_t=t\,\frac{d}{dt}.
\]
Then \(a(0)=\int_\R a(t)\,dt=0\), and its Mellin transform is
\(\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\). For any \(U\in\mathcal H_j\) we have \(XU\in \M V_j\). Indeed
\[
 \sup_{|\Rea z|\le\alpha}|X^{(k)}(z)|
 \le\int_\R |u|^k e^{\alpha|u|}|v_a(u)|\,du<\infty
 \qquad(0\le k\le2)
\]
by rapid decay at both ends in the multiplicative variable.
The edge product rule gives
\(\|XU\|_{\mathcal H_j}\ll_\alpha\|U\|_{\mathcal H_j}\).
For an idèle $r$ with $\log|r|=t$, the function
$\Phi_r(x)=|r|^{-1/2}\Phi(r^{-1}x)$ satisfies both vanishing
conditions and $\Theta_{\Phi_r}(g)=\Theta_\Phi(r^{-1}g)$.
Thus for \(v\in C_c^\infty(\R)\), translation invariance gives
\[
 v*v_a=\int_\R v(t)v_a(\,\cdot-t)\,dt\in V_j,\qquad
 X\M v=\M(v*v_a)\in\M V_j.
\]
The assertion follows by density in \(H_j\).

We give the estimates for division by \(X\). The local partial fractions for \(\zeta'/\zeta\) \cite[Lemma 12.1]{MV}, integrated in the real direction from \(2+iy\), give for \(0\le\sigma\le2\) and large \(|y|\)
\begin{equation}\label{eq:short-product}
 \log|\zeta(\sigma+iy)|=
 \sum_{|\gamma-y|\le1}m_\rho\log\left|
      \frac{\sigma+iy-\rho}{2+iy-\rho}\right|
 +O(\log(2+|y|)),\qquad \gamma=\Ima\rho.
\end{equation}
One first integrates at heights distinct from the zero ordinates and then uses continuity at the nonzero points in question. On the edges, condition \eqref{eq:width} bounds the distances from nearby zeros from below by a negative power of \(\br{y}\). The same holds in disks about the edges of radius \(c'_\alpha\br{y}^{-2}\) for sufficiently small \(c'_\alpha>0\).

On horizontal lines at heights \(T_k\to\pm\infty\), chosen at distance \(\gg 1/\log(2+|T_k|)\) from the ordinates, \eqref{eq:short-product} holds with the same lower bound up to constants, uniformly across the strip. Such heights exist by \(N(t+1)-N(t-1)=O(\log(2+|t|))\). Together with Stirling this gives
\[
 |X(z)|^{-1}\le
 \exp\bigl(O_\alpha(|y|+\log^2(2+|y|)+1)\bigr)
\]
on these edge disks and horizontal lines. The first two derivatives of \(1/X\) on the edges obey the same type of bound by Cauchy's estimate.

We also record elementary edge estimates for \(B\). For a zero \(\lambda=x+i\gamma\), its factor has the form
\[
 b_\lambda(z)=\eta_\lambda
       \frac{\sin(\kappa(z-\lambda))}
            {\cos(\kappa(z+\bar\lambda))},\qquad |\eta_\lambda|=1.
\]
Writing \(t=\kappa(z+\bar\lambda)\), we have
\[
 b_\lambda'(z)=\eta_\lambda\kappa\cos(2\kappa x)\sec^2 t,\qquad
 b_\lambda''(z)=2\kappa\tan t\, b_\lambda'(z).
\]
On \(z=\pm\alpha+iy\), \(|b_\lambda|=1\), and \eqref{eq:width} gives
\[
 |\cos t|^2=\cos^2(\Rea t)+\sinh^2(\Ima t),\qquad
 |\sec t|\ll_\alpha
 \begin{cases}
  \br{\gamma}^{2}, & |y-\gamma|\le1,\\
  e^{-\kappa|y-\gamma|}, & |y-\gamma|>1 .
 \end{cases}
\]
Thus the zero count gives polynomial bounds in \(y\) for
\(\sum_\lambda |b_\lambda^{(j)}(z)|\), \(j=1,2\), counting multiplicities.
By the product rule the derivatives of order \(1,2\) of all finite
products and of \(B\) satisfy a common polynomial bound there.

For \(\epsilon>0\), let \(U_\epsilon=e^{\epsilon z^2}B/X\). The zeros in the denominator are removable. The preceding estimates and the maximum principle on the rectangles with heights \(T_k\) show \(U_\epsilon\in H^\infty(S_\alpha)\). Its first two derivatives on the edges are bounded as well, due to the Gaussian factor and the edge estimates. If \(F\in \mathcal H_j\cap B\mathcal H_0\), then
\[
 e^{\epsilon z^2}F=X\left[U_\epsilon\frac{F}{B}\right],
 \qquad U_\epsilon\frac{F}{B}\in\mathcal H_j.
\]
The bracket belongs to \(H^2\) by bounded multiplication.
For \(j=4\) its values on both edges satisfy
\[
 U_\epsilon F/B=(e^{\epsilon z^2}/X)F,\qquad
 \sup_{y\in\R}
 \left|\partial_y^l(e^{\epsilon z^2}/X)(\pm\alpha+iy)\right|
 <\infty\quad(0\le l\le2).
\]
The weak product rule gives membership in \(\mathcal H_4\)
without differentiating \(F/B\).

Finally \(e^{\epsilon z^2}F\to F\) in \(\mathcal H_j\) as \(\epsilon\downarrow0\), by dominated convergence on the edges, including the first two derivatives when \(j=4\). This proves \eqref{eq:theta}.

\subsection{Trace class and removal of cutoffs}

\sectionopening{In this subsection, we compute the trace on the quotient
and control the cutoff error in both operator orders. We use these
estimates again in Section~\ref{sec:diagonal}.}

Write \(\mathcal Q_j=\mathcal H_j/\M V_j\), and \(Q_j(m)\) for the quotient action by multiplication by \(m\). In degree zero we identify \(\mathcal Q_0\) with \(K_B=H^2(S_\alpha)\ominus BH^2(S_\alpha)\).

Enumerate the interior zero multiset as \((\lambda_n)\) (allowing a finite or empty list), and put \(B_n=\prod_{k\le n}b_{\lambda_k}\). The kernel in the boundary norm is
\[
 K_\lambda(z)=\int_{\mathbb R}
                  \frac{e^{(z+\bar\lambda)u}}{2\cosh(2\alpha u)}\,du
          =\frac{\kappa}{\cos(\kappa(z+\bar\lambda))}.
\]
The first formula follows by evaluation in the weighted
\(L^2\) model. The second is Euler's beta integral after
substituting \(t=e^{4\alpha u}\). With
\(k_\lambda=K_\lambda/K_\lambda(\lambda)^{1/2}\), the
orthonormal basis is \(e_n=B_{n-1}k_{\lambda_n}\). The identity \(K_{B_n}=K_{B_{n-1}}\oplus B_{n-1}K_{b_{\lambda_n}}\) follows from the isometry of multiplication by inner functions. The union is dense in \(K_B\) since \(\bigcap_n B_nH^2=BH^2\), by Blaschke division. Repeated zeros cause no change to this construction.

On the edges \(|B_{n-1}|=1\). Cancel this factor in both
arguments of the inner product and use the reproducing property at \(\lambda_n\). The diagonal entries are
\[
 \langle Q_0(m)e_n,e_n\rangle_{\partial}=m(\lambda_n).
\]
The kernel formula and the edge bounds give, with fixed \(c>0\) and \(C<\infty\),
\begin{equation}\label{eq:rows}
 |\partial_y^j e_n(\pm\alpha+iy)|
 \ll_\alpha \br{y}^{C}\br{\gamma_n}^{C}e^{-c|y-\gamma_n|},
 \quad 0\le j\le2,\qquad \gamma_n=\Ima\lambda_n.
\end{equation}
Indeed, use the product rule for \(B_{n-1}\) and the cosine denominator for \(k_{\lambda_n}\), with \eqref{eq:width} in \(|y-\gamma_n|\le1\). For a bounded holomorphic multiplier \(m\) rapidly decreasing on
the edges (as for \(m_f\) and its polynomial multiples by integration
by parts uniformly on the closed strip), \(\sum_n\|m e_n\|_{\partial}<\infty\), by \eqref{eq:rows} and the zero count. The rank-one expansion in this orthonormal basis converges in trace norm. In particular,
\begin{equation}\label{eq:tracezero}
 \tr Q_0(m)=\sum_n m(\lambda_n).
\end{equation}

For degree four take \(m=m_f\). For \(j=0,1,2\), integration by
parts with \(u^jf(u)\) gives rapid vertical decay of \(m^{(j)}\)
uniformly on the closed strip. The weak product rule and
\eqref{eq:theta} therefore give bounded multiplication on
\(\mathcal H_4\) preserving \(\M V_4\).

By \eqref{eq:theta} the natural map
\(J:\mathcal Q_4\to\mathcal Q_0\) is bounded and injective.
Take \(r(z)=(b_0^2-z^2)^{-N}\) with \(b_0>\alpha\) and
\(N>C+1\), where \(C\ge0\) is as in \eqref{eq:rows}. On both edges,
\[
 |\partial_y^l r|\ll\br y^{-2N},\qquad
 |\partial_y^l(r e_n)|\ll
 \br{\gamma_n}^{-2}e^{-c|y-\gamma_n|/2}\quad(0\le l\le2),
\]
since \(\br{\gamma_n}\ll\br y\br{y-\gamma_n}\).
Thus \(\sum_n\|r e_n\|_{\mathcal H_4}<\infty\), and
\(L:\mathcal Q_0\to\mathcal Q_4\), \(e_n\mapsto[r e_n]\),
is trace class with \(JL=Q_0(r)\).
Intertwining and injectivity of \(J\) yield
\[
 Q_4(m)=L Q_0(m/r)J,\qquad
 \tr Q_4(m)=\tr\bigl(Q_0(m/r)JL\bigr)=\tr Q_0(m).
\]
Here \(Q_0(m/r)\) is trace class by the same edge estimate, and the two quotient multiplier actions compose as multiplication of symbols. This proves \eqref{eq:tracezero} in degree four, in the quotient of the original weighted norm.

Let \(E_Y\) project orthogonally onto
\(\operatorname{span}\{e_n:|\gamma_n|\le Y\}\). By the zero count,
\eqref{eq:rows} and rapid decay of \(m/r\), for every \(A>0\),
\[
 \operatorname{rank}E_Y\ll Y\log(2Y),\qquad
 \|Q_0(m/r)(1-E_Y)\|_1\ll_A Y^{-A}.
\]
Approximating \(Q_4(m)\) by \(LQ_0(m/r)E_YJ\) with \(Y=\sqrt{k}\)
gives \(\sigma_k(Q_4(m))\ll_A k^{-A}\) for every \(A>0\).

Put \(P=1-P_{\rm geom}\). Translation invariance of \(V_4\)
identifies \(PA_f\) with the lift of \(Q_4(m)\) by the orthogonal
complement. We prove that \(A_fP\) is also trace class and give a
rate for both scalar cutoff limits.

For any fixed log interval and any smooth function \(v\) supported
there, put
\[
 I_Yv(u)=\frac{v(u-Y)}{e^{\alpha|Y|}(1+Y^2)}.
\]
This translation has uniformly bounded operator norm from ordinary
\(L^2\) on the fixed interval to \(H_4\). Its inverse after restriction
to the translated interval is also uniformly bounded. Let \(N\) be
the exponent in \(r(z)=(b_0^2-z^2)^{-N}\) above. Put \(F_Y=\M(I_Yv)\). Since \(v\) is smooth with compact
support, \(F_Y/r\in\mathcal H_0\). Writing brackets for quotient
classes, we have
\[
 JL[F_Y/r]_0=Q_0(r)[F_Y/r]_0=[F_Y]_0=J[F_Y]_4 .
\]
Injectivity of \(J\) and the edge norms give
\begin{align}
 \|PI_Yv\|_{H_4}
 &=\|L[\M(I_Yv)/r]\|_{\mathcal Q_4}\notag\\
 &\ll_\alpha (1+Y^2)^{-1}\|v\|_{H^{2N}} .
 \label{eq:localized-quotient}
\end{align}

Indeed, for \(\Rea z=\pm\alpha\),
\[
 \frac{F_Y(z)}{r(z)}
 =\frac{e^{Yz-\alpha|Y|}}{1+Y^2}(b_0^2-z^2)^N\M v(z),
 \qquad |e^{Yz-\alpha|Y|}|\le1 .
\]
Apply Plancherel to \(e^{\pm\alpha u}v(u)\) and its first \(2N\)
derivatives, extending \(v\) by zero.

Choose a smooth partition of unity \(\sum_{n\in\mathbb Z}\psi_n=1\)
by translates of a nonnegative compactly supported function. For
\(D=A_f\) and \(D=A_f^*\), the localized operator \(D\psi_n\) acts
between two intervals of fixed length centered at \(Y=n\). On intervals disjoint from zero
the kernel is smooth in the \(I_n\) coordinates. Its derivatives
are uniformly bounded for \(|n|\) larger than both radii. For \(A_f\) this is convolution by \(f\). For its Hilbert
adjoint the corresponding kernel in the original coordinates is
\[
 \overline{f(y-x)}\,\frac{w(y)}{w(x)},\qquad
 w(u)=e^{2\alpha|u|}(1+u^2)^2 ,
\]
and the weight ratio and its derivatives are uniformly bounded
on the translated rectangles away from zero.

Extend the smooth
localized kernels to a fixed larger torus, with a smooth cutoff in the range variable equal to one on the given interval. After Fourier expansion,
multiply the two factors by fixed smooth bumps supported inside the
torus chart and equal to one on the respective kernel supports.
This permits zero extension in the Sobolev norms. The resulting series
give uniformly bounded trace norms as operators from ordinary
\(L^2\) into \(H^{2N}\). By \eqref{eq:localized-quotient},
\[
  \|PD\psi_n\|_1\ll_{\alpha,f}(1+n^2)^{-1}
   \qquad(D=A_f,\ A_f^*).
\]
On the finitely many central rectangles the same trace-class claim
follows from the smooth unweighted kernel and bounded weight
multipliers. Summing the localized operators proves that
\(PA_f\) and \(PA_f^*\) are trace class, and therefore so is \(A_fP\).
Their trace values satisfy
\(\tr(PA_f)=\tr(A_fP)=\tr(PA_fP)=\tr Q_4(m)\), by the orthogonal
decomposition.

For the cutoff \(M_L\), only intervals with \(|n|\ge L-O(1)\)
meet the support of \(1-M_L\). It follows that
\begin{equation}\label{eq:comm}
 \|PA_f(1-M_L)\|_1+\|(1-M_L)A_fP\|_1
       \ll_{\alpha,f}(1+L)^{-1}.
\end{equation}
The second term uses the same estimate for \(PA_f^*\) and adjointness.

On full intervals in the tail, write the preceding expansion in \(H_4\) as
\[
 D\psi_n=\sum_j (I_n v_{nj})\otimes(I_n w_{nj})^*,\qquad
 \sum_j\|v_{nj}\|_{H^{2N}}\|w_{nj}\|_{H^{2N}}\ll_{\alpha,f}1 .
\]
Indeed, for $w(x)=e^{2\alpha|x|}(1+x^2)^2$,
\[
 \langle I_n v,I_n z\rangle_{H_4}
 =\int v(u)\overline{z(u)}W_n(u)\,du,\qquad
 W_n(u)=w(n+u)/w(n).
\]
The second factor therefore acquires $W_n^{-1}$. On the fixed
interval $\|W_n^{\pm1}\|_{C^{2N}}\ll_{\alpha,N}1$ for large $|n|$.
Since \(P=P^*=P^2\), applying \eqref{eq:localized-quotient} twice gives
\[
 |\tr(PD\psi_n)|\le
 \sum_j\|PI_n v_{nj}\|_{H_4}\|PI_n w_{nj}\|_{H_4}
 \ll_{\alpha,f}(1+n^2)^{-2}.
\]
Only a bounded number of intervals meet the transitions of the
cutoff, and each of those has the single-factor bound
\(O_{\alpha,f}((1+L)^{-2})\) from \eqref{eq:localized-quotient}.
The remaining intervals contribute \(O_{\alpha,f}((1+L)^{-3})\).
Indeed
\[
 \tr(M_LPA_f)=\tr(PA_fM_L),\qquad
 \tr(M_LA_fP)=\overline{\tr(PA_f^*M_L)} .
\]
Thus both scalar errors are \(O_{\alpha,f}((1+L)^{-2})\)
without commuting the cutoff with the projection.

The bare \(M_LA_f\) is trace class and its trace is
\(f(0)\int M_L(u)\,du=0\). This follows from the diagonal
formula on a bounded rectangle for the smooth kernel before
multiplication by \(M_L\); all weight changes there are bounded.
Consequently both global geometric traces equal
\(-\tr Q_4(m)+O_{\alpha,f}((1+L)^{-2})\).
No differentiability of the cutoff multiplier is used for the
error in \eqref{eq:comm}.

\subsection{The boundary term}

\sectionopening{In this subsection, we move the line of integration to the
edge of the strip. The residues give the correction term, and
Section~\ref{sec:local} identifies the local integrals.}

For real \(c\) and a symbol \(H\) regular on its line with at most polynomial growth there, define
\[
 \mathcal B_c(H)=\frac1{2\pi i}\int_{\Rea z=c}
                 (m(z)+m(-z))H(z)\,dz,
\]
oriented upwards. For \(b>1/2\), expand \(X'/X\) on \(\Rea z=b\):
\[
 \frac{X'}{X}(z)=
 \frac1{z-\tfrac12}+\frac1{z+\tfrac12}
 +\frac12\psi\!\left(\frac{z+\tfrac12}{2}\right)
 -\frac12\log\pi+\frac{\zeta'}{\zeta}(z+\tfrac12).
\]
For a rational term \(1/(z+c_0)\) with \(b+c_0>0\), insert its integral \(\int_0^\infty e^{-(z+c_0)v}\,dv\) and use Laplace inversion. The \(m(z)\) part gives \(\int_0^\infty f(v)e^{-c_0v}\,dv\) and the \(m(-z)\) part vanishes. The two poles therefore give \(R(f)\).

The digamma series gives the negative of the real integral defining \(W(f)\). Its renormalized summands are \(1/(2n+2)-1/(z+\tfrac12+2n)\). Their partial sums are \(O_b(\log(2+|y|))\) on \(z=b+iy\), by splitting at \(n\asymp 1+|y|\). This justifies integration term by term against the rapidly decreasing test. The constants give multiples of \(f(0)=0\), and the resulting integrals sum absolutely since the support of \(f\) is away from zero.

The absolutely convergent Euler series gives the negative of the prime sum. We obtain
\begin{equation}\label{eq:outer}
 \mathcal B_b(X'/X)=R(f)-W(f).
\end{equation}
The archimedean kernel agrees with the real orbital calculation. The even projection gives the two summands
\(\tfrac12 e^{u/2}(1/|1-e^u|+1/(1+e^u))\), whose sum for \(u>0\) is \(e^{-u/2}/(1-e^{-2u})\).
At a prime \(p\) and \(|x|_p=p^k>1\), the orbital density \(|x|_p^{1/2}/|1-x|_p\) equals \(p^{-k/2}\), and each multiplicative shell has unit mass with the units so normalized. These are the local terms of \cite[\S VII, Theorem 4]{Connes}. The identity contribution proportional to \(f(0)\) is zero.

For finite \(E\) of primes, let \(D_E(z)=\prod_{p\in E}(1-p^{-1/2-z})\). Direct series inversion on any \(c>-1/2\) gives
\[
 \mathcal B_c(D_E'/D_E)=
       \sum_{p\in E}\log p\sum_{k\ge1}p^{-k/2}f(k\log p).
\]
Thus \((\mathcal B_b-\mathcal B_\alpha)((XD_E)'/(XD_E))
=(\mathcal B_b-\mathcal B_\alpha)(X'/X)\) at every finite stage. Convergence of the Euler product on the outer edge supplies no inner-edge convergence. In fact \(D_E'(\alpha)/D_E(\alpha)=\sum_{p\in E}\log p/(p^{1/2+\alpha}-1)\) diverges as \(E\) exhausts the primes.

By \eqref{eq:width} and the local logarithmic derivative estimate,
\[
 |(X'/X)(\pm\alpha+iy)|\ll_\alpha \br{y}^2\log(2+|y|).
\]
Thus the edge integrals converge absolutely.
Since \(X(-z)=X(z)\), \(\mathcal B_\alpha(X'/X)\) equals the difference of the two upward edge integrals with test \(m(z)\). The residue theorem gives
\[
 \mathcal B_\alpha(X'/X)=\sum_{|\Rea\lambda_\rho|<\alpha}
                        m_\rho m(\lambda_\rho)=-G_\alpha(f).
\]
The horizontal integrals tend to zero along the separated heights used in \eqref{eq:short-product}, by the local logarithmic derivative estimate and rapid vertical decay. Beyond \(\Rea s=2\) the convergent
Euler series and Stirling give \(X'/X=O_b(\log(2+|\Ima s|))\)
on these horizontals, and reflection covers the opposite side.
Moving the right edge from \(b\) to \(\alpha\) crosses precisely the right-hand omitted zeros. The test \(m(z)+m(-z)\), together with the symmetry of \(X\), accounts for both sides. Hence
\[
 \mathcal B_b(X'/X)-\mathcal B_\alpha(X'/X)=\Delta_\alpha(f).
\]
This proves \eqref{eq:correct} through the cutoff boundaries.

Finally, suppose \(\Delta_\alpha\) vanishes on all one-sided tests and let \(\lambda_0\) be an omitted zero. Choose a bump \(f\) supported in \(u>0\) with \(m(\lambda_0)\ne0\). Apply the assumed equality to \(f(u-T)\), \(T\ge0\), and Laplace-transform in \(T\), initially for \(\Rea z>1/2\). The result is
\[
 0=\sum_{|\Rea\lambda_\rho|>\alpha}
       \frac{m_\rho m(\lambda_\rho)}{z-\lambda_\rho}.
\]
The series is meromorphic by rapid decay and the zero count. Its residue at \(\lambda_0\) is nonzero, a contradiction. The converse is immediate from the empty sum, completing Theorem~\ref{thm:main}.

\subsection{The rational source comparison}
\label{sub:mas-source-gap}

\sectionopening{In this subsection, we identify the step on p.~520 of
\cite{Masullo} for which Sections~\ref{sec:local}
and~\ref{sec:diagonal} give a separate trace comparison.}

In Masullo's draft~\cite{Masullo}, Section~12.3 on p.~514 announces
the global-to-\(S\)-local comparison. Footnote~1 marks the section
for insertion. On p.~520 the proof of Theorem~12.5.1.1 applies
the local calculation of Theorem~12.4.1.1 to the integrated
\(S\)-part of the global kernel. Equation~(11.3.1.4) defines the
successive shell differences. Identification of the remaining
\(S\)-part with the \(S\)-local kernel requires a comparison beyond
that shell definition. In the trivial isotypic component over
\(\mathbb Q\), the comparison for the original global projection
and the Weil local terms is \eqref{eq:correct}, including the
residues of the zeros outside the strip.

For clarity, the data taken from \cite{Masullo} are the weighted
space, theta subspace and orthogonal projection specified above,
the periodization condition (12.4.1.4) and the local Fourier expression (12.4.1.24).
We compute both traces here. In particular, the one-sided local
cutoffs in Section~\ref{sec:local} address the issue raised in
footnote~2 on p.~514. Theorem~\ref{thm:shift} compares the integrated
diagonals for these cutoffs. It requires no identification of the
underlying global and local spaces.

\section{Compact tests for the omitted divisor}\label{sec:compact}

\sectionopening{In this section, we use compactly supported tests
to isolate a conjugate pair of zeros in the correction term of
Section~\ref{sec:trace}. The resulting prime sums enter
Section~\ref{sec:bands}.}

Write \(X\) for a positive scale, \(T=\log X\) and \(z_\rho=\rho-1\).
The completed function \(X(z)\) will no longer be needed. Choose a nonnegative smooth compactly supported weight \(w\)
and a real \(t\) with \(t+\operatorname{supp}w\subset(0,\infty)\). Put
\[
 f_t(u)=e^{-u/2}(1-e^{-u})w(u-t),\quad
 D_p=\frac{p-1}{p^2},\qquad
 S_w(t)=\sum_pD_p\log p\,w(\log p-t).
\]
\begin{lemma}\label{lem:weight}
Fix an admissible width \(\alpha\). If \(0\le w\le1\), \(\int w=b\) and \(t+\operatorname{supp}w
\subset[\log U,\infty)\), \(U\ge2\), then
\begin{align*}
 S_w(t)-b&=G_\alpha(f_t)-\Delta_\alpha(f_t)-E_t,\\
 E_t&=\sum_p\sum_{k\ge2}(\log p)p^{-k}(1-p^{-k})w(k\log p-t)\\
 &\quad+\int_0^\infty
 \left(\frac{e^{-u}}{1+e^{-u}}+e^{-2u}\right)w(u-t)\,du,
 \qquad 0\le E_t\ll_b U^{-1/2}.
\end{align*}
\end{lemma}
\begin{proof}
The prime term is exact since \(p^{-1/2}f_t(\log p)=D_pw(\log p-t)\).
The two pole terms integrate \((1-e^{-2u})w(u-t)\).
Apply \eqref{eq:correct}. The prime-power tail follows by partial
summation from
\(\sum_{p^k\le y,k\ge2}\log p\ll\sqrt y\), by Chebyshev's bound
summed over \(2\le k\le\log_2 y\). The integral is \(O(b/U)\).
\end{proof}

\subsection{A family with a common period}

\sectionopening{In this subsection, we choose tests whose translates give
a prime excess on disjoint intervals of fixed logarithmic length.
Section~\ref{sec:dirsplit} treats the analogous sums in a residue class.}

Suppose \(\Delta_\alpha\ne0\) for an admissible width. By symmetry
choose \(\rho_*\) with \(\beta_*=\Rea\rho_*>1/2+\alpha\).
Fix
\[
 0<\delta<10^{-3},\quad 12\delta<\beta_*-1/2-\alpha,\quad
 a=1/2-\delta,\quad \xi=\delta/1000.
\]
For any fixed prime \(q\), put \(b=\log q\),
\(m=q^{\lfloor aT/b\rfloor}\asymp X^a\).
Here \(m\) is an integer, and test transforms are denoted by \(m_f\).
\begin{proposition}\label{prop:smooth}
For all large \(X\) there is a weight \(w=w_X\) with
\[
 \sum_{j\in\Z}w(y+jb)=1,\qquad
 \operatorname{supp}w\subset[-\tfrac12\xi\log m,\tfrac12\xi\log m],
 \qquad 0\le w\le1,\quad \|w'\|_\infty\ll1 .
\]
There is a union \(\mathcal H\subset[m^{-\xi},m^\xi]\) of
\(\asymp\log m\) closed intervals with logarithmic lengths and
intervening logarithmic gaps bounded above and below by positive
constants such that
\[
 S_w(T-\log s)\ge b+X^{-1/2+7\delta}\qquad(s\in\mathcal H).
\]
\end{proposition}
\begin{proof}
Take an even smooth probability density \(h\) supported in \([-1,1]\)
of positive variance. Set \(h_r(v)=r^{-1}h(v/r)\),
\(F(z)=\int h(v)e^{zv}\,dv\), \(I_b(z)=\int_0^b e^{zv}\,dv\).
For \(N=\lfloor cT\rfloor\) take
\[
 w=\one_{[0,b]}*h_r^{*N},\qquad
 \widehat w(z)=\int w(v)e^{zv}\,dv=I_b(z)F(rz)^N.
\]
The period identity follows by integration of the tiling by
intervals. Also \(\int w=b\), and
\(\|w^{(j)}\|_1\le b\|h_r^{(j)}\|_1\),
\(\|w'\|_\infty\le\|h_r'\|_1\) for \(N\ge1\).
We take \(0<r<1\), \(cr<a\xi/4\), so the support condition holds.

We specify \(r,c\) to isolate one pair \emph{among the omitted zeros}.
For \(z=z_\rho\) in this set write
\[
 d_z(v)=v\Rea z+c\log|F(rz)|.
\]
Choose \(r\) avoiding all zeros of \(F(rz)\) and all equalities
\(|F(rz)|=|F(rz')|\) for distinct nonconjugate \(z,z'\) with
the same real part. Indeed
\[
 |F(rz)|^2=1+r^2\left(\int v^2 h(v)\,dv\right)\Rea(z^2)+O_z(r^4).
\]
The real analytic differences are nontrivial, so the exclusions
are countable. Now choose \(c>0\) small enough that
\(d_{z_*}(1)>-1/2+\alpha+11\delta\), avoiding all ties at \(1\)
except conjugation. This again excludes only countably many values.

For \(v\) near \(1\) the rates tend uniformly to \(-\infty\)
with the ordinate by integration by parts in \(F\).
Thus for some \(\eta,\epsilon>0\) a single pair \(z_0,\bar z_0\)
maximizes throughout \(|v-1|\le\epsilon\), with
\[
 d_{z_0}(v)>-1/2+\alpha+10\delta,\qquad
 d_z(v)\le d_{z_0}(v)-\eta
 \quad(z\ne z_0,\bar z_0).
\]
There is no real zero in \(0<\rho<1\) by the alternating zeta series.
Take \(\gamma_0=\Ima z_0>0\).
For \(t=T-\log s\), \(|\log s|\le\min(\epsilon T,\xi\log m)\),
put \(U=Xm^{-2\xi}\). Then
\[
 m_{f_t}(\rho-1/2)=e^{tz_\rho}\widehat w(z_\rho)
                         -e^{t(z_\rho-1)}\widehat w(z_\rho-1).
\]
For \(-2\le\Rea z\le0\), two integrations by parts give
\[
 |e^{tz}\widehat w(z)|\ll_{b,r} U^{\Rea z}(1+|\Ima z|)^{-2}.
\]
Consequently the second terms summed over all zeros are \(O(U^{-1})\)
and \(G_\alpha(f_t)\ll U^{-1/2+\alpha}\).

Write \(T'=(N-2)/c=T+O(1)\). For \(|t/T-1|\le\epsilon/2\)
and large \(T\), we have \(|t/T'-1|\le\epsilon\). Over the
omitted zeros outside the maximizing pair,
\[
 \begin{aligned}
 \sum_\rho' m_\rho |e^{tz_\rho}\widehat w(z_\rho)|
 &\le b e^{T'(d_{z_0}(t/T')-\eta)}
            \sum_\rho m_\rho |F(rz_\rho)|^2\\
 &\ll e^{T(d_{z_0}(t/T)-\eta)}.
 \end{aligned}
\]
The last sum converges by rapid decay and the zero count, and
\(T'd_{z_0}(t/T')=Td_{z_0}(t/T)+O(1)\).

Since $\Rea z_0<0$ and $N=cT+O(1)$,
\[
 |I_b(z_0)|=\frac{|e^{bz_0}-1|}{|z_0|}>0,\qquad
 e^{t\Rea z_0}|F(rz_0)|^N\asymp e^{T d_{z_0}(t/T)} .
\]
The principal part of \(-\Delta_\alpha(f_t)\) is
\[
 2m_{\rho_0}|I_b(z_0)|e^{t\Rea z_0}|F(rz_0)|^N
 \cos(\theta_T-\gamma_0\log s),
\quad
 \theta_T=\arg(-I_b(z_0)F(rz_0)^N)+T\gamma_0 .
\]
Retain the complete intervals on which the cosine is at least \(1/2\)
inside the smaller interval and \(|\log s|\le\xi\log m\).
Their lengths and gaps in \(\log s\) are \(2\pi/(3\gamma_0)\)
and \(4\pi/(3\gamma_0)\). On them the principal part is
\(\gg X^{-1/2+\alpha+10\delta}\);
\(U^{-1/2+\alpha}\le X^{-1/2+\alpha+a\xi}\).
Lemma~\ref{lem:weight} proves the assertion.
\end{proof}

\section{One choice of primes for all dilations}\label{sec:bands}

\sectionopening{In this section, we replace the smooth weights of
Section~\ref{sec:compact} by the characteristic function of a
single set that works for all the prescribed dilations.}

\begin{proposition}\label{prop:round}
Under Proposition~\ref{prop:smooth} there are compact bands
\(L^\circ\subset L\subset[m^{-\xi},m^\xi]\) satisfying \eqref{lowtile}, with
\[
 |L^\circ|_{\log}\ge b-m^{-3},\qquad
 \#\pi_0(L)+\#\pi_0(L^\circ)\le 2\lceil bm^2\rceil ,
\]
and
\begin{equation}\label{eq:excess}
 \inf_{s\in\mathcal H}\sum_{sp/X\in L^\circ}D_p\log p
 \ \ge\ \log q+m^{-1+\xi}.
\end{equation}
\end{proposition}
\begin{proof}
We give a bounded-differences argument for the random selection
in \cite[\S3.4]{E}. In log coordinates take
\(J=\lceil bm^2\rceil\), \(\ell=b/J\), \(\tau=m^{-12}\).
For \(0\le j<J\), choose all \(\varepsilon_j,k_j\) independently with
\[
 \varepsilon_j\sim\operatorname{Unif}[-\ell/10,\ell/10],\qquad
 \Pr(k_j=k)=w((j+1/2)\ell+kb)\quad(k\in\Z).
\]
Thus the probabilities use the unperturbed centers. Put
\[
 c_j=j\ell+\varepsilon_j,\qquad c_{j+J}=c_j+b,\qquad
 B_i=\bigcup_{0\le j<J}([c_j+i\tau,c_{j+1}-i\tau]+k_jb)
 \quad(i=0,1,2).
\]
Take \(\log L=B_0\), \(\log L^\circ=B_1\), with \(B_2\) auxiliary.

The cells tile modulo \(b\), so their lifts have disjoint interiors,
\(L\) is a fundamental domain for \(q^\Z\) up to endpoints, and
\[
 |L|_{\log}=\sum_{j=0}^{J-1}(c_{j+1}-c_j)=b .
\] Every point of a chosen lifted cell lies within
\(2\ell\) of its nominal center in the support of \(w\), and hence the
bands lie in the required range. After merging touching cells,
positive gaps and lengths in \(\log L\) are at least \(4\ell/5\)
by periodicity of the cut grid. In \(\log L^\circ\) they are
at least \(\tau\). Also
\[
 \int_{L\setminus L^\circ}\frac{du}{u}\le 2J\tau\le m^{-3},
 \qquad \operatorname{dist}(L^\circ,\R\setminus L)
 \ge \tfrac12 m^{-\xi}\tau.
\]
Exponentiation preserves polynomial lower bounds on lengths and
gaps. In particular
\[
 \#\pi_0(L)+\#\pi_0(L^\circ)\le 2J\ll_q m^2,\qquad
 \operatorname{dist}(L^\circ,\R\setminus L)\ge m^{-16}.
\]

Fix \(v\in\log\mathcal H\), \(y_p=\log p+v-T\),
\(a_p=D_p\log p\). Write \(Z_v=\sum_p a_p\one_{B_2}(y_p)\).
For a fixed \(y\) the probability of distance at most \(2\tau\)
from a periodic cut is at most $20\tau/\ell$. Indeed, at most
one $j\ell$ lies within $\ell/10+2\tau$ modulo $b$, and the
density of $\varepsilon_j$ is $5/\ell$. Otherwise the unique
cell containing \(y\) modulo \(b\) lifts to cover it with
conditional probability \(w(y)+O(\ell)\) by the derivative bound.
Only \(U\le p\le Xm^{2\xi}\) can contribute to either weight,
where \(U=Xm^{-2\xi}\). Thus, with \(E=X^{-1/2+7\delta}\),
\[
 \mathbb E Z_v\ge b+E-O((\ell+\tau/\ell)\log X)
                  \ge b+3E/4.
\]
Here \(\sum a_p\ll\log X\) on this range by partial summation.

For clarity, bound the change in \(Z_v\) under resampling one
variable uniformly over all realizations. For a lift at \(j\)
only residues within \(2\ell\) of \(j\ell\bmod b\) matter.
For a cut at \(j\) the same bound covers both neighboring cells.
Let \(A_j\) be the sum of the \(a_p\) in this neighborhood within
the indicated prime range. Then
\[
 \sum_j A_j\ll\log X,\qquad
 \max_j A_j\ll(\ell+1/U)(\log X)^2\ll_q m^{-2}(\log X)^2.
\]
Indeed there are \(O_b(\log X)\) translates meeting the range.
Each corresponds to a real interval \([Y,Ye^{4\ell}]\)
with \(Y\gg U\). Even counting all integers gives
\(O((Y\ell+1)(\log X)/Y)\) for the mass of that interval.
Also \(m^2/U\le X^{-2\delta+2a\xi}=o(1)\). Each residue is in
only boundedly many neighborhoods.

Let \(\mathcal F_i\) be generated by the first \(i\) variables and
\(M_i=\mathbb E(Z_v\mid\mathcal F_i)\). For either variable at \(j\),
the conditional range of \(M_i-M_{i-1}\) has length at most \(A_j\).
Hoeffding's lemma and successive conditioning give, for \(h>0\),
\[
 \mathbb E(e^{-h(M_i-M_{i-1})}\mid\mathcal F_{i-1})
 \le e^{h^2 A_j^2/8},\qquad
 \mathbb E e^{-h(Z_v-\mathbb E Z_v)}
 \le e^{(h^2/4)\sum_j A_j^2}.
\]
Taking \(h=E/(2\sum_j A_j^2)\) gives
\[
 \Pr(Z_v<b+E/2)\le
 \exp\!\left(-\frac{E^2}{16\sum_j A_j^2}\right)
 \le \exp\!\left(-c_1\frac{X^{12\delta}}{(\log X)^3}\right).
\]

Take a maximal \(\tau/2\)-separated subset of \(\log\mathcal H\).
It is a net of radius \(\tau/2\) with at most
\(1+4\xi\log m/\tau\) points. Summing the probability bounds gives a choice
valid at every point of the net. Every prime counted there remains in
the singly trimmed cell for every displacement of at most \(\tau/2\).
Now \(E/m^{-1+\xi}\asymp X^{6\delta-a\xi}\to\infty\), proving
\eqref{eq:excess}.
\end{proof}

\section{From the trace discrepancy to a covolume bound}\label{sec:tensor}
\label{bridge}\label{bridgepositive}

\sectionopening{In this section, we use the lattice index of
Section~\ref{sec:lattice} to contradict the prime excess of
Section~\ref{sec:bands}.}

Take \(K=\Q\) and fix a prime \(q\ge1000\).
For the next proposition take any \(0<\delta<10^{-3}\) and put
\[
 b=\log q,\quad \xi=\delta/1000,\quad
 m=q^{\lfloor(1/2-\delta)\log X/b\rfloor}.
\]
The proposition assumes nothing about zeros.

The arithmetic arguments in the
later parts are stated over a Galois field to preserve the field
and residue conventions of \cite{LiuCov}. In this section we specialize to \(d=1\),
\(\theta=h=1\), so \(W_p(1)=1\) in \eqref{prime}.
In Section~\ref{sec:dirsplit} we instead use the cyclotomic weights
\(W_p(\theta)=\one_{p\equiv\theta\bmod M}\) at \(p\nmid M\).
Section~\ref{nf:arithmetic} uses the full conjugacy class weights.
The field \(F_e=\Q(\zeta_{2^e})\) used for the auxiliary coordinates
can still have large degree.

\begin{proposition}\label{prop:single-index}
Fix \(\ell_0,C_L>0\). There exist \(B_0,C_0,X_0\) depending
only on \(q,\delta,\ell_0,C_L\) with the following property.
For \(X\ge X_0\) let \(L^\circ,L\) satisfy \eqref{lowtile} with
component count at most \(C_Lm^2\) and \(|L^\circ|_{\log}\ge b-m^{-3}\).
Suppose \(\mathcal H\subset[m^{-\xi},m^\xi]\) contains \(B_0\)
disjoint closed intervals of logarithmic length at least \(\ell_0\).
With \(R=q^{3m}\) and \(\mu_s=R^{-1}\log[\Z^R:\Lambda_s]\)
for the lattice of Section~\ref{sec:lattice}, we have
\[
                  \inf_{s\in\mathcal H}\mu_s\le mb+C_0 .
\]
\end{proposition}
\begin{proof}
At a prime with \(sp/X\in L^\circ\) the last two coordinates
of the lattice index select \(m\) residues and a nonzero residue,
respectively. The first coordinate is unrestricted. Thus the
proportion in the uniform residue model is
\((m/p)(1-1/p)=mD_p\), and Theorem~\ref{index} gives uniformly
\[
 \mu_s=m\sum_{sp/X\in L^\circ}D_p\log p+O(X^{-1/2}).
\]

The fixed prime \(q\) lies below the range for large \(X\).
Suppose no such constants exist. For successive integers $A\ge1$
take counterexamples with $B_0=A^2$, $C_0=(b+3)A$ and
$X=X_A\ge A$, increasing strictly. Choose the lower threshold
for $X$ at each step so that $A\le\lfloor\sqrt{\log m}\rfloor$.
Keep only the union of \(A^2\) intervals in \(\mathcal H\).
Thus for large \(A\),
\[
 m\inf_{s\in\mathcal H}\sum_{sp/X\in L^\circ}D_p\log p
                       \ge mb+(b+2)A .
\]
Fix the pair \(H,J\) and tower of Lemma~\ref{simultower}
for the whole sequence.

Apply Proposition~\ref{carryfree} with these \(A,m\) and the same
\(L^\circ,L\). This gives graph tensors with \(n\ge1\) functions \(y_j\),
\[
 H_*\le(m+A)b+O(1)\le mb+(b+1)A,\qquad
 J(T^+)-H(T)-\mathcal B\ge n((b\Delta/100) A-O(1)).
\]
Here \(\Delta=\tfrac12(3/\sqrt{10}-2/\sqrt5)>0\) is the constant of
Section~\ref{lowsec} and \(\mathcal B\) is defined in
\eqref{upperineq}. The digit proposition supplies the local and
size conditions of Theorem~\ref{uppermain}, and
\(m(b-|L^\circ|_{\log})\le m^{-2}\). The first inequality
above for the prime sum gives \eqref{upperprime}.
In particular \(m\) satisfies \eqref{upperorder} and the component
bound is fixed along the sequence. By Theorem~\ref{uppermain},
\[
 \frac{b\Delta}{100}A-O(1)
 \le \frac{J(T^+)-H(T)-\mathcal B}{n}
 \le C/A,
\]
with $C$ independent of $A$ and $n$, a contradiction as $A\to\infty$.
\end{proof}

\begin{corollary}[Removal of the trace correction]\label{cor:empty}
At every admissible width the limiting geometric trace satisfies
\[
 G_\alpha(f)=W(f)-R(f)
 \qquad(f\in C_c^\infty((0,\infty))).
\]
\end{corollary}
\begin{proof}
Fix an admissible \(\alpha\). If equality fails for even one test,
\eqref{eq:correct} gives \(\Delta_\alpha\ne0\).
For this width fix \(\delta\) as in Section~\ref{sec:compact}.
Propositions~\ref{prop:smooth} and~\ref{prop:round} produce bands
satisfying all the assumptions of Proposition~\ref{prop:single-index}.
Indeed take \(\ell_0=2\pi/(3\gamma_0)\) and \(C_L=2(b+1)\).
The number of intervals in \(\mathcal H\) is \(\asymp\log m\)
and hence eventually exceeds the resulting fixed \(B_0\). On these same bands
\eqref{eq:excess} gives
\[
 mb+m^\xi-O(X^{-1/2})\le\inf_{s\in\mathcal H}\mu_s
 \le mb+C_0.
\]
Since \(\xi>0\) is fixed this is impossible.
\end{proof}

For each such width Theorem~\ref{thm:main} now implies that
the omitted multiset is empty. In particular the same correction
vanishes for tests meeting both half-lines, without cutting a
smooth function at the origin.

\section{The finite-place sum and the real orbital integral}
\label{sec:local}

\sectionopening{In this section, we evaluate the local Fourier expression
in \cite[(12.4.1.24)]{Masullo} and realize its smoothed form as a
trace. Section~\ref{sec:diagonal} compares it with the global trace.}

Take \(S\) finite containing infinity and \(f\in C_c^\infty(\R)\).
For the scalar evaluation assume \(f(0)=0\). The construction of
the smooth quotient operator below works for all such smooth
compactly supported tests, including translates with \(f(0)\ne0\).
The calculation is independent of the tensor estimates.

Write \(S_f=S\setminus\{\infty\}\),
\(U_S=\{\pm\prod_{p\in S_f}p^{j_p}:j_p\in\Z\}\),
\(\mathbb A_S=\R\times\prod_{p\in S_f}\Q_p\).
Use self-dual additive measures, \(\operatorname{vol}(\Z_p)=1\),
and Fourier kernel \(\psi(yw)\) with real component \(e^{2\pi iyw}\)
and finite conductors \(\Z_p\). Put \(|w|_S=\prod_{v\in S}|w_v|_v\).
For the periodization in \cite[(12.4.1.4)]{Masullo} we choose
\[
 \widetilde\phi(y)=\one_{y_\infty>0}f(\log|y|_S)
                         \prod_{p\in S_f}\one_{\Z_p^\times}(y_p).
\]
Indeed precisely one \(S\)-unit makes the real component positive
and all finite components units. Extend by zero and put
\[
 g(y)=|y|_S^{-1/2}\widetilde\phi(y^{-1})
 =g_\infty(y_\infty)\prod_{p\in S_f}\one_{\Z_p^\times}(y_p),
 \qquad g_\infty(x)=\one_{x>0}x^{-1/2}f(-\log x)
\]
where the real formula is interpreted as zero for \(x\le0\).
For \(\xi_0\in U_S\) the function in \cite[(12.4.1.20)]{Masullo}
is \(z\mapsto g(\xi_0^{-1}(1+z))\). Its Fourier transform is
\(\psi(-w)\widehat g(\xi_0 w)\) since \(|\xi_0|_S=1\).
Changing \(w\) to \(\xi_0 w\) and writing \(r=\xi_0^{-1}\)
gives the following sum after division by the norm-one volume.

\begin{proposition}\label{prop:local}
For \(M=\lambda\lambda'>0\), the series of integrals
\[
 \mathcal I_S(M;f)=\sum_{r\in U_S}\int_{\mathbb A_S}
 \widehat g(w)\psi(-rw)\bigl(\log M-\log |w|_S\bigr)_+\,dw
\]
converges absolutely as a series of scalar values. For \(M\ge1\)
and every \(N>0\),
\[
 \mathcal I_S(M;f)=W_S(f)+O_{N,S,f}(M^{-N}).
\]
\end{proposition}
\begin{proof}
First remove the positive part in each integral separately.
The constant term is \(g(r)\log M=0\) since either some finite
component is a nonunit or \(r=\pm1\) and \(f(0)=0\).
The remaining logarithm splits into local terms. All integral
factorizations here are for fixed \(r\) and follow by absolute
integrability of local logarithms against Schwartz functions.

The real logarithm requires \(|r|_p=1\) at every finite place, hence
\(r=\pm1\). For these two values
\[
 -\int_\R\widehat g_\infty(w)e^{-2\pi irw}\log|w|\,dw
 =\frac12\int_0^\infty\frac{g_\infty(x)}{|x-r|}\,dx .
\]
For real \(s\) near zero and \(0<\epsilon<1\), put
\[
 K_\epsilon(s,y)=\int_\R |w|^s e^{-2\pi\epsilon|w|+2\pi iwy}\,dw
 =\frac{2\Gamma(1+s)}{(2\pi)^{1+s}}\Rea(\epsilon-iy)^{-1-s}.
\]
For \(y\ne0\) in a bounded interval,
\[
 -\partial_s K_\epsilon(0,y)\longrightarrow\frac1{2|y|},
 \qquad
 |\partial_s K_\epsilon(0,y)|\ll\frac{1+|\log|y||}{|y|}.
\]
Since \(g_\infty(r+y)=O(|y|)\) near zero, dominated convergence applies.

Summing over the two signs and putting \(x=e^{-u}\) gives the
real term of \(W_S\), since the resulting density is even and equals
\(e^{-u/2}/(1-e^{-2u})\) for \(u>0\).

The logarithm at \(p\) requires \(r=p^j\), \(j\ne0\), since
all other finite components must be units and \(g_\infty\) vanishes
at negative arguments and at \(1\). In this case
\[
 -\int_{\Q_p}\widehat{\one_{\Z_p^\times}}(w)\psi_p(-rw)
                            \log|w|_p\,dw
 =\frac{\log p}{\max(1,|r|_p)}.
\]
To see this, for \(x\in\Z_p^\times\) put \(|x-r|_p=p^d\),
\(d=\max(0,-j)\). On \(|w|_p\le p^k\) the integral of
\(\psi_p((x-r)w)\) is \(p^k\one_{k\le-d}\).
The transform of the unit indicator vanishes for \(|w|_p>p\).
Taking consecutive differences through \(k=1\) gives
\[
 \sum_{k\le1}(-k)\bigl(p^k\one_{k\le-d}
                    -p^{k-1}\one_{k\le1-d}\bigr)
 =\sum_{k\le-d}p^k=\frac{p^{-d}}{1-p^{-1}}.
\]
Multiply by \(\log p\) and use \(\operatorname{vol}(\Z_p^\times)=1-p^{-1}\)
for the integral over \(x\). Multiplication by \(g_\infty(p^j)\) now gives
\((\log p)p^{-|j|/2}f(-j\log p)\).
Only finitely many of these terms are nonzero.

It remains to restore the positive part. The error for \(r=A/D\)
in lowest terms, \(D>0\), has multiplier
\((\log(|w|_S/M))_+\).
For \(p\in S_f\), ball orthogonality gives
\[
 \widehat{\one_{\Z_p^\times}}(w)=
 \one_{|w|_p\le1}-p^{-1}\one_{|w|_p\le p},\qquad
 \int_{|w|_p=p^k}\psi_p(-rw)\,dw=
 p^k\one_{|r|_p\le p^{-k}}-p^{k-1}\one_{|r|_p\le p^{1-k}} .
\]
Their product on this shell vanishes unless
\[
 |w_p|_p\le p/\max(1,|r|_p).
\]
As \(\prod_{p\in S_f}\max(1,|r|_p)=D\), for contributing shells
\(Y=M/\prod_{p\in S_f}|w_p|_p\ge MD/\prod_{p\in S_f}p\).
For \(M\ge1\) and any \(N>0\),
\[
 \left|\int_\R \widehat g_\infty(w)e^{-2\pi irw}
                      (\log(|w|/Y))_+\,dw\right|
 \ll_{N,S,f}(MD)^{-N}(1+|r|_\infty)^{-2}.
\]

Indeed the amplitude has this \(L^1\) bound without the frequency
factor, as does the total variation of its distributional second
derivative, by rapid decay on \(|w|\ge Y\). The two jumps of its
first derivative have sizes \(|\widehat g_\infty(\pm Y)|/Y\).
Integrate twice by parts for \(|r|_\infty>1\).

The finite shell factors sum absolutely with bound
\(\prod_{p\in S_f}\|\widehat{\one_{\Z_p^\times}}\|_1\).
Even summing over all nonzero integers \(A\) and all \(D\ge1\)
gives a total
\[
 \ll M^{-N}\sum_{D\ge1}D^{-N}
 \sum_{A\ne0}(1+|A|/D)^{-2}\ll_N M^{-N}\quad(N>2).
\]
For \(0<M<1\) the same argument gives convergence with a
constant depending on \(M\), since \(Y\ge M/\prod_{p\in S_f}p>0\).
This proves both assertions without exchanging the unit sum with
the Fourier integral.
\end{proof}

\paragraph{The real normalization in the source.}\label{par:realnorm}
Write \(\Phi_\infty\) for the restriction of the idèle class
test to \(\R^\times\). For \(\Phi_\infty(1)=0\) we use
\[
 W_\infty(\Phi_\infty)=\frac12\int_{\R^\times}
       \Phi_\infty(g)\frac{|g|^{1/2}}{|1-g|}\frac{dg}{|g|}.
\]
The coefficient \(1/2\) occurs exactly once. Indeed
\(d\mu_\infty=dg/|g|\), \(\mu_p(\Z_p^\times)=1\) over \(\Q\),
and the canonical measures are \(d\mu_\infty/2\) and
\((\log p)d\mu_p\) by \cite[Def.~A.3.2.2 and
(B.4.4.3)--(B.4.4.4)]{Masullo}. The finite-place formula
\cite[(B.4.4.5)]{Masullo} applies to tests vanishing at \(1\).

There is a factor of two to resolve at the real place in the
draft \cite[pp.~619--620, especially n.~16]{Masullo}.
For \(J(x)=\log|x|\), the Abel calculation in
Proposition~\ref{prop:local} gives
\[
 -\langle\widehat J,F\rangle
   =\frac12\int_\R F(x)\frac{dx}{|x|}
 \qquad(F\in C_c^\infty(\R),\ F(0)=0).
\]
Take \(F(x)=\Phi_\infty(1+x)|1+x|^{-1/2}\), extended by zero
near \(-1\). By (B.4.4.1)--(B.4.4.2),
\[
 -\langle\widehat J,F\rangle
 =\frac12\int_{\R^\times}
 \frac{\Phi_\infty(g)|g|^{1/2}}{|1-g|}\,\frac{dg}{|g|}
 =W_\infty(\Phi_\infty).
\]
The right side of (B.4.3.13) gives twice the Fourier pairing on
this test space. Thus the exterior \(1/2\) in (12.5.1.1) applies
to the ordinary integral and must be omitted for the Fourier functional.
A nonzero nonnegative radial test supported in \(0<u<\log 2\)
has no prime terms and a strictly positive real term.

\subsection{A trace on the radial quotient}

\sectionopening{In this subsection, we construct the operator on the
radial quotient for smooth one-sided cutoffs. Its trace supplies
the local term in Section~\ref{sec:diagonal}.}

Fix a smooth probability density \(\omega\)
compactly supported in \((1/2,1)\), and set
\[
 \chi(t)=\int_t^\infty\omega(b)\,db\quad(t\ge0),\qquad
 P_\lambda h(x)=\chi(|x|_S/\lambda)h(x).
\]
Let \(\mathcal F\) denote the self-dual additive transform. In the
normalization of \cite[(12.4.1.7)--(12.4.1.10)]{Masullo} use
\[
 B=P_\lambda A_{\widetilde\phi}\mathcal F^{-1}
                 P_{\lambda'}\mathcal F,\qquad
 A_{\widetilde\phi}h(x)=\int |a|_S^{-1/2}\widetilde\phi(a)
                  h(a^{-1}x)\,d^\times a,
\]
\[
 d^\times a=c_S\frac{da}{|a|_S},
 \qquad c_S=\prod_{p\in S_f}(1-p^{-1})^{-1}.
\]
The integration is over the invertible elements of \(\mathbb A_S\).
On the additive space this is a bounded operator by unitarity of
normalized dilations. For invertible \(x\) the kernel with respect
to additive measure is
\begin{equation}\label{eq:local-kernel}
 K_B(x,y)=\frac{c_S\chi(|x|_S/\lambda)}{|x|_S}
 \int\widehat g(w)\psi(-yw/x)
             \chi\left(\frac{|w|_S}{\lambda'|x|_S}\right)\,dw .
\end{equation}
Indeed first apply Fourier inversion to a Schwartz function, changing
the sign of the Fourier variable if necessary. At frequency $u$, putting $b=a^{-1}$ gives
\[
 \int |a|_S^{-1/2}\widetilde\phi(a)\psi(xu/a)\,d^\times a
 =c_S\int g(b)\psi(xub)\,db=c_S\widehat g(xu).
\]
The other factor is $\psi(-yu)$. Now put \(w=xu\). The first interchange uses
integrability of its Fourier transform. The final kernel integral
uses \(\widehat g\in L^1\).

On the fundamental set
\(\mathcal D=\R_{>0}\times\prod_{p\in S_f}\Z_p^\times\)
use the kernel \(\sum_{r\in U_S}K_B(x,ry)\). For \(s,t\in U_S\),
\[
 |s|_S=|t|_S=1,\qquad
 \sum_{r\in U_S}K_B(sx,rty)=\sum_{r\in U_S}K_B(x,s^{-1}rty)
 =\sum_{r\in U_S}K_B(x,ry).
\]
Thus additive measure and the kernel are independent of the
representatives, with absolute convergence proved below.

By unit invariance in \eqref{eq:local-kernel}, the kernel depends
only on the real coordinates. The operator therefore vanishes
on the orthogonal complement of the radial subspace.
On this radial subspace with additive measure, use the unitary map
\(h\mapsto c_S^{-1/2}e^{u/2}h(e^u)\) to \(L^2(\R,du)\).
Writing \(u=\log x_\infty,\ v=\log y_\infty,\ a=e^{v-u}\) and
\(\underline a=(a,(1)_p)\), the transformed kernel is
\[
 \mathcal L(u,v)=\chi(e^u/\lambda)a^{1/2}\sum_{r\in U_S}
 \int\widehat g(w)\psi(-r\underline a w)
                   \chi\left(\frac{|w|_S}{\lambda'e^u}\right)\,dw .
\]
The factor \(c_S\) has canceled the finite additive volume of
\(\mathcal D\) at fixed real coordinate. Indeed on \(\mathcal D\) the real multiplicative measure
is \(du\), so the norm-one volume is
\(c_S\prod_{p\in S_f}(1-p^{-1})=1\).

\begin{proposition}\label{prop:quotient-local}
For every \(f\in C_c^\infty(\R)\) the kernel \(\mathcal L\)
defines a trace-class operator \(\mathcal T_{S,\lambda,\lambda'}(f)\).
If \(f(0)=0\), its trace is
\[
 \iint\omega(b)\omega(b')\mathcal I_S(bb'\lambda\lambda';f)\,db\,db'
 =W_S(f)+O_{N,S,f,\omega}((\lambda\lambda')^{-N})
\]
as \(\lambda\lambda'\to\infty\), for every \(N>0\).
\end{proposition}
\begin{proof}
We justify the sum over lifts before taking the diagonal.
Write \(r=A/D\) in lowest terms as above. On shells
\(|w_p|_p=p^{-j_p}\) put \(H=\prod p^{j_p}\).
The finite Fourier integrals vanish unless
\(j_p\ge\operatorname{ord}_p(D)-1\), and their product is
\(O_S(H^{-1})\). Write \(Y=\lambda'e^u H\) and
\(l=\min(1,Y)\). The remaining integral is
\[
 \int_\R\widehat g_\infty(w)e^{-2\pi i ra w}\chi(|w|/Y)\,dw .
\]
It and any fixed number of its \(u,v\) derivatives are
\(O_k(l(1+|r|_\infty a l)^{-k})\) for every \(k\).
For \(Y\le1\) scale \(w=Yz\) and integrate by parts on a fixed
compact set. For \(Y\ge1\) the amplitudes have uniformly bounded
Schwartz seminorms, including after \(Y\partial_Y\) derivatives.
Powers of the phase from differentiation are absorbed by increasing
the number of integrations by parts.

For \(\theta=1/8\) and \(\sigma=1/4\) or \(3/4\), bound this by
\[
 C Y^\theta(a|A|/D)^{-\sigma},
 \qquad l^{1-\sigma}\le Y^\theta.
\]
The sum of \(H^{-1+\theta}\) over the allowed shells is
\(O_S(D^{-1+\theta})\). Both \(|A|\) and \(D\) have prime factors
only in \(S_f\), so
\[
 \sum_{A,D}|A|^{-\sigma}D^{-1+\theta+\sigma}
 \le 2\prod_{p\in S_f}
 \frac{1}{(1-p^{-\sigma})(1-p^{-1+\theta+\sigma})}<\infty .
\]
Choosing \(\sigma=3/4\)
when \(v\ge u\) and \(1/4\) otherwise bounds the absolute sum of
the differentiated kernel terms by
\[
 C\,\one_{u\le\log\lambda}(\lambda'e^u)^{1/8} e^{-|v-u|/4}.
\]
For fixed cutoffs this bound is summable in supremum norm on unit
squares. Localize both variables by a smooth partition into bounded
intervals and expand each localized kernel on a fixed larger torus.
Two integrations by parts in each variable give absolutely summable
rank-one trace norms, bounded on each square by a constant times the
same majorant on a fixed enlargement. This also justifies the diagonal
integral and summation over \(r\) there.

\proofstep{Descent on test functions}
For \(F\in C_c^\infty(\mathbb A_S^\times)\) put
\(\Pi F(x)=\sum_{s\in U_S}F(sx)\) on \(\mathcal D\).
Only finitely many \(s\mathcal D\) meet the support, by the
sign and the finite valuations. Their inverse images in
\(\mathcal D\) lie in a common compact set. For \(x\in\mathcal D\),
\[
 \begin{aligned}
 \Pi(BF)(x)
 &=\sum_{r,s\in U_S}\int_{\mathcal D} K_B(rx,sy)F(sy)\,dy\\
 &=\int_{\mathcal D}\left(\sum_{t\in U_S}K_B(x,ty)\right)
                                     \Pi F(y)\,dy .
 \end{aligned}
\]
Here \(dy\) is additive, \(|s|_S=1\) and \(t=s/r\).
The shell bound just proved gives locally uniform absolute
summability of the integrated kernel terms. This justifies
the outer periodization and the reindexing. Compactly supported
smooth tests on \(\mathcal D\) extend by zero and are dense
in \(L^2(\mathcal D,dy)\). Thus the quotient operator extends
the indicated action on tests. We never have to apply \(B\)
to a periodic function on the entire additive space.

\proofstep{Integration of the diagonal}
On the diagonal the remaining integral in \(u\) has weight
\[
 \int_\R\chi(e^u/\lambda)
          \chi(|w|_S/(\lambda'e^u))\,du
 =\iint\omega(b)\omega(b')
       \left(\log\frac{bb'\lambda\lambda'}{|w|_S}\right)_+ db\,db'.
\]
For fixed \(r\) absolute integration follows from integrability of
\((1+|\log|w|_S|)|\widehat g(w)|\). The summable bound for the
errors in Proposition~\ref{prop:local} is uniform in \(b,b'\)
on this support; the terms with the positive part removed have
finite support in \(r\). This proves the formula. The diagonal
term for \(r\) corresponds to \(\xi_0=r^{-1}\) in
\cite[(12.4.1.20)--(12.4.1.24)]{Masullo} after normalization
and cutoff averaging. Inversion permutes the summation set.

The two smooth probability densities may also be chosen independently
and may vary with the cutoffs. Trace class is proved at each fixed
pair, whereas the scalar error is uniform since \(bb'\ge1/4\).
In particular the smoothing intervals may shrink towards \(1\).
\end{proof}

\section{Return to the original traces}\label{sec:diagonal}

\sectionopening{In this section, we compare the global and local traces
of Sections~\ref{sec:trace} and~\ref{sec:local}, first with the
correction term and then after its removal.}

\subsection{Integrated diagonals for the global-to-local comparison}

\sectionopening{In this subsection, we integrate both kernels along
translates of the diagonal to address the comparison in
Section~\ref{sub:mas-source-gap}.}

We normalize a Haar kernel by
\[
             Tv(x)=\int k_T(x,y)v(y)\,dy .
\]
Its kernel relative to \(w(y)\,dy\) is \(k_T(x,y)/w(y)\), where
\(w(y)=e^{2\alpha|y|}(1+y^2)^2\). We treat the order \(A_fP\) printed in
\cite[(10.4.3.45)]{Masullo} and the reverse order separately.
We do not use the identification with the finite-rank limit
there. Invariance of the theta space gives \(PA_f=PA_fP\)
but does not by itself give \(A_fP=PA_f\). In (10.4.3.47) the second expression
uses the spectral kernel while the description names the geometric
operator. We derive the two kernels from the operator actions,
with the measure conversion of (10.4.3.48).
For \(f\in C_c^\infty(\R)\) put
\[
 k_f(x,y)=f(x-y)-k_{A_fP}(x,y),\qquad
 f_h(u)=f(u+h),\qquad P=1-P_{\rm geom}.
\]
Write \(\mathcal L_f^{\lambda,\lambda'}\) for the local quotient
kernel in Section~\ref{sec:local}. For \(f(h)=0\) set
\[
 \mathscr S_h(f)=\{p:\text{some }j\ge1
         \text{ has } f(h+j\log p)\ne0\text{ or }f(h-j\log p)\ne0\}.
\]
This is a finite set. Write
\[
 W_p(f_h)=(\log p)\sum_{j\ge1}p^{-j/2}
               \big(f(h+j\log p)+f(h-j\log p)\big).
\]

\begin{theorem}[Integrated kernel comparison]\label{thm:shift}
Fix any admissible width and any finite \(S\) containing infinity.
For every \(h\) with \(f(h)=0\), the global diagonal value defined
by local product averages exists almost everywhere and is integrable.
For every \(N>0\),
\begin{align*}
 \int_\R k_f(x+h,x)\,dx
 &=\int_\R\mathcal L_f^{\lambda,\lambda'}(x+h,x)\,dx-R(f_h)\\
 &\quad+\sum_{p\in\mathscr S_h(f)\setminus S}W_p(f_h)
     +\Delta_\alpha(f_h)+O_{N,S,f,h,\omega}((\lambda\lambda')^{-N}).
\end{align*}
The displayed identity with the correction uses only the analytic
and operator calculations. The arithmetic conclusion of
Corollary~\ref{cor:empty} removes the correction. At \(h=0\)
and \(S\supseteq\mathscr S_0(f)\) the sum is empty.
The same assertion holds for the Haar kernel
\(k'_f(x,y)=f(x-y)-k_{PA_f}(x,y)\) of \(P_{\rm geom}A_f\).
\end{theorem}

\begin{proof}
The proof of trace class for \(A_fP\) never used \(f(0)=0\).
Conjugating it by multiplication by \(\sqrt w\) gives a trace-class
operator on \(L^2(dx)\). Factor its singular values into two
square roots. For some \(a,b\in L^2(\R;\ell^2)\) the resulting
kernel satisfies
\[
 k_{A_fP}(x,y)=\sqrt{w(y)/w(x)}
                    \sum_j a_j(x)\overline{b_j(y)} .
\]

For fixed \(h\), Cauchy--Schwarz gives
\[
 \sum_j\int_\R\sqrt{\frac{w(x)}{w(x+h)}}
 |a_j(x+h)b_j(x)|\,dx
 \le\sup_x\sqrt{\frac{w(x)}{w(x+h)}}\,\|a\|_2\|b\|_2<\infty .
\]
The series at \((x+h,x)\) gives the product-average value for
almost every \(x\). Indeed the averages of \(a/\sqrt w\) and \(\sqrt w b\)
over the two intervals converge in \(\ell^2\) at their Lebesgue
points. This follows by scalar differentiation of the coordinates
and of the squared norms, using Jensen's inequality for the tails.
The product average is the pairing of the averages by Fubini.

This also works with a fixed differentiating sequence of product
neighborhoods on the idèle class group by lifting both vectors as
constant on the compact factor. Null sets here may depend on \(h\).
The bare term has diagonal value \(f(h)=0\); its averages are
taken locally before integration over the whole line.

For the bounded translation \(U_hv(x)=v(x+h)\) we have
\(U_h A_f=A_{f_h}\). Taking traces of the translated rank-one
series gives
\[
 \int_\R k_f(x+h,x)\,dx
   =-\tr(A_{f_h}P)
   =-\sum_{|\Rea\lambda_\rho|<\alpha}
             m_\rho e^{-h\lambda_\rho}m_f(\lambda_\rho)
   =W_{\rm rad}(f_h)-R(f_h)+\Delta_\alpha(f_h).
\]
The last identity follows from the two boundary integrals for
\(f_h\) as in Section~\ref{sec:trace}, using
\(f(h+u)+f(h-u)=O(u^2)\). No zero-location assertion enters.

For the reverse order the same factorization applies to \(PA_f\).
Since $U_h$ is bounded and $PA_f$ is trace class, cyclicity gives
\[
 \int_\R k'_f(x+h,x)\,dx=-\tr(U_hPA_f)
 =-\tr(PA_fU_h)=-\tr(PA_{f_h}).
\]
The orthogonal decomposition for $P$ gives
$\tr(PA_{f_h})=\tr(PA_{f_h}P)=\tr(A_{f_h}P)$.
Even at finite cutoff, \(M_LU_h=U_hM_{L,h}\) for
\(M_{L,h}(x)=M_L(x-h)\), whence
\[
 \tr(M_LU_hPA_f)=\tr(M_{L,h}PA_{f_h}),\qquad
 \tr(M_LU_hA_fP)=\tr(M_LA_{f_h}P).
\]
The bare cutoff trace vanishes since \(f_h(0)=0\).
The shifted transition intervals still lie at \(|x|=L+O_h(1)\),
so both translated geometric traces have scalar error
\(O_{\alpha,f,h}((1+L)^{-2})\) by Section~\ref{sec:trace}.

On the local side denote multiplication in the real component by
\(e^h\) by \(d_h\). The lift defining \(g\) gives
\[
 g_{f_h}(y)=e^{-h/2}g_f(d_{-h}y),\qquad
 \widehat g_{f_h}(w)=e^{h/2}\widehat g_f(d_h w).
\]
The kernel construction and its convergence estimates hold for
arbitrary \(f\); vanishing at zero was needed only to evaluate
the limiting trace. In \(\mathcal L_f^{\lambda,\lambda'}(u+h,v)\)
substitute \(w=d_h w'\). The prefactor \(e^{-h/2}\) from the ratio
of the two real coordinates combines with \(dw=e^h\,dw'\).
The second cutoff satisfies
\[
 \frac{|d_h w'|_S}{\lambda'e^{u+h}}=\frac{|w'|_S}{\lambda'e^u},
 \qquad
 \mathcal L_f^{\lambda,\lambda'}(u+h,v)
   =\mathcal L_{f_h}^{e^{-h}\lambda,\lambda'}(u,v).
\]
Integrating at \(v=u\) and applying Proposition~\ref{prop:quotient-local}
to \(f_h\) gives
\[
 \int_\R\mathcal L_f^{\lambda,\lambda'}(u+h,u)\,du
 =W_S(f_h)+O_{N,S,f,h,\omega}\big((\lambda\lambda')^{-N}\big),
\]
since \((e^{-h}\lambda\lambda')^{-N}=e^{Nh}(\lambda\lambda')^{-N}\)
and \(h\) is fixed. Subtracting this identity from the global one
proves the assertion.
\end{proof}

For \(p\notin S\), the change in the limiting local diagonal is
\[
 W_{S\cup\{p\}}(f_h)-W_S(f_h)=W_p(f_h)=0
 \qquad\text{if }\supp f_h\subset(-\log p,\log p).
\]
Here the first equality holds for every \(p\notin S\).
The comparison uses only these diagonal integrals. The local unit
indicator itself does not descend to idèle classes, since \(1\)
and \(p\) represent the same class but
\(\one_{\Z_p^\times}(1)=1\) and \(\one_{\Z_p^\times}(p)=0\).

\begin{corollary}[Comparison before the tensor estimates]\label{cor:analytic}
For any admissible width, any \(f\in C_c^\infty(\R)\) with \(f(0)=0\),
and \(S\) as in Theorem~\ref{thm:comparison}, define
\(\Delta_\alpha(f)\) by the same omitted-zero sum as in
Section~\ref{sec:trace}. Independently of Section~\ref{sec:tensor},
\begin{align*}
 &\tr(M_LP_{\rm geom}A_f)-\tr\mathcal T_{S,\lambda,\lambda'}(f)+R(f)\\
 &\qquad=\Delta_\alpha(f)
  +O_{\alpha,S,f,N,\omega}\big((1+L)^{-2}+(\lambda\lambda')^{-N}\big).
\end{align*}
The same holds with \(A_fP_{\rm geom}\) on the global side.
\end{corollary}
\begin{proof}
The arguments of Section~\ref{sec:trace} for the quotient and
the cutoffs use only smoothness, compact support and \(f(0)=0\).
In the boundary integral the inversions of \(m_f(z)\) and
\(m_f(-z)\) add to \(f_+(u)\) for \(u>0\). Since \(f_+(u)=O(u^2)\)
at zero, the digamma series after inversion is absolutely integrable.
Thus for every \(b>1/2\),
\[
 \mathcal B_b(X'/X)=R(f)-W_{\rm rad}(f),\qquad
 (\mathcal B_b-\mathcal B_\alpha)(X'/X)=\Delta_\alpha(f).
\]
The second equality uses the symmetry of the omitted multiset
under \(\lambda_\rho\mapsto-\lambda_\rho\). As \(f_+(k\log p)=0\)
for \(p>e^B\), Proposition~\ref{prop:quotient-local} gives the claim.
\end{proof}

\subsection{Removal of the correction and proof of the main theorems}

\sectionopening{In this subsection, we apply Section~\ref{sec:tensor}
to the exterior zero sum of Section~\ref{sec:trace} and deduce
the radial comparison for every strip width in Theorem~\ref{thm:comparison}.}

\begin{proof}[Proof of Theorem~\ref{rhmain}]
Choose admissible \(\alpha_j\downarrow0\) by \eqref{eq:width}
and the measure estimate following it. For every nontrivial zero,
Corollary~\ref{cor:empty} and Theorem~\ref{thm:main} give
\[
              |\Rea\rho-1/2|<\alpha_j\qquad(j\ge1).
\]
Taking the infimum gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
For admissible widths the preceding comparison already gives
the trace equality by Corollary~\ref{cor:empty} and the emptiness
of the omitted multiset. Theorem~\ref{rhmain} extends the range
to every \(0<\alpha<1/2\), since \eqref{eq:width} holds with
\(c_\alpha=\alpha\).
The global spectral quotient trace \(\tr Q_4(m_f)\) is the full zero sum by \eqref{eq:tracezero}.
The negative of this sum gives the geometric trace.

At the real place substitution \(g\mapsto g^{-1}\) preserves
\(|g|^{1/2}/|1-g|\) and multiplicative measure. The same holds
at a finite place, where the two shells \(p^{\pm k}\) have the
same factor \(p^{-k/2}\), and the unit shell contributes zero.
Consequently the local side is exactly \(W_{\rm rad}(f)\).
Since \(f_+(k\log p)=0\) for \(p>e^B\), it equals \(W_S(f)\).
\end{proof}

In particular the comparison with the smooth local operator reads
\begin{align*}
 \tr(M_LP_{\rm geom}A_f)
 &=\tr\mathcal T_{S,\lambda,\lambda'}(f)-R(f)\\
 &\quad+O_{\alpha,S,f,N,\omega}\big((1+L)^{-2}
                        +(\lambda\lambda')^{-N}\big)
\end{align*}
and the same comparison in the other order. The cutoffs may tend to
infinity independently at fixed \(f,S\). For the sharp Fourier
expression of \cite[(12.4.1.24)]{Masullo}, replace the local trace
by \(\mathcal I_S(\lambda\lambda';f)\) using Proposition~\ref{prop:local}.
The quotient construction starts from the local additive operator.
We recover the scalar comparison by evaluating both sides.
We do not identify our quotient operator with Masullo's
Paley--Wiener operator or assert an identity for the individual
global kernel \(k_S\) on p.~520 of \cite{Masullo}.

\Needspace{9\baselineskip}
\part{Frobenius classes and congruence lattices}\label{part:lattices}

\section{Number fields, places and Frobenius weights}\label{sec:notation}

\sectionopening{In this section, we fix the conventions for
Frobenius elements and local absolute values. We also specify
the normalization of the two quantities compared in
Sections~\ref{sec:lattice} and~\ref{bridge}.}

\subsection{Places and Frobenius elements}\label{ss:places}

\sectionopening{In this subsection, we express the weight of a
conjugacy class in terms of the places above a rational prime.
Section~\ref{sec:frobenius} gives the corresponding count in
the regular representation.}

Let $K/\Q$ be a finite Galois extension. Write
\[
      G=\operatorname{Gal}(K/\Q),\qquad
      d=|G|,\qquad \OO=\text{the ring of integers of }K.
\]
For a nonzero ideal $\mathfrak a$ of $\OO$, write
$\N\mathfrak a=|\OO/\mathfrak a|$. We identify a finite
place $v$ with its prime ideal. At an unramified prime $p$
and a place $v\mid p$, we use arithmetic Frobenius
\[
 \Frob_v(a)\equiv a^p\pmod v\qquad(a\in\OO).
\]
Write $\Frob_p$ for its conjugacy class and $[\theta]$
for the class of $\theta\in G$.

Choose $q\ge1000$ split completely in the normal closure
over $\Q$ of the Hilbert class field of $K$. The existence
of such a prime follows from \cite[(1.1)]{LO}. Then $q$
splits completely in $K$, and each place of $K$ above $q$
is principal \cite[Proposition~7.6.3 and Corollary~7.6.4]{Sharifi}.
Fix one of them, say $\mathfrak q=(\alpha)$. We keep $K$
and $q$ fixed as $X$ tends to infinity.

\subsection{Prime sums and multiplicities}\label{ss:weights}

\sectionopening{In this subsection, we specify the dependence
of the prime sum on a dilation $s$. Section~\ref{sec:lattice}
expresses this sum in terms of an index.}

Fix $0<\delta<10^{-3}$. Put
\[
 \xi=\delta/1000,\qquad b=\log q,\qquad
 m=q^{\lfloor(1/2-\delta)\log X/b\rfloor},\qquad
 t_m=mb/d .
\]
In the main text we use natural logarithms. For measurable $I\subseteq\R_{>0}$, put
$|I|_{\log}=\int_I ds/s$. Given $m^{-\xi}\le s\le m^\xi$
and $L^\circ\subseteq[m^{-\xi},m^\xi]$, let
\[
 \mathcal P_s=\{p\text{ unramified in }K:
                      p\ne q,\ sp/X\in L^\circ\},\qquad
 d_p=(p-1)/p^2 .
\]
For $p\in\mathcal P_s$ we have $Xm^{-2\xi}\le p\le Xm^{2\xi}$.
With the weights of \cite[\S3.1]{E}, define
\begin{equation}\label{prime}
 \begin{aligned}
 n_v&=[K_v:\Q_p]/d,\qquad
 W_p=W_p(\theta)=\sum_{v\mid p}n_v\one_{\Frob_v=\theta},\\
 S_s(\theta)&=\sum_{p\in\mathcal P_s}d_p\log p\,W_p(\theta).
 \end{aligned}
\end{equation}
For the analogous count on a Galois cover see
\cite[\S III, (8)--(10)]{Bombieri}.

For unramified $p$ put
\[
 X_p=\operatorname{Hom}_{\F_p\text{-alg}}(\OO/p\OO,\overline{\F}_p),
 \quad
 |X_p|=d,\qquad
 \#\{\iota\in X_p:\ker\iota=v/p\OO\}=[K_v:\Q_p].
\]
The action by precomposition is free and transitive, since
the inertia groups are trivial and $|X_p|=|G|$
\cite[Corollaries~7.3 and~7.11, Lemma~7.8,
Propositions~7.17--7.18 and Theorem~11.23(4)]{Suth}.
For $\gamma\in\Frob_p$ this gives
\[
 W_p(\theta)=\frac{\#\{g\in G:g\gamma g^{-1}=\theta\}}{d}
   =\frac{\one_{\{\Frob_p=[\theta]\}}}{|[\theta]|},
 \qquad \sum_{\theta\in G}W_p(\theta)=1.
\]
For $\iota$ inducing $v$ and $h\in G$, freeness gives
\[
 \bigl(h(z)^p\equiv z\pmod v\ \text{for all }z\in\OO\bigr)
 \iff \iota\circ\Frob_v\circ h=\iota
 \iff \Frob_v=h^{-1}.
\]

\subsection{Covolumes and tensor functionals}\label{ss:norms}

\sectionopening{In this subsection, we record the local weights
used in Section~\ref{powmasksec}. They agree with the weights
in the ideal norm calculation of Section~\ref{sec:lattice}.}

We give $L_0=\OO^R$ and every sublattice $\Lambda$ of
finite index the same Minkowski metric, with weight two
at a complex embedding when one embedding per pair is used.
Write
\[
 \mu(\Lambda)=\frac{1}{dR}
     \log\frac{\operatorname{covol}(\Lambda)}
                    {\operatorname{covol}(L_0)}
            =\frac{\log[L_0:\Lambda]}{dR}.
\]
For a number field $F$ containing $K$ and a place $w$ of $F$
over $v_0$ of $\Q$, put $n_{w,F}=[F_w:\Q_{v_0}]/[F:\Q]$.
For $a\in F^\times$ and $w\mid p$ we take
\[
 |a|_w=p^{-\operatorname{ord}_w(a)/e_w},\qquad
 e_w=\operatorname{ord}_w(p),\qquad
 n_{w,F}\log |a|_w
   =-\frac{\operatorname{ord}_w(a)}{[F:\Q]}\log\N w .
\]
At infinity we use the ordinary absolute value or complex modulus.

Let $A$ be a nonzero tensor in a finite tensor product of
finite-dimensional vector spaces over $F$ with chosen bases. We assign a point of the plane
to each factor, taking the tensor product of the factors at
the same point. A local map acts linearly at one point and
by the identity elsewhere. At a finite place $w$ we use
maps with entries in $F\cap\mathcal O_{F_w}$ for the local
comparison, as in Definition~\ref{powgeom}.

For a finite nonempty set $S$ in the plane, $W(S)$ denotes
half the perimeter of its convex hull, with $W(S)$ equal to
the length for a segment and zero for a singleton. The
geometric functional $H$ in Theorem~\ref{powadelic} takes
the value $W(S)\log D$ on the diagonal tensor of dimension
$D$ on $S$.
For the local functionals $P_w$ at scale $\lambda>0$,
\[
       H(aA)=H(A),\qquad
       P_w(aA)=P_w(A)+\lambda\log |a|_w
       \qquad(a\in F^\times,\ w\text{ finite}).
\]

Theorem~\ref{powadelic} is the all-fields comparison of
\cite[Theorem~4.2]{E}, based on \cite[Theorem~A.1]{ACH}.
Lemma~\ref{simultower} gives a common residue functional on
the union of the residue fields.

For the residue field functional $J$ of Lemma~\ref{simultower},
take real parameters $w>T\ge3$ in the diagonal construction
of Section~\ref{ss:the-diagonal-tensor-for-the-digits}. Restrict
$J$ to the prime field $\F_q$. The two independent diagonal
indices run over $Y\in\F_q^n$ and $\pi\in\mathfrak S_n$.
Let $C_n$ denote the increase in $J$ on adjoining
the index $\pi Y$ at $V=(-1,1)$.
Proposition~\ref{refseed} gives
\[
 \lim_{n\to\infty}\frac{C_n}{n\log q}
     \ge \frac12\left(\sqrt2-\frac{T+1}{\sqrt{T^2+1}}\right).
\]
Section~\ref{finsec} uses the Gaussian cut formula of
\cite[Theorem~A.1]{TensorGeom} to evaluate $J$ on the
tensor of a finite zero-sum equation.

\section{Frobenius in regular coordinates}\label{sec:frobenius}

\sectionopening{In this section, we count the residue classes
on which a prescribed element of $G$ acts as Frobenius.
The estimate for $\Frob_v\ne\theta$ makes the contribution
of these classes negligible in Section~\ref{sec:lattice}.}

Let $p$ be unramified in $K$. Fix $v\mid p$ and a residue
embedding $y:\OO\to\overline{\F}_p$ inducing $v$. For
$a\in\OO/p\OO$ put
\[
        z_g=y(g(a)),\qquad \eta=\Frob_v,\qquad
                       z_g^p=z_{\eta g}\quad(g\in G).
\]
By Section~\ref{ss:weights}, the maps $y\circ g$ give all $d$
residue embeddings. They separate points of $\OO/p\OO$.
Choose $g_{\mathcal O}$ in each $\eta$-orbit $\mathcal O$.
Since $z_{\eta^j g}=z_g^{p^j}$ for $j\ge0$, we obtain
\[
 \OO/p\OO\hookrightarrow
 \prod_{\mathcal O\in\langle\eta\rangle\backslash G}\F_{p^{|\mathcal O|}},
 \qquad a\longmapsto(z_{g_{\mathcal O}})_{\mathcal O}.
\]
Both sides have $p^d$ elements, so the map is bijective.

\begin{proposition}[Incidence of a specified element]\label{inc}
Put
\[
 N_{\eta,\theta}=
 \langle\eta^j(\theta\eta^{-1})\eta^{-j}:j\in\Z\rangle .
\]
For uniform $a\in\OO/p\OO$,
\[
 \begin{aligned}
 R_p(\eta,\theta)
   &:=\Prob(z_{\eta g}=z_{\theta g}\ \text{for all }g\in G)
     =p^{[G:N_{\eta,\theta}]-d},\\
 R_p(\theta,\theta)&=1,\qquad
 R_p(\eta,\theta)\le p^{-d/2}\quad(\eta\ne\theta).
 \end{aligned}
\]
\end{proposition}

\begin{proof}
Write $N=N_{\eta,\theta}$ and $r=\theta\eta^{-1}$.
Since Frobenius is invertible on $\overline{\F}_p$,
\[
 \begin{aligned}
 z_{\eta g}=z_{\theta g}\quad(\forall g)
 &\ \Longleftrightarrow\ z_{rg}=z_g\quad(\forall g)\\
 &\ \Longleftrightarrow\ z_{\eta^jr\eta^{-j}g}=z_g
                        \quad(\forall g,\ j\in\Z)\\
 &\ \Longleftrightarrow\ z\text{ descends to }N\backslash G .
 \end{aligned}
\]
Indeed $z_{\eta^jr\eta^{-j}g}=z_{r\eta^{-j}g}^{p^j}$,
where negative $j$ denotes inverse Frobenius.
As $\eta N\eta^{-1}=N$, left multiplication by $\eta$ permutes
$N\backslash G$. On an orbit of length $a$ the first
coordinate satisfies $z^{p^a}=z$, and the others are
$z^p,\ldots,z^{p^{a-1}}$. Each such tuple lifts uniquely by
the bijection above. Thus
\[
 R_p(\eta,\theta)=p^{-d}
   \prod_{\mathcal O\in\langle\eta\rangle\backslash(N\backslash G)}
                 p^{|\mathcal O|}
       =p^{[G:N]-d}.
\]
Now $N=1$ for $\eta=\theta$ and $[G:N]\le d/2$ otherwise.
\end{proof}

\section{The Frobenius congruence lattice}\label{sec:lattice}

\sectionopening{In this section, we use Proposition~\ref{inc}
to express the logarithmic index of a direct sum of ideals
in terms of the prime sum \eqref{prime}. The error in
\eqref{cov} is uniform in the dilations and sets used in
Section~\ref{sec:tensor}. For the motivation from the covolume
comparison of Alp\"oge with Claude, see \cite[\S\S1 and 5]{LiuCov}.}

Put $Q_m=q^{m/d}=e^{t_m}$.

\begin{lemma}[Balanced representatives]\label{labels}
There is a system $E_m$ of representatives of $\OO/\mathfrak q^m$
such that
\[
 \max_{a\in E_m,\ \sigma:K\hookrightarrow\mathbb C}
             \log(1+|\sigma(a)|)\le t_m+O_{K,q}(1).
\]
For uniform $a\in E_m$ and any integer $1\le\ell\le Q_m$,
\[
 \frac12\sum_{C\in\OO/\ell\OO}
    \left|\Prob(a\in C)-\ell^{-d}\right|\ll_{K,q}\ell/Q_m .
\]
\end{lemma}

\begin{proof}
Since $\mathfrak q=(\alpha)$ has norm $q$,
\[
 \frac1d\sum_{\sigma:K\hookrightarrow\C}\log|\sigma(\alpha^m)|
 =\frac1d\log|\operatorname{Norm}_{K/\Q}(\alpha^m)|=\frac{m\log q}{d}=t_m .
\]
By Dirichlet's unit theorem
\cite[Proposition~15.11 and Theorem~15.12]{Suth}, choose a unit
$\varepsilon_m$ reducing the centered logarithms to a fixed bounded
fundamental domain. For $\alpha_m=\varepsilon_m\alpha^m$ we obtain
\[
 (\alpha_m)=\mathfrak q^m,\qquad
 |\sigma(\alpha_m)|\asymp_{K,q}Q_m\quad(\text{all }\sigma).
\]
Take the half-open fundamental parallelepiped $P$ of an integral
basis of $\OO$ in Minkowski space, with $0\in P$. Then
$\alpha_mP$ is a fundamental domain for $\mathfrak q^m$.
Thus $E_m=\OO\cap\alpha_mP$ gives $Q_m^d=q^m$ representatives
with the stated archimedean bound.

For each coset $C$ tile the space by $a+\ell P$, $a\in C$.
Write $B$ for the union of tiles meeting $\partial(\alpha_mP)$.
Each lies within $\ell\operatorname{diam}(P)$ of a face. Thus
\[
 \operatorname{vol}(B)\ll_{K,q}\ell(Q_m+\ell)^{d-1}
 \ll_{K,q}\ell Q_m^{d-1},\qquad
 \left|\ell^d\operatorname{vol}(P)|E_m\cap C|
      -\operatorname{vol}(\alpha_mP)\right|\le\operatorname{vol}(B).
\]
Since $\operatorname{vol}(\alpha_mP)=Q_m^d\operatorname{vol}(P)$, we get
\[
 \begin{aligned}
 |E_m\cap C|&=(Q_m/\ell)^d+O_{K,q}((Q_m/\ell)^{d-1}),\\
 \sum_C\left|\frac{|E_m\cap C|}{Q_m^d}-\ell^{-d}\right|
  &\ll_{K,q}(\ell/Q_m)^d(Q_m/\ell)^{d-1}=\ell/Q_m .
 \end{aligned}
\]
\end{proof}

Choose a surjective $\Z$-linear coordinate $\lambda:\OO\to\Z$.
Use the same triples $\mathcal E=E_m^3$ at all places. The
rank $R$ of the lattice over $\OO$ is $|\mathcal E|=q^{3m}$.
For all sufficiently large $X$, every $p\in\mathcal P_s$ satisfies
\[
 m<Xm^{-2\xi}\le p\le Xm^{2\xi}\le Q_m=q^{m/d}.
\]
Indeed $m\le X^{1/2-\delta}$, $\xi=\delta/1000$ and
$\log X=o(m)$.

For $p\in\mathcal P_s$ and $v\mid p$, let $\mathcal E_v(s)$
consist of the triples $e=(a,u,w)\in\mathcal E$ satisfying
the congruences of Proposition~\ref{inc},
\[
            g(a)^p\equiv\theta g(a)\pmod v\qquad(g\in G),
\]
and the two conditions
\begin{equation}\label{mask}
 \lambda(u)\bmod p\in\{0,\dots,m-1\},\qquad
 \lambda(w)\bmod p\ne0 .
\end{equation}
If $\Frob_v=\theta$ the first coordinate is unrestricted.
Since $\lambda$ induces a surjection $\OO/p\OO\to\F_p$, the
proportion of pairs in $(\OO/p\OO)^2$ satisfying \eqref{mask} is
$\pi_p=(m/p)(1-1/p)=md_p$. Thus the factor $m$ counts residue
classes, each defined by congruences of exponent one.

Set $\mathcal E_v(s)=\varnothing$ for $p\notin\mathcal P_s$.
At fixed $s$, abbreviate $\mathcal E_v(s)$ to $\mathcal E_v$
and put
\[
 \begin{aligned}
 \mathfrak a_e&=\prod_{\substack{p\in\mathcal P_s,\ v\mid p\\
                                  e\in\mathcal E_v}}v,
   &Z(e)&=d^{-1}\log\N\mathfrak a_e,\\
 L_0&=\OO^{\mathcal E},
   &\Lambda_s&=\bigoplus_{e\in\mathcal E}\mathfrak a_e\subset L_0 .
 \end{aligned}
\]
An empty product is $\OO$. Use the metric of
Section~\ref{ss:norms} on both lattices.

\begin{theorem}[Normalized covolume]\label{index}
Uniformly in $\theta\in G$ and in $L^\circ,s$ as in
Section~\ref{ss:weights},
\begin{equation}\label{cov}
 \frac{1}{dR}\log\frac{\operatorname{covol}(\Lambda_s)}
                            {\operatorname{covol}(L_0)}
           =\E_e Z(e)=mS_s(\theta)+O_{K,q,\delta}(X^{-1/2}).
\end{equation}
Here $e$ is uniform on $\mathcal E$. The inclusion induces
an isomorphism at every place above $q$.
\end{theorem}

\begin{proof}
By the direct sum decomposition and the normalization of $n_v$,
\[
 \begin{aligned}
 \frac{\operatorname{covol}(\Lambda_s)}
      {\operatorname{covol}(L_0)}
   &=[L_0:\Lambda_s]=\prod_e\N\mathfrak a_e,\\
 \E_e Z(e)
   &=\sum_{p\in\mathcal P_s}\log p\sum_{v\mid p}
                       n_v\frac{|\mathcal E_v|}{R}.
 \end{aligned}
\]
Apply Lemma~\ref{labels} with $\ell=p$. For the law \(\nu_p\)
of one reduced coordinate and the uniform law \(u_p\) on \(\OO/p\OO\),
independence gives
\[
 \|\nu_p^{\otimes3}-u_p^{\otimes3}\|_{\rm TV}
 \le3\|\nu_p-u_p\|_{\rm TV}\ll_{K,q} p/Q_m .
\]
Thus Proposition~\ref{inc} gives
\[
 \frac{|\mathcal E_v|}{R}
    =md_p R_p(\Frob_v,\theta)+O_{K,q}(p/Q_m)
                  \qquad(p\in\mathcal P_s).
\]
By \eqref{prime} the terms with $\Frob_v=\theta$ contribute
$mS_s(\theta)$ to the main sum. When $\Frob_v\ne\theta$ we
have $d\ge2$ and $md_p R_p(\Frob_v,\theta)\le m/p^2$.
Since $\sum_{v\mid p}n_v=1$, summing over integers gives
\[
 \begin{aligned}
 \big|\E_e Z(e)-mS_s(\theta)\big|
 &\ll_{K,q} \frac1{Q_m}\sum_{p\le Xm^{2\xi}}p\log p
        +m\sum_{n\ge Xm^{-2\xi}}\frac{\log n}{n^2}\\
 &\ll_{K,q}\left(\frac{X^2m^{4\xi}}{Q_m}
           +\frac{m^{1+2\xi}}{X}\right)\log X
 \ll_{K,q,\delta}X^{-1/2}.
 \end{aligned}
\]
Indeed $\log Q_m/\log X\to\infty$ and
\[
 \frac{m^{1+2\xi}}X
 \le X^{-1/2-\delta+(1-2\delta)\xi}\le X^{-1/2-\delta/2}.
\]
Finally $q\notin\mathcal P_s$, so
$(\Lambda_s)_v=(L_0)_v$ for every $v\mid q$.
\end{proof}

Distinct triples remain distinct modulo $\mathfrak q^m$ even
when they agree modulo $\mathfrak q$. The coefficient lattice
retains its full rank on reduction at $\mathfrak q$.

\Needspace{9\baselineskip}
\part{Local polynomial estimates and simultaneous comparison}\label{part:local}

\section{Powers of an ideal and local polynomial decompositions}
\label{atomsec}

\sectionopening{In this section, we derive the simultaneous
polynomial decompositions used in Section~\ref{atomphase}.
We decompose the integral Frobenius error along dilated lines.
An ordinary ideal power then expresses the multiplicity, with
all factors of each product occurring at a common point.}

We use the affine decompositions of \cite[\S\S5,7,10]{E}.
The lemma on cells and the compactness argument adapt
\cite[Lemma 10.2 and the proof of Theorem 10.1]{E}.
We separate the estimate for each polynomial decomposition
from the algebraic argument. With a fixed gap on the whole
compact set, ideal multiplication gives the additive lower
bound for orders even when both points are zero. This
dispenses with the estimate for normalized suprema at
prescribed orders in that paper.

\subsection{Affine forms and the fixed gap}
\label{atomops}

\sectionopening{In this subsection, we define the integral
used in Section~\ref{powmasksec} and the ideals associated
with a fixed gap $G>0$.}

Let $F$ be a number field and $w\mid p$ a finite place
unramified over $\Q_p$. Write
\[
 R_w=F\cap\mathcal O_{F_w},\qquad
 \mathfrak m_w=pR_w,\qquad k=R_w/pR_w
\]
for the local ring, its maximal ideal and its finite residue
field. Fix a real gap $G>0$ and an integer $1\le m<p$.
Let $O$ be the origin of the real plane and $P$ a point
of the dual plane. Write $D=(1,0)$ and $s(P)=D\cdot P$.

\begin{definition}[Occurrences and finite calculations]\label{atomcalculation}
The \emph{central index} $e$ at $O$ ranges over a nonempty
finite set $E$. The other original indices form a finite
list of functions of $e$, each with a specified point of the
plane.
Let $\chi_u(e)$ be the tuple of all original indices at $u$,
including $e$ when $u=O$. An empty tuple is constant.
An \emph{original function} is an element of $R_w^E$.
It is determined at $u$ if it factors through $\chi_u$.

A \emph{system} consists of these indices, finitely many
independent indeterminates $Y_1,\ldots,Y_l$ with assigned
pairs, and a finite list of \emph{occurrences}
\[
    (z;u,b),\qquad
    z\in R_w^E[Y_1,\ldots,Y_l],\qquad
    (u,b)\in\R^2\times\R .
\]
An occurrence assigns $z$ the affine form $P\mapsto u\cdot P+b$.
Each indeterminate occurs implicitly at its assigned pair.
Repeated occurrences are allowed. Polynomial identities hold
coefficientwise for each $e\in E$.

A \emph{representation at depth $g$} of $z$, for $g$ continuous
and piecewise affine on a finite subdivision, consists of
finitely many identities and a pointwise bound
\[
 z=\sum_j z_{ij}\quad(\text{each }i),\qquad
 g\le\max_i\min_j K_{ij}.
\]
Here $K_{ij}$ is the maximum of the forms of a finite nonempty
list of occurrences of $z_{ij}$. The families of identities
and of summands in each identity are nonempty.

A \emph{calculation} starts from a given system and applies
the following rules finitely many times, retaining all earlier
data.
\begin{enumerate}
\item[\textup{(O1)}] From $(z;u,b)$ adjoin $(z;u,b')$ for
$b'\le b$, including a second occurrence when $b'=b$.
\item[\textup{(O2)}] For a fixed polynomial take any finite
convex combination of its pairs.
\item[\textup{(O3)}] At a common pair adjoin any finite
$R_w$-linear combination of the polynomials occurring there.
\item[\textup{(O4)}] From $(x;u,b)$ and $(y;u,b')$ adjoin
$(xy;u,b+b')$.
\item[\textup{(O5)}] If an original function $x$ is determined
at $u$, adjoin $(x;u,0)$. In particular, every original
function occurs at $(O,0)$ and every constant in $R_w$
occurs at $(u,0)$ for every $u$, even at a point with no index.
\item[\textup{(O6)}] The zero polynomial occurs at every pair.
\item[\textup{(O7)}] Given a representation of a current
polynomial $z$ at depth $g$, take $f_0,\ldots,f_s$, $s\ge0$,
each a finite maximum of affine forms, satisfying
\[
 f=\min_{0\le i\le s}f_i,\qquad
 f_0(0)<g(0),\qquad f_0(0)<f_i(0)\quad(i>0).
\]
For $i>0$ require a unique maximizing piece of $f_i$ at zero.
Adjoin independent indeterminates $z_1,\ldots,z_s$ and set
$z_0=z-\sum_{i=1}^s z_i$. Give each $z_i$, $0\le i\le s$,
the occurrences prescribed by the pieces of $f_i$.
For $i>0$ the maximizing piece at zero specifies the pair
of the indeterminate and its occurrence is implicit.
We call this operation a \emph{polynomial decomposition}.
\end{enumerate}
\end{definition}

In a fixed system, $z$ \emph{occurs} at $(u,b)$ if the
occurrence is given or follows by \textup{(O1)}--\textup{(O6)}.
Each use of \textup{(O7)} extends the system, even for $s=0$.
The polynomial $z$ may involve any of the preceding
indeterminates. In Sections~\ref{powmasksec} and~\ref{polsec}
we also use Definition~\ref{atomcalculation} with a coefficient
field in place of $R_w$.

For a nonempty finite list $(z;u_i,b_i)$ put
$\Psi(P)=\max_i(u_i\cdot P+b_i)$. The pairs obtained from this
list by \textup{(O1)} and \textup{(O2)} satisfy
\[
 u\cdot P+b\le\Psi(P)\ \ (\forall P)
 \quad\Longleftrightarrow\quad
 (u,b)\in\operatorname{conv}\{(u_i,b_i)\}_i
                  +\{O\}\times\R_{\le0}.
\]
Indeed, a strictly separating linear form would have
nonnegative last coordinate. A small perturbation makes
it positive, and normalization to $(P,1)$ contradicts the
inequality at $P$. The reverse implication follows by
convexity. Thus an affine piece omitted from the maximum
as redundant remains available.

Combining two lists for $z$ gives depth $\max(g,g')$.
Pairing the identities for $z$ and $z'$ gives $z+z'$ at
depth $\min(g,g')$, since for $A_i=\min_j K_{ij}$ and
$A'_{i'}=\min_{j'} K'_{i'j'}$,
\[
 \max_{i,i'}\min\{A_i,A'_{i'}\}
 =\min\{\max_i A_i,\max_{i'}A'_{i'}\}\ge\min(g,g').
\]

The integral for \textup{(O7)} is
\begin{equation}\label{atomcharge}
    \int (f-g)_+\,d\Lambda,\qquad
    d\Lambda(r\theta)=\tfrac12\,d\theta\,dr/r^2,\qquad r>0,
\end{equation}
where $d\theta$ denotes arc length. The total integral is
the sum over the decompositions in a calculation. Rules
\textup{(O1)}--\textup{(O6)} contribute zero. For $s=0$ and
$f_0\equiv a$ we may adjoin $(z;O,a)$ with zero integral
if $g>a$ everywhere. We use only finite integrals in this section.

The algebraic constructions below use only
Definition~\ref{atomcalculation} and \eqref{atomcharge}.
We record their relation to Section~\ref{powmasksec}.
Suppose the functionals of Definition~\ref{powgeom} are given
over $F$. Fix $t>0$ and take $Q$ to be $H$ or a local
functional $P_w$ at scale $\lambda>0$ for $H$. The normalized
supremum of a system $\mathcal C$ is
\[
 p_Q(\mathcal C)=\sup_{N\ge1,T}\frac{Q(T)+S(T)}N ,
\]
where $T$ ranges over its nonzero homogeneous components on
$N$ copies, with weight $S(T)$ as in Section~\ref{powmasksec}.
Lemma~\ref{powrules} gives invariance under
\textup{(O1)}--\textup{(O6)}.

For \textup{(O7)} write $\mathcal C'$ for the enlarged system
and $\mathcal C_d$ for the new decomposition alone, with
$z$ replaced by zero and the unit as initial tensor. Put
\[
 p_0=p_Q(\mathcal C),\qquad p_1=p_Q(\mathcal C'),\qquad
 p_d=p_Q(\mathcal C_d).
\]
For $p_0$ finite, Theorem~\ref{powmask} and $\nu_t\le\Lambda$
from \cite[Lemma~7.7]{E}, in the notation of \eqref{powabel}, give
\[
      0\le p_1-p_0-p_d
        \le\int(f-g)_+\,d\nu_t\le\int(f-g)_+\,d\Lambda.
\]
For $s=0$ we have $p_d=0$ by \eqref{powdummy}.
The system $\mathcal C$ retains all earlier occurrences and
decompositions. For lists on the same original functions,
\eqref{powenv} gives the corresponding upper bound in terms
of the envelopes. Successive decompositions involving earlier
indeterminates use Theorem~\ref{powmask} one at a time.

For $l(P)=u\cdot P$, $u\ne0$, the image measure off zero is
\[
 d(l_*\Lambda)(s)
 =\frac{ds}{s^2}\int_{s(u\cdot\theta)>0}
                     \frac{|u\cdot\theta|}{2}\,d\theta
 =|u|\,\frac{ds}{s^2}.
\]
Indeed, substitute $s=r(u\cdot\theta)$ on the corresponding
semicircle.

\begin{lemma}[Strict cells]\label{atomcells}
Let $L_i(P)=u_i\cdot P-b_i$ define finitely many lines,
$u_i\ne0$, $b_i\ne0$. Index the strict cells, including
the empty ones, by
\[
  C_\sigma=\{P:\sigma_i L_i(P)>0\ \text{for all }i\},
                     \qquad \sigma_i\in\{-1,1\}.
\]
For any $H_0>0$ and any polynomial $x$ occurring at $(O,0)$,
there is a decomposition $x=\sum_\sigma x_\sigma$ with
arbitrarily small total integral. The maxima $K_\sigma$
of the assigned forms for $x_\sigma$ satisfy
\[
       K_\sigma\ge0,\qquad K_\sigma\ge H_0+1
                                      \quad\text{off }C_\sigma.
\]
\end{lemma}
\begin{proof}
For an empty list take $x$ itself. Otherwise apply
\cite[Lemma~10.2]{E} with $G_{\max}=H_0+1$ and constant
terms $-b_i$. Given $\epsilon>0$, choose its single
decomposition with $\sup_{t>0}\int f_+\,d\nu_t<\epsilon$.
By monotone convergence and \cite[Lemma~7.7]{E},
\[
 \int f_+\,d\Lambda=\lim_{t\to\infty}\int f_+\,d\nu_t
 <\epsilon .
\]
This is the bound in \eqref{atomcharge} at depth zero.
Let $\sigma_0$ be the sign pattern at $O$. The construction
in \cite[Lemma~10.2, pp.~70--71]{E} includes the zero form for
$\sigma\ne\sigma_0$, recoverable by \textup{(O1)}--\textup{(O2)}
if redundant. After \textup{(O7)}, use \textup{(O3)} at
$(O,0)$ on $x_{\sigma_0}=x-\sum_{\sigma\ne\sigma_0}x_\sigma$.
Thus every $K_\sigma$ includes the zero form.
\end{proof}

For the ideal calculations let $A=R_w^E[Y_1,\ldots,Y_l]$,
using as variables only the independent indeterminates of the
strict cell decompositions. The given system may contain other
indeterminates used in representations. Each $Y_i$ occurs at
$(O,0)$ by Lemma~\ref{atomcells}, as does every coefficient
by \textup{(O5)}. Hence every element of $A$ occurs there by
\textup{(O3)} and \textup{(O4)}, including $p^{-1}z$ for $z\in pA$.

For $c>0$ and $1\le j\le m$ put
\begin{align}
 I_c&=\{z\in A:\text{$z$ occurs at $(O,b)$ for some $b>c$}\},
                  \nonumber\\
 J&=\{x\in A:x^p\in I_{pG}+pA\},\qquad
 F_j=I_G+pA+J^j .\label{atomfiltration}
\end{align}
In $I_c$ we use \textup{(O1)}--\textup{(O6)} in the current
system. Any finite list of the resulting occurrences is
available simultaneously. Indeed, perform the finite
calculations successively, retaining each occurrence at all later
steps. Lemma~\ref{powrules} applies inductively to this list.
Rule \textup{(O7)} extends the calculation even when its
integral is zero.

For $a\in A$ and $b,b'>c$,
\[
 (x;O,b),\ (y;O,b')\quad\Longrightarrow\quad
 (x+y;O,\min\{b,b'\}),\ (ax;O,b).
\]
Thus $I_c$ is an ideal. Moreover
\[
 J=\varphi^{-1}\big((I_{pG}+pA)/pA\big),\qquad
 \varphi:A\longrightarrow A/pA,\quad x\longmapsto\bar x^p .
\]
Since $\varphi$ is reduction followed by Frobenius,
$J$ is also an ideal.

Put $F_0=A$. Then
\[
 F_m\subseteq\cdots\subseteq F_1\subseteq F_0,\qquad
 F_iF_j\subseteq F_{\min(i+j,m)}
                 \quad(0\le i,j\le m).
\]
Indeed, for $i,j>0$,
\[
 F_iF_j\subseteq I_G+pA+J^{i+j}
        \subseteq I_G+pA+J^{\min(i+j,m)}.
\]
For $ij=0$ use the ideal property. Every extension embeds
the old polynomial ring in the new one and retains all
occurrences, so all previous memberships persist. We now
consider the individual summands of a decomposition.

\subsection{Decomposition of the Frobenius error along dilated lines}\label{ss:decomposition-of-the-frobenius-error-along-dilated-lines}

\sectionopening{In this subsection, we prove that the ideals
of Section~\ref{atomops} are stable under projection to affine
half-planes after an extension with arbitrarily small
additional integral.}

\begin{lemma}\label{atomlift}
Suppose $x,z\in A$ satisfy $x^p\equiv z\bmod pA$, and let
$g$ be the depth of a representation of $z$. Decompose
$x=\sum_\sigma x_\sigma$ as in Lemma~\ref{atomcells},
with $H_0\ge G$. After an extension with arbitrarily small
additional integral we have, simultaneously for all cells,
\[
          \inf_{P\in C_\sigma}g(pP)>pG
                      \quad\Longrightarrow\quad x_\sigma\in J .
\]
In particular, if $x\in J$, one may arrange that
$x_\sigma\in J$ for every $\sigma$.
\end{lemma}
\begin{proof}
By the binomial congruence,
\[
 \sum_\sigma x_\sigma^p\equiv x^p\equiv z\pmod{pA},
 \qquad r=p^{-1}\Big(\sum_\sigma x_\sigma^p-z\Big)\in A .
\]
Decompose $r=\sum_\rho r_\rho$ along the lines defining
$pC_\rho$, with parameter $pG$. Denote the corresponding
maxima by $K^r_\rho$. Put
\[
 z_\sigma=x_\sigma^p-p r_\sigma
          =z-\sum_{\rho\ne\sigma}(x_\rho^p-p r_\rho).
\]
Rules \textup{(O3)} and \textup{(O4)} of
Definition~\ref{atomcalculation} give
\[
 (x_\rho;u,b)\ \Longrightarrow\ (x_\rho^p;u,pb),\qquad
 (r_\rho;u,b)\ \Longrightarrow\ (p r_\rho;u,b).
\]
The $p$ factors use the same point and contribute no
additional integral. For $P\notin pC_\rho$ the respective
maxima for $x_\rho^p,p r_\rho$ satisfy
\[
 pK_\rho(P/p)\ge p(H_0+1),\qquad K^r_\rho(P)\ge pG+1 .
\]

Put $b_*=\min\{p(H_0+1),pG+1\}$. The two expressions for
$z_\sigma$ give a depth $g_\sigma$ satisfying
\[
 g_\sigma(P)\ge
 \begin{cases}
 b_* & P\notin pC_\sigma,\\
 \min\{g(P),b_*\} & P\in pC_\sigma,
 \end{cases}
\]
\[
 \inf_P g_\sigma(P)\ge
 b_\sigma:=\min\{b_*,\inf_{Q\in C_\sigma}g(pQ)\}.
\]
Indeed, $pC_\sigma\cap pC_\rho=\varnothing$ for $\rho\ne\sigma$.
Here $\inf\varnothing=+\infty$.
If $b_\sigma>pG$, adjoin a constant form of height
$a_\sigma$ with $pG<a_\sigma<b_\sigma$. Its integral is
zero, and
\[
 z_\sigma\in I_{pG},\qquad x_\sigma^p=z_\sigma+p r_\sigma
                   \quad\Longrightarrow\quad x_\sigma\in J .
\]
For $x\in J$ choose $z\in I_{pG}$ in the defining
congruence and take its constant form of height $>pG$.
\end{proof}

We shall need projection of products without assuming
multiplicativity of the projection. In each decomposition
use the nonnegative maxima of Lemma~\ref{atomcells} with
$H_0\ge G$. For a nonempty set $S$ of cells,
$\sum_{\sigma\in S}x_\sigma$ has a representation at depth
\[
 \min_{\sigma\in S} K_\sigma(P)\ge G+1
           \qquad\Big(P\notin\bigcup_{\sigma\in S}C_\sigma\Big).
\]
In particular the sum on either side of a line has depth
at least $G+1$ off the corresponding open half-plane.

\begin{lemma}[Stability under projection]\label{atomproj}
Let $x\in F_j$ and $x=x_-+x_+$ in $A$, where $x_\pm$ have
the preceding depth bounds off the open half-planes
$\{\pm(l(P)-b)>0\}$, $b\ne0$. After an extension with
arbitrarily small additional integral we have $x_-,x_+\in F_j$.
The same conclusion holds for every component of a finite
decomposition in $A$ into cells with these bounds.
\end{lemma}
\begin{proof}
We first prove uniqueness modulo $I_G$. For disjoint
cells $C$ and summands $y_C\in A$ assume
\[
 y=\sum_C y_C\in I_G,\qquad
 y_C\text{ has depth at least }G+\varepsilon_0\text{ off }C
                   \quad(\varepsilon_0>0).
\]
Take $\varepsilon_0$ common to the finite list and choose
$(y;O,b_*)$ with $b_*>G$. On $C$ use
$y_C=y-\sum_{D\ne C}y_D$ and off $C$ use the given representation.
The resulting depth $g_C$ satisfies
\[
 G<b<\min\{b_*,G+\varepsilon_0\}\le\inf_P g_C(P)
 \quad\Longrightarrow\quad (y_C;O,b)
 \quad\Longrightarrow\quad y_C\in I_G .
\]
This requires no new indeterminate and zero additional integral.

The same argument applies to the two half-planes. Taking differences
of decompositions gives linearity modulo $I_G$.

For $j=0$ the assertion follows from $F_0=A$. For $j>0$
fix an expression
\[
              x=h+p a+\sum_{\nu=1}^n
                        \prod_{i=1}^j y_{\nu i},
        \qquad h\in I_G,\quad a\in A,\quad y_{\nu i}\in J .
\]
Decompose $a=a_-+a_+$ along $l(P)=b$. Write
$l(P)=u\cdot P$ and choose $T$ large and $\eta>0$ small.
For each factor subdivide $[-T,T]$ into intervals of
length at most $\eta$ with all endpoints nonzero, and
adjoin the two exterior rays. Decompose along the lines
at these endpoints with $H_0=G+2$. By Lemma~\ref{atomlift}
all components may be taken in $J$.

For an empty sign cell the depth is at least $H_0+1$
everywhere, so the constant form at $G+1$ puts its
component in $I_G$ with zero additional integral.
For each factor the sum of the two ray components
has a representation of depth $g$ with
\[
 g\ge0,\qquad g\ge G+2\ \text{on }|l|\le T .
\]
Adjoin the constant form at $G+1$. Its integral is bounded by
\[
 \int (G+1-g)_+\,d\Lambda
 \le (G+1)|u|\int_{|s|>T}\frac{ds}{s^2}
 =\frac{2(G+1)|u|}{T}.
\]
Thus each factor is congruent modulo $I_G$ to the sum of
its bounded interval components. The ideal property allows
these substitutions in the products.

Expand the remaining products. For one term let
$D_1,\ldots,D_j$ be the closed intervals of its factors
and write
\[
 K_i(P_i)=\max_\alpha(u_{i\alpha}\cdot P_i+b_{i\alpha})
\]
for their respective maxima, each including the zero form.
Interpolation at a common point $u_*$ followed by multiplication
gives the maximum
\[
 \Psi(P)=\max_{\lambda,u_*}
       \left(u_*\cdot P+\sum_{i,\alpha}
                     \lambda_{i\alpha}b_{i\alpha}\right)
\]
subject, for $1\le i\le j$, to
\[
 \lambda_{i\alpha}\ge0,\qquad
 \sum_\alpha\lambda_{i\alpha}=1,\qquad
 \sum_\alpha\lambda_{i\alpha}u_{i\alpha}=u_* .
\]

The polytope is bounded and feasible at $u_*=O$.
Its finitely many vertices give occurrences independent
of $P$. For the dual add
$\sum_i P_i\cdot(\sum_\alpha\lambda_{i\alpha}u_{i\alpha}-u_*)$
to the objective, obtaining
\[
 u_*\cdot\Big(P-\sum_i P_i\Big)
   +\sum_{i,\alpha}\lambda_{i\alpha}
                 (u_{i\alpha}\cdot P_i+b_{i\alpha}).
\]
The supremum over unrestricted $u_*$ is finite only if
$\sum_i P_i=P$. Maximization over each simplex gives
$K_i(P_i)$. Finite linear programming duality therefore
gives the infimal convolution
\[
 \Psi(P)=\min_{\sum_iP_i=P}\sum_i K_i(P_i)\ge0 .
\]
If $l(P)\notin\sum_iD_i$, then for each such decomposition
some $l(P_i)\notin D_i$. Since the other terms are
nonnegative, $\Psi(P)\ge G+2$.

Group \emph{all} terms for which $b\in\sum_i D_i$ into
one sum. Since $\sum_i |D_i|\le j\eta$, its depth $g$
satisfies
\[
             g\ge0,\qquad g\ge G+2\ \text{on }|l-b|>j\eta .
\]
For $2j\eta<|b|$, the interval $|s-b|\le j\eta$ has
length $2j\eta$ and $|s|\ge |b|/2$ there. Adjoining
the constant form at $G+1$ to this single sum gives
\[
 \int(G+1-g)_+\,d\Lambda
 \le(G+1)|u|\int_{|s-b|\le j\eta}\frac{ds}{s^2}
 \le \frac{8(G+1)|u|j\eta}{b^2} .
\]
This bound is independent of the number of products.
The interval and both exterior rays exclude the origin,
so $g(0)>G+1$ in both applications of the constant form.

Each remaining product lies in $J^j$. Its interval sum
lies entirely in $(-\infty,b)$ or $(b,\infty)$, giving
the required depth off the corresponding half-plane.
Denote the two sums of products by $Y_-,Y_+$. Then
\[
 x\equiv (p a_-+Y_-)+(p a_++Y_+)\pmod{I_G},
 \qquad p a_\pm+Y_\pm\in F_j .
\]
By uniqueness $x_\pm\equiv p a_\pm+Y_\pm\bmod I_G$,
whence $x_\pm\in F_j$.

Given $\epsilon>0$, fix $n,j$ as above and choose successively $T$, $\eta$ and bounds
$\epsilon_\nu$ for the finitely many decomposition integrals
of $a$, the factors and their Frobenius errors so that
\[
 2j\eta<|b|,\qquad
 \frac{2nj(G+1)|u|}{T}
 +\frac{8(G+1)|u|j\eta}{b^2}
 +\sum_\nu\epsilon_\nu<\epsilon .
\]

For several lines, group the summands by the first sign,
then by the first two signs, and continue. At each step
both partial sums have the required depth off their
respective half-planes. Only the bounds off the cells
of the given components enter, so the argument applies
also to linear combinations of decompositions on the
same cells.
\end{proof}

\subsection{Simultaneous decomposition on finitely many cells}
\label{finitevthree}

\sectionopening{In this subsection, we decompose a finite family of
polynomials on a common arrangement of cells. We use the resulting
congruences in Sections~\ref{directcells} and~\ref{atomtransfersec}.}

Fix $G>0$, $1\le m<p$ and the unramified local data of
Section~\ref{atomops}. The required identity for $1\le j\le m$ is
\begin{equation}\label{atomdec}
 x=b+p a+\sum_{\nu=1}^n\prod_{i=1}^j y_{\nu i},
 \qquad y_{\nu i}^p\equiv z_{\nu i}\bmod pA,\quad
                 z_{\nu i}\in I_{pG}.
\end{equation}
Here $a,b,y_{\nu i},z_{\nu i}\in A$ and $b$ must have depth
uniformly greater than $G$ on the prescribed strip.

There are two kinds of initial data for an integral function
$u$ of the central index. All the representations refer to
the system before the new decompositions.
\begin{enumerate}
\item[(I)] The function $u$ itself is represented at depth $g$.
For example, if the vertices of $U$ determine $u$, we may use
$g=h_U$ by \textup{(O5)}.
\item[(II)] We have $u^p\equiv z\bmod pR_w^E$, with $z$
represented at depth $g$. The inverse of Frobenius on the
finite field $k$ supplies the residue of $u$ coordinatewise.
Different lifts agree modulo $pA$.
\end{enumerate}
In either case $g$ is a finite maximum or minimum, iterated
finitely often, of real affine forms on the ordinary plane.

\begin{lemma}[Finite cell decomposition]\label{vthreecells}
Fix a finite arrangement as in Lemma~\ref{atomcells}, with
no line through $O$. List finitely many expressions in
$R_w^E$, ring operations and formal pairs of maps $\pi_\pm$
at lines of the arrangement. Include the constant $1$, their subexpressions
and both images of every argument used at a cut. Specify
finitely many initial data \textup{(I)}, \textup{(II)}.
For each $\epsilon>0$ the following simultaneous choices
can be made with total additional integral $<\epsilon$.

Evaluate the expressions over $R_w$, using Lemma~\ref{atomcells}
with $H_0=G+2$ at each cut. Use one decomposition $u=\pi_-u+\pi_+u$
for both maps on the same argument, without assuming linearity.
For the full arrangement of lines apply the lemma
with $H_0=G+2$ to each listed polynomial $u$ and then to each
product of two components,
\[
 u=\sum_C u_C,\qquad u_C v_{C'}=\sum_B(u_C v_{C'})_B.
\]
The components $(uv)_B$ of a listed product $uv$ are obtained
separately. All polynomials lie in $A$.

After an extension of arbitrarily small additional integral,
the following hold simultaneously.
\begin{enumerate}
\item[\textup{(i)}] For $1\le i\le m$ and coefficients
$c_\nu$ in a fixed set of representatives of $k$,
\[
 \begin{aligned}
 \sum_\nu c_\nu u_\nu\in F_i
 &\ \Longrightarrow\ \sum_\nu c_\nu(u_\nu)_C\in F_i
                      &&\text{for all }C,\\
 u_Cv_{C'}\in F_i
 &\ \Longrightarrow\ (u_Cv_{C'})_B\in F_i
                      &&\text{for all }B .
 \end{aligned}
\]
\item[\textup{(ii)}] For a listed image or product,
\[
 \begin{aligned}
 (\pi_\pm u)_C&\equiv
 \begin{cases}
 u_C &\text{on the chosen side},\\
 0 &\text{on the opposite side}
 \end{cases}
 &&\pmod {I_G},\\
 (uv)_B&\equiv\sum_{C,C'}(u_Cv_{C'})_B &&\pmod {I_G}.
 \end{aligned}
\]
\item[\textup{(iii)}] For the two initial conditions, respectively,
\[
 \inf_C g>G\ \Longrightarrow\ u_C\in I_G,\qquad
 \inf_{P\in C}g(pP)>pG\ \Longrightarrow\ u_C\in J .
\]
Also $1_C\in I_G$ if a cut separates $C$ from $O$.
For $C=\varnothing$ every $u_C$ belongs to $I_G$.
\item[\textup{(iv)}] For ordinary Minkowski addition,
\[
             B\cap(C+C')=\varnothing
              \ \Longrightarrow\ (u_Cv_{C'})_B\in I_G .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Start with the indicated applications of Lemma~\ref{atomcells}.
In the two decompositions of a product the difference between
the assigned components will be controlled in $I_G$. We need
no multiplicativity of the choices themselves.

For \textup{(i)} apply Lemma~\ref{atomproj} to
$\sum_\nu c_\nu u_\nu=\sum_C\sum_\nu c_\nu(u_\nu)_C$
and to the decomposition of $u_Cv_{C'}$. Each component
has depth at least $G+1$ off its cell.

For \textup{(ii)} put $v=\pi_+u$. On $C$ use
\[
 \begin{cases}
 v_C-u_C=-\pi_-u-\displaystyle\sum_{C'\ne C}(v_{C'}-u_{C'})
      & (C\text{ positive}),\\[3pt]
 v_C=v-\displaystyle\sum_{C'\ne C}v_{C'}
      & (C\text{ negative}).
 \end{cases}
\]
The right sides have depth uniformly above $G$ on $C$,
the left sides off $C$. Adjoining a constant form gives
the first congruence, and the signs are interchangeable.
For the second apply uniqueness for disjoint cells to
\[
 d_B=(uv)_B-\sum_{C,C'}(u_Cv_{C'})_B,\qquad
       \sum_B d_B=0 .
\]
Indeed $d_B$ has depth uniformly above $G$ off $B$.

In \textup{(iii)} the identity $u_C=u-\sum_{C'\ne C}u_{C'}$
gives depth at least $\min\{\inf_C g,G+1\}$ on $C$ in the
first case. The second follows from Lemma~\ref{atomlift}.

Orient a separating cut so that $C\subseteq\{l>b\}$,
where $l(P)=u\cdot P$ and $b>0$. Take $M_0b>G$. By \textup{(O5)},
\[
 (1;M_0u,0),\qquad \inf_{P\in C} M_0l(P)\ge M_0b>G .
\]
On $C$ use $1_C=1-\sum_{C'\ne C}1_{C'}$ and off $C$ use the
given decomposition. The depth is uniformly above $G$ in both cases.
For an empty cell the estimate off the cell
holds everywhere. We retain all such components in the exact
identities, also for subdivisions of a scalar coordinate.

For \textup{(iv)} let $K_C^u,K_{C'}^v$ be the nonnegative maxima
for the two factors. If $P\in B$ and $B\cap(C+C')=\varnothing$,
then
\[
 \begin{aligned}
 P_1+P_2=P&\ \Longrightarrow\ P_1\notin C\ \text{or}\ P_2\notin C',\\
 \min_{P_1+P_2=P}\bigl(K_C^u(P_1)+K_{C'}^v(P_2)\bigr)&\ge G+2 .
 \end{aligned}
\]
By the infimal convolution in Lemma~\ref{atomproj}, use this
bound on $B$ in
\[
 (u_Cv_{C'})_B=u_Cv_{C'}-\sum_{B'\ne B}(u_Cv_{C'})_{B'}
\]
and the left side off $B$.

First impose \textup{(ii)}--\textup{(iv)}. In \textup{(i)} we may
combine repeated terms and reduce their coefficients modulo $p$
before and after taking components, since $pA\subseteq F_i$.
Let $\mathcal L$ consist of the resulting sums and products
with their specified decompositions $v=\sum_B v_B$.
The field $k$, the list of polynomials and the set of cells
are finite, hence so is $\mathcal L$. Under extension,
\[
 N=\sum_{(v,(v_B)_B)\in\mathcal L}\sum_B
         \#\{1\le i\le m:v_B\in F_i\}
 \le m\,|\mathcal L|\,\#\{B\}
\]
cannot decrease. Whenever $v\in F_i$ but $v_B\notin F_i$,
Lemma~\ref{atomproj} gives an extension strictly increasing $N$.
Thus finitely many extensions suffice for \textup{(i)}.
Number the initial decompositions and subsequent applications
of Lemmas~\ref{atomlift} and~\ref{atomproj} in their order of use.
At step $r\ge1$ take the entire additional integral, including
all decompositions within that step, below $\epsilon 2^{-r-1}$.
Their sum is at most $\epsilon/2$.
\end{proof}

\begin{lemma}[Multiplicity one on a strip]\label{vthreesplit}
Let $0<u<v$, $I=[u,v]$, and let $x\in R_w^E$ occur at $(O,0)$.
Suppose $x^p\equiv x\bmod pR_w^E$ and a representation of $x$
has depth $g$ with
\[
             \inf_{s(P)\in I}g(pP)>pG .
\]
Then \eqref{atomdec} holds with $j=1$ and $g_b$ uniformly
greater than $G$ on $s(P)\in I$, at arbitrarily small total integral.
\end{lemma}
\begin{proof}
Use $s-u,s-v$ as the two defining forms, $H_0=G+2$ and
integral $<\epsilon/2$ in Lemma~\ref{atomcells}. Of the four
strict cells, $C_{+-}$ is $u<s<v$, $C_{-+}$ is empty, and
the other two lie strictly outside the closed strip. Thus
\[
 x=x_{+-}+b,\qquad b=x_{++}+x_{--}+x_{-+},\qquad
 g_b\ge\min_{\rho\ne(+,-)}K_\rho\ge G+3
                   \quad(u\le s\le v).
\]
The inequalities include the two boundary lines. Apply
Lemma~\ref{atomlift} to the same decomposition with $z=x$
and additional integral $<\epsilon/2$. The strict uniform
hypothesis on $C_{+-}$ gives $x_{+-}\in J$. By the definition
of $J$, take $y_{11}=x_{+-}$, $n=1$ and $a=0$.
\end{proof}

\subsection{A finite calculation with polyhedra}
\label{directcells}

\sectionopening{In this subsection, we deduce the strip criterion
for the integral functions in Section~\ref{finiteapplication}
from the component estimates of Lemma~\ref{vthreecells}.}

Consider expressions over $k^E$ formed by ring operations
and pairs of $k$-linear maps $L_-,L_+$ indexed by oriented
affine cuts $\lambda(P)=b$. Use the same pair at every
occurrence of the cut, with $L_-+L_+=\operatorname{id}$.
We allow all equations obtained by finitely many applications
of these identities, linearity and the commutative
$k$-algebra identities with the given map from $k^E$.
In particular an equality of functions on $E$ may be used
before applying the maps.

For an expression $x$ and $1\le i\le m$, the notation
$\mathcal D_i(x)\subseteq B$ means that the order can be
less than $i$ only in $B$. Here $B$ is a finite union of
closed polyhedra, possibly unbounded. The following rules
for bounds do not presuppose spectra.
\begin{enumerate}
\item The plane is a bound at every level, with
\[
 \mathcal D_i(0)\subseteq\varnothing,\qquad
              \mathcal D_i(c)\subseteq\{O\}\quad(c\in k).
\]
A bound at level $i$ applies at every level $1\le j\le i$.
We may enlarge bounds, intersect bounds for the same
expression and substitute equal expressions.

\item For data \textup{(I)} and \textup{(II)} of
Section~\ref{finitevthree}, with $u=x$, use respectively
\[
 \mathcal D_m(\bar x)\subseteq\{g\le G\},\qquad
 \mathcal D_1(\bar x)\subseteq\{P:g(pP)\le pG\}.
\]

\item Given bounds $B_i(x),B_i(y)$ and the closed sides
$C_\pm$ of a cut, use
\[
 \begin{aligned}
 \mathcal D_i(x+y)&\subseteq B_i(x)\cup B_i(y),\\
 \mathcal D_i(cx)&\subseteq B_i(x)\qquad(c\in k),\\
 \mathcal D_i(L_\pm x)&\subseteq B_i(x)\cap C_\pm .
 \end{aligned}
\]
For products use the ordinary Minkowski sum of any
previously obtained bounds at the indicated levels,
\[
 \mathcal D_i(xy)\subseteq
   \bigcup_{\substack{a,b\ge0\\a+b<i}}
      \left(B_{a+1}(x)+B_{b+1}(y)\right).
\]
\end{enumerate}

For example, suppose $m\ge2$, $a'\ge a$, $b'\ge b$, and
\[
 \begin{array}{ll}
   \mathcal D_1(u)\subseteq\{s\le a\},&\mathcal D_1(v)\subseteq\{s\le b\},\\
   \mathcal D_2(u)\subseteq\{s\le a'\},&\mathcal D_2(v)\subseteq\{s\le b'\}.
 \end{array}
\]
The pairs $(0,0),(0,1),(1,0)$ give
\[
 \mathcal D_1(uv)\subseteq\{s\le a+b\},\qquad
 \mathcal D_2(uv)\subseteq\{s\le\max(a+b',a'+b)\}.
\]
The pair $(1,1)$ is excluded by $1+1=2$. Thus in general
\[
 \mathcal D_1(u),\mathcal D_1(v)\subseteq\varnothing
 \quad\Longrightarrow\quad \mathcal D_2(uv)\subseteq\varnothing ,
\]
even if both bounds for $\mathcal D_2(u),\mathcal D_2(v)$ are the
whole plane. We use this filtration for the distinguished factors
in Section~\ref{finiteapplication}.

\begin{theorem}[Finite calculation on a strip]\label{directstrip}
Fix an integer $1\le j\le m$. Let $I$ be a compact horizontal
interval and $x$ a fixed integral function of the central index.
Suppose that for
each $\sigma\in I$ a finite calculation as above gives
\[
 \mathcal D_j(\bar x)\subseteq B_\sigma,\qquad
                B_\sigma\cap\{P:s(P)=\sigma\}=\varnothing .
\]
The calculation and its cuts may depend on $\sigma$.
Then \eqref{atomdec}, with this same $j$ in every product,
holds on the whole strip $s\in I$
with arbitrarily small total integral and a single
remainder admitting a representation at depth $g_b$ with
\[
                         \inf_{s(P)\in I}g_b(P)>G .
\]
\end{theorem}
\begin{proof}
\emph{A common arrangement of lines.}
Fix $\sigma\in I$ and a calculation at $\sigma$. We vary its
bounds with a parameter $\eta\ge0$, keeping the original
calculation at $\eta=0$. Use finite unions of closed polyhedra
in $(P,\eta)$. Take unions and intersections as before, and put
\[
 (B_1+B_2)_\eta
   =\{P_1+P_2:P_1\in B_{1,\eta},\ P_2\in B_{2,\eta}\}.
\]
Thus both summands use the same parameter. At a cut use
$\pm(\lambda(P)-b)\ge-\eta$. For an enlargement $B\subseteq B'$
take $B_\eta\cup B'$ with $B'$ unperturbed.

After each operation, including an initial bound, write the
result as a finite union of systems of inequalities and replace
\[
 l(P)\le c+\beta\eta\quad\text{by}\quad
 l(P)\le c+\beta\eta+\eta\qquad(l\ne0).
\]
Retain all inequalities independent of the variable being
eliminated, including those in $\eta$ alone. For the remaining
inequalities, projection amounts to
\[
 \begin{aligned}
 &\exists r\in\R:\quad
 r\ge L_i(s,\eta)\ (i\in I_-),\qquad
 r\le U_j(s,\eta)\ (j\in I_+)\\
 &\quad\Longleftrightarrow\quad
 \max_{i\in I_-}L_i(s,\eta)\le\min_{j\in I_+}U_j(s,\eta)\\
 &\quad\Longleftrightarrow\quad
 L_i\le U_j\quad((i,j)\in I_-\times I_+).
 \end{aligned}
\]
Here $\max\varnothing=-\infty$ and $\min\varnothing=+\infty$.
Thus the projection of each closed polyhedron is a closed
polyhedron, even in the unbounded case. For each pair of
pieces in a Minkowski sum, impose $P=P_1+P_2$ by opposite
inequalities and eliminate the coordinates of $P_1,P_2$.

Write $B^\sigma_\eta$ for the final bound. By the same elimination,
\[
 S_\sigma=\{(s(P),\eta):\eta\ge0,\ P\in B^\sigma_\eta\}
 \quad\text{is closed},\qquad (\sigma,0)\notin S_\sigma .
\]
Choose an open interval $U_\sigma\ni\sigma$ and $\eta_\sigma>0$
with $S_\sigma\cap(U_\sigma\times[0,\eta_\sigma))=\varnothing$.
By compactness we may fix
\[
 I\subseteq\bigcup_{\sigma\in T} U_\sigma,\qquad
 T\subseteq I\ \text{finite},\qquad
 0<\eta<\min_{\sigma\in T}\eta_\sigma .
\]

For all these calculations form one arrangement. For each
increase $l(P)\le c_0\ \longmapsto\ l(P)\le c_0+\eta$ insert
a line $l(P)=c'$ with $c_0<c'<c_0+\eta$ and $c'\ne0$.
Every strict cell $C$ then satisfies
\[
 \overline C\cap\{l\le c_0\}\ne\varnothing
 \ \Longrightarrow\ \overline C\subseteq\{l\le c'\}
 \ \Longrightarrow\ \overline C\subseteq\{l\le c_0+\eta\}.
\]
Take closures in the ordinary plane. If $U_\eta$ is the
union before this enlargement and $U_\eta^+$ the result, then
\[
 \overline C\cap U_\eta\ne\varnothing
 \quad\Longrightarrow\quad \overline C\subseteq U_\eta^+ .
\]
Indeed, choose one polyhedron containing a point of the
intersection and apply the preceding implication to each
of its inequalities. Conditions on $\eta$ alone are unchanged.
For the maps at each cut use a single shifted line avoiding
the origin, with change of constant term less than $\eta$ in
absolute value in every normalization used. Both maps use this
line at every occurrence. Each chosen side then lies in its
prescribed closed half-plane $\pm(\lambda(P)-b)\ge-\eta$.

\proofstep{Realization in the quotient}
Apply Lemma~\ref{vthreecells} to this arrangement. Include $x$, $1$,
all initial conditions and expressions in the chosen calculations,
all intermediate expressions in the derivations of the substitutions,
their subexpressions and both images at each cut used on an argument.
For a fixed cut let $\mathcal C_\pm$ denote the cells on its two sides.
By \textup{(i)} and \textup{(ii)} of that lemma,
\[
 \sum_\nu c_\nu u_\nu\in F_m
 \ \Longrightarrow\
 \sum_\nu c_\nu(u_\nu)_C\in F_m\quad(\text{all }C)
 \ \Longrightarrow\
 \sum_\nu c_\nu L_\pm u_\nu\in F_m .
\]
Indeed, sum over $C\in\mathcal C_\pm$ and use
$I_G\subseteq F_m$. Changing the lifts of the $c_\nu$ changes
each sum by an element of $pA\subseteq F_m$.

Thus $L_\pm$ act linearly on the span of the listed arguments in
$A/F_m$. Extend $L_-$ linearly to the quotient and set
$L_+=1-L_-$. Both extensions agree with every listed application.

If $F_m=A$, then $x\in F_m\subseteq F_j$ and the conclusion follows.
Otherwise $pA\subseteq F_m$ and every nonzero scalar lifts to a unit.
Thus $k\hookrightarrow A/F_m$, although $k^E\to A/F_m$ need not be injective.

The ring identities, $k$-linearity and $L_-+L_+=1$ give all the
specified equations, independently of the lifts under successive maps.
By \textup{(i)}, for each such equation,
\[
 u\equiv v\pmod{F_m}
 \quad\Longrightarrow\quad
 u_C\equiv v_C\pmod{F_i}\qquad(C\text{ any cell},\ 1\le i\le m).
\]

\proofstep{The cell bounds}
At each step with enlarged bound $B_\eta(u,i)$ we prove
\[
        u_C\notin F_i\quad\Longrightarrow\quad
        \overline C\subseteq B_\eta(u,i).
\]
Empty cells contribute only to the exact identities. For a
scalar $c$, (i) applied to $c-c\cdot1$ gives
$(c)_C\equiv c\,1_C\bmod F_i$. By (iii) only the cell
containing $O$ can contribute.
For a nonempty cell the initial implications in \textup{(iii)}
give
\[
 \begin{aligned}
 u_C\notin F_m&\ \Longrightarrow\ \inf_C g\le G
      &&\text{in the first case},\\
 u_C\notin F_1&\ \Longrightarrow\ \inf_{P\in C}g(pP)\le pG
      &&\text{in the second case}.
 \end{aligned}
\]
A strict inequality, even with infimum $-\infty$, gives a point
of $C$ below the threshold. A finite infimum is attained on
$\overline C$. Indeed, continuity preserves the infimum on
passing to the closure. Intersect $\overline C$ with each of the
finitely many closed polyhedral pieces. The image of each intersection under
the corresponding affine function is closed by elimination.
The intermediate lines now give the asserted inclusion.

For sums, substitutions and cuts use \textup{(i)} and \textup{(ii)}.
Intersections preserve the inclusion for the entire closure,
and $F_i\subseteq F_{i'}$ for $i'\le i$.
For a product, \textup{(ii)} and \textup{(i)} give
\[
 (uv)_B\notin F_i
 \ \Longrightarrow\ \exists\,C,D:\quad
 (u_Cv_D)_B\notin F_i,\qquad u_Cv_D\notin F_i .
\]
Put $a=\max\{h:u_C\in F_h\}$ and $b=\max\{h:v_D\in F_h\}$,
where $0\le h\le m$ and $F_0=A$. By \eqref{atomfiltration},
\[
 u_Cv_D\in F_aF_b\subseteq F_{\min(a+b,m)}
 \quad\Longrightarrow\quad a+b<i
\]
even when $O\in C\cap D$. By \textup{(iv)} and induction,
\[
 \varnothing\ne B\cap(C+D)
 \subseteq B\cap\bigl(B_\eta(u,a+1)+B_\eta(v,b+1)\bigr).
\]
The intermediate lines give the inclusion for $\overline B$.

\proofstep{The strip}
Set $S=\{P:s(P)\in I\}$. For $P\in\overline C\cap S$
choose $\sigma\in T$ with $s(P)\in U_\sigma$. Then
\[
 (s(P),\eta)\notin S_\sigma
 \ \Longrightarrow\ P\notin B^\sigma_\eta
 \ \Longrightarrow\ x_C\in F_j .
\]
All calculations use the same components $x_C$. Hence
by \eqref{atomfiltration},
\[
 \sum_{\overline C\cap S\ne\varnothing}x_C
 =h+pa+\sum_{\nu=1}^n\prod_{i=1}^j y_{\nu i},
 \qquad h\in I_G,\quad a\in A,\quad y_{\nu i}\in J .
\]
Choose $(h;O,c)$ with $c>G$. Since $K_C\ge G+2$ off $C$,
\[
 b=h+\sum_{\overline C\cap S=\varnothing}x_C,\qquad
 \inf_S g_b\ge\min\{c,G+2\}>G .
\]
This gives \eqref{atomdec} with arbitrarily small total integral.
\end{proof}

\begin{corollary}[Normalized finite strip criterion]\label{vthreeplane}
Let $I=[a_1,a_2]\subset(0,\infty)$, $s_*\in I$, $l=p s_*$,
$s(Q)=D\cdot Q$, $D=(1,0)$ and $V_i=v_iD$. Take finite lists
$x_i,y_j\in R_w^E$ of functions of the central index. Write $h_w(z)$
for a lift of inverse Frobenius applied to $\bar z$. Suppose
$x_i$ is represented at depth $L_i$ and
\[
 L_i(p\sigma Q)\ge p\sigma V_i\cdot Q
 \qquad(\sigma\in I,\ l s(Q)\in\operatorname{int} S_i).
\]
Use finite unions of closed intervals $S_i$.
Put
\[
 A_i=\{Q:l s(Q)\in\operatorname{int} S_i,\ V_i\cdot Q>3/4\}.
\]
Reducing all functions at $w$, for $f$ determined at every vertex of its defining
polytope $U$ and for $h_w(x_i)$, use the initial bounds
\[
 \mathcal D_m(f)\subseteq\{h_U\le3/4\},\qquad
 \mathcal D_1(h_w(x_i))\subseteq\R^2\setminus A_i.
\]
Require a finite calculation giving, for every index $j$,
\[
               \mathcal D_m(h_w(y_j))\subseteq B_j,\qquad
                          B_j\cap\{s=1\}=\varnothing .
\]
Only finitely many initial bounds need be used.

Then for every $0<G\le3a_1/4$ the decomposition \eqref{atomdec}
holds for $x=h_w(y_j)$ at order $m$ with $\inf_{s(P)\in I}g_b(P)>G$.
\end{corollary}
\begin{proof}
Choose one lift for each value of $f$. At each vertex the
lift depends on precisely the same data, so \textup{(I)}
applies with $g=h_U$. For the other initial bound
$h_w(x_i)^p\equiv x_i\bmod pR_w^E$, giving \textup{(II)}.

The complement of $A_i$ is a finite union of closed
polyhedra, with the endpoints retained. Fix $\sigma\in I$ and
dilate the normalized calculation by $\sigma$. Since
$G\le3a_1/4\le3\sigma/4$ and $h_U(\sigma Q)=\sigma h_U(Q)$, we have
\[
 \begin{aligned}
 \{P:h_U(P)\le G\}
       &\subseteq\sigma\{Q:h_U(Q)\le3/4\},\\
 \{P:L_i(pP)\le pG\}
       &\subseteq\sigma(\R^2\setminus A_i).
 \end{aligned}
\]
For the second inclusion, $Q\in A_i$ implies
$L_i(p\sigma Q)\ge p\sigma V_i\cdot Q>3p\sigma/4\ge pG$.
We may therefore enlarge the initial bounds to the dilated
ones. All operations commute with dilation and
$\sigma B_j\cap\{s=\sigma\}=\varnothing$.
Theorem~\ref{directstrip} now applies.

For finitely many functions $y_j$, use the union of the finite
arrangements before applying Lemma~\ref{vthreecells}. All
the strict gaps survive and the integral can be made smaller
than any given positive number.
\end{proof}

\subsection{A second criterion on a compact space}
\label{atomtransfersec}

\sectionopening{In this subsection, we treat arbitrary compact
sets, including limiting directions. As in Section~\ref{directcells},
we start from Lemma~\ref{vthreecells}. We construct the limiting
algebra and prove its product formula following
\cite[\S\S10.3--10.4]{E}.}

Let $l$ run over all real linear coordinates on the dual
plane. Put
\[
 \mathcal M=\overline{\{(l(P))_l:P\in\R^2\}}
                 \subseteq\prod_l[-\infty,\infty] .
\]
This is a compact Hausdorff space. Affine forms and their
finite maxima and minima extend continuously with values
in $[-\infty,\infty]$. Define the addition relation by
\[
 P=P_1+P_2\quad\Longleftrightarrow\quad
 (P_1,P_2,P)\in
 \overline{\{(Q_1,Q_2,Q_1+Q_2):Q_1,Q_2\in\R^2\}}
                   \ \subseteq\mathcal M^3 .
\]
Thus the relation is defined even if a coordinate would
require adding $+\infty$ to $-\infty$.

We recall the local condition of
\cite[Definitions 5.1 and 5.3]{E}.
An auxiliary algebra is a commutative unital $k$-algebra
$B$, possibly zero, with a unital $k$-algebra map
$k^E\to B$ and closed spectra
\[
 \Sigma_1(x)\subseteq\cdots\subseteq\Sigma_m(x)
                  \subseteq\mathcal M\qquad(x\in B).
\]
For $x,y\in B$, $c\in k^\times$ and $1\le j\le m$ we require
\[
 \begin{gathered}
 \Sigma_m(x)=\varnothing\ \Longleftrightarrow\ x=0,
 \qquad \Sigma_m(1)\subseteq\{0\},\\
 \Sigma_j(x+y)\subseteq\Sigma_j(x)\cup\Sigma_j(y),
 \qquad \Sigma_j(cx)=\Sigma_j(x).
 \end{gathered}
\]

Each nonconstant affine form $L$ determines a cut with
closed sides $C_\pm=\{P\in\mathcal M:\pm L(P)\ge0\}$.
For each cut we use a single pair of $k$-linear maps
$\pi_\pm:B\to B$, common to all $x$ and $j$, with
\[
 \pi_-+\pi_+=\operatorname{id}_B,\qquad
 \Sigma_j(\pi_\pm x)\subseteq\Sigma_j(x)\cap C_\pm .
\]
The maps need not be idempotent.

Define the order by
\[
 \tau(x,P)=\max\big(\{0\}\cup
                 \{1\le j\le m:P\notin\Sigma_j(x)\}\big).
\]
By nesting, $P\in\Sigma_j(x)$ if and only if $\tau(x,P)<j$.
For every $P\in\Sigma_j(xy)$ the product condition requires
\[
 \begin{gathered}
 P=P_1+P_2,\qquad
 (P_1,P_2)\in\Sigma_m(x)\times\Sigma_m(y),\\
                   \tau(x,P_1)+\tau(y,P_2)<j
 \end{gathered}
\]
for some pair $P_1,P_2$. At $P_1=P_2=0$ the maximum
of the two orders may replace their sum.
More explicitly, put
\[
 d_{x,y}(P_1,P_2)=
 \begin{cases}
 \max\{\tau(x,O),\tau(y,O)\},&P_1=P_2=O,\\
 \tau(x,P_1)+\tau(y,P_2),&\text{otherwise}.
 \end{cases}
\]
The equivalent bound for arbitrary auxiliary algebras is
\[
 \tau(xy,P)\ge
 \min\left\{m,\,
  \min_{\substack{P=P_1+P_2\\
                 P_1\in\Sigma_m(x),\,P_2\in\Sigma_m(y)}}
                 d_{x,y}(P_1,P_2)\right\}.
\]
An empty family gives the bound $m$. Our construction
gives the bound with the sum even at $P_1=P_2=0$.

Fix any family of the following initial conditions, using
representations in the given system before adjoining the
new decompositions. The depths are finite maxima and minima
of affine forms extended continuously to $\mathcal M$.
A bar denotes reduction followed by the map $k^E\to B$.
\begin{enumerate}
\item For an original integral function $x$ of the central
index with a representation at depth $g$, require
\[
                g(P)>G\quad\Longrightarrow\quad
                                  \tau(\bar x,P)=m .
\]
\item For integral functions $x,z$ of the central index
with $x^p\equiv z\bmod p$, where $z$ has a representation
at depth $g$, require
\[
                g(pP)>pG\quad\Longrightarrow\quad
                                  \tau(\bar x,P)\ge1 .
\]
\end{enumerate}
In the first condition, if $x$ is determined at each
vertex of a polytope $U$, \textup{(O5)} gives
$g(P)=h_U(P)=\max_{u\in U}u\cdot P$ on the ordinary plane
and we extend by continuity. In the second condition we
may take any lift $x\in R_w^E$ of the inverse of Frobenius
applied to the reduction of $z$ in $k^E$. Such lifts exist
since $k$ is finite and differ by elements of $pR_w^E$.

\begin{theorem}[Local polynomial decomposition]\label{atomtransfer}
Let $x$ be an original integral function of the central
index, $1\le j\le m$ and $D\subseteq\mathcal M$ compact.
Suppose that in every auxiliary algebra the initial
conditions imply
\[
                    \tau(\bar x,P)\ge j\qquad(P\in D).
\]
For each $\epsilon>0$ there is a finite calculation of
total integral less than $\epsilon$ giving \eqref{atomdec}.
All terms belong to $A$. The remainder $b$ has a
representation at a depth $g_b$ satisfying
$g_b(P)>G$ for every $P\in D$. One calculation suffices
simultaneously for any finite list of such data.
\end{theorem}

\begin{proof}
Suppose the conclusion fails for $x,j,D$ and some $\epsilon>0$.
In every finite calculation of total integral $<\epsilon$,
\[
 x\notin F_j=I_G+pA+J^j,\qquad F_m\subseteq F_j\ne A .
\]
Indeed, membership would give \eqref{atomdec} by
\eqref{atomfiltration}, with $b\in I_G$ of constant depth $>G$.
The finitely many required occurrences can be used simultaneously.

\proofstep{Finite calculations}
Form expressions from integral functions of the central index
by ring operations and the two formal maps $\pi_\pm$ for each cut.
Use the directed set
\[
 \iota=(\mathcal T,\mathcal C,\mathcal I,N),\qquad
 \iota\le\iota'\ \Longleftrightarrow\
 \mathcal T\subseteq\mathcal T',\quad
 \mathcal C\subseteq\mathcal C',\quad
 \mathcal I\subseteq\mathcal I',\quad N\le N',
\]
where the three finite sets consist of expressions, cuts and
initial conditions, respectively, and $N\ge1$ is an integer.
Include $x,1$, all subexpressions and all functions and cuts
required by the data. Every finite collection thus occurs on
a tail. Fix a defining form $l(P)-b$ for each cut and replace
$b$ at $\iota$ by $b_\iota$ with
\[
 b_\iota=b\quad(b\ne0),\qquad 0<|b_\iota|<1/N\quad(b=0).
\]
Use one choice per cut. The calculations at different indices
need not extend one another.

At each index include both images of every listed argument
at its specified cut. Apply Lemma~\ref{vthreecells} to the
perturbed cuts with total additional integral $<\epsilon/2$.
We use its components and properties \textup{(i)}--\textup{(iv)} below.

\proofstep{The algebra and its maps}
Let $\mathcal U$ be an ultrafilter containing all tails.
Write $A_\iota,F_{i,\iota}$ for the final ring and ideals.
The classes of expressions form a subalgebra
\[
  \mathcal A\subseteq\prod_{\mathcal U}(A_\iota/F_{m,\iota}),
 \qquad
 [u]=[v]\ \Longleftrightarrow\
 \{\iota:u_\iota-v_\iota\in F_{m,\iota}\}\in\mathcal U .
\]
Evaluate each expression on its tail and arbitrarily elsewhere.
Ring operations agree with evaluation on a common tail, and
$pA_\iota\subseteq F_{m,\iota}$ gives the unital map
$R_w^E\to k^E\to\mathcal A$.

For a fixed cut, let $\mathcal C_{\iota,\pm}$ be the cells on
either side of its perturbed line. On the tail containing
$u_\nu$ and both images for every $\nu$, \textup{(i)} holds
for arbitrary lifts $c_\nu\in R_w$ of coefficients in $k$.
Indeed, combine repeated expressions and change representatives
modulo $pA\subseteq F_i$. At each such index, \textup{(i)}
and \textup{(ii)} give
\[
 \begin{aligned}
 \sum_\nu c_\nu u_\nu\in F_m
 &\ \Longrightarrow\ \sum_\nu c_\nu(u_\nu)_C\in F_m
                     \quad(\text{all }C)\\
 &\ \Longrightarrow\ \sum_\nu c_\nu\pi_\pm u_\nu
   \equiv\sum_{C\in\mathcal C_{\iota,\pm}}
                 \sum_\nu c_\nu(u_\nu)_C\equiv0\pmod{F_m},
 \end{aligned}
\]
since $I_G\subseteq F_m$. Thus both maps descend to
$k$-linear maps on $\mathcal A$ with $\pi_-+\pi_+=1$.

\proofstep{Closed spectra}
Taking closures in $\mathcal M$, define
\[
 \begin{aligned}
 D_{i,\iota}(u)&=\bigcup_{C:\,u_C\notin F_{i,\iota}}\overline C,\\
 P\in\Sigma_i([u])\quad&\Longleftrightarrow\quad
 \{\iota:D_{i,\iota}(u)\cap V\ne\varnothing\}\in\mathcal U
          \quad\text{for every open }V\ni P .
 \end{aligned}
\]
If the displayed condition fails for $V$, then
$V\cap\Sigma_i([u])=\varnothing$. Hence the $\Sigma_i$ are closed, and $F_{i+1}\subseteq F_i$ gives
$\Sigma_i\subseteq\Sigma_{i+1}$. Suppressing $\iota$, we have
by \textup{(i)} on the corresponding tails
\[
 \begin{aligned}
 u-v\in F_m&\ \Longrightarrow\ u_C-v_C\in F_m\subseteq F_i
         \quad(\text{all }C)
         \ \Longrightarrow\ D_i(u)=D_i(v),\\
 D_i(u+v)&\subseteq D_i(u)\cup D_i(v),\qquad
 D_i(cu)=D_i(u)\quad(c\in R_w^\times).
 \end{aligned}
\]
Thus the spectra depend only on the class. The last line passes
to $\Sigma_i$ by intersecting the two neighborhoods of a point
outside both spectra and the corresponding members of $\mathcal U$.

By \textup{(i)}, \textup{(iii)} and $u=\sum_Cu_C$,
\[
 u\in F_m\ \Longleftrightarrow\ (\forall C)\ u_C\in F_m
       \ \Longleftrightarrow\ D_m(u)=\varnothing .
\]
If $[u]\ne0$, choose $P_\iota\in D_{m,\iota}(u)$ on a member
of $\mathcal U$. Compactness gives
$\lim_{\mathcal U}P_\iota\in\Sigma_m([u])$. Hence
$\Sigma_m([u])=\varnothing$ exactly when $[u]=0$.
For the closed sides $C_{\iota,\pm}$ of a perturbed cut,
\textup{(ii)} gives
\[
 D_{i,\iota}(\pi_\pm u)\subseteq D_{i,\iota}(u)\cap C_{\iota,\pm}
 \quad\Longrightarrow\quad
 \Sigma_i(\pi_\pm[u])\subseteq\Sigma_i([u])\cap C_\pm .
\]
Indeed, every point outside $C_\pm$ has a neighborhood disjoint
from $C_{\iota,\pm}$ for all sufficiently large $N$.

\proofstep{Localization}
For every neighborhood $V$ of $P\in\mathcal M$ there is a
neighborhood $V'$ of $P$ such that, on a tail,
\[
 \overline C\cap V'\ne\varnothing\quad\Longrightarrow\quad
                    \overline C\subseteq V .
\]
Choose a basic neighborhood in $V$ given by finitely many
strict coordinate inequalities. Between each finite endpoint
and the corresponding coordinate of $P$, possibly infinite,
choose a nonzero finite threshold. The stricter inequalities
define $V'$. On a tail all these cuts occur without perturbation.
The weak inequalities at the new thresholds imply the original
strict ones. In particular, two choices in the same cell closures
have the same limit whenever one converges along an ultrafilter
projecting to $\mathcal U$.

By \textup{(iii)} only the cell containing $O$ contributes to
$D_m(1)$, so $\Sigma_m(1)\subseteq\{O\}$. For each initial
condition choose $\varepsilon_0>0$ and $V\ni P$ by continuity.
On the tail also containing that condition, for every
$\overline C$ meeting $V'$ we obtain from \textup{(iii)}
\[
 \begin{aligned}
 g(P)>G
   &\ \Longrightarrow\ \inf_V g\ge G+\varepsilon_0
   \ \Longrightarrow\ u_C\in I_G\subseteq F_m,\\
 g(pP)>pG
   &\ \Longrightarrow\ \inf_{Q\in V}g(pQ)\ge pG+\varepsilon_0
   \ \Longrightarrow\ u_C\in J\subseteq F_1 .
 \end{aligned}
\]
Consequently
\[
 g(P)>G\implies P\notin\Sigma_m(\bar u),\qquad
 g(pP)>pG\implies P\notin\Sigma_1(\bar u).
\]

\proofstep{Products}
For $P\in\Sigma_j([uv])$ consider triples
\[
 (\iota,B,Q),\qquad (uv)_B\notin F_{j,\iota},\quad Q\in\overline B ,
\]
on the tail containing $u,v,uv$. For each neighborhood $V$ of
$P$ the indices admitting such a triple with $Q\in V$ belong
to $\mathcal U$ by the spectral condition. Thus the sets of
triples with $\iota\in U$ and $Q\in V$, for $U\in\mathcal U$
and $V\ni P$, form a filter base. Any ultrafilter $\mathcal V$
extending it projects to $\mathcal U$ and has
$\lim_{\mathcal V}Q=P$.

By \textup{(ii)}, \textup{(i)} and \textup{(iv)}, choose one
pair $C,C'$ at each triple with
\[
 (u_Cv_{C'})_B\notin F_j,\qquad u_Cv_{C'}\notin F_j,\qquad
 B\cap(C+C')\ne\varnothing .
\]
For this pair put
\[
 a=\max\{0\le i\le m:u_C\in F_i\},\qquad
 b=\max\{0\le i\le m:v_{C'}\in F_i\}.
\]
Since $F_0=A$, \eqref{atomfiltration} gives
$u_Cv_{C'}\in F_{\min(a+b,m)}$, whence $a+b<j$.
The pair $(a,b)$ is constant on a member of $\mathcal V$.
Choose ordinary points
\[
 P_1\in C\subseteq D_{a+1,\iota}(u),\qquad
 P_2\in C'\subseteq D_{b+1,\iota}(v),\qquad P_1+P_2\in B .
\]
By compactness and projection to $\mathcal U$,
\[
 Q_1=\lim_{\mathcal V}P_1\in\Sigma_{a+1}([u]),\qquad
 Q_2=\lim_{\mathcal V}P_2\in\Sigma_{b+1}([v]).
\]
Both points belong to the respective last spectra.
Since $P_1+P_2,Q\in\overline B$, localization gives
$\lim_{\mathcal V}(P_1+P_2)=P$. The closed addition relation
therefore gives
\[
 P=Q_1+Q_2,\qquad
 \tau([u],Q_1)+\tau([v],Q_2)\le a+b<j ,
\]
including the case $Q_1=Q_2=O$.

\proofstep{The compact set}
At any index, $D\cap D_j(x)=\varnothing$ would imply
by \eqref{atomfiltration}
\[
 \sum_{\overline C\cap D\ne\varnothing}x_C
     =h+pa+\sum_{\nu=1}^n\prod_{i=1}^j y_{\nu i},
 \qquad h\in I_G,\quad y_{\nu i}\in J .
\]
Choose $z_{\nu i}\in I_{pG}$ with
$y_{\nu i}^p\equiv z_{\nu i}\pmod{pA}$. For an occurrence
of $h$ at $(O,c)$, $c>G$, put
\[
 b=h+\sum_{\overline C\cap D=\varnothing}x_C .
\]
For every cell in this sum $K_C\ge G+2$ on $D$ by continuity
and density off $\overline C$. Hence $b$ has depth at least
$\min\{c,G+2\}>G$ on $D$, giving \eqref{atomdec}.

We must therefore have $P_\iota\in D\cap D_{j,\iota}(x)$
for some $P_\iota$ at every index. Compactness gives
\[
          \lim_{\mathcal U}P_\iota\in D\cap\Sigma_j(\bar x),
\]
contrary to the hypothesis applied to $\mathcal A$.
For a finite list divide $\epsilon$ among the calculations
and apply the result successively. Extensions preserve all
earlier representations and ideal memberships.
\end{proof}

\subsection{A common point for the mixed coefficients}\label{ss:a-common-point-for-the-mixed-coefficients}

\sectionopening{In this subsection, we apply the decomposition
of Section~\ref{atomtransfersec} to products indexed by
matchings. One decomposition will suffice on a whole strip.}

Fix one product $\prod_{i=1}^j y_i$ in \eqref{atomdec}
and the corresponding $z_i$. On $r\ge1$ vertices choose
a matching of $b_i$ disjoint edges of size $p$ for each
color $i$. Edges of different colors may intersect.
If the edges cover the vertices, then
\[
                 pb_i\le r\le p\sum_{i=1}^j b_i
                              \qquad(1\le i\le j).
\]
Consequently at $O$ we have
\begin{equation}\label{atommixed}
               \prod_{i=1}^j y_i^{r-pb_i}z_i^{b_i}
                                       \in I_{rG}.
\end{equation}
Indeed, choose occurrences of $y_i,z_i$ at $(O,0)$
and $(O,c_i)$, respectively, with $c_i>pG$.
The covering condition gives
\[
 0<r\le p\sum_i b_i
 \quad\Longrightarrow\quad
 \sum_i b_i c_i>pG\sum_i b_i\ge rG .
\]
The ideal property gives the same conclusion for integral
linear combinations at fixed $r$. This includes connected
configurations of several colors, for example
$z_1z_2(y_1y_2)^{p-1}$ at $r=2p-1$. The coefficient
of order zero is the unit with intercept zero. We use no
independence among colors or local index coordinates.

For $z\in R_w^E$ write $h_w(z)$ for a fixed lift of the
inverse Frobenius image just described. In the application
to \eqref{uppertest}, $F/\Q$ is Galois. At $w\mid v\mid p$
we take $h_w=\Frob_{w/p}^{-1}$ acting before reduction, so
\[
 h_w(z)^p\equiv z\pmod{pR_w^E},\qquad
 h_w|_K=\Frob_v^{-1}=h\quad(\Frob_v=\theta=h^{-1}).
\]
In \cite[Definition 5.3]{E} the automorphism $h$ acts on the
$K$-valued functions before reduction. Here $h_w$ acts on $F$. In Lemma~\ref{carrypoly}
we verify the local condition directly over $k_w$. We use no
extension of scalars from $k_v$ in this verification.

\begin{corollary}[A single calculation on a strip]\label{atomstrip}
Work over $R_w$ at the unramified place $w\mid p$ of $F$
as in Section~\ref{atomops}. Let $I=[a,b]\subset(0,\infty)$
and $s_*\in I$. Take
$x_i,y\in R_w^E$ and $V_i=v_iD$, where $D=(1,0)$ and
$s(Q)=D\cdot Q$. Assume the local condition
\eqref{uppertest} over $k$ with $l=p s_*$, with
$\overline{h_w(x_i)}$ in the hypotheses and
$\overline{h_w(y)}$ in the conclusion.

Suppose the $x_i$ have representations at depths $L_i$ with
\[
 L_i(p\sigma Q)\ge p\sigma V_i\cdot Q
 \quad(\sigma\in I,\ l s(Q)\in\operatorname{int}S_i).
\]
Then for any $0<G\le3a/4$, \eqref{atomdec} holds with
$x=h_w(y)$ and $j=m$ simultaneously on
$\{P\in\mathcal M:s(P)\in I\}$.
\end{corollary}
\begin{proof}
Fix $G$ in this range and any auxiliary algebra satisfying
the initial conditions from the given representations at
this gap. For $\sigma\in I$ let $\rho_\sigma(Q)=\sigma Q$.
The map $\rho_\sigma$ is a homeomorphism of $\mathcal M$,
acting by positive dilation in every linear coordinate.
It carries the graph of ordinary addition onto itself,
hence also its closure. Pull back the spectra by
\[
 \Sigma_{j,\sigma}(u)=\rho_\sigma^{-1}(\Sigma_j(u)),\qquad
                 \tau_\sigma(u,Q)=\tau(u,\sigma Q).
\]
For each cut use the maps for its image under $\rho_\sigma$.
These spectra and maps satisfy the auxiliary algebra
conditions.

Lift a residue function $f$ by choosing one representative
for each value. At every vertex determining $f$, the same
indices determine its lift. For its defining polytope $U$,
\[
 \begin{aligned}
 h_U(Q)>3/4
 &\ \Longrightarrow\ h_U(\sigma Q)=\sigma h_U(Q)
                       >3\sigma/4\ge G\\
 &\ \Longrightarrow\ \tau_\sigma(f,Q)=m .
 \end{aligned}
\]

This is the first hypothesis of \eqref{uppertest}.
For the second, $h_w(x_i)^p\equiv x_i\bmod pR_w^E$.
Whenever $l s(Q)\in\operatorname{int}S_i$
and $V_i\cdot Q>3/4$,
\[
             L_i(p\sigma Q)\ge p\sigma V_i\cdot Q
                              >3p\sigma/4\ge pG ,
\]
so $\tau_\sigma(\overline{h_w(x_i)},Q)\ge1$.
The inequality for $L_i$ extends to limiting directions by
density of the ordinary plane and continuity on the open set
$l s(Q)\in\operatorname{int} S_i$, where $s(Q)$ is finite.
The same $l$ works for every $i$ and every $Q$.
Applying \eqref{uppertest} gives
\[
 \begin{aligned}
 s(P)=\sigma\ &\Longrightarrow\ s(P/\sigma)=1\\
 &\Longrightarrow\,
 \tau(\overline{h_w(y)},P)=
             \tau_\sigma(\overline{h_w(y)},P/\sigma)=m .
 \end{aligned}
\]
The initial representations and $G$ were fixed before
varying $\sigma$. Since $s^{-1}(I)$ is compact in
$\mathcal M$, Theorem~\ref{atomtransfer} applies once to
the entire strip.
\end{proof}

For example, if $0.95s_*\le s\le1.05s_*$, then
\[
 0.55s\le0.5775s_*<G=2s_*/3<0.7125s_*\le3s/4 .
\]
We select the primes using the interior point $s_*$.

\section{Polynomial powers and an integral bound for decompositions}
\label{powmasksec}

\sectionopening{In this section, we bound the change in a normalized
supremum under the polynomial decompositions of Section~\ref{atomsec}.
We use the adelic comparison of \cite[Theorem~4.2]{E} and
the polynomial estimates of \cite[\S7]{E}. For the arithmetic
application in Section~\ref{uppersec} we compute the maximal
weight of a basis of linear forms with a common sum.}

We follow the notation of \cite[\S7]{LiuCov}.
The scale $t$ divides every intercept by $t$ and leaves the
positions unchanged. All logarithms are natural.

\subsection{Convexity and reduction of the local functionals}\label{ss:convexity-and-reduction-of-the-local-functionals}

\sectionopening{In this subsection, we recall the comparison and reduction
theorems used in Section~\ref{simulsec}.}

Over a field $k$, a \emph{placed tensor} is an element
of $\bigotimes_{i=1}^r k^{D_i}$ with a point $x_i\in\R^2$
assigned to each factor in its given basis. We group factors
at a common point and allow insertion or removal of trivial
one-dimensional factors. A restriction acts by one linear map
on the grouped space at each point. Products use the union
of the two point sets, grouping the factors there, whether
or not the sets coincide. In a direct sum on a specified
finite nonempty set $S$ containing the points of all
nontrivial factors, we give the summands disjoint blocks
at every point of $S$.

For a nonempty finite set $S$ put
\[
 W(S)=\tfrac12\operatorname{perimeter}(\operatorname{conv} S)
     =\int_{S^1}\max_{x\in S}x\cdot\theta\,d\mu(\theta),
 \qquad d\mu=\tfrac12\,d\theta ,
\]
with $W$ equal to length on segments.
This is the planar mean-width diversity of Bryant
and Tupper \cite[Example~10 and (3)]{BryantTupper}.
Zhou \cite[\S3.2, p.~56, following (16)]{Zhou} credits Bryant and
Tupper with identifying this diversity on a Euclidean flat
via the binary diagonal. In our normalization the diagonal
tensor of dimension $D$ on $S$ has value $W(S)\log D$.

For a number field $F$ use the absolute values and weights
$n_v=n_{v,F}$ of Section~\ref{ss:norms}. For an array $T=(T_j)$
put
\[
 F_v(T)=
 \begin{cases}
  \max_j |T_j|_v,&v\text{ finite},\\
  (\sum_j|T_j|_v^2)^{1/2},&v\mid\infty .
 \end{cases}
\]
At infinity use one embedding per place. At a finite place
a matrix over $F$ is integral if its entries lie in
$F\cap\mathcal O_{F_v}$.

\begin{definition}\label{powgeom}
A \emph{geometric functional} $H$ over $k$ assigns values to
all placed tensors over $k$. A \emph{local functional} $P_v$
at a finite place $v$ of $F$, of scale $\lambda>0$ for a
geometric functional $H$ over $F$, acts on placed tensors
over $F$. Both satisfy the following rules, with $Q=H$ or
$Q=P_v$.
\begin{enumerate}
\item $Q$ is real-valued off zero, $Q(0)=-\infty$, and for $a\ne0$,
\[
 Q(T\otimes U)=Q(T)+Q(U),\qquad
 H(a)=0,\qquad P_v(a)=\lambda\log|a|_v .
\]
Restrictions cannot increase $Q$. For $P_v$ we require this
only for integral maps. For $T\ne0$,
\[
 |Q(T;\mathbf x)-Q(T;\mathbf y)|
             \le\sum_i |x_i-y_i|\log D_i .
\]

\item For the direct sum on $S$, with $W=W(S)$,
\[
 Q\left(\bigoplus_{i=1}^m T_i\right)
 =W\log\sum_{i=1}^m e^{Q(T_i)/W}
 \le\max_i Q(T_i)+W\log m .
\]
At $W=0$ the middle expression means the maximum.
\end{enumerate}
In addition, $H(T;r\mathbf x)=rH(T;\mathbf x)$ for $r>0$,
and $P_v(T)\le H(T)+\lambda\log F_v(T)$ for $T\ne0$.
\end{definition}

For $H$ and the finite-place $P_v$ in this definition, adding
blocks locally for summands in the same spaces gives
$Q(\sum_i T_i)\le Q(\bigoplus_i T_i)$. The maps are integral.
A direct sum of $D$ units on $S$ is the diagonal tensor
$\sum_{i=1}^D\bigotimes_{x\in S} e_i$ of value $W(S)\log D$.
In particular the identity of dimension $D$ between points
at distance $l$ has value $l\log D$.

We use \cite[Theorem~4.2 and $(*)$ in its proof, pp.~29--30]{E}.
This form of \cite[Theorem~A.1(1)--(3)]{ACH} permits a single
choice of $H$ before choosing the number field.

\begin{theorem}[Adelic comparison]\label{powadelic}
There exists a geometric functional $H$ over $\overline{\Q}$
with the following property. For every number field
$F\subset\overline{\Q}$, every $\lambda>0$ and every finite place
$v$ of $F$, local functionals for $H|_F$ of scale $\lambda$ exist.
For a nonzero placed tensor $A$ over $F$, put
$B_v(A)=\sup_{P_v}P_v(A)$ over these functionals. Then
\begin{equation}\label{powach}
 0\le\sum_{v\nmid\infty} n_v(B_v(A)-H(A))
   +\lambda\sum_{v\mid\infty}n_v\log F_v(A),
\end{equation}
where the first sum converges. For each finite set $S$ of
finite places containing the denominators of $A$, one can
choose $P_v$ for $v\in S$ so that
\[
 0\le\sum_{v\in S} n_v(P_v(A)-H(A))
   +\lambda\sum_{v\mid\infty}n_v\log F_v(A).
\]
The $P_v$ may depend on $A,S,\lambda$.
\end{theorem}

For the following properties see \cite[\S\S4.1--4.2 and
Lemmas~4.3--4.4, pp.~28--31]{E}. Joint convexity follows
from the other rules in Definition~\ref{powgeom}. The proof
of the reduction inequality uses only these rules and the
upper bound for the individual pair $H,P_v$.

\begin{lemma}\label{powreduce}
Every $Q$ of Definition~\ref{powgeom} is translation invariant
and jointly convex in the placement on nonzero tensors. For any local functional
$P_v$ there is a geometric functional $J$ over the residue
field of $v$ such that for every $v$-integral array $T$ over $F$,
\[
              J(\bar T)\le P_v(T)\le H(T).
\]
\end{lemma}

\subsection{Homogeneous components of polynomial powers}\label{ss:homogeneous-components-of-polynomial-powers}

\sectionopening{In this subsection, we define the normalized
supremum $p_Q$ by fixing total degrees in polynomial powers.
We state the rules of \cite[Lemmas~7.4 and~7.6]{E}
for the operations of Section~\ref{atomops} and for linear models.}

Start with a graph tensor whose central index $e$ at $O$
ranges over a nonempty finite set. Each other index is a
function of $e$, and the entry is the indicator of these
equalities. We also allow the unit as initial tensor.
For independent indeterminates $Y_i$ and polynomial
occurrences $u_j(e,Y)$, adjoin in one copy the coefficient
\[
                     [Y^{\mathbf r}]\prod_j u_j(e,Y)^{a_j},
                     \qquad 0^0=1 .
\]
A pair $C=(x,b)$ specifies an index at $x$ and the affine
function $C(P)=x\cdot P+b$. Assign pairs $C_i$ to the
indeterminates and $B_j$ to the occurrences.

In $N$ copies use separate indeterminates and coefficient
extractions. The indices at the assigned points are lists
of individual degrees and exponents with prescribed totals
\[
 \sum_{\nu=1}^N r_{i,\nu}=R_i,\qquad
 \sum_{\nu=1}^N a_{j,\nu}=A_j .
\]
All totals range independently over the nonnegative integers.
Call the resulting tensor $T$ a homogeneous component.
At scale $t>0$ define its weight and the normalized supremum by
\[
 S(T)=\frac1t\left(\sum_j B_j(0)A_j-\sum_i C_i(0)R_i\right),
 \qquad p_Q=\sup_{N,T}\frac{Q(T)+S(T)}N .
\]
Here and below $Q$ is as in Definition~\ref{powgeom}.
For $P_v$ all coefficients and operations are integral at $v$.
For a geometric functional the operations use the ground field.
In the absence of indeterminates and occurrences we recover
the value of the initial tensor.

Fix the system, $t$ and $Q$. Let $T_n$ have totals $nR_i,nA_j$
on $nN$ copies. Imposing the original totals locally in each block gives
\[
 T_n\longrightarrow T^{\otimes n},\qquad S(T_n)=nS(T),\qquad
 \frac{Q(T)+S(T)}N\le\frac{Q(T_n)+S(T_n)}{nN}.
\]
This identifies $p_Q$ with the supremum of upper limits in
\cite[\S7.1]{E} for systems without a common coefficient extraction
across copies. Indeed each fixed component gives totals $O(nN)$
on this subsequence, and every individual rate is at most $p_Q$.
For independent systems every component factors. Taking common
multiples for the reverse inequality gives
$p_Q(C_1 C_2)=p_Q(C_1)+p_Q(C_2)$, where $C_1 C_2$ denotes their product.

For a fixed component repeated $n$ times, polynomially many
intermediate totals contribute at most $O(\log(2+n))/(nN)=o(1)$
after normalization. Individual degree lists may be exponentially numerous.

\begin{lemma}[Operations on occurrences]\label{powrules}
Adjoining any finite list of occurrences obtained by
\textup{(O1)--(O6)} of Definition~\ref{atomcalculation}
preserves $p_Q$, also in any larger system retaining the
original occurrences. This includes making the implicit
occurrence of an indeterminate explicit at its pair.
\end{lemma}
This is \cite[Lemma~7.4]{E} with intercepts divided by $t$.
We use the central index with coefficient one and impose no
additional degree constraint. The extraction and power indices
have respective weights $-C_i(0)/t$ and $B_j(0)/t$ per degree.
In \textup{(O6)} any positive total gives the zero tensor.

A linear model has a trivial central index, indeterminates
$Z_i$ and homogeneous linear forms $L_j(Z)$. Include the
coordinates at their own pairs in the list of forms, with
no extra indices unless needed. Strictness means that for
each form with an explicit power index,
\[
            [Z_i]L_j\ne0\quad\Longrightarrow\quad B_j(0)<C_i(0).
\]
Here $j$ ranges only over the explicit occurrences. On a
compact neighborhood in the strict region choose $\gamma>0$
so that $C_i(0)-B_j(0)\ge t\gamma$ whenever $[Z_i]L_j\ne0$. Matching the factors in any nonzero
component to the indeterminates gives
\[
 D=\sum_j A_j=\sum_i R_i,\qquad S(T)\le-\gamma D .
\]
Each index has size at most
$\binom{D+N-1}D\le[e(1+D/N)]^N$. Gathering all indices at
one point and using integrality for $P_v$ gives
\[
 \frac{Q(T)+S(T)}N
 \le O\big(\log(2+D/N)\big)-\gamma D/N .
\]

The component of degree zero gives $p_Q\ge0$. Thus the
supremum is finite and we may restrict to $D\le c_*N$
uniformly on this neighborhood. Changing all intercepts by
at most $\epsilon$ within it leaves each array unchanged
and, for $D\le c_*N$, changes its weight per copy by at
most $2c_*\epsilon/t$.
It follows that $p_Q$ is locally Lipschitz in the intercepts
at fixed $t,Q$.

\begin{lemma}[Transfer of a linear model]\label{powtransfer}
Let $C$ be a system with finite normalized supremum.
Suppose that for a strict model $M$ the system $C$
gives $z_i$ at the pairs of its indeterminates and
$L_j(z)$ at the pairs of its linear forms. The $z_i$ may
be polynomials in the indeterminates of $C$. Adjoin
indeterminates $U_a$ and homogeneous linear forms $Q_l(Z,U)$
to obtain a strict model $M'$. Either list may be empty.
Let $C'$ be obtained from $C$ by
adjoining those indeterminates and the occurrences
$Q_l(z,U)$. Then
\[
                  p_Q(C')+p_Q(M)\le p_Q(C)+p_Q(M').
\]
\end{lemma}
Apply \cite[Lemma~7.6]{E} to $C,C',M,M'$.
The strictness estimate above gives finiteness for both models.
The prescribed pairs supply exactly the old occurrences required
there. For $P_v$ all substitutions are integral at $v$.

\subsection{The integral for an identity tensor and the radial measure}\label{ss:the-integral-for-an-identity-tensor-and-the-radial-measure}

\sectionopening{In this subsection, we record the degree choice
for the identity tensor used in Lemma~\ref{upperexactbound}
and the normalization of the radial measure in
\cite[\S7, Lemma~7.7]{E}.}

Begin at $t=1$ with a geometric functional, denoted by
$H$ also over other fields. Take one indeterminate and
one explicit occurrence of that indeterminate at displacement
$x$ and intercept difference $-a<0$. The component of total degree $D$
is an identity tensor of dimension $\binom{D+N-1}D$.
By \cite[\S7.4]{E},
\[
 p_H=\sup_{N,D}\frac1N\left(|x|\log\binom{D+N-1}D-aD\right)
    ={\cal L}(x,-a),
\]
where
\[
 {\cal L}(x,-a)=
 \begin{cases}
 -|x|\log(1-e^{-a/|x|}),&x\ne0,\\
 0,&x=0 .
 \end{cases}
\]
For $x=0$ take $D=0$. Otherwise put $z=e^{-a/|x|}$ and
$\beta=z/(1-z)$. For the specific totals
$D=\lfloor(N-1)\beta\rfloor$ used below, Stirling's formula
\cite[(5.11.1)]{DLMF} gives
\[
 \begin{aligned}
 \lim_{N\to\infty}\frac1N\log\left(\binom{D+N-1}D z^D\right)
 &=(1+\beta)\log(1+\beta)-\beta\log\beta+\beta\log z\\
 &=-\log(1-z).
 \end{aligned}
\]

For $t>0$ define an even density off zero and a radial
measure on the plane by
\begin{equation}\label{powabel}
 g_t(y)=\frac{1}{4t^2\sinh^2(y/(2t))},\qquad
 \rho_t(r)=\frac1\pi\int_r^\infty
        \frac{-g'_t(y)}{\sqrt{y^2-r^2}}\,dy,\qquad
 d\nu_t(P)=\rho_t(|P|)\,d^2P .
\end{equation}
To identify this measure with that of \cite[Lemma~7.7]{E},
write $y=r\cosh u$ for $r>0$. The differentiated geometric
series and Tonelli's theorem give
\[
 -g_t'(y)=t^{-3}\sum_{n\ge1}n^2 e^{-ny/t},\qquad
 \rho_t(r)=\frac1{\pi t^3}\sum_{n\ge1}n^2
               \int_0^\infty e^{-nr\cosh u/t}\,du .
\]
Thus by \cite[Lemma~7.7 and the preceding change of scale]{E},
for each unit vector $e$ the projection $P\mapsto e\cdot P$
has density $g_t$ off zero, and
\[
 \rho_t(r)=t^{-3}\rho_1(r/t),\qquad
 \nu_t(E)=t^{-1}\nu_1(E/t),\qquad
 0<d\nu_t/d\Lambda\uparrow1\quad(t\to\infty).
\]
At fixed $t$ the projection also gives
\[
 \int_{|P|\ge R}(1+|P|)\,d\nu_t(P)
 \le4\int_{R/\sqrt2}^\infty(1+\sqrt2 y)g_t(y)\,dy
 \longrightarrow0\qquad(R\to\infty).
\]
Indeed one of the two coordinates has absolute value at
least $|P|/\sqrt2$. This tail estimate is used before
letting $t$ tend to infinity.

\subsection{Linear forms with a common sum}\label{ss:elimination-of-indeterminates-in-lists-with-a-common-sum}

\sectionopening{In this subsection, we specialize the basis
formula of \cite[Theorem~7.8]{E} to lists with a common sum.
This gives the reference integral for the decompositions
in Section~\ref{uppersec}.}

\begin{theorem}\label{powlinear}
Let $(K_{ij})_j$ be finitely many nonempty lists of convex
functions, each the maximum of the affine functions assigned
to the occurrences of one summand. Put
\[
       g_i=\min_jK_{ij},\qquad G=\max_i g_i .
\]
Choose $a$ with $g_a(0)>g_i(0)$ for $i\ne a$. In every
other list suppose $K_{i0}(0)<K_{ij}(0)$ for $j>0$.
Use independent indeterminates $X_{aj}$ for all $j$ and
$X_{ij}$ for $i\ne a$, $j>0$. The common sum and the
remaining summands are
\[
             u=\sum_j X_{aj},\qquad
             u-\sum_{j>0}X_{ij}\quad(i\ne a).
\]
For each summand prescribe the occurrences corresponding
to its affine pieces. Give each indeterminate $X$ the
pair $C_X$ of its unique maximizing piece at zero, assumed
to exist. The corresponding occurrence is implicit.
For a geometric functional and for $P_v$ we have
\[
 p_Q=\int\Big(\sum_{ij}K_{ij}-\sum_i g_i+G-\sum_X C_X\Big)
                                                \,d\nu_t .
\]

For a single list $f_0,\ldots,f_s$ with sum zero, use
indeterminates $X_j$ for $j>0$ and the form $-\sum_{j>0}X_j$
at $f_0$. Suppose $f_j(0)>f_0(0)$ and $f_j$ has a unique
maximizing piece at zero for each $j>0$. Then
\begin{equation}\label{powdummy}
 p_d=\int\Big(\sum_{j=0}^s f_j-\min_j f_j
                    -\sum_{j>0}C_{X_j}\Big)\,d\nu_t .
\end{equation}
\end{theorem}
\begin{proof}
Apply \cite[Theorem~7.8]{E} to the affine pieces of
$K_{ij}(tP)/t$ with coordinate functions $C_X(tP)/t$.
Before division by $t$, each intercept of the dependent
summand in list $i\ne a$ is bounded above by $K_{i0}(0)$, where
\[
 K_{i0}(0)=g_i(0)<g_a(0)\le K_{aj}(0),\qquad
 K_{i0}(0)<K_{ij}(0)\quad(j>0).
\]
The remaining explicit pieces of each independent coordinate
are strictly below its chosen piece at zero. These are the
strict inequalities in the cited theorem.

Use one oriented path per list, with common endpoints and
disjoint interiors. The edge forms are differences of vertex
potentials. Fix the initial potential at zero. The edges of
path $a$ and the edges $j>0$ of the other paths form a tree,
so their differences give independent coordinates over every
field. Each path has total difference $u$. Parallel copies
of an edge correspond to its affine pieces.

A basis is a spanning tree, since the reduced incidence
determinant is $\pm1$ for a tree and zero otherwise. Thus
reduction preserves the bases. At $P$ a tree keeps one whole
path $i$ and omits one edge of every other path. Its maximal
weight, before rescaling, is
\[
 \max_i\left(\sum_{l,j}K_{lj}-\sum_{l\ne i}g_l\right)
 =\sum_{l,j}K_{lj}-\sum_lg_l+G .
\]
For the zero sum identify the endpoints of a single path.
Omitting one edge gives $\sum_j f_j-\min_j f_j$,
when $s>0$. For $s=0$ the only explicit form vanishes,
so every positive total gives zero and $p_d=0$.
Subtract the weights of the
independent coordinates and use $\nu_t(E)=t^{-1}\nu_1(E/t)$.
For $P_v$, the same conclusion follows by applying
Lemma~\ref{powreduce} to each integral component, giving
$p_J\le p_{P_v}\le p_H$, with equal outer values.
\end{proof}

\begin{theorem}[Integral bound for a polynomial decomposition]\label{powmask}
Fix a system with finite normalized supremum $p_0$ at
$t>0$. Let $z$ be any polynomial in the current system,
possibly involving its auxiliary indeterminates, with a
representation at depth $g$ as in Section~\ref{atomops}.
For $s\ge0$ let $f_0,\ldots,f_s$ be finite maxima of affine
functions and suppose
\[
 f=\min_{0\le j\le s} f_j,\qquad
 f(0)=f_0(0)<g(0),\qquad f_0(0)<f_j(0)\quad(j>0).
\]
For $j>0$ assume that a unique piece of $f_j$ is maximal
at zero.

Adjoin the decomposition \textup{(O7)} of
Definition~\ref{atomcalculation}, with independent new
indeterminates $z_j$ for $j>0$ and $z_0=z-\sum_{j>0}z_j$.
Write $p_1$ for the resulting supremum and $p_d$ for that
of the new list alone with $z=0$, the reference system.
For $Q$ as in Definition~\ref{powgeom}, using integral
operations for $P_v$,
\[
             0\le p_1-p_0-p_d\le\int(f-g)_+\,d\nu_t .
\]
The reference value is given by \eqref{powdummy} over
every field and is zero for $s=0$. The $f_j$ need not
be bounded. At fixed $t>0$ the estimate holds even if
the integral with respect to $\Lambda$ is infinite.
\end{theorem}
This is \cite[Theorem~7.12, pp.~54--55]{E} with
$P\mapsto g(tP)/t$ and $P\mapsto f_j(tP)/t$.
The representation of Definition~\ref{atomcalculation} gives
the required polynomial identities for each central index.
The unique maximizing pieces make $f_j$ affine near zero for
$j>0$. Lemma~\ref{powrules} permits redundant pieces.

The old representations may have ties at zero. In the cited
proof, lower each old edge intercept by an amount in $(0,\eta)$
so that the resulting intercepts are pairwise distinct. For the
perturbed maxima $K_{ij}^\eta$ we have
\[
 G_\eta=\max_i\min_j K_{ij}^\eta\ge g-\eta,\qquad
 0<2\eta<g(0)-f(0)\ \Longrightarrow\
 G_\eta(0)>\tfrac12(g(0)+f(0)).
\]
By exchange, each edge outside a spanning tree of maximal
total intercept has smaller intercept than every edge on
its tree path. The path between the common endpoints therefore
has minimum intercept at least $G_\eta(0)>f(0)$. Both linear
models are strict and their bases survive reduction by
Theorem~\ref{powlinear}.

Only the individual pair $H,P_v$ is needed at the given place.
The functions $(f-G_\eta)_+$ vanish on a common neighborhood
of zero and grow at most linearly elsewhere. The tail estimate
following \eqref{powabel} permits dominated convergence as
$\eta\downarrow0$ at fixed $t$.

As a consequence, fix an initial finite system with finite
normalized supremum. Take two lists $D,D'$ of decompositions
of polynomials $z$ in that system, using independent new
indeterminates. Let $D_z$ consist of the decompositions
of $z$ in $D$. Write
\[
 \widehat p_Q(D)=p_Q(D)-\sum_{d\in D}p_d,\qquad
 E_z=\max\big(\{g\}\cup\{f_d:d\in D_z\}\big),
\]
where $g$ is the original depth for $z$, $f_d$ the function
of decomposition $d$ and $p_d$ its reference value.

Define $E'_z$ similarly for $D'$. Use the same original
representation at depth $g$ for $z$ in both lists. If
$f_d(0)<g(0)$ for every decomposition of $z$ in either list,
then
\begin{equation}\label{powenv}
       \widehat p_Q(D)-\widehat p_Q(D')
                   \le\sum_z\int(E_z-E'_z)_+\,d\nu_t.
\end{equation}
Only this two-list comparison excludes $z$ involving
indeterminates newly adjoined in either list. For dependent
successive decompositions apply Theorem~\ref{powmask} one
step at a time, removing them in reverse order.

Inequality~\eqref{powenv} is \cite[Remark~7.13, pp.~55--56]{E}
for several polynomials, with the same initial representations
and independent new indeterminates. For each single
decomposition Theorem~\ref{powmask} and $\nu_t\le\Lambda$
give the bound \eqref{atomcharge} uniformly in $t$. The
repetition argument fixes the finite list of points before
taking powers, so no uniform bound on the slopes of the
affine functions is required.

\section{Valuations from colored matchings}
\label{atomphase}

\sectionopening{In this section, we compare the local and
geometric suprema of Section~\ref{powmasksec}. A matching
expansion bounds the coefficient valuations from below.
The intercept bound at the origin in \eqref{atommixed}
allows us to use one additional index for a collection
of mixed monomials.}

We follow the integral argument of \cite[Lemmas~8.1--8.2 and
Prop.~8.3]{LiuCov}. The divided powers below avoid the extension
by $\pi^{p-1}=-p$ used in \cite[\S9.2]{E}.
For the upper envelopes and active pieces we follow
\cite[\S\S9,11.2]{E}.

\subsection{An integral matching polynomial}\label{ss:an-integral-matching-polynomial}

\sectionopening{In this subsection, we compute the valuation
bound for the matching polynomial and apply it to products
in the ideal decomposition of Section~\ref{atomtransfersec}.}

Fix a number field $F$ and a place $v\mid p$. Write $v_p$
for the additive valuation at $v$ with $v_p(p)=1$, so
$\log|a|_v=-v_p(a)\log p$ for $a\ne0$. Set $v_p(0)=+\infty$.
For a polynomial
in the original indeterminates take the minimum coefficient
valuation over all central indices. Put
$d_p=(p-1)/p^2$ and $e_p=(p-1)^2/p^2$.
In the calculations of Section~\ref{atomsec} use $R_v$
and congruences modulo $pR_v$. At places where we apply
Theorem~\ref{atomtransfer} we assume $v$ unramified over $p$.

\begin{lemma}\label{matchingval}
For $h\in\Z_{\ge0}$ and integral $u,z$ with $u^p\equiv z\bmod p$, put
\[
 \Phi_h(u,z)=\sum_{b=0}^{\lfloor h/p\rfloor}
       \frac{h!}{(h-pb)!(p!)^b b!}\,u^{h-pb}(-z)^b .
\]
Then
\[
 v_p(\Phi_h)\ge\lfloor h/p\rfloor-\lfloor h/p^2\rfloor
                                      \ge d_p h-e_p .
\]
\end{lemma}
\begin{proof}
The exponential series in \cite[\S9]{E} is modeled on Dwork's splitting
function \cite[p.~44, (5)]{Dwork}. For comparison,
\[
 \sum_{h\ge0}\Phi_h(u,z)\frac{w^h}{h!}
      =\exp(uw-zw^p/p!).
\]
For $w=\pi T$, $\pi^{p-1}=-p$, the exponent is
$\pi(uT-z'T^p)$ with $z'=-z/(p-1)!\equiv z\bmod p$.
We work directly over the original ring.

The coefficient of $u^{h-pb}(-z)^b$ counts matchings of
$b$ disjoint unordered $p$-element subsets of $h$ vertices.
Each edge contributes $-z$ and each isolated vertex $u$.
Partition the vertices into $l=\lfloor h/p\rfloor$ full
blocks of size $p$ and a remainder. Retain only the
edges that are not whole blocks. Fix the set of $a$ full
blocks met by these edges. Summing over all choices of whole
blocks as additional edges contributes $(u^p-z)^{l-a}$.

Rotate the $a$ blocks independently. Let $U\le\F_p^a$ be the
full stabilizer of the retained matching. Call a block active if the projection
of $U$ to its rotation group is nonzero. An edge meeting
an active block intersects it in a nonempty proper subset,
so the edge has a nontrivial $U$-orbit. Its translates are
disjoint and all meet the same blocks. Thus the orbit has
exactly $p$ edges, none containing a fixed vertex. Each edge
meets each of these blocks once, so the orbit exhausts
exactly $p$ active blocks.

Distinct such orbits use disjoint blocks. Choose one block
per orbit. Fixing it pointwise fixes every incident edge,
hence its unique vertex in each other block of the orbit.
Thus for $m$ such orbits
\[
 U\hookrightarrow\F_p^m,\qquad
 \dim U\le m\le\lfloor a/p\rfloor,\qquad
 [\F_p^a:U]=p^{a-\dim U}.
\]
Each orbit under $\F_p^a$ therefore contributes a multiple of
$p^{a-\dim U}(u^p-z)^{l-a}$, of valuation at least
\[
 l-\dim U\ge l-\lfloor a/p\rfloor\ge l-\lfloor l/p\rfloor .
\]
For $h=p^2q'+pj+c$, $0\le j,c<p$,
\[
 l-\lfloor l/p\rfloor-d_ph
          =\frac jp-\frac{(p-1)c}{p^2}\ge-e_p .
\]
\end{proof}

For a sequence $(J_h)_{h\ge0}$ write $J(w)=\sum_{h\ge0}J_h w^h/h!$.
For two such series the coefficients of their product satisfy
\[
 (JK)_h=\sum_{r=0}^h\binom hr J_{h-r}K_r .
\]
For the algebra $A$ and ideals $I_{pG}$ of
\eqref{atomfiltration} at $v$, suppose
\[
 y=p a+\sum_{\ell=1}^L\prod_{i=1}^n x_{\ell i},
 \qquad x_{\ell i}^p-z_{\ell i}\in pA,\quad
 z_{\ell i}\in I_{pG},\quad 1\le n<p,
\]
with $a,x_{\ell i}\in A$ as in Section~\ref{atomsec}.
Define
\begin{equation}\label{matchseries}
 J^*(w)=\exp(pa w)
 \prod_{\ell=1}^L\left(\sum_{h\ge0}
    \prod_{i=1}^n\Phi_h(x_{\ell i},z_{\ell i})\frac{w^h}{h!}\right).
\end{equation}

\begin{lemma}\label{matchtrans}
We have $v_p(J_h^*)\ge n d_p h-nLe_p$.
Put $C(w)=J^*(w)\exp(-yw)$. For $r>0$ the divided-power
coefficient of order $r$ in either $C$ or $C^{-1}$ is
an integral sum of monomials in the displayed
$x_{\ell i},z_{\ell i}$. Before substitution each monomial
has total degree at most $nr$ in these factors, counted with
multiplicity. After substitution it occurs at $O$ with
total intercept $>rG$.
\end{lemma}
\begin{proof}
If $a_0$ vertices contribute to $\exp(pa w)$,
Lemma~\ref{matchingval} gives valuation at least
\[
 a_0+nd_p(h-a_0)-nLe_p\ge nd_p h-nLe_p,\qquad nd_p<1 .
\]

For fixed $\ell$ let $D_{\ell,r}$ be the sum of the signed
weights of $n$ matchings on a fixed set of $r$ vertices,
one in each color, whose edges together cover that set. Put $D_{\ell,0}=1$.
Choosing the union of the covered vertices gives
\[
 \prod_i\Phi_h(x_{\ell i},z_{\ell i})
 =\sum_{r=0}^h\binom hr\left(\prod_i x_{\ell i}\right)^{h-r}D_{\ell,r},
 \qquad C(w)=\prod_\ell\sum_{r\ge0}D_{\ell,r}\frac{w^r}{r!}.
\]
Indeed the uncovered vertices contribute the exponential
of $w\prod_i x_{\ell i}$, and these factors together with
$\exp(pa w)$ cancel against $\exp(-yw)$.

Fix occurrences of $x_{\ell i},z_{\ell i}$ at $(O,0),(O,b_{\ell i})$
with $b_{\ell i}>pG$. For $r>0$ and $b_i$ edges of color $i$,
the monomial, its degree and its intercept satisfy
\[
 \prod_i x_{\ell i}^{r-pb_i}z_{\ell i}^{b_i},\qquad
 nr-(p-1)\sum_i b_i\le nr,\qquad
 \sum_i b_i b_{\ell i}>pG\sum_i b_i\ge rG
\]
by \eqref{atommixed}. Orders add in products. Since $C_0=1$,
\[
 (C^{-1})_r=\sum_{k=1}^r(-1)^k
 \sum_{\substack{r_1+\cdots+r_k=r\\r_i\ge1}}
 \binom{r}{r_1,\ldots,r_k}\prod_{i=1}^k C_{r_i}\qquad(r>0).
\]
The multinomial coefficients are integral, and the degrees
and intercepts of the factors add.
\end{proof}

\subsection{Moving a single order index}\label{ss:moving-a-single-order-index}

\sectionopening{In this subsection, we apply the matching
expansion to representations such as those obtained in
Section~\ref{directcells}. By varying the position of the
order index, we compare the local supremum with the geometric
supremum at lower intercepts.}

Fix $c,t>0$ and put
$\lambda=c/t$ and $\Delta_n=cn d_p\log p$.
Write \eqref{atomdec} as $x=y+b$ with
$y=pa+\sum_{\ell=1}^L\prod_{i=1}^n x_{\ell i}$ as above.
Consider a new polynomial decomposition of $x$ with affine
constituents. Put
\[
 f(P)=\min_{0\le i\le s}(U_i\cdot P+q_i),\qquad
 q_0<0,\quad q_0<q_i\ (i>0),\qquad \sup f<G .
\]
Suppose $b$ has a representation at depth $g_b\ge f$
throughout the plane. Consider a finite list of such
decompositions, each with its own $G,n,L$ and separate
indeterminates. Denote the given list by $+$.
The list $-$ replaces every $q_i$ by $q_i-\Delta_n$ in
the corresponding decomposition. The initial data over
$F$ are integral at $v$ and have finite normalized supremum.

Include in the initial system the calculations furnishing
\eqref{atomdec} for every member of the list, including the
occurrences of $x_{\ell i}$ and $z_{\ell i}$ used in
\eqref{atommixed}. They are fixed before taking tensor powers.
\begin{proposition}\label{matchaff}
With the reference values subtracted as in \eqref{powenv},
and the sum taken over the new systems, we have
\[
 \widehat p_{P_v}(+)\le \widehat p_H(-)
        +\frac{c e_p\log p}{t}\sum_{\rm systems} nL .
\]
\end{proposition}
\begin{proof}
Both $x,y\in A$ occur at $(O,0)$. For $\delta\in\{0,\Delta_n\}$
put $f'=f-\delta$. Then
\[
 f'(0)=q_0-\delta<0,\qquad q_0-\delta<q_i-\delta\quad(i>0).
\]
Since $y=x-b$, $x=y+b$ and $\min(f',g_b)=f'$, a
decomposition of either polynomial at depth $f'$ represents
the other at depth $\max(0,f')$. Adjoin both with distinct
indeterminates in either order. By Theorem~\ref{powmask}
the second increment after reference subtraction is at most
$\int(f'-\max(0,f'))_+\,d\nu_t=0$. Thus we may use $y$
in both lists, also in the presence of the other systems.

Change signs of the new indeterminates if necessary. In
one copy write $d$ for the exponent at the zeroth affine
piece, $e_i$ for the degrees in the new indeterminates
and $h=d-\sum_{i>0}e_i$. Before extracting coefficients
in the original indeterminates the factor is
\[
  \begin{cases}
    \displaystyle\frac{d!}{h!\prod_{i>0}e_i!}J_h,& h\ge0,\\
    0,&h<0 ,
  \end{cases}
  \qquad J_h=y^h .
\]
With $k=\sum_{\nu=1}^N h_\nu$ the change in weight for
this decomposition is
\[
             -\frac{\Delta_n}t
             \sum_{\nu=1}^N\Big(d_\nu-\sum_{i>0}e_{i,\nu}\Big)
             =-\Delta_n k/t .
\]
In a nonzero reference component $h_\nu=0$ for every
$\nu$, so the reference value is unchanged.

We show that in a common enlargement of the initial
system, replacing $J$ by \eqref{matchseries} preserves
the supremum for each list and either functional.
For the two directions use $C$ and $C^{-1}$, respectively.
Write $c_r$ for the divided-power coefficients of the chosen
multiplier and $J$ for the sequence before the change,
either the powers of $y$ or $J^*$. The new factor is
\[
 \frac{d!}{h!\prod_{i>0}e_i!}
       \sum_{r=0}^h\binom hr J_{h-r}c_r
 =\sum_{r=0}^h\frac{d!}{(h-r)!\,r!\prod_{i>0}e_i!}
                                  J_{h-r}c_r .
\]
By Lemma~\ref{powrules} make the finitely many factor
occurrences of Lemma~\ref{matchtrans} explicit in the
initial system, retaining the decompositions giving them.
Use separate occurrences at $(O,0)$ for
$x_{\ell i}$ and at $(O,b_{\ell i})$, $b_{\ell i}>pG$,
for $z_{\ell i}$. Keep this enlargement fixed in both
directions.

For each decomposition let $m_b$ be the extra exponent of factor
occurrence $b$ in a monomial of $\prod_\nu c_{r_\nu}$, and let
$\eta_b$ be its intercept. Group terms by $R$ and $(m_b)_b$, where
\[
 R=\sum_\nu r_\nu,\qquad
 \beta=\sum_b m_b\eta_b\ge RG
 \quad\text{by Lemma~\ref{matchtrans}}.
\]
If the old total at $b$ is $A_b$, prescribe $A_b+m_b$.
At $O$ use the integral map on lists of $N$ exponents
\[
 \mathbf e_{\mathbf d}\longmapsto
 \sum_{\substack{\mathbf a+\mathbf u=\mathbf d\\
        |\mathbf a|=A_b,\ |\mathbf u|=m_b}}
 \mathbf e_{\mathbf a}\otimes\mathbf e_{\mathbf u}.
\]
Indeed the factors multiply before coefficient extraction,
and each splitting has coefficient one. Retain $(r_\nu)_\nu$
as one index. For extra lists $(u_{b,\nu})_\nu$ the final
contraction at $O$ uses the coefficient of
$\prod_{b,\nu} Z_{b,\nu}^{u_{b,\nu}}$ in
$\prod_\nu c_{r_\nu}((Z_{b,\nu})_b)$, with the factor
occurrences treated as formal variables.

By linear programming duality,
\[
 \begin{aligned}
 \sup f
 &=\sup_{P,a}\{a:\ a\le U_i\cdot P+q_i\ \text{for all }i\}\\
 &=\min\left\{\sum_i\alpha_i q_i:\ \alpha_i\ge0,\quad
       \sum_i\alpha_i=1,\quad \sum_i\alpha_i U_i=O\right\}.
 \end{aligned}
\]
Use minimizing weights $\alpha_i$ for convexity in the
position of the order index before contraction.
In each copy use the following integral maps on the degree basis.
\[
 \begin{aligned}
 U_0:\quad \mathbf e_a&\longmapsto
  \sum_{r=0}^{R}\binom{a+r}r\mathbf e_{a+r}\otimes\mathbf e_r,\\
 U_i\ (i>0):\quad \mathbf e_a&\longmapsto
  \sum_{r=0}^{\min(a,R)}\binom ar\mathbf e_{a-r}\otimes\mathbf e_r .
 \end{aligned}
\]
Project the last indices onto $\sum_\nu r_\nu=R$. To obtain
$d,e_1,\ldots,e_s$, start with $d-r$ at $U_0$ or $e_i+r$ at $U_i$.
For $0\le r\le h$ both give
\[
 \begin{aligned}
 \binom dr\frac{(d-r)!}{(h-r)!\prod_j e_j!}
 &=\binom{e_i+r}r\frac{d!}{(h-r)!(e_i+r)!\prod_{j\ne i}e_j!}\\
 &=\frac{d!}{r!(h-r)!\prod_j e_j!}.
 \end{aligned}
\]
Negative degrees give zero. For $r>h$ both source entries
vanish, so neither map compares indices at different points.
The prescribed total decreases by $R$ at $U_0$ or increases
by $R$ at $U_i$. Split the extra powers at $O$ as in
Lemma~\ref{powrules}. The resulting arrays differ only in
the position of the order index.

Let $S_0$ be the required weight, $T_i$ the source
component and $V(U)$ the array before contraction with
the order index at $U$. For the given intercepts,
\[
 \begin{aligned}
 S(T_i)-S_0&=(\beta-Rq_i)/t\qquad(0\le i\le s),\\
 \sum_i\alpha_i\big(S(T_i)-S_0\big)
      &=\frac{\beta-R\sup f}{t}\ge\frac{R(G-\sup f)}t .
 \end{aligned}
\]
At the lower intercepts the bound increases by
$R\Delta_n/t$. If $V\ne0$ then all $T_i\ne0$ and
\[
 Q(V(O))+S_0
 \le\sum_i\alpha_i Q(V(U_i))+S_0
 \le\sum_i\alpha_i\big(Q(T_i)+S(T_i)\big).
\]
Contraction at $O$ can only decrease the value.

For several decompositions indexed by $\gamma$ use the
product weights $\prod_\gamma\alpha_{\gamma,i_\gamma}$
and split the extra exponents at $O$ in one operation.
The barycenter is $(O,\ldots,O)$ and the mean weight difference is
\[
 t^{-1}\sum_\gamma(\beta_\gamma-R_\gamma\sup f_\gamma)\ge0
\]
with the additional term $t^{-1}\sum_\gamma R_\gamma\Delta_{n_\gamma}$
at the lower intercepts. For each system $0\le R\le k$ and
the added degree is at most $nR$. For system $\gamma$ there
are $2n_\gamma L_\gamma$ factor occurrences. On multiplying
the prescribed totals by $l$, the number of groups of terms is
at most
\[
 M_l=\prod_\gamma(1+lk_\gamma)
              (1+n_\gamma lk_\gamma)^{2n_\gamma L_\gamma}.
\]
The first factor counts $R_\gamma$, the others the added totals
$m_b$. The maps already sum over the individual exponents.

Write $p_Q^{\rm old}$ for the supremum before multiplication
by the chosen series, always extracting the original coefficients
after substitution. Each copy uses only its own coefficient
$J_h$ or $J_h^*$ and its own original indeterminates. Hence
for a nonzero component $T$ after multiplication, imposing the
totals separately in each of $l$ blocks projects the component
at $l$ times the totals onto $T^{\otimes l}$. For the fixed set $\mathcal S$
of positions including $O$, the direct sum inequality gives
\[
 l\big(Q(T)+S(T)\big)
 \le lN p_Q^{\rm old}
    +W(\mathcal S)\log M_l .
\]
Here $\log M_l=O(\log(2+l))$ at fixed totals and all maps are integral at $v$.
Divide by $lN$ and let $l\to\infty$. Applying the inequality
with $C$ and $C^{-1}$ proves equality of the suprema.
We use Lemma~\ref{powrules} to remove the extra occurrences
only from the ordinary polynomial systems.

In a nonzero component $T$ after replacement, each contributing
term has $h_\nu\ge0$ in every system. Its sum
$k=\sum_\nu d_\nu-\sum_{i>0}\sum_\nu e_{i,\nu}$ is fixed by the
prescribed totals. The old coefficients and multinomials are
integral. By Lemma~\ref{matchtrans}, even after coefficient extraction,
\[
 v_p(T)\ge\sum_{\rm systems}\sum_{\nu=1}^N(n d_p h_\nu-nLe_p)
 =\sum n d_p k-Ne_p\sum nL,\qquad
 \log F_v(T)=-v_p(T)\log p .
\]
Since $\lambda=c/t$ and $\Delta_n=cn d_p\log p$,
the individual bound in Definition~\ref{powgeom} gives,
for the weights $S_\pm$,
\[
 \begin{split}
 P_v(T)+S_+(T)
 &\le H(T)+S_+(T)-t^{-1}\sum\Delta_n k
                    +N\lambda e_p(\log p)\sum nL\\
 &= H(T)+S_-(T)+N\lambda e_p(\log p)\sum nL .
 \end{split}
\]
Divide by $N$, take suprema and reverse the replacements.
The reference values agree by Theorem~\ref{powmask}.
\end{proof}

\subsection{Local bounds for individual affine pieces}\label{ss:local-bounds-for-individual-affine-pieces}

\sectionopening{In this subsection, we allow the change of
intercept to vary from one affine piece to another. Following
\cite[Corollary~9.4, pp.~68--69]{E}, we compare the two envelopes. We apply
Proposition~\ref{matchaff} on each interval where the upper
envelope decreases to obtain the local comparison of
Section~\ref{simulsec}.}

Let $s$ be the horizontal coordinate and put $D=(1,0)$.
For a function $z$ of the central index consider an
elementary system with two convex constituents,
\[
 \begin{aligned}
 W_z(s)&=\min(f(s),g(s)),\\
 f(s)&=\max_i(a_i s+b_i),\qquad
 g(s)=\max_j(a'_j s+b'_j),
 \end{aligned}
 \qquad a_i>0>a'_j,\quad f(0)<0<g(0).
\]
Assume $g$ has a unique maximizing piece $g_0$ at zero.
Give a new indeterminate $Y$ the pair of $g_0$. Prescribe
$z+Y$ at the pieces of $f$ and $Y$ at the remaining
pieces of $g$. The sign of $Y$ is immaterial. This is
a polynomial decomposition of the preceding kind, with
reference integrand $\max(f,g)-g_0$ by the one-indeterminate
formula. Several elementary systems may decompose the same
function.

A piece is active at $s$ if it maximizes its constituent,
that constituent equals $W_z(s)$ and $W_z(s)\ge0$.
Index by $i$ all pieces in a finite new list, including
those assigned to indeterminates. Write $u$ for their
intercept vector, $C$ for the initial system and $D(u)$
for the new list.

At the prescribed vector $u$, call a piece active if it
is active at some $s$. For each active piece choose a compact
interval $I_i\subset(0,\infty)$ containing its active set in
its interior. At $v\mid p$ assign integers
\[
 0\le n_i<p,\qquad n_i=0\ \text{on inactive pieces},
                  \qquad \sigma_i=n_i d_p\log p .
\]

\begin{proposition}\label{matchfacets}
Fix $C$, the new list at $u$, the intervals $I_i$, the
place $v$ and the integers $n_i$ as above. Assume the data
of $C$ and the functions to be decomposed are integral at
$v$ and $p_H(C)<\infty$ for every sufficiently large $t$.
For each $i$ with $n_i>0$, let $j$ be its system and $z$
the function of that system. Write $W_{z,j}$ for its minimum,
even when several systems represent $z$. Fix a gap
\[
                  G_i>\max_{s\in I_i} W_{z,j}(s)
\]
at the prescribed intercepts.

For each such $i$ and every $\epsilon>0$, assume that a
single finite calculation at $v$ starting from $C$ has sum
of integrals \eqref{atomcharge} less than $\epsilon$ and
gives \eqref{atomdec} for $z$ with multiplicity $n_i$ and gap $G_i$,
together with a representation of its remainder $b^{(i)}$
at a depth satisfying
\[
             g_i^{\rm rem}(P)>G_i\qquad(s(P)\in I_i).
\]
The calculation may use its own fresh indeterminates.
It uses none from the new list and is independent of
$x,c,t,P_v$, where $x$ varies the intercept vector of that
list, including the pairs of its indeterminates.

There exist a closed ball $\mathcal B$ of positive radius
about $u$ and $c_0>0$ such that for every fixed $0<c<c_0$,
\begin{equation}\label{matchlocal}
 \limsup_{t\to\infty}\sup_{x\in\mathcal B}\sup_{P_v}
 \left(\widehat p_{P_v}(C+D(x))-
        \widehat p_H(C+D(x-c\sigma))\right)\le0 .
\end{equation}
The inner supremum is over all local functionals of
Definition~\ref{powgeom} of scale $\lambda=c/t$ for $H$.
Subtract only the reference values of the new systems at
the respective intercepts. The intervals and assignments
at $u$ remain fixed throughout the ball. A piece becoming
inactive retains its integer.
\end{proposition}
\begin{proof}
For large $t$ we have $p_{P_v}(C)\le p_H(C)<\infty$ by integrality.
Theorem~\ref{powmask} gives finiteness after every finite
sequence of the stated decompositions. In a neighborhood
of $u$ the strict inequalities at zero
and the maximizing pieces of the functions $g$ there
persist. The slope signs give a common compact interval
$[a_*,b_*]\subset(0,\infty)$ containing every set
$\{s:W_{z,j}(s)\ge0\}$. Shrink the neighborhood to retain
the strict bounds $\max_{I_i} W_{z,j}<G_i$ whenever $n_i>0$.

For $x$ and $x-c\sigma$ in this neighborhood, let
$E_z^+,E_z^-$ be the respective maxima of zero and all
functions $W_{z,j}$ for $z$ in the two lists. Where $E_z^+>E_z^-$,
choose a system $j$ attaining $E_z^+$. In it choose a constituent
attaining the minimum after lowering, then a piece $i$
maximizing that constituent before lowering. With $A_i$
its affine function at $x$,
\[
       0<E_z^+=W_{z,j}\le A_i\le E_z^-+c\sigma_i ,
               \qquad n_i>0 .
\]
We can choose $\mathcal B,c_0$ so that for all
$x\in\mathcal B$, $0<c<c_0$, both vectors stay in the
neighborhood and every such point lies in $I_i$.
Otherwise take $x\to u$, $c\downarrow0$ and a subsequence
with the choices fixed and $s$ converging in $[a_*,b_*]$.
At the limit $E_z^+=E_z^-$, so $A_i=W_{z,j}\ge0$ and $i$
still maximizes its constituent. This would be an active
point outside the interior of $I_i$. Thus $\mathcal B,c_0$
can be fixed before the auxiliary calculations.

For each $z$ count the affine functions in both lists with
multiplicity and include zero once. If the count is $J_z$, their
distinct graphs divide the line at their intersections into at most
$1+\binom{J_z}2$ intervals, uniformly in $x,c$.

The ordering is constant on each interior. By continuity the closures
of the intervals with $E_z^+>E_z^-$ cover the strict decrease set.
On each such $[a,b]$ the interior choices give
\[
 [a,b]\subset I_i,\qquad E_z^+=L,\qquad L-c\sigma_i\le E_z^-,
                  \qquad \max_{[a,b]} L<G_i ,
\]
where $L$ is the affine restriction of $W_{z,j}$ before lowering.
It can differ from $A_i$. Only the weak comparisons need pass
to the endpoints by continuity, since the strict gap holds on
all of $I_i$ for this system.

Fix $\epsilon>0$. If $r$ pieces have $n_i>0$, take for
each of them a calculation on its whole strip of total
integral below $\epsilon/(1+r)$. Use disjoint new
indeterminates. Write $\ell_i$ for the number of products
in \eqref{atomdec}. Replace $g_i^{\rm rem}$ by
the maximum of zero and the minima of the convex functions
assigned to the summands in its representations. This is
permitted since $b^{(i)}\in A$ occurs at $(O,0)$.
Each calculation uses only $C$ and serves for all intervals
assigned to the piece.

For each $[a,b]$ take a decomposition of $z$ with
independent new indeterminates and three affine constituents
\[
 B(s)=\min\{L(a)+M(s-a),\, L(s),\, L(b)-M(s-b)\}.
\]
Choose $M$ sufficiently large that the first affine function
is strictly lowest and negative at zero, and
\[
 M>\max\{|L'|,\operatorname{Lip}_s E_z^+,
         \operatorname{Lip}_s E_z^-,\operatorname{Lip}_s g_i^{\rm rem}\}.
\]
For $g_i^{\rm rem}$ this bound is uniform over all finite vertical
coordinates, since it is a finite maximum of minima of
finite maxima of affine functions. Now $B=L$ on $[a,b]$,
and outside it
\[
 B(s)=L(s_0)-M|s-s_0|,\qquad s_0\text{ the nearer endpoint}.
\]
At fixed vertical coordinate $u'$, outside $[a,b]$ we have
\[
 B(s)\le g_i^{\rm rem}(s_0,u')-M|s-s_0|\le g_i^{\rm rem}(s,u').
\]
The same argument for the two envelopes therefore gives
\[
 B\le E_z^+,\qquad B-c\sigma_i\le E_z^-,
              \qquad B\le g_i^{\rm rem},\qquad\sup B<G_i .
\]
For each $z$ index these intervals by $\alpha$, with
functions $B_\alpha$ and chosen pieces $i(\alpha)$. Since
$B_\alpha=E_z^+$ on its interval, continuity at the endpoints gives
\[
 \begin{aligned}
 \max\big(\{E_z^-\}\cup\{B_\alpha\}_\alpha\big)&=E_z^+,\\
 \max\big(\{E_z^-\}\cup
     \{B_\alpha-c\sigma_{i(\alpha)}\}_\alpha\big)&=E_z^- .
 \end{aligned}
\]
If there is no strict decrease, both maxima reduce to $E_z^-$.

Write $R(\mathcal L)$ for the sum of individual reference
values at the current intercepts. Thus
$\widehat p_Q(C+\mathcal L)=p_Q(C+\mathcal L)-R(\mathcal L)$,
with no subtraction for $C$. Write
$\mathcal A$ for the calculations, $\mathcal D$ for the
decompositions defined by $B$, and $\mathcal D^-$ for
the latter with intercepts lowered by $c\sigma_i$.
Put $D^+=D(x)$ and $D^-=D(x-c\sigma)$, renaming their
indeterminates disjointly for the comparison. Adjoin $\mathcal A$
in its prescribed order. By Theorem~\ref{powmask} each increment
for $P_v$ after reference subtraction is nonnegative. Since each $z$ has its original
representation at depth zero, \eqref{powenv} in both
orders gives
\[
 \begin{aligned}
 \widehat p_{P_v}(C+D^+)
 &\le\widehat p_{P_v}(C+\mathcal A+D^+)\\
 &=\widehat p_{P_v}(C+\mathcal A+D^-+\mathcal D).
 \end{aligned}
\]
Apply Proposition~\ref{matchaff} to $\mathcal D$ in the
presence of $\mathcal A,D^-$. On each interval take
$(n,L,G,f)=(n_i,\ell_i,G_i,B)$. All three intercepts decrease
by $\Delta_n=c\sigma_i$, giving a single error term
$(c e_p\log p/t)n_i\ell_i$ for the interval.
Subtract the common $R(\mathcal A)+R(D^-)$ on both sides.
After lowering, the inequality
$B-c\sigma_i\le E_z^-$ gives zero increment for $H$ by
\eqref{powenv}. Adjoin $\mathcal A$ instead after $D^-$,
using its original representations at each step. Since
$\nu_t\le\Lambda$, Theorem~\ref{powmask} bounds the sum
of its increments after reference subtraction by $\epsilon$.
Thus
\[
 \begin{aligned}
 \widehat p_H(C+\mathcal A+D^-+\mathcal D^-)
 &=\widehat p_H(C+\mathcal A+D^-)\\
 &\le\widehat p_H(C+D^-)+\epsilon .
 \end{aligned}
\]

All new reference values agree across the functionals.
Combining the bounds yields
\[
 \begin{aligned}
 &\widehat p_{P_v}(C+D^+)-\widehat p_H(C+D^-)\\
 &\qquad\le\epsilon+\frac{c e_p\log p}{t}
    \left(\sum_z\left(1+\binom{J_z}{2}\right)\right)
    \max_{i:\,n_i>0} n_i\ell_i ,
 \end{aligned}
\]
with the empty maximum taken as zero. The $\ell_i$ may
depend on $\epsilon$, but the bound is independent of
$x\in\mathcal B$ and $P_v$.

Let $t\to\infty$ and then $\epsilon\downarrow0$.
For finitely many places take the smallest radius and
$c_0$, and a common lower bound on $t$ for any prescribed
error, as required in \eqref{walkback}. No coefficient
of the auxiliary local operations enters an archimedean
estimate.
\end{proof}

\section{Averaging translations of the tensor supremum}\label{simulsec}
\sectionopening{In this section, we combine the local inequalities of
Section~\ref{atomphase} with the field tower and coefficient
estimates of \cite[\S9]{LiuCov}. This gives the bound for
successive groups of intervals used in Section~\ref{uppersec}.}

In \cite[\S11.2]{E} the limiting increment of the normalized
supremum is differentiated with respect to the new intercepts.
In Lemma~\ref{simulomit} we integrate finite differences against
a smooth density. Since \(\Gamma=\sum_w n_w\sigma(w)\), the
linear terms in the translations by \(-c\Gamma\) and \(c\sigma(w)\)
cancel before the limit \(t\to\infty\). We then let \(c\downarrow0\).

\subsection{Geometric functionals on a field tower}\label{ss:geometric-functionals-on-a-field-tower}

\sectionopening{In this subsection, we extend the reduction
inequality of Section~\ref{powmasksec} to a tower of fields.
We fix the geometric functionals on the two unions of fields
before choosing the array and the finite places.}

Let $K$ be a number field and fix a finite place
$\mathfrak q$ of odd residue characteristic $q$.
Choose compatible primes in the tower
\[
 F_e=K(\zeta_{2^e}),\qquad
 \mathfrak a_{e+1}\mid\mathfrak a_e\mid\mathfrak q,\qquad
 k_e=\mathcal O_{F_e}/\mathfrak a_e\hookrightarrow k_{e+1}
 \quad(e\ge2).
\]
Here $e$ is the level of the tower. In Section~\ref{sec:lattice}
the notation $\mathfrak a_e$ denotes a coordinate ideal
indexed by $e\in\mathcal E$.

\begin{lemma}\label{simultower}
There are geometric functionals $H,J$ in the sense of
Definition~\ref{powgeom} over $\bigcup_e F_e$ and
$\bigcup_e k_e$, respectively, such that for each $F=F_e$,
$e\ge2$,
\[
  J(\bar A)\le H(A)\qquad
  (A\text{ a placed array integral at }\mathfrak a_e).
\]
Fix a nonzero placed array $A$ over $F$ integral at every
finite place, a finite set $S$ of finite places of $F$ and
$\lambda>0$. There exist individual local functionals
$P_v$ of scale $\lambda$ for $H|_F$ at $v\in S$ as in
Definition~\ref{powgeom}. They satisfy the bound
\[
 P_v(B)\le H(B)+\lambda\log F_v(B)
       \qquad(v\in S,\ 0\ne B\text{ over }F),
\]
and the simultaneous inequality
\begin{equation}\label{simulach}
 0\le\sum_{v\in S} n_v(P_v(A)-H(A))
             +\lambda\sum_{v\mid\infty}n_v\log F_v(A).
\end{equation}
\end{lemma}
\begin{proof}
Embed $F_\infty=\bigcup_e F_e$ in $\overline{\Q}$ and restrict
the single functional of Theorem~\ref{powadelic} to $F_\infty$.
For integral $A$ the denominator set is empty. The finite
comparison of that theorem gives \eqref{simulach} for every
$S$, with the individual bound of Definition~\ref{powgeom}.

\proofstep{Reduction at each level}
For the order of choices we follow the Lean formalization
accompanying \cite{E}. Within the namespace
\texttt{OAI.NumberTheory.ExtendedRiemannHypothesis.ColdPrice}
the two relevant declarations are
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/Price/Global.lean#L16-L23}{\texttt{Global.lean}, lines 16--23}
 & \texttt{exists\_pf}\\
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/Price/Residue.lean#L28-L43}{\texttt{Residue.lean}, lines 28--43}
 & \texttt{ProductFormulaAt.exists\_reduction}.
\end{tabular}
\end{center}
The first fixes $H$ over an algebraic extension of $\Q$.
The second treats one surjective residue map with $H$ fixed.
Here the corresponding inputs are \cite[Theorem~4.2 and
Lemma~4.3]{E}. We pass from individual reductions to the tower
below.

For each $l\ge2$ use the place $\mathfrak a_l$ and scale $1$.
The reduction map $\mathcal O_{F_l}\twoheadrightarrow k_l$
has kernel $\mathfrak a_l$, and for $c\in\mathcal O_{F_l}$,
\[
 |c|_{\mathfrak a_l}\le1,\qquad
 |c|_{\mathfrak a_l}<1\iff\bar c=0 .
\]
Lemma~\ref{powreduce} gives a geometric functional $J_l$ on $k_l$
with $J_l(\bar A)\le H(A)$ for integral $A$.
For $A$ integral only at $\mathfrak a_l$, take a common
denominator $c\in\mathcal O_{F_l}\setminus\mathfrak a_l$
of its finitely many entries. Then
\[
 J_l(\bar A)=J_l(\overline{cA})\le H(cA)=H(A).
\]

\proofstep{One functional on the residue tower}
Put $k_\infty=\bigcup_l k_l$. We need no compatibility
of the $J_l$. For each nonzero placed tensor $B$ over $k_\infty$
choose $l(B)$ with entries in $k_{l(B)}$. For $l\ge l(B)$,
extraction of a nonzero entry and movement of all indices
to the origin give
\[
 0\le J_l(B)\le C_B:=\sum_i|x_i|\log d_i,
\]
where $d_i$ is the dimension of the index at $x_i$.
At the origin a nonzero tensor and the unit restrict to each
other. Assign the coordinate $B$ the value zero for $l<l(B)$.
Compactness of $\prod_{B\ne0}[0,C_B]$ gives a convergent subnet
with limit $J$. Set $J(0)=-\infty$.

Each instance of a rule in Definition~\ref{powgeom} uses
finitely many coefficients of tensors and linear maps, hence
holds throughout a tail of the subnet. The equalities and
inequalities are closed, including the maximum rule for
$W=0$. Zero summands may be omitted, with an all-zero sum
treated separately. Thus $J$ is geometric.

For $l\ge e$ the inclusion $F_e\subseteq F_l$ sends units of
$\mathcal O_{F_e,\mathfrak a_e}$ to units of
$\mathcal O_{F_l,\mathfrak a_l}$ since
$\mathfrak a_l\cap\mathcal O_{F_e}=\mathfrak a_e$.
Consequently, for $A$ integral at $\mathfrak a_e$,
\[
 \overline A^{\,l}=\iota_{e,l}(\overline A^{\,e}),\qquad
 J_l(\iota_{e,l}(\overline A^{\,e}))\le H(A),
 \qquad \iota_{e,l}:k_e\hookrightarrow k_l .
\]
Here the superscript indicates the level of reduction.
Passing to the subnet gives the assertion for every $e$ at once.
\end{proof}

Fix $(H,J)$ before the index sets, the number of copies
and the subsequent optimizations. For each $v,\lambda$
the class of all individual local functionals for $H|_F$ is
nonempty by Lemma~\ref{simultower}. Proposition~\ref{matchfacets}
uses only the individual rules and holds uniformly on this
class. We take suprema over systems after passing to the
limit of fields.

\subsection{Weights and degree bounds}\label{ss:weights-and-degree-bounds}

\sectionopening{In this subsection, we bound the degrees
of the homogeneous components of
Section~\ref{ss:homogeneous-components-of-polynomial-powers}.
These bounds control the archimedean sum in \eqref{simulach}.}

Fix $F=F_e$ and a finite graph tensor $T$ over $F$.
The central index at $O$ determines all its other indices.
Take a finite list of elementary systems of
Section~\ref{atomphase}. System $j$ decomposes an integral
function $z_j$ of the central index, with its own
indeterminate $Y_j$, increasing constituent $f_j$ and
decreasing constituent $g_j$. We have $f_j(0)<0<g_j(0)$
and $g_j$ has a unique maximizing piece at zero. Fix
$h_j\ge0$ with $|\iota z_j|\le e^{h_j}$ for every index
and embedding $\iota$.

Partition these systems into a fixed earlier list $C$, possibly
empty, and a new list $D$. All indeterminates in the two lists
are distinct, even for equal functions.
The initial system of Proposition~\ref{matchfacets} is $T$
with $C$ adjoined. In the new list $D(x)$ alone we vary
the vector $x$ of all piece intercepts, including those
assigned to indeterminates. In a neighborhood of the
prescribed $x_0$ choose $s_{0j}>0$ for all systems so
that throughout this neighborhood
\[
          s\le s_{0j}\quad\Longrightarrow\quad
          f_j(s)<\min(0,g_j(s)).
\]
The affine piece of $g_j$ maximal at zero stays the same.
We retain every affine index, since the arrays and their
entries are independent of the intercepts. A form dominated
by the maximum of the remaining forms in the same constituent
leaves the supremum unchanged.

For a nonzero homogeneous component $A$ on $N$ copies let
$S_x(A)$ denote its weight. Write $\mathcal D_t(x)$ for the
sum of the separate normalized reference suprema over
\emph{all} systems in $C$ and $D(x)$. Put
\[
 \Phi_Q(A,x)=\frac{Q(A)+S_x(A)}N-\mathcal D_t(x),\qquad
 p_{Q,t}(x)=\sup_A\Phi_Q(A,x).
\]
Write $\Phi=\Phi_H$, $p_t=p_{H,t}$ and denote by $p_{t,-L}$
the analogous supremum after deleting $L\subseteq D$. Put
\[
              G_t(L)=p_t(x_0)-p_{t,-L}(x_0).
\]

On a smaller closed ball, $W_j=\min(f_j,g_j)$ can be
positive only on a common strip $0<a\le s\le b$. By
Lemma~\ref{powrules} each $z_j$ has a representation at
depth zero at $O$. Thus in \eqref{powenv} we use the
maximum of $(W_j)_+$ over all systems for the same
function, with value zero for the empty list. Comparing
with the graph tensor alone gives, for $Q=H$ or any
individual local functional,
\[
 \begin{aligned}
 0\le p_{Q,t}(x)-Q(T)
 &\le\sum_{j\in C\cup D}\int(W_j)_+\,d\Lambda\\
 &\le (|C|+|D|)M_0\Lambda\{a\le s\le b\}.
 \end{aligned}
\]
Here $M_0$ bounds all $(W_j)_+$ on $[a,b]$ and the
closed ball. In particular the suprema are finite,
also after any deletion.

Maxima and minima are
$1$-Lipschitz for the supremum norm. Applying
\eqref{powenv} in both directions with $\nu_t\le\Lambda$
gives
\[
 \begin{aligned}
 |p_{Q,t}(x)-p_{Q,t}(x')|&\le C_{\rm Lip}\|x-x'\|_\infty,\\
 C_{\rm Lip}&=1+(|C|+|D|)\Lambda\{a\le s\le b\}<\infty .
 \end{aligned}
\]
The bound holds after any deletion and for every $t$.
Adjoining a system cannot decrease the supremum after
reference subtraction, by \eqref{powenv}. Hence with
$C_*=H(T)+(|C|+|D|)M_0\Lambda\{a\le s\le b\}$ independent
of $t$ and the component,
\begin{equation}\label{walkbounded}
 H(T)\le p_{t,-L}(x)\le p_t(x)\le C_*,
                 \qquad \Phi(A,x)\le C_* .
\end{equation}

In system $j$, let $A_j$ and $B_j$ be the total degrees of
the occurrences of $z_j+Y$ for $f_j$ and of $Y$ for the
remaining pieces of $g_j$, respectively. Denote the total
degree extracted in $Y$ by $R_j$. Set
\[
    D_j=\frac{A_j}{tN},\qquad
    k_j=\frac{A_j+B_j-R_j}{tN},\qquad
    \kappa=\sum_{j\in D} k_j,\qquad k=tN\kappa .
\]
In each copy,
\[
 [Y^e](z_j+Y)^aY^b=
 \begin{cases}
  \binom a{a+b-e}z_j^{a+b-e},&0\le a+b-e\le a,\\
  0,&\text{otherwise}.
 \end{cases}
\]
Thus $0\le A_j+B_j-R_j\le A_j$ and $0\le k_j\le D_j$.

Optionally fix finitely many subsets $I\subseteq C$.
For each $I$, increase all intercepts of the systems in $I$
by a common sufficiently small fixed $a_I>0$. Suppose the
resulting normalized supremum $p_t^{I,a_I}$ satisfies
\begin{equation}\label{simulcap}
             p_t^{I,a_I}(x)-p_t(x)\le a_I C_I
\end{equation}
uniformly on the ball for all sufficiently large $t$.

\begin{lemma}\label{simulnorm}
Fix $\tau>0$. For suitable fixed finite $M_j$, call a
homogeneous component corrected if
\[
 D_j\le 2/s_{0j},\qquad B_j/(tN)\le M_j,\qquad
            \sum_{j\in I} k_j\le C_I+\tau
\]
for all systems $j$ and all specified $I$. There exists
$a_0>0$ such that for all sufficiently large $t$, if $A$
fails any bound at $x$, some component $A'$ at the same
$x$, possibly on a different number of copies, satisfies
$\Phi(A',x)\ge\Phi(A,x)+a_0$.
Every corrected component satisfies
\begin{equation}\label{simularch}
 \begin{aligned}
 \frac1{tN}\sum_{v\mid\infty}n_v\log F_v(A)
 &\le\sum_j U_j+O\big(\log(2+t)/t\big),\\
 U_j&= k_jh_j+k_j\log(eD_j/k_j),
 \end{aligned}
\end{equation}
where $k_j\log(eD_j/k_j)=0$ for $k_j=0$.
The constants may depend on all fixed data.
\end{lemma}
\begin{proof}
For an empty list take $a_0=1$. Otherwise consider shifts of
system $j$ preserving the signs and the maximizing piece of $g_j$
at zero. Write $\Delta$ for shifted minus original and $E_{z_j}$
for the full positive envelope for $z_j$.
Compare the two lists on $T$ by \eqref{powenv}, even for an
auxiliary shift in $C$. Evaluating the same component after
the shift gives
\[
 p_t(x)-\Phi(A,x)\ge
 \Delta S_x(A)/N-\Delta\mathcal D_t(x)
 -\int(\Delta E_{z_j})_+\,d\nu_t .
\]
The strict gaps at $s_{0j}$ and at zero have positive minima
on the closed ball. Thus the following shifts can be fixed
independently of $x,N,t$.

Increase all intercepts of $f_j$
by a small fixed $a>0$.
The weight of the same component increases by $aD_j$ per
copy. Write $g_{0j}$ for the affine piece assigned to the indeterminate.
If several systems represent the same function, the increase
of the full positive envelope in \eqref{powenv} is at most
$\Delta[(\min(f_j,g_j))_+]$. Together with the reference
integrand we obtain
\[
 \begin{aligned}
 &\Delta\big(\max(f_j,g_j)-g_{0j}\big)
          +\Delta\big[(\min(f_j,g_j))_+\big]\\
 &\hspace{18mm}\le \Delta\max(f_j,g_j)+\Delta\min(f_j,g_j)=a .
 \end{aligned}
\]
Both terms on the left vanish for $s\le s_{0j}$. Since $\nu_t\le\Lambda$
and the horizontal projection of $\Lambda$ off zero is
$ds/s^2$, comparison with the original family gives
\[
 p_t(x)-\Phi(A,x)\ge aD_j-a\int_{s_{0j}}^\infty\frac{ds}{s^2}
                =a(D_j-1/s_{0j}).
\]
Thus $D_j>2/s_{0j}$ allows an increase in $\Phi$ of at
least $a/(2s_{0j})$ in the original system.

Next raise the intercepts of all pieces of $g_j$ except
$g_{0j}$ by a small fixed $a>0$. They remain strictly below
$g_{0j}$ at zero. For some fixed $b_j>0$ the changes vanish
on $|s|<b_j$. Since $\Delta g_{0j}=0$ and
$\Delta\max(f_j,g_j)+\Delta\min(f_j,g_j)=\Delta g_j\le a$,
the same argument gives
\[
 p_t(x)-\Phi(A,x)\ge a\big(B_j/(tN)-\Lambda\{|s|\ge b_j\}\big).
\]
Take $M_j=1+\Lambda\{|s|\ge b_j\}$, or $M_j=0$ if there are
no other pieces. A violation allows an increase of at least
$a/2$.

Raising all intercepts of system $j$ by $a$ preserves its
reference supremum and adds $ak_j$ to the weight per copy.
Thus \eqref{simulcap} gives
\[
  p_t(x)-\Phi(A,x)
      \ge a_I\Big(\sum_{j\in I}k_j-C_I\Big)
      >a_I\tau
\]
if the corresponding bound fails. Here an increase of
$a_I\tau/2$ suffices. Take $a_0$ to be the minimum of the
finitely many positive bounds so obtained. In each case
choose a component within half the guaranteed gap of the
original supremum.

For a corrected component, $R_j\le A_j+B_j=O(tN)$.
At each index of total degree $L'=O(tN)$ there are
\[
 \binom{N+L'-1}{L'}\le [e(1+L'/N)]^N
\]
weak compositions. Let $d_T$ be the product of the graph
index dimensions. For $l$ power and extraction indices with
totals at most $C' tN$, the number of entries satisfies
\[
 M_A\le d_T^N[e(1+C't)]^{lN},
 \qquad\log M_A=O(N\log(2+t)).
\]

Coincident points retain separate indices. For a nonzero entry
write $a_\nu,b_\nu,r_\nu$ for the degrees contributing to
$A_j,B_j,R_j$ in copy $\nu$ and $k_\nu=a_\nu+b_\nu-r_\nu$.
Then
\[
 \prod_\nu\binom{a_\nu}{k_\nu}
 \le [u^{tNk_j}]\prod_\nu(1+u)^{a_\nu}
 =\binom{tND_j}{tNk_j}.
\]
The central indices fix the values of all $z_j$, and distinct
$Y_j$ separate the extractions even for repeated functions. Hence the absolute value of each
entry at every embedding is at most
\[
 \prod_j e^{tNk_jh_j}\binom{tND_j}{tNk_j}
       \le\exp\Big(tN\sum_j U_j\Big)
\]
by $\binom ab\le(ea/b)^b$ for $b>0$. The archimedean Euclidean norm gives
\[
 \log F_v(A)\le tN\sum_j U_j+\tfrac12\log M_A .
\]
Since $\sum_{v\mid\infty}n_v=1$, this gives \eqref{simularch}.
\end{proof}

\subsection{Cancellation of first differences}

\sectionopening{In this subsection, we sum the finite-place inequalities
of Section~\ref{ss:local-bounds-for-individual-affine-pieces}
with the normalized local degrees as weights. Averaging over the intercepts
gives a bound for the change in the supremum when we omit a
collection of systems.}

At $x_0$ write $\mathcal I_j$ for the set of active pieces
of system $j\in D$. For a nonempty finite set $S$ of
finite places of $F$, let $p_w$ be the residue characteristic
at $w\in S$. Write
\[
  \sigma(w)=(\sigma_i(w))_i,\qquad
  \sigma_i(w)=n_i(w)d_{p_w}\log p_w,\qquad
  0\le n_i(w)<p_w ,
\]
where $n_i(w)$ is an integer, zero on inactive pieces.

For $L\subseteq D$ take $P>0$ with $\sup_s W_j(s)\le P$
throughout the ball for every \(j\in L\).
Use the degree bounds and notation of Lemma~\ref{simulnorm}.
Assume \(D\ne\varnothing\) and \(\sup_s W_j(s)>0\) at \(x_0\)
for each \(j\in D\). Impose \eqref{simulcap} for the specified
subsets of \(C\). At every \(w\in S\) assume the hypotheses
of Proposition~\ref{matchfacets} at \(x_0\) with \(C\) adjoined
to \(T\), with fixed strips \(I_i^{\rm loc}\) (the $I_i$ of that proposition),
assignments \(n_i(w)\)
and gaps \(G_i(w)\) whenever \(n_i(w)>0\).
In particular the local calculations are uniform on the entire
prescribed strip. Use \(n_w=[F_w:\Q_{p_w}]/[F:\Q]\) and put
\[
                  \Gamma=\sum_{w\in S} n_w\sigma(w).
\]

\begin{lemma}\label{simulomit}
Under these assumptions suppose for some \(r>0\) that
for every \(j\in D\) and \(i\in\mathcal I_j\),
\begin{equation}\label{simulgain}
             \sum_{w\in S}n_w\sigma_i(w)\ge h_j+r .
\end{equation}
Let $U\ge0$ bound $\sum_{j\in C}U_j$ on corrected components
for all sufficiently large $t$. Then
\begin{equation}\label{simulfinal}
 \limsup_t G_t(L)\le
       \frac{2P}r\left(U+2e^{-r/2}\sum_{j\in D}1/s_{0j}\right).
\end{equation}
\end{lemma}

\begin{proof}
The choice \(U=2\sum_{j\in C}(1+h_j)/s_{0j}\) always suffices
by \(k_j\le D_j\) and \(k_j\log(eD_j/k_j)\le D_j\).
Put \(B=U+2e^{-r/2}\sum_{j\in D}1/s_{0j}\).

Fix a closed ball about \(x_0\) on which \eqref{walkbounded}
and all the local comparisons hold. Pieces inactive at \(x_0\)
stay inactive after shrinking the ball. Indeed the sets
\(\{W_j\ge0\}\) lie in a common compact strip by the slope signs,
and activity there is closed in \((x,s)\).

Fix a smooth probability density \(\varphi\) supported in
\(|x-x_0|<\varrho\) strictly inside the ball. For all sufficiently
small \(c>0\) the shifts proportional to \(c\) and the segments
between them stay in the ball on this support. Take \(c\)
below every threshold of Proposition~\ref{matchfacets}.

At each such \(x\) take a component \(A\) on \(N\) copies with
\(\Phi(A,x)\ge p_t(x)-1/t\). It is corrected as soon as
Lemma~\ref{simulnorm} applies and \(1/t<a_0\).

For \(j\in L\) decrease all intercepts by
\(u_j=\max(0,\sup W_j)\). Since \(f_j<0\) up to \(s_{0j}\)
and \(g_j\) decreases strictly,
\[
 u_j\le\max(0,g_j(s_{0j}))<g_j(0).
\]
The signs at zero persist even outside the ball. Moreover,
\[
 (W_j-u_j)_+=0,\qquad
 \max(f_j-u_j,g_j-u_j)-(g_{0j}-u_j)=\max(f_j,g_j)-g_{0j}.
\]
Thus the reference integrand is unchanged and the envelopes agree
with those after deletion, even for repeated functions. Applying
\eqref{powenv} in both directions gives the shifted supremum
\(p_{t,-L}(x)\) after reference subtraction. Comparing the weights
of \(A\) gives
\[
 G_t(L)-2C_{\rm Lip}\varrho-1/t
 \le p_t(x)-p_{t,-L}(x)-1/t
 \le \sum_{j\in L}u_j k_j\le P\kappa .
\]

The component \(A\ne0\) is integral at every finite place.
Its entries are products of graph indicators, binomial coefficients
and powers of the integral functions \(z_j\). Intercepts affect only
the weight.

At scale \(c/t\) use Lemma~\ref{simultower} for this
same \(A\) and the whole set \(S\). The \(P_w\) may depend on
\(A,S,c/t\), while \(H,J\) remain fixed. In particular
\[
 p_t(x)-1/t\le\Phi(A,x)
 =\Phi_{P_w}(A,x)+\frac{H(A)-P_w(A)}N
 \le p_{P_w,t}(x)+\frac{H(A)-P_w(A)}N .
\]

The earlier reference values are independent of the functional.
By \eqref{matchlocal}, for each fixed \(c\),
\[
 e_t(c):=\frac1t+\max_{w\in S}\sup_{x,P_w}
 \big[p_{P_w,t}(x)-p_t(x-c\sigma(w))\big]_+\longrightarrow0 ,
\]
where \(x\in\operatorname{supp}\varphi\) and the supremum uses
all local functionals at scale \(c/t\). Indeed, for each \(\eta>0\),
Proposition~\ref{matchfacets} and its proof give
\(e_t(c)\le 1/t+\eta+cK_\eta/t\) for large \(t\), taking the
maximum over the finite set of places before \(t\to\infty\)
and then letting \(\eta\downarrow0\). Thus
\begin{equation}\label{walkback}
 p_t(x)-p_t(x-c\sigma(w))
 \le \frac{H(A)-P_w(A)}N+e_t(c).
\end{equation}

By \eqref{simulach} and \eqref{simularch},
\[
 \sum_w n_w\frac{H(A)-P_w(A)}N
 \le\frac{c}{tN}\sum_{v\mid\infty}n_v\log F_v(A)
 \le c\left(U+\sum_{j\in D}U_j\right)+C_1c\frac{\log(2+t)}t .
\]
Here \(C_1\) depends only on the fixed data, uniformly in \(x,A,N\).

For the opposite displacement set \(\omega_i=h_j+r\) on system \(j\in D\).
At \(x+c\omega\) the reference is unchanged and the normalized weight
increases by \(c\sum_{j\in D}k_j(h_j+r)\). Along the segment we have
\[
 x_\theta=x+c\omega+\theta c(\Gamma-\omega),\quad 0\le\theta\le1,
 \qquad \frac{d}{d\theta}(x_\theta)_i
 =c(\Gamma_i-h_j-r)\ge0\quad(i\in\mathcal I_j)
\]
by \eqref{simulgain}. At fixed \(s\), each positive part
\((W_j(s))_+\) is continuous and piecewise affine in \(\theta\).
Every positive segment has one of these slopes, since inactive
pieces remain inactive. Thus \eqref{powenv} gives
\[
 p_t(x+c\Gamma)-p_t(x)
 \ge c\sum_{j\in D}k_j(h_j+r)-1/t .
\]

Subtract the weighted sum of \eqref{walkback} and use
\(k\log(eD/k)\le rk/2+De^{-r/2}\) and \(D_j\le2/s_{0j}\).
With \(E_t(c)=1/t+e_t(c)\sum_w n_w+C_1c\log(2+t)/t\) this gives
\begin{align*}
 \mathcal L_c p_t(x)
 &:=p_t(x+c\Gamma)-p_t(x)
   +\sum_w n_w\big(p_t(x-c\sigma(w))-p_t(x)\big)\\
 &\ge c(r\kappa/2-B)-E_t(c)\\
 &\ge c\left(\frac r{2P}\big(G_t(L)-2C_{\rm Lip}\varrho-1/t\big)-B\right)-E_t(c).
\end{align*}
The last bound is independent of the chosen component.
Only the continuous left side is integrated, so no measurable
selection is needed.

By translation, \(\int\varphi\,\mathcal L_c p_t\) equals the
integral of \(p_t\) against
\[
 \varphi(\cdot-c\Gamma)-\varphi
   +\sum_w n_w\big(\varphi(\cdot+c\sigma(w))-\varphi\big).
\]

The linear terms cancel since \(\Gamma=\sum_w n_w\sigma(w)\).
Taylor's formula with integral remainder and \eqref{walkbounded} give
\[
 \left|\int\varphi\,\mathcal L_c p_t\right|\le K_\varphi c^2,\qquad
 K_\varphi=\tfrac12\max(|H(T)|,|C_*|)
 \int\|\nabla^2\varphi(x)\|_{\rm op}\,dx\,
 \left(|\Gamma|^2+\sum_w n_w|\sigma(w)|^2\right).
\]
Consequently
\[
 G_t(L)\le 2C_{\rm Lip}\varrho+\frac1t+
 \frac{2P}r\left(B+K_\varphi c+\frac{E_t(c)}c\right).
\]
For fixed \(\varphi,c\) and every \(\eta>0\),
\[
 0\le\limsup_{t\to\infty}\frac{E_t(c)}c
 \le \frac{\eta}{c}\sum_{w\in S}n_w .
\]
Here $K_\eta/t\to0$ before $\eta\downarrow0$. Hence
\[
 \limsup_{t\to\infty}G_t(L)
 \le 2C_{\rm Lip}\varrho+\frac{2P}r(B+K_\varphi c).
\]
Let \(c\downarrow0\) with \(\varphi\) fixed, then \(\varrho\downarrow0\).
This proves \eqref{simulfinal} without a uniform bound on \(K_\varphi\).
\end{proof}

\begin{corollary}\label{simulprefix}
Take $n$ elementary systems at each of $b$ centers
$S_1,\ldots,S_b$, with $S_{l+1}\le e^{-\beta}S_l$ for some
$\beta>0$. At $S_l$ let $s_{0j}=S_l/2$ and $\sup W_j\le3S_l$.
Assume the hypotheses of Lemma~\ref{simulomit} for each list
of the first $l$ centers, $1\le l\le b$, deleting only
the systems at $S_l$, with the same earlier family, $r$
and $U$. Then
\[
 \limsup_t G_t(D)\le
  \frac{6}{r(1-e^{-\beta})}
        \left(S_1 U+4nb e^{-r/2}\right).
\]
\end{corollary}
\begin{proof}
Let $D_l$ consist of the first $l$ centers, $D_0=\varnothing$,
$D_b=D$. Write $p_t^{[l]}$ for the normalized supremum for
$C\cup D_l$ at the prescribed intercepts after subtracting
the reference values. At each $t$,
\[
 G_t(D)=\sum_{l=1}^b(p_t^{[l]}-p_t^{[l-1]}).
\]

Apply \eqref{simulfinal} to $D_l$ with $L=D_l\setminus D_{l-1}$
and $P=3S_l+\varepsilon$ on a sufficiently small ball.
The density and shift thresholds may depend on $l,\varepsilon$.
After the limits in the lemma let $\varepsilon\downarrow0$.
Since $\sum_{j\in D_l}1/s_{0j}=2n\sum_{i\le l}1/S_i$,
subadditivity of the upper limit for this fixed finite sum gives
\[
 \limsup_t G_t(D)\le
 \frac6r\sum_{l=1}^b\left(
      S_l U+4n e^{-r/2}\sum_{i\le l}\frac{S_l}{S_i}\right).
\]
Since $S_l/S_i\le e^{-(l-i)\beta}$ for $i\le l$, both
$\sum_l S_l/S_1$ and $\sum_{i\le l}S_l/S_i$ are at most
$(1-e^{-\beta})^{-1}$.
\end{proof}

\section{The arithmetic upper bound for mixed residue fields}
\label{uppersec}

\sectionopening{In this section, we apply the averaged
comparison of Section~\ref{simulsec} to graph tensors over
a number field. Successive families of intervals give the required
polynomial depths. Interpolation with one additional fixed
index then recovers the integral functions. We follow the choice
of functions and the local condition in \cite[\S5]{E}.
The argument uses neither of the two main tensor bounds
of \cite{E}.}

\subsection{Hypotheses and the upper bound}\label{ss:hypotheses-and-the-upper-bound}

\sectionopening{In this subsection, we state the prime sum
hypothesis and the conditions on the functions $x_i$ and $y_j$.
The local condition uses the auxiliary algebras of
Section~\ref{atomtransfersec} at the places above each prime
under consideration.}

Take $K,q,\mathfrak q,d,\delta,\xi,b$ as in
Section~\ref{sec:notation}, with $q$ odd. Fix the pair
$(H,J)$ of Lemma~\ref{simultower} and put
\[
 h\in\operatorname{Gal}(K/\Q),\qquad
 \theta=h^{-1},\qquad D=(1,0).
\]
In this section the digit order $m$ is any power of $q$ with
\begin{equation}\label{upperorder}
       X^{1/2-\delta}/q\le m\le X^{1/2-\delta/2}.
\end{equation}
Thus $\log m\asymp\log X$, $Xm^{-5\xi}>m$ and
\[
 \frac{m^{2+61\xi}}X\le X^{-\delta+(1/2-\delta/2)61\xi}=o(1).
\]
The lattice multiplicity in Section~\ref{sec:lattice} stays
unchanged. For each $X,m$ choose one $F=F_e$ with
$Q=|k_e|$ and $\log Q=O_q(\log m)$.

Let $L^\circ\subset[m^{-\xi},m^\xi]$ be a finite union of
closed intervals. For all groups after the first we require
\begin{equation}\label{upperlength}
           m\big(b-|L^\circ|_{\log}\big)_+=o(1).
\end{equation}
In particular $|L^\circ|_{\log}\ge b-m^{-3}$ suffices.
We specify the additional conditions on the dilations
$\mathcal H$ only when estimating the first group.

Take a finite graph tensor $T$ as in Section~\ref{powmasksec}.
A function $f$ of the central index is given on $U$ if
$U$ is the convex hull of a nonempty finite set of points
at each of which the indices determine $f$.
Write $h_U$ for its support function. Assume the following conditions
with uniform estimates as $X\to\infty$.
\begin{enumerate}
\item The central index determines functions $y_j$ and
auxiliary functions $x_i$ with
\[
 \begin{aligned}
  y_j&\in\OO,& |y_j|&\le e^{H_*},& H_*&\ge0\quad(1\le j\le n),\\
  x_i&\in\mathcal O_F,& |x_i|&\le e^{h_i},& h_i&\ge0 .
 \end{aligned}
\]
Here $n\ge1$ and the bounds hold at every embedding and
every value of the index. Each $x_i$ is given on $K_i\ni O$
and $\bar x_i=x_i\bmod\mathfrak a_e$ belongs to $\F_{q_i}$
for some $q_i\in\{q,Q\}$.
\item Choose $v_i,s_i>0$. Let $S_i\subset[s_i,\infty)$
have $J_i$ compact interval components, possibly singletons,
with
\begin{equation}\label{uppertile}
 |S_i|_{\log}=\log q_i,\qquad
             \bigcup_{k\in\Z}q_i^k S_i=(0,\infty).
\end{equation}

For some fixed $C_0\ge1$ assume
\[
 \max\left\{v_i,J_i,1/s_i,\frac1n\sum_\ell 1\right\}
                   \le\exp((\log m)^{C_0})
\]
for every $i$, where the sum counts the auxiliary functions
with multiplicity. Require also
\begin{equation}\label{upperbudget}
 \sum_i(1+h_i)\alpha_i/s_i\le n m^{2+50\xi},\qquad
 \alpha_i=\int_{\{s>0,\ h_{K_i}\le2v_i s\}}s\,d\mu
\end{equation}
on the unit circle, with $s(P)=D\cdot P$.
\item For every unramified prime $p\ge X m^{-5\xi}$ take
all choices
\[
       v\mid p,\qquad\Frob_v=\theta,\qquad
       w\mid v\text{ in }F,\qquad l\in L^\circ .
\]
Let $h_w=\Frob_{w/p}^{-1}$ be the inverse of arithmetic
Frobenius over $\Q$. Apply automorphisms before reducing,
and use the same notation for the images in the algebra.
For every auxiliary algebra of Section~\ref{atomtransfersec}
over the residue field at $w$, require
\begin{equation}\label{uppertest}
 \left.
 \begin{aligned}
  \tau(f,P)&=m &&(f\text{ given on }U,\ h_U(P)>3/4),\\
  \tau(h_w(x_i),P)&\ge1 &&
   (ls(P)\in\operatorname{int} S_i,\ v_i s(P)>3/4)
 \end{aligned}
 \right\}
 \ \Longrightarrow\
 \begin{aligned}
  &\tau(h(y_j),P)=m\\
  &\quad(s(P)=1).
 \end{aligned}
\end{equation}
The first premise ranges over all residue-field-valued functions
given on $U$. For each $j$ the conclusion includes both infinite
vertical directions on the fiber $s(P)=1$.

For strip decompositions the normalized finite calculation of
Corollary~\ref{vthreeplane} with the same local data may replace
the implication \eqref{uppertest} with both premises. For the tensors
of Proposition~\ref{carryfree} we use this calculation and also prove
\eqref{uppertest}.
\end{enumerate}

Put $V=1/100$. Form $T^+$ from $T$ by adjoining basis
indices for $\bar x_i$ at $v_iD$ and for the exact values
of $y_j$ at $VD$. Equal values of a function correspond
to the same basis vector.

\begin{theorem}\label{uppermain}
Assume \eqref{upperorder}, the three conditions above,
\eqref{upperlength} and, for an integer \(A=A(X)\to\infty\),
\[
    A\le\lfloor\sqrt{\log m}\rfloor,\qquad H_*\le mb/d+(b+1)A.
\]
Let \(\mathcal H\subset[m^{-\xi},m^\xi]\) be a union of at least
\(A^2\) disjoint closed intervals of logarithmic length at least a
fixed \(\ell_0>0\). Suppose
\begin{equation}\label{upperprime}
 m\inf_{a\in\mathcal H}
 \sum_{ap/X\in L^\circ} d_p\log p
 \sum_{v\mid p} n_{v,K}\one_{\Frob_v=\theta}
                   \ge H_*+A .
\end{equation}
Here $n_{v,K}=[K_v:\Q_p]/d$ and the primes are unramified.
Then
\begin{equation}\label{upperineq}
 J(T^+)-H(T)\le \mathcal B+O(n/A),\qquad
 \mathcal B=\sum_i\log q_i\,
              \big(W(K_i\cup\{v_iD\})-W(K_i)\big).
\end{equation}
Fix $K,q,\mathfrak q,\delta,\ell_0,C_0$, the tower and $(H,J)$,
and a bound for $\log Q/\log m$. The tensors, functions and $n$
may vary with $X$. The implied constant is independent of the
allowed level $e$, $n$, the sizes of the images of the $y_j$ and
the rate of growth of $A$. The threshold for $X$ may depend on
the sequence.
\end{theorem}

In Lemma~\ref{upperlater}, \eqref{upperprime} enters only
for the first group. At fixed \(X\) choose the digit data,
then all radii and the mesh, then all centers and assignments.
The lists are then finite. In Lemma~\ref{simulomit}
take \(t\to\infty\), then \(c\downarrow0\), then the support
radius \(\varrho\downarrow0\). Sum the bounds at fixed \(X\)
before letting \(X\to\infty\).

\subsection{The angular integral for the auxiliary functions}\label{ss:the-angular-integral-for-the-auxiliary-functions}

\sectionopening{In this subsection, we bound the contribution
of the auxiliary functions $x_i$ to the normalized supremum
and to the degree bounds in Section~\ref{simulsec}.
The piecewise affine functions, their
simultaneous shift and the use of successive depths
follow \cite[\S\S12.1--12.2]{E}.}

On $s>0$ put $P=(s,su)$. The change of variables in
\eqref{atomcharge} gives
\[
 d\Lambda=\frac{ds}{s^2}\,d\omega(u),\quad
 d\omega(u)=\frac{du}{2(1+u^2)^{3/2}},\quad
 \Delta_i(v)=\int(v-h_{K_i}(1,u))_+\,d\omega(u).
\]
Since $O\in K_i$, only $s>0$ contributes to the width
increment in \eqref{upperineq}. Thus
\[
 W(K_i\cup\{v_iD\})-W(K_i)=\Delta_i(v_i),\qquad
 \alpha_i=\omega\{h_{K_i}(1,u)\le2v_i\}.
\]
Take
\[
        \eta_{\rm net}=\exp(-(\log m)^{C_0+2}),\qquad \rho=\eta_{\rm net}^2/4 .
\]
Use a logarithmic $\rho$-net on each component of $S_i$,
with $N_i\le2J_i+4\log(q_i)/\eta_{\rm net}^2$ centers in all.
At every such center $c$ take the elementary system for
$x_i$ associated with
\[
 \begin{aligned}
 T_c(s)&=(1+\eta_{\rm net})v_i s-(v_i/\eta_{\rm net})|s-c|,\\
 L_i(P)&=\max\{h_{K_i}(P),\max_c T_c(s)\}.
 \end{aligned}
\]
Write $I_i$ for this family of systems for $x_i$. Take
\[
 R_0=\log\Big(2+\frac4n\sum_i N_i/s_i\Big),\qquad
 \tau=\frac{n}{n+\sum_i(h_i+R_0)} .
\]

\begin{lemma}\label{upperauxiliary}
Assume \eqref{upperorder} and conditions \textup{(1)--(2)}
above. For all sufficiently large $m$, the systems in $I_i$
have cutoff $s_i/2$ and give $x_i$ a representation at
depth $L_i(P)$, with
\[
  L_i(P)\ge v_i s\qquad
  \big(s>0,\ \operatorname{dist}(\log s,\log S_i)\le\rho\big).
\]
Adjoining all these systems to $T$ increases the normalized
supremum for $H$, after reference subtraction, by at most
$\mathcal B+O(n/m^2)$ uniformly in $t$.

In the presence of
any additional elementary systems as in Section~\ref{simulsec},
\eqref{simulcap} holds with $C_{I_i}=2\alpha_i/s_i$. For
$j\in I_i$ use height bound $h_i$ and cutoff $s_i/2$.
For corrected components of Lemma~\ref{simulnorm} with these
bounds and the above $\tau$, put $U_{\rm low}=
\sum_i\sum_{j\in I_i}U_j$. Uniformly in the additional
systems,
\begin{equation}\label{upperold}
 \begin{aligned}
 U_{\rm low}&\le 2\sum_i(h_i+R_0)\alpha_i/s_i
                        +4e^{-R_0}\sum_i N_i/s_i+n\\
            &\le n m^{2+60\xi}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $\eta=\eta_{\rm net}\le1/4$. The two constituents are
\[
 f_c=(1+\eta)v_i s+v_i(s-c)/\eta,\qquad
 g_c=(1+\eta)v_i s-v_i(s-c)/\eta .
\]
For $s\le s_i/2$ and $c\ge s_i$,
\[
 f_c<g_c,\qquad f_c\le\tfrac12(1+\eta-\eta^{-1})v_i s_i
 \le-v_i s_i .
\]
The values at the vertices of $K_i$ give depth
$h_{K_i}$ by Lemma~\ref{powrules}. Together with the
representations at the centers this gives depth $L_i$.
Within logarithmic distance $\rho$ of $S_i$, some center
satisfies
\[
 |\log(s/c)|\le2\rho
 \ \Longrightarrow\ |1-c/s|\le e^{2\rho}-1\le\eta_{\rm net}^2
 \ \Longrightarrow\ L_i(P)\ge v_i s.
\]
Conversely $T_c(s)>0$ implies $s>0$ and
$|1-c/s|<\eta_{\rm net}(1+\eta_{\rm net})$, hence $|\log(s/c)|<2\eta_{\rm net}$ for
large $m$. The logarithmic length of this neighborhood of
$S_i$ is at most $\log q_i+4J_i\eta_{\rm net}$. By \eqref{powenv}
the increment for $I_i$ after reference subtraction is
at most the integral of $(\max_c T_c-h_{K_i})_+$ against
$\Lambda$, even if another family uses the same function.
Since $T_c(s)\le(1+\eta_{\rm net})v_i s$, the sum is bounded by
\[
 \begin{aligned}
 &\sum_i(\log q_i+4J_i\eta_{\rm net})\Delta_i((1+\eta_{\rm net})v_i)\\
 &\hspace{12mm}\le\mathcal B+O\left(\eta_{\rm net}\sum_i v_i(\log q_i+J_i)\right)
 =\mathcal B+O(n/m^2).
 \end{aligned}
\]
Here $0\le\Delta_i(v)\le v$ for $v\ge0$ and $\Delta_i$
is $1$-Lipschitz since $\int d\omega=1$. After division
by $n$ the error is
$O(\eta_{\rm net}\exp(O((\log m)^{C_0})))=o(m^{-2})$ by
condition \textup{(2)} and the choice of $\eta_{\rm net}$.

Keep all other systems fixed, including any other occurrences of
$x_i$. Shift both constituents at every center in $I_i$ by the
same $0<\epsilon\le v_i s_i/4$. The reference integrand in
\eqref{powdummy} is unchanged since
\[
 \max(f_c+\epsilon,g_c+\epsilon)-(g_c+\epsilon)=\max(f_c,g_c)-g_c .
\]
For $s\le s_i/2$ the shifted minimum is negative. For $s\ge s_i/2$,
\[
 T_c(s)+\epsilon\le(1+\eta)v_i s+\epsilon\le2v_i s .
\]
Including $h_{K_i}$ in both maxima, their difference is at most
$\epsilon\one_{\{s\ge s_i/2,\ h_{K_i}(P)\le2v_i s\}}$, independently
of $N_i$.
Thus \eqref{powenv} gives
\[
 p_t^{I_i,\epsilon}(x)-p_t(x)
   \le\epsilon\alpha_i\int_{s_i/2}^{\infty}\frac{ds}{s^2}
   =2\epsilon\alpha_i/s_i.
\]
This proves \eqref{simulcap} with $C_{I_i}=2\alpha_i/s_i$
uniformly in the additional systems.

For a corrected component of Lemma~\ref{simulnorm},
\[
 \sum_{j\in I_i} k_j\le2\alpha_i/s_i+\tau,\qquad
 D_j\le4/s_i\quad(j\in I_i),\qquad
 \sum_{j\in I_i} D_j\le4N_i/s_i.
\]
Sum $k\log(eD/k)\le R_0k+De^{-R_0}$ and use the choice
of $\tau$ for the first inequality in \eqref{upperold}.
Here $\tau\sum_i(h_i+R_0)\le n$.
For the second inequality use $4e^{-R_0}\sum_i N_i/s_i\le n$.
Also,
with $u=\log m$, $E=\exp(u^{C_0})$ we have
\[
 \frac1n\sum_i N_i/s_i\le E^2(2E+O_q(u)\eta_{\rm net}^{-2}),
 \qquad R_0\le 2u^{C_0+2}+O_q(u^{C_0}).
\]
Thus \eqref{upperbudget} bounds the first sum by
$O(nm^{2+50\xi}(1+R_0))=o(nm^{2+60\xi})$.
\end{proof}

\subsection{Active affine pieces for the conjugate functions}\label{ss:active-affine-pieces-for-the-conjugate-functions}

\sectionopening{In this subsection, we choose an interval
for each active affine piece. The local calculation of
Section~\ref{atomsec} then applies on the entire interval
with one fixed choice of primes.}

Both \cite[\S12.2]{E} and \cite[Lemma~10.4]{LiuCov}
use three stages. The latter lemma requires
$B_1\rho_1/\log\log m\to\infty$, which need not hold for
$B_1\rho_1\asymp A$.

We allow more groups, keeping the depths
of $z_j=h(y_j)$ bounded below. For
group \(g\ge1\) set
\[
 a_g=\tfrac14+2^{-g-1},\qquad \epsilon_g=2^{-g-4},
 \qquad \rho_g=\rho_*2^{-g}.
\]
Let \(\ell_0\) bound the logarithmic lengths of the first intervals
from below. Choose \(r_0,C>0\) and then \(\rho_*>0\) so that
\[
 r_0<\min(\log 2,\ell_0/4),\quad
 C>\max\{4,2+(1-e^{-r_0})^{-1}\},\quad
 \rho_*<\min(r_0/4,1/(64C)).
\]
For center \(S\), \(x=s/S\) and \(a=a_g\), use the linear
interpolant \(Q_{\rm mesh}\) of \((x-1)^2\) on \([0,2]\)
with step \(1/M_{\rm mesh}\), extended linearly at both ends.
The two constituents are
\[
 f,g'=S\big(ax\pm C(x-1)+Q_{\rm mesh}(x)\big),
 \qquad W=\min(f,g').
\]
\begin{lemma}\label{uppercentral}
These systems have cutoff \(S/2\), maximum \(aS\), and
\begin{equation}\label{uppercore}
 \{W\ge0\}\subset\{s>0:|\log(s/S)|<r_0\},\qquad
 W\le as,\qquad W>(a-\epsilon_g)s\quad(|\log(s/S)|\le\rho_g).
\end{equation}
Each active set has logarithmic diameter at most \(2/M_{\rm mesh}\).
\end{lemma}
\begin{proof}
The slopes of the convex interpolant lie in \([-2,2]\), so
the constituent slopes have the required signs. The first
interval extends to the left and the decreasing constituent has
a unique maximizing piece at zero. Since \(Q_{\rm mesh}(1)=0\),
\[
 as-CS|x-1|\le W\le as-(C-2)S|x-1|.
\]
Thus \(W\) is negative and \(f<g'\) for \(s\le S/2\).
For \(x>0\), \(|\log x|\ge r_0\) implies
\(|x-1|/x\ge1-e^{-r_0}\), whereas on the central interval
\(C|x-1|/x\le C(e^{\rho_g}-1)<\epsilon_g\).
The successive slopes $(2k+1)/M_{\rm mesh}-2$,
$0\le k<2M_{\rm mesh}$, increase strictly. Thus the active set
of each piece lies in a single closed mesh segment and in
$1/2<x<2$, where $|(\log x)'|\le2$.
\end{proof}

Let \(M_*\) be the maximum cardinality of the ranges of the \(y_j\).
Choose the counts before choosing the mesh. Put
\[
 B_1=\lceil 8d(b+2)A/\rho_1\rceil,\qquad
 B_g=8^{g-1}B_1 .
\]
Take \(G_*\) to be the first integer \(g\ge2\) with
\((B_g-1)\rho_g\ge\log(M_*m^2)\). It exists since
\(B_g\rho_g=4^{g-1} B_1\rho_1\). All choices are finite at
fixed \(X\). The mesh may depend on \(G_*\). Make
\(2/M_{\rm mesh}<\min(\rho,\rho_{G_*})/20\), where \(\rho\)
is the tolerance for the auxiliary functions. At each active piece
choose a point \(s_*\) of its active set and a compact interval \(I\)
containing that set in its interior with
\[
 |\log(\sigma/s_*)|<\min(\rho,\rho_{G_*})/4\qquad(\sigma\in I).
\]
In particular \(|\sigma/s_*-1|<0.05\).

By compactness on the common strip, a sufficiently small
ball of intercepts, including the one for the indeterminate,
keeps the active sets in the chosen interiors and all
inactive pieces inactive. Assign primes at the prescribed
intercepts. Keep $s_*,I$ and these primes fixed throughout
the ball, even if $s_*$ leaves the active set or the piece
ceases to be active. The strict decrease argument in
\eqref{matchlocal} permits this choice in \eqref{walkback}.

If $p\ge Xm^{-5\xi}$ is unramified and $ps_*\in L^\circ$,
assign multiplicity $m$ at each $w\mid v\mid p$ with
$\Frob_v=\theta$. The cutoff in \eqref{uppertest} gives $p>m$.
These primes are unramified in $F$ since the cyclotomic
extension is unramified at odd primes. Thus
\[
 h_w(x_i)^p\equiv x_i\bmod p\mathcal O_{F,w},\qquad
 h_w(y_j)=z_j,\qquad \sum_{w\mid v}n_{w,F}=n_{v,K}.
\]
Indeed $h_w|_K=\Frob_v^{-1}=h$. By \eqref{prime},
\[
 \sum_{\substack{v\mid p\\\Frob_v=\theta}}\ \sum_{w\mid v}n_{w,F}
 =\sum_{\substack{v\mid p\\\Frob_v=\theta}}
 \frac{[K_v:\Q_p]}{[F:\Q]}\sum_{w\mid v}[F_w:K_v]
 =\frac{\one_{\Frob_p=[\theta]}}{|[\theta]|}.
\]
This holds also for noncentral $\theta$.

For $l=ps_*$ and $\sigma\in I$ we have $|\log(p\sigma/l)|<\rho$,
so
\[
 \begin{aligned}
 l s(P)\in\operatorname{int} S_i
 &\ \Longrightarrow\
  \operatorname{dist}(\log(p\sigma s(P)),\log S_i)<\rho\\
 &\ \Longrightarrow\ L_i(p\sigma P)\ge p\sigma v_i s(P),\\
 \max_I W&\le a_g\max I<2s_*/3<3\min I/4 .
 \end{aligned}
\]
Apply Corollary~\ref{vthreeplane} in the finite case, or
Corollary~\ref{atomstrip} under \eqref{uppertest}, with
$G=2s_*/3$ over $F\cap\mathcal O_{F_w}$. Its residue
field is that of $F_w$, its maximal ideal is generated by
$p$, and the auxiliary coefficients belong to $F$.

Here and below the gap in Proposition~\ref{matchfacets}
is chosen separately at each place. The multiplicity-one
assignment below can therefore use a different gap on the same
piece. The earlier system alone thus supplies the hypothesis of
Proposition~\ref{matchfacets}.

For \(g\ge2\) assign also primes split completely in \(K\).
Let \(S'\) be a center of the previous group. For
\(|\log(ps_*/S')|\le\rho_{g-1}/2\) assign multiplicity one at
all places over \(p\). The new centers will be small enough that
all such primes exceed \(Xm^{-5\xi}\). Every earlier central interval lies below \(m^{-\xi}\).
Indeed the upper endpoints are bounded by \(e^{r_0}m^\xi/X<m^{-\xi}\)
in the first group and by \(e^{r_0}S<\eta_g<m^{-\xi}\) at the
corresponding later stage of Lemma~\ref{upperlater}.
Thus on this piece the primes are disjoint from the multiplicity
\(m\) assignment. The intervals with
half radius used here are disjoint. This disjointness is required
for each piece separately, even if \(\theta=1\).

Proposition~\ref{matchfacets} allows different multiplicities for
different pieces at the same place. Splitting in \(K\) suffices
because \(z_j=h(y_j)\) takes values in \(K\), so
\(z_j^p\equiv z_j\bmod p\) at every place above \(p\) in \(F\).

For \(\sigma\in I\),
\[
 |\log(p\sigma/S')|\le\rho_{g-1}/2+\rho_{G_*}/4<\rho_{g-1},
 \qquad a_g(\max I/\min I-1)\le a_g(e^{\rho_{G_*}/2}-1)
 \le\rho_g/2<2^{-g-3}.
\]
Since \(a_{g-1}-a_g-\epsilon_{g-1}=3\cdot2^{-g-3}\),
\[
 (a_{g-1}-\epsilon_{g-1})\min I-a_g\max I\ge2^{-g-2}\min I.
\]
Take \(G'\) midway between these two terms on the left.
By \eqref{uppercore} the preceding system represents \(z_j\)
on \(pI\) at depth at least \(pG'+p2^{-g-3}\min I\).
This margin need only be positive on the fixed strip.
Lemma~\ref{vthreesplit} gives the decomposition required by
Proposition~\ref{matchfacets} using only earlier groups.

For either assignment the old indeterminates belong to the
fixed list $C$. Use disjoint new indeterminates for the
calculations at each piece and place. The strip, the gap and
the calculation are independent of the perturbed intercepts
in the new list and of the local functional.

\subsection{Summable estimates for successive groups}

\sectionopening{In this subsection, we apply Corollary~\ref{simulprefix}
of Section~\ref{simulsec} to the centers in each group.
The resulting series is bounded by \(O(n/A)\) independently
of the number of groups.}

Use \(n\) systems at every center. Write \(B_t^{(g)}\) for the
increment in group \(g\) after subtraction of its reference terms.
Write \(\Gamma_i=\sum_w n_{w,F}\sigma_i(w)\), with \(w\) ranging
over the union of places assigned to the group. After these
increments have been defined we use \(p_t,p_t^+\) for the full
suprema before subtraction of the reference values.

\begin{lemma}\label{upperlater}
Under the assumptions of Theorem~\ref{uppermain} the centers may
be chosen so that
\[
 \frac1n\sum_{g=k}^{G_*}\limsup_{t\to\infty} B_t^{(g)}
 \ll_{d,b,\ell_0} \frac{2^{1-k}}A \qquad(1\le k\le G_*).
\]
In the last group each \(z_j\) has depth at least \(Vs\) on
a common interval \([A',C']\) with
\begin{equation}\label{upperratio}
                  0<A'/C'\le1/(M_*m^2).
\end{equation}
\end{lemma}
\begin{proof}
For each application of Corollary~\ref{simulprefix} the fixed list
\(C\) consists of the auxiliary systems and all strictly earlier
groups. Their functions are integral and \eqref{powdummy}
and \eqref{powenv} give finite suprema. Each \(z_j\) is
available at \((O,0)\) from the central index.

For \(1\le l\le B_g\), apply Lemma~\ref{simulomit} to the
systems \(D_l\) at the first \(l\) centers of group \(g\),
omitting those at the \(l\)-th center. At a center $S_j$,
Lemma~\ref{uppercentral} gives
\[
 s_0=S_j/2,\qquad 0<\max W=a_g S_j\le S_j/2 .
\]
The strict cutoff inequalities and $\sup W<3S_j$ persist
on a sufficiently small ball. For $D_l$ take
\[
 \Sigma_l=\bigcup_{i\ {\rm active}}\{w:n_i(w)>0\},
 \qquad \Gamma_i=\sum_{w\in\Sigma_l}n_{w,F}n_i(w)d_{p_w}\log p_w .
\]
Each place occurs once, with zero entries on unassigned pieces.
The prime ranges are bounded at fixed $X$, and the lower bounds
for $\Gamma_i$ below give $\Sigma_l\ne\varnothing$.
Intersect the finitely many neighborhoods for $D_l$ and take
the minimum of the positive shift thresholds.

The ball and threshold may depend on $l$ and the mesh.
In Corollary~\ref{simulprefix} the same $C,U,r$ work for all $l$,
with $r=A$ for $g=1$ and $r=R_g$ below for $g\ge2$.

Take \(h_j=H_*\) for \(z_j=h(y_j)\), since \(h\) permutes the embeddings.
Take the central radii \(\rho_g\) as functions of \(g\) and \(\ell_0\) alone.
For \(C_B=1+8d(b+2)/\rho_1\) and \(A\ge C_B\),
\(B_1\le C_B A\le A^2\).
Take the geometric midpoints of \(B_1\) of the prescribed disjoint
intervals of \(X^{-1}\mathcal H\) in decreasing order. They have
logarithmic spacing at least \(\ell_0\). For every active piece
at a midpoint \(S\), \eqref{uppercore} gives
\[
 |\log(s_*/S)|<r_0<\ell_0/4,\qquad Xs_*\in\mathcal H .
\]
Thus \(ps_*\in L^\circ\) implies
\(p\ge Xm^{-2\xi}\). The local degree formula gives
\[
 \Gamma_i=m\sum_{ps_*\in L^\circ}d_p\log p
        \sum_{v\mid p}n_{v,K}\one_{\Frob_v=\theta}\ge H_*+A
\]
by \eqref{upperprime}. In Corollary~\ref{simulprefix} take $C$
to be the auxiliary list with the subsets $I_i$ and $\tau$ of
Lemma~\ref{upperauxiliary}. By \eqref{upperold} the same
$U=nm^{2+60\xi}$ works for every $D_l$. Take $r=A$ and use
$S_1\le m^\xi/X$. We obtain
\[
 n^{-1}\limsup_t B_t^{(1)}
 \le\frac{6(m^{2+61\xi}/X+4B_1 e^{-A/2})}{A(1-e^{-\ell_0})}
 \le\frac{6(1+4C_B)}{A(1-e^{-\ell_0})}.
\]

For each \(2\le g\le G_*\) put
\[
 R_g=B_{g-1}\rho_{g-1}/(4d)
      =4^{g-2}B_1\rho_1/(4d)\ge 2(b+2)A\,4^{g-2}.
\]
Hold \(X\) and all preceding intervals fixed. For any fixed
finite union \(E'\) of bounded intervals bounded away from zero,
the Chebotarev prime theorem \cite{Chebotarev,LO} gives
\[
 \lim_{s_*\downarrow0}\sum_{ps_*\in E'} c_p d_p\log p
          =|E'|_{\log}/d,\qquad
 c_p=\one_{\Frob_p=[\theta]}/|[\theta]|
       \quad\text{or}\quad c_p=\one_{p\ {\rm split\ in}\ K}.
\]
Sum only over unramified primes. Split $E'$ into disjoint
interval components, counting any isolated point once.
On \([u,v]=[a/s_*,b'/s_*]\) insert
\(\sum_{p\le y} c_p\log p=y/d+o(y)\) in partial summation.
More precisely, with $\Delta(y)=\sum_{p\le y}c_p\log p-y/d$,
\[
 \left|\sum_{u\le p\le v}c_p d_p\log p-\frac{\log(v/u)}d\right|
 \le (2+\log(v/u))\sup_{y\ge u}\frac{|\Delta(y)|}y
       +O\!\left(\frac{\log u}u\right).
\]
The last term covers the endpoint and $\sum_{p\ge u}p^{-2}\log p$.
For \(K=\Q\) only the ordinary prime number theorem is used.

Let \(E_{g-1}\) be the union of the concentric halves of
the preceding central intervals. Their centers have logarithmic
spacing at least \(3\rho_{g-1}\), so the intervals are disjoint.
Apply the first weight on \(L^\circ\) with multiplicity \(m\)
and the second on \(E_{g-1}\) with multiplicity one.
At split primes the local degrees sum to one after normalization.
At fixed \(X\) the two limits are
\[
 \frac{m|L^\circ|_{\log}}d\ge\frac{mb}d-\frac12,\qquad
 \frac{|E_{g-1}|_{\log}}d=\frac{B_{g-1}\rho_{g-1}}d=4R_g ,
\]
where the inequality holds for large \(X\) by \eqref{upperlength}.

At fixed \(X\) choose \(\eta_g>0\) so the respective errors are
less than \(1/2\) and \(R_g\) for every \(0<s_*<\eta_g\).
Shrink \(\eta_g<m^{-\xi}\) so that \(\eta_g Xm^{-5\xi}\)
is below the least endpoint of both sets. Then every assigned
prime exceeds the cutoff and
\[
 \Gamma_i\ge mb/d-1+3R_g\ge H_*+R_g.
\]

For $g\ge2$ take $C$ to consist of the auxiliary systems and all
earlier groups, with no prescribed subsets in \eqref{simulcap}.
Lemma~\ref{simulomit} gives the finite bound
\(U=2\sum_{j\in C}(1+h_j)/s_{0j}\) before choosing
the largest new center \(S\). Require \(e^{r_0}S<\eta_g\) and
\(SU\le n\). This works for all active points since
\(s_*<e^{r_0}S\). Use the centers
\(Se^{-j\beta_g}\), \(0\le j<B_g\), with
\(\beta_g=3\rho_g\) for \(g<G_*\) and \(\beta_g=\rho_g\) for
\(g=G_*\). Only the preceding group enters $E_{g-1}$, and
$\beta_{g-1}=3\rho_{g-1}$ for $g>2$. The first group has
spacing at least $\ell_0>3\rho_1$. Since
\(1-e^{-\beta_g}\ge\rho_g/2\), Corollary~\ref{simulprefix} gives
\[
 \frac1n\limsup_t B_t^{(g)}
 \le\frac{6(SU/n+4B_g e^{-R_g/2})}{R_g(1-e^{-\beta_g})}
 \le\frac{12(1+4B_g e^{-R_g/2})}{\rho_g R_g}.
\]

Put $y=A4^{g-2}\ge1$. Since $B_g\le8C_B A^{-1/2}y^{3/2}$
and $R_g\ge2(b+2)y$, we have
\[
 B_g e^{-R_g/2}\le 8C_B A^{-1/2}y^{3/2}e^{-(b+2)y}
 \le 8C_B,\qquad
 \sum_{g=k}^{G_*}\frac1{\rho_g R_g}
 \le\frac{\sum_{g=k}^\infty 2^{3-g}}{(b+2)\rho_* A}
 =\frac{2^{4-k}}{(b+2)\rho_* A}\quad(k\ge2).
\]
In particular, for $2\le k\le G_*$,
\[
 \frac1n\limsup_{t\to\infty}\sum_{g=k}^{G_*}B_t^{(g)}
 \le\frac1n\sum_{g=k}^{G_*}\limsup_{t\to\infty}B_t^{(g)}
 \le\frac{12(1+32C_B)2^{4-k}}{(b+2)\rho_* A}.
\]
Adding the first group gives the assertion for $k=1$.
The first inequality uses only finiteness at fixed $X$.
The last bound is independent of the mesh, $M_*$ and $G_*$.
Thus neither the prime theorem thresholds nor the thresholds in
$t$ need be uniform as $X\to\infty$.

Finally $\beta_{G_*}=\rho_{G_*}$, so the last central intervals
cover $[A',C']$ with
\[
 C'=S,\qquad A'/C'=e^{-(B_{G_*}-1)\rho_{G_*}}\le(M_*m^2)^{-1}.
\]
On this interval \eqref{uppercore} gives depth at least
$(a_{G_*}-\epsilon_{G_*})s>Vs$.
\end{proof}

\subsection{Interpolation in characteristic zero at fixed totals}\label{ss:exact-recovery-at-one-choice-of-totals}

\sectionopening{In this subsection, we use the Hermite interpolation
of \cite[Lemma~10.5]{LiuCov} to recover the exact indices of $y_j$
at fixed totals. We keep the dependence on $t$ explicit for
the interval supplied by Lemma~\ref{upperlater}. For a different interpolation argument
see \cite[\S12.3.1]{E}.}

\begin{lemma}\label{upperexactbound}
Fix a finite list of elementary systems on $T$ over $F$.
Write $p_t,p_t^+$ for its normalized suprema for $H$ before
and after adjoining the exact indices of all $y_j$ at $VD$.
Suppose that each $z_j=h(y_j)$ has a representation at depth
at least $Vs$ throughout $A\le s\le C'$, with $0<A<C'$.
Here $A$ denotes a real endpoint local to this lemma, independent
of the notation for the digit count. Assume $A/C'\le 1/(M_*m^2)$.
Then for every $t>0$,
\[
 \frac{p_t^+-p_t}{n}\le \frac{2V}{m^2}+\frac{VC'}{m^2t}.
\]
Here $M_*$ bounds the number of values of each $y_j$.
\end{lemma}

\begin{proof}
Both suprema are finite. Indeed, each old function has depth zero
at the central index, and $(W_z)_+$ has compact support in
$(0,\infty)$. Apply Theorem~\ref{powmask} successively to the
graph tensor with or without the exact indices.

Fix a central index $e_*$ and use
$z=z_j+1-z_j(e_*)$ in the new system for $j$, so $z(e_*)=1$.
The map $u\mapsto h(u)+1-z_j(e_*)$ identifies the image
of $y_j$ with that of $z$. If $G_j$ is the
given depth of $z_j$, adjoining the constant at $(VD,0)$
and using \textup{(O5)} at $(O,0)$ gives $z$ depth
$\max(0,\min(G_j,Vs))$ without changing the supremum
by Lemma~\ref{powrules}. This depth is at least $Vs$ on $[A,C']$.

Put $a'=VA$, $b'=VC'$ and $g=\max(0,\min(G_j,Vs))$. For
$f_0=Vs-a'$ and $f_1=b'-Vs$ we have
\[
 f_0(0)=-a'<g(0)=0<b'=f_1(0),\qquad
 \min(f_0,f_1)_+\le Vs\,\one_{\{A\le s\le C'\}}\le g .
\]
Apply \textup{(O7)} with a separate indeterminate $-Y$ for each
$j$, so the explicit occurrence is $z+Y$ at $VD$. Replacing $-Y$
by the variable $Y$ in coefficient extraction multiplies the
degree-$r$ basis vector at $-VD$ by $(-1)^r$.

On $N$ copies a reference component vanishes unless the
occurrence and extraction totals coincide. For common total $R$
it is an identity between $VD$ and $-VD$, of dimension
$\binom{N+R-1}{R}$ and weight $-(a'+b')R/t$. Thus successive
applications of Theorem~\ref{powmask} give the enlarged supremum
\[
 \widetilde p_t=p_t+nL\ell_t((a'+b')/L),\qquad L=2V,\qquad
 \ell_t(u)=-\log(1-e^{-u/t}).
\]

\proofstep{Interpolation at one total}
Fix a nonzero component $B^+$ with the exact indices on $M$ copies.
Put $N=kM$.
For one translated range $\mathcal X$ of cardinality $N_z$
and an integer $J_0\ge0$, put
\[
 P(U)=\prod_{x\in\mathcal X}(U-x),\qquad
 F_{x,d}(U)=\left(\frac{P(U)}{P'(x)}\right)^d
                  \prod_{y\in\mathcal X\setminus\{x\}}\frac{U-y}{x-y}.
\]
At $z\in\mathcal X$ the first factor vanishes to order $d$
and the second has value $\one_{x=z}$. Thus for $0\le r\le d$,
\[
 [Y^r]F_{x,d}(z+Y)=
 \begin{cases}
     0,&r<d,\\
     \one_{x=z},&r=d,
 \end{cases}
\]
since $[Y]P(x+Y)=P'(x)\ne0$.
For weak compositions $\mathbf d,\mathbf r$
of $J_0$ into $N$ parts it follows that
\begin{equation}\label{upperexact}
 [\mathbf Y^{\mathbf r}]\prod_{l=1}^N F_{x_l,d_l}(z_l+Y_l)
           =\one_{\mathbf d=\mathbf r}\one_{\mathbf x=\mathbf z}.
\end{equation}
Indeed $\mathbf r\ne\mathbf d$ implies $r_l<d_l$ for some $l$.
We recover the exact indices and an independent identity
tensor of dimension $\binom{N+J_0-1}{J_0}$ between $VD$
and $-VD$.

On $N+1$ copies take the old totals of $B^+$ multiplied by $k$.
For each translated function choose $J_0$ separately and prescribe
the extraction and occurrence totals, respectively, to be
\[
             J_0,\qquad N_zJ_0+N(N_z-1)
                     =\sum_{l=1}^N\deg F_{x_l,d_l}.
\]
On the first $N$ copies project the old indices onto the totals
of $B^+$ in each block of length $M$. In the extra copy set all
old degrees and all new extraction degrees to zero.
Project the central index to
$e_*$ and all remaining old indices to the corresponding
entries of the graph tensor.

For a monomial of degrees $a_l$ in the factors of
\eqref{upperexact}, give the extra occurrence of $z+Y$ degree
\[
           a_{N+1}=N_zJ_0+N(N_z-1)-\sum_{l=1}^N a_l\ge0 .
\]
It contributes $[Y^0](z(e_*)+Y)^{a_{N+1}}=1$.
At $VD$ the coefficient of the map from the power list
$(a_1,\ldots,a_{N+1})$ to $(\mathbf x,\mathbf d)$ is
\[
 \prod_{l=1}^N [U^{a_l}]F_{x_l,d_l}(U).
\]
It is independent of the central indices and the extraction list
$\mathbf r$ at $-VD$. Formula~\eqref{upperexact} therefore gives
the required identity factor. The same extra copy works for all $j$.
At coincident positions tensor the maps with the identity on the
unchanged factors. Relabeling the values of $z$ by the corresponding
values of $y_j$ is a basis permutation over $F$.

\proofstep{Comparison of the suprema}
Write $d_j$ for the size of the $j$th translated range and $R_j$
for its chosen $J_0$. Put
\[
 P_j=d_j R_j+N(d_j-1),\qquad D_j=\binom{N+R_j-1}{R_j}.
\]
The enlarged component restricts to
$(B^+)^{\otimes k}\otimes\bigotimes_j\operatorname{Id}_{D_j}$.
By Definition~\ref{powgeom}, the identity factors contribute
$L\sum_j\log D_j$ even when the functions are dependent. Thus
\[
 (N+1)\widetilde p_t\ge k\big(H(B^+)+S(B^+)\big)
 +\sum_{j=1}^n\left(L\log D_j-\frac{a'P_j+b'R_j}{t}\right).
\]
Only $F$-linear maps enter this inequality. The interpolation
denominators never enter the reduction in the next subsection.

Fix $t$ and $B^+$. For $\lambda_j=(d_j a'+b')/L$ choose
$R_j=\lfloor (N-1)/(e^{\lambda_j/t}-1)\rfloor$. As $k\to\infty$,
the identity tensor calculation of
Section~\ref{ss:the-integral-for-an-identity-tensor-and-the-radial-measure}
gives
\[
 \frac1N\left(L\log D_j-\frac{a'P_j+b'R_j}{t}\right)
 \longrightarrow L\ell_t(\lambda_j)-\frac{a'(d_j-1)}t .
\]
Divide the finite inequality by $N$, pass to the limit and then
take the supremum over $M,B^+$. We obtain
\[
 p_t^+-p_t\le\sum_{j=1}^n\left[
 \frac{a'(d_j-1)}t+
 L\left(\ell_t((a'+b')/L)-\ell_t(\lambda_j)\right)\right].
\]

For $0<u\le v$, $\ell_t(u)-\ell_t(v)\le\log(v/u)$ since
$(1-e^{-x})/x$ decreases on $x>0$. Thus for every $t>0$,
\[
 \frac{p_t^+-p_t}{n}
 \le\frac{VA M_*}t+2V\log\left(1+\frac{(M_*-1)A}{A+C'}\right)
 \le\frac{V C'}{m^2 t}+\frac{2V}{m^2}.
\]
Here $M_* A/C'\le m^{-2}$ regardless of the absolute scale.
\end{proof}

\subsection{Interpolation over the residue field for disconnected sets}\label{ss:recovery-on-a-disconnected-set-in-the-residue-field}

\sectionopening{In this subsection, following
\cite[Lemma~10.6]{LiuCov}, we apply the Frobenius and Vandermonde
argument of \cite[Lemma~7.14 and \S12.3.2]{E} to the auxiliary
functions of Sections~\ref{lowsec} and~\ref{highsec}, whose
reductions take values in $\F_q$ or $\F_Q$.}

\begin{lemma}\label{upperresbound}
Fix a finite list of elementary systems for integral functions
on $T$, including the systems just constructed for $x_i$.
Assume \eqref{uppertile}, $\bar x_i\in\F_{q_i}$ and that after
reduction $\bar x_i$ has a representation of depth $L_i(P)$
with $L_i(P)\ge v_i s$ for $s\in S_i$.
Let $p_t^+$ denote the normalized supremum for $H$ with
the exact indices of $y_j$ at $VD$, and $D_t$ the sum of
the reference suprema. Set $C_i=\max S_i$ and
$N_i^{\rm val}=\#\{\text{values of }\bar x_i\}$.
For every $t>0$,
\[
 J(T^+)\le p_t^+-D_t+\frac1t\sum_i(N_i^{\rm val}-1)v_i C_i .
\]
\end{lemma}

\begin{proof}
Reduce the original homogeneous components with the exact
indices of the $y_j$ already adjoined. Their coefficients
are integral, since the interpolation matrices do not occur.
Distinct basis indices stay distinct even for values congruent
modulo $\mathfrak a_e$. By Lemma~\ref{simultower},
$J(\bar A)\le H(A)$ for each such component $A$, so the
normalized supremum over the residue field is at most $p_t^+$.

Let $\mathcal I$ index the auxiliary functions. Write $p_J(I)$
for the residue supremum with basis indices for $\bar x_i$,
$i\in I\subseteq\mathcal I$, in addition to the exact indices.
Thus $p_J(\varnothing)\le p_t^+$. Fix $t>0$, assume $p_J(I)$
finite and take $i\notin I$.

\proofstep{Adjoining the powers}
Let $\widetilde p_J(I;i)$ denote the supremum after adjoining the
power occurrence of $\bar x_i$ at $(v_iD,-v_iC_i)$.
For $r=q_i^k$, $k\ge0$, each identity in the representation gives
\[
 \bar x_i=\sum_l u_l\quad\Longrightarrow\quad
 \bar x_i=\bar x_i^r=\sum_l u_l^r
 \qquad\text{in } k_e[\mathbf Y]
\]
at each central index. By \textup{(O4)} and Lemma~\ref{powrules},
\[
 (u;v,b)\ \Longrightarrow\ (u^r;v,rb),\qquad
 v\cdot P+rb=r\big(v\cdot(P/r)+b\big).
\]
Only $\bar x_i$ must be fixed by this Frobenius power. The
indeterminates in the $u_l$ are raised to the same power.

For $R'>C_i$ set $K'=\lfloor\log_{q_i}(R'/s_i)\rfloor$ and take
the depth
\[
 G_{R'}(P)=\max\bigl(\{0\}\cup
       \{q_i^k L_i(P/q_i^k):0\le k\le K'\}\bigr).
\]
The zero depth comes from the central index. If $C_i<s\le R'$,
\eqref{uppertile} gives $s/q_i^k\in S_i$ for some integer $k$.
Since $s_i\le s/q_i^k\le C_i<s$, we have $1\le k\le K'$.
Thus $G_{R'}(P)\ge v_i s$ in this range. In particular,
\[
 -v_i C_i<G_{R'}(0),\qquad
 (v_i(s-C_i)-G_{R'}(P))_+\le v_i s\,\one_{\{s>R'\}} .
\]
Apply Theorem~\ref{powmask} with no new indeterminate, hence with
zero reference value. By \eqref{powabel}, with $u=R'/t$,
\[
 \begin{aligned}
 0\le\widetilde p_J(I;i)-p_J(I)
 &\le v_i\int_{R'}^\infty s g_t(s)\,ds\\
 &=v_i\left(\frac{u}{e^u-1}-\log(1-e^{-u})\right)
 \longrightarrow0\qquad(R'\to\infty).
 \end{aligned}
\]
By Lemma~\ref{powrules} the temporary occurrences used for the
depth do not change either supremum. The left side is independent
of $R'$, so $\widetilde p_J(I;i)=p_J(I)$.

\proofstep{Recovery at fixed old totals}
Let $\xi_1,\ldots,\xi_a$ be the distinct values of $\bar x_i$,
where $a=N_i^{\rm val}\le q_i$. With $0^0=1$ put
\[
 \mathcal V=(\xi_j^r)_{0\le r<a,\,1\le j\le a},\qquad
 \det\mathcal V=\prod_{1\le j<l\le a}(\xi_l-\xi_j)\ne0 .
\]
Fix any nonzero component $B$ of $p_J(I\cup\{i\})$ on $M$ copies.
For $N=kM$ take the old totals of $B$ multiplied by $k$ and a
single new power total $R$ in the system for $\widetilde p_J(I;i)$.
Project the old indices to the prescribed totals in each block
of $M$ copies. At $v_iD$ retain $0\le r_l<a$ for $1\le l\le N$,
without imposing any block totals on the $r_l$.

Call this projected tensor $T_R$, embedded by zero extension in
the common space of power lists. Then
\[
 J(T_R)+kS(B)-Rv_i C_i/t\le Np_J(I),\qquad
 0\le R\le N(a-1).
\]
Every retained list occurs once in the sum over $R$, with
$R=\sum_l r_l$. Applying $(\mathcal V^{-1})^{\otimes N}$ to the
power indices of $\sum_R T_R$ recovers $B^{\otimes k}$.
The map acts as the identity on all other factors at $v_iD$.

Let $\mathcal S$ be the fixed set of positions, including $v_iD$.
The direct sum inequality of Definition~\ref{powgeom} gives
\[
 \begin{aligned}
 kJ(B)&\le\max_R J(T_R)+W(\mathcal S)\log(1+N(a-1)),\\
 \frac{J(B)+S(B)}M
 &\le p_J(I)+\frac{(a-1)v_i C_i}t
       +\frac{W(\mathcal S)}N\log(1+N(a-1)).
 \end{aligned}
\]
Let $k\to\infty$ at fixed $X,t,B$, then take the supremum over
$M,B$. Induction from $I=\varnothing$ yields
\[
 p_J(\mathcal I)\le p_t^+
       +\frac1t\sum_i(N_i^{\rm val}-1)v_i C_i .
\]

\proofstep{The reference terms}
For each system $j$ choose a nonzero reference component $B_j$
on $M_j$ copies. Take a common multiple $N$ of the $M_j$ and
multiply its totals by $N/M_j$. In each system the total degree
of the explicit occurrences, including the pure indeterminate
pieces, equals the extracted degree. Hence each contributing
monomial uses only the indeterminate terms. Imposing the totals
of $B_j$ on each block of $M_j$ copies at its own indices gives
a restriction to
\[
 (T^+)^{\otimes N}\otimes\bigotimes_j B_j^{\otimes N/M_j},
 \qquad
 p_J(\mathcal I)\ge J(T^+)+\sum_j\frac{J(B_j)+S(B_j)}{M_j}.
\]
The reference suprema are unchanged by reduction by \eqref{powdummy}.
Taking the separate suprema gives $J(T^+)+D_t\le p_J(\mathcal I)$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{uppermain}]
For the list of Lemma~\ref{upperlater} write $D_t$ for its
total reference value. For the auxiliary list alone write
$p_t^{\rm aux},D_t^{\rm aux}$ for the full supremum and reference
value. With $L_t^{\rm low}=p_t^{\rm aux}-D_t^{\rm aux}-H(T)$ we have
\[
 p_t-D_t=H(T)+L_t^{\rm low}+\sum_{g=1}^{G_*}B_t^{(g)} .
\]

The depth assertion of Lemma~\ref{upperauxiliary} survives reduction
at $\mathfrak a_e$. The original basis indices remain distinct,
so they still determine $\bar x_i$ at the vertices of $K_i$.
At each center the identity $\bar x_i=(\bar x_i+Y)-Y$ gives the
same depth $T_c$ over $k_e$. Taking the maximum gives $L_i$.

Put $E_t=t^{-1}\sum_i(N_i^{\rm val}-1)v_i C_i$.
Lemmas~\ref{upperresbound} and~\ref{upperexactbound}, the latter
with endpoints $A',C'$, give
\[
 J(T^+)\le p_t^+-D_t+E_t
 \le p_t-D_t+E_t+\frac{nV}{m^2}\left(2+\frac{C'}t\right).
\]
The sum $tE_t$ is finite at fixed \(X\) even without a uniform bound
on \(C_i=\max S_i\). Now let \(t\to\infty\) at this \(X\).
By Lemmas~\ref{upperauxiliary} and~\ref{upperlater},
\[
 J(T^+)-H(T)\le 2Vn/m^2+\limsup_t L_t^{\rm low}
       +\sum_{g=1}^{G_*}\limsup_t B_t^{(g)}
       \le \mathcal B+O(n/A).
\]
Indeed, after subtraction of $\mathcal B$ and division by $n$,
the upper error is bounded by a constant times
\[
 m^{-2}+\eta_{\rm net}\exp\!\big(O((\log m)^{C_0})\big)
 +\frac{m^{2+61\xi}/X+B_1e^{-A/2}+1}{A}
 \ll A^{-1}.
\]
Here $B_1\ll A$, $A\le\sqrt{\log m}$ and $m^{2+61\xi}/X=o(1)$.
The last $1/A$ bounds the sum over all later groups independently
of $M_*,G_*$ and $n$. This proves \eqref{upperineq}.
\end{proof}

\Needspace{9\baselineskip}
\part{Tensor geometry and additive decompositions over finite fields}\label{part:finite}

\section{Reflection of a distinguished tensor index}
\label{refsec}

\sectionopening{In this section, we prove a reflection inequality
for the permutation of one index in tensor powers. This gives the
initial estimate for each digit in the lower bound of
Section~\ref{carrysec}.}

We use the permutation construction of
\cite[Theorem~16.1 and Lemma~16.6]{E}.
The extension in \cite[Lemma 16.8]{E} is constructed for a
prescribed tensor. We construct one extension for all nonzero
tensors with a distinguished index. Diagonal increments in a
Euclidean region of dimension at most three determine the
limiting gradient of the distance to the additional point
as we approach $H_0$ from above. This identifies the
required midpoint.

\subsection{Spectral points and diagonal tensors}\label{ss:spectral-points-and-diagonal-tensors}

\sectionopening{In this subsection, we recall the spectral comparison
theorem and the geometric properties of diagonal tensors.
The inequalities for adjoining a common index will also be used
in Section~\ref{finsec}.}

Let $k$ be any field. We use natural logarithms
in the statements from \cite[\S\S3--4]{TensorGeom}, multiplying
the spectral functionals there by $\log 2$.

Let $B$ be a finite set with $|B|\ge2$. Write $X\le Y$
when local linear maps send $Y$ to $X$. Use $X^n$ for the
tensor power and $lX$ for $l$ copies in a full direct sum
$\oplus_B$, with disjoint blocks at every point. For
$\varnothing\ne A\subseteq B$, let $D_A(l)$ be the diagonal
of size $l$ on $A$ with trivial factors elsewhere. Put
$E_{xy}(l)=D_{\{x,y\}}(l)$ and $D_B(0)=0$. The unit $1$
has one-dimensional spaces and coefficient one.

A spectral point is a map $\varphi$ to $\R_{\ge0}$ satisfying
\[
 \begin{gathered}
 \varphi(XY)=\varphi(X)\varphi(Y),\qquad
 \varphi(X\oplus_B Y)=\varphi(X)+\varphi(Y),\\
 \varphi(0)=0,\qquad\varphi(1)=1,\qquad
 X\le Y\ \Longrightarrow\ \varphi(X)\le\varphi(Y).
 \end{gathered}
\]
Matrix rank across any fixed nontrivial cut is an example.
The displayed conditions are closed and $\varphi(X)$ is
bounded by the tensor rank of $X$. Thus the spectrum is
compact for pointwise convergence.

We use the strict spectral comparison of
\cite[Proposition~3.1]{TensorGeom}, based on
\cite[Lemma~2.2]{Euclidean}. For $X,Y\ne0$ it gives
\begin{equation}\label{refstrict}
 \varphi(X)<\varphi(Y)\ \text{for every spectral point}
 \quad\Longrightarrow\quad
 \exists C\in\Z_{\ge1}\ \forall l\ge1,\quad X^l\le CY^l .
\end{equation}
Here $C$ can depend on $X,Y$. For the general asymptotic
spectrum theorem see Strassen~\cite{Strassen} and
\cite[Definitions 2.4 and 3.1, Theorem 3.22]{WZ}.
We work modulo mutual restriction, with zero neutral for sums
and absorbing for products. Local inclusions and projections
identify $X\oplus_B0$ with $X$ even for a zero block of positive
dimension. For $X\ne0$,
\[
 1\le X\le D_B(\operatorname{rank} X),\qquad
 D_B(r)\le D_B(s)\ \Longleftrightarrow\ r\le s .
\]
These follow from selection of a nonzero entry, rank decomposition
and matrix rank across a nontrivial cut.

For $f=a\log\varphi$, $a>0$, set $f(0)=-\infty$,
$e^{-\infty}=0$ and put
\[
 \delta(A)=f(D_A(2))/\log2,\quad
 \delta(X\mid A)=\delta(A\cup X)-\delta(A),\quad
 d(x,y)=\delta(\{x,y\}).
\]
We abbreviate singletons by their points and unions by commas.
Since $D_B(2)=1\oplus_B1$, we have $\delta(B)=a$. More generally,
\[
 2^j\le l^n<2^{j+1}
 \quad\Longrightarrow\quad
 j f(D_A(2))\le n f(D_A(l))\le(j+1)f(D_A(2)).
\]
Thus $f(D_A(l))=\delta(A)\log l$ after dividing by $n$
and letting $n\to\infty$. Pairwise restrictions and equality
of incident indices in a spanning tree $\mathcal T$ on $A$ give
\[
       \operatorname{diam} A\le\delta(A)
                      \le\sum_{\{x,y\}\in\mathcal T}d(x,y).
\]

Adjoin trivial factors on $B\setminus A$ to evaluate tensors on
$A$. Put $e=\delta(A)$. For $e=0$, comparison with a diagonal
of size equal to the tensor rank gives $f(X)=0$ for $X\ne0$.
For $e>0$ it remains to prove that $\exp(f/e)$ on $A$
is additive under $\oplus_A$.

In $(X\oplus_A Y)^n$, local permutations put all terms of type
$j$ into one block $D_A(\binom nj)X^jY^{n-j}$. Each block is
a restriction of the whole. Conversely the sum of the blocks
is a restriction of their full direct sum on $B$. Thus for
$X,Y\ne0$,
\[
 0\le nf(X\oplus_A Y)-
 \max_{0\le j\le n}\left(e\log\binom nj+jf(X)+(n-j)f(Y)\right)
 \le a\log(n+1).
\]
After division by $e$ and exponentiation, that maximum
is the largest term in
$(\exp(f(X)/e)+\exp(f(Y)/e))^n$. Its ratio to the sum
is between $1/(n+1)$ and $1$. Taking $n$-th roots proves
additivity in the limit. Zero summands may be omitted.

The tree bounds for triples give the triangle inequality for
$d$. To move an index of dimension $q_i$ from $x_i$ to $y_i\ne x_i$,
contract it against $E_{x_i y_i}(q_i)$ at $x_i$. Moving in
both directions gives, for $T\ne0$,
\[
  |f(T;\mathbf x)-f(T;\mathbf y)|
              \le \sum_i d(x_i,y_i)\log q_i .
\]
Thus identifying points at distance zero preserves all values.

\begin{definition}[Spectral space]\label{refspace}
Following \cite[\S3.2]{TensorGeom}, a spectral space over $k$
is a metric space $(M,d)$ with values $f(T;\mathbf x)$ for
every finite placement of tensor indices in $M$. We group
indices at coincident points. Inserting trivial factors
preserves the values. We require $f(0)=-\infty$ and value zero
for nonzero tensors at a single point. For finite nonempty
$A\subseteq M$ put
\[
 \delta(A)=\frac{f(D_A(2))}{\log 2}.
\]
We require $\delta(\{x,y\})=d(x,y)$. For each $A$ of
positive diameter we require $\delta(A)>0$ and one spectral
point $\varphi_A$ on $A$ such that
\[
            f(T)=\delta(A)\log\varphi_A(T)
                 \qquad(0\ne T\text{ on }A).
\]
A spectral extension is an isometric embedding preserving
every placed tensor value.
\end{definition}

The preceding argument gives a spectral space on the metric
quotient of $B$. By \cite[Proposition~3.3]{TensorGeom}, every
spectral space has a complete geodesic spectral extension.
The same proposition gives stability under positive rescaling
of distances and values, completion and pointed metric
ultralimits, with simultaneous limits on all placed tensors.
By \cite[Theorem~3.4]{TensorGeom}, every complete geodesic
spectral space is CAT$(0)$.
See also \cite[\S2.3, Corollary~3.4 and Theorem~4.3]{Euclidean}.

Comparing with the Euclidean triangle at the point
$m_t=[x,y]_t$ a fraction $t$ of the way along the geodesic gives
\[
 d(z,m_t)^2\le (1-t)d(z,x)^2+t d(z,y)^2
                                      -t(1-t)d(x,y)^2 .
\]
For $T\ne0$ and a common $0\le t\le1$,
\cite[Lemma~3.2]{TensorGeom} gives joint convexity
\begin{equation}\label{refjoint}
 f\big(T;([x_i,y_i]_t)_i\big)
 \le (1-t)f(T;\mathbf x)+t f(T;\mathbf y).
\end{equation}

For any nonempty finite $A$ in an isometrically embedded
convex region of $\R^D$, \cite[Theorem~4.2]{TensorGeom} gives
\begin{equation}\label{refwidth}
        \delta(A)=\sqrt{2\pi}\,\E\max_{x\in A}G\cdot x,
                   \qquad G\sim N(0,I_D).
\end{equation}
This extends the flat formula of \cite[Theorem~5.3]{Euclidean}.
For the convex-region argument see also the proof of
\cite[Lemma~2.2, pp.~8--9]{HC}. For $D=2$, polar integration
gives $\delta(A)=W(A)$.

Let $X\ne0$ be a tensor over $k$ on a finite set $B$ in a spectral
space. For $\varnothing\ne A\subseteq B$ suppose
\[
 V_b=\bigoplus_{i=1}^l V_{b,i}\quad(b\in A),\qquad
 X=\sum_{i=1}^l X_i,\qquad
 X_i\in\bigotimes_{b\in A}V_{b,i}\otimes
             \bigotimes_{b\in B\setminus A}V_b .
\]
The blocks may share all spaces outside $A$. For a finite set $C$ put
\[
 X^+_C=\sum_i X_i\otimes\bigotimes_{c\in C}e_i(c).
\]
For every probability vector $p$ on the nonzero blocks,
\cite[Corollary~4.1, (4.1)--(4.2)]{TensorGeom} gives
\begin{equation}\label{refcopy}
 \begin{aligned}
 f(X^+_C)&\le f(X)+\delta(C\mid A)\log l,\\
 f(X)&\ge\delta(A)\mathsf h(p)+\sum_{i:p_i>0} p_i f(X_i),
        \qquad \mathsf h(p)=-\sum_i p_i\log p_i .
 \end{aligned}
\end{equation}
We take $0\log0=0$. For a single new point see also
\cite[Proposition~5.2]{Euclidean} and \cite[Lemma~6.1]{E}.

Iteration telescopes the width increments. At a point where
$i$ is already specified, the diagonal map
$e_i\mapsto e_i\otimes e_i$ is local.
For a related interpolation argument for trilinear forms over
sufficiently large fields, see L\"u~\cite[Proposition~2.1]{Lu}.

Apply the first inequality of \eqref{refcopy} to $D_{A'}(2)$
with common index on $\varnothing\ne A\subseteq A'$. Then
\[
 \delta(A'\cup C)\log 2
 \le \big(\delta(A')+\delta(C\mid A)\big)\log 2,
 \qquad \delta(C\mid A')\le\delta(C\mid A).
\]
Convexity in the additional index and contraction against
the all-ones covector give $\delta(A,m)=\delta(A)$ for a
point $m$ on a geodesic segment with endpoints in $A$.
Iterate to obtain the equality throughout the planar convex
hull. We adjoin the actual basis vector at each point where
we use the common index.

\begin{lemma}\label{refplane}
Let $Q$ be a geometric functional over $k$ as in
Definition~\ref{powgeom}. For every finite planar $B$ with
$W(B)>0$ the map
\[
                  \varphi_{Q,B}(T)=\exp\big(Q(T)/W(B)\big)
\]
is a spectral point. Thus $Q$ gives a spectral space on the
whole plane with its Euclidean metric. In the base-two
convention of \cite[Appendix~A]{TensorGeom}, $Q/\log 2$
is an ordinary spectral system on $\R^2$. This applies to
both $H$ and $J$ of Lemma~\ref{simultower} and to their
restrictions to subfields.
\end{lemma}
\begin{proof}
Write $W=W(B)>0$ and $\varphi=\varphi_{Q,B}$. Since
$Q(0)=-\infty$ and $Q(1)=0$, $\varphi$ fixes zero and one.
The product, restriction and full direct sum rules give
\[
 \begin{aligned}
 \varphi(XY)&=\varphi(X)\varphi(Y),&
 X\le Y&\ \Longrightarrow\ \varphi(X)\le\varphi(Y),\\
 \varphi(X\oplus_B Y)&=e^{Q(X)/W}+e^{Q(Y)/W},&
 Q(D_B(2))&=W\log 2 .
 \end{aligned}
\]
In particular $\delta(B)=W(B)$, and two-point widths equal
Euclidean distances. At a single point every nonzero tensor
is mutually reducible to the unit by local linear maps.
The values agree under insertion of trivial factors. Hence
Definition~\ref{refspace} holds and
$Q/\log 2=W(B)\log_2\varphi$ on $B$.

Lemma~\ref{powreduce} gives the geometric rules for the
residue functional in the tangent limit. In particular the
direct sum there has width $sW(B)$ before division by $s$.
The rules pass to the pointwise limits in
Lemma~\ref{simultower}, since each finite list of tensors
and local maps is defined at every sufficiently large level.
They persist on restriction of the coefficients to a subfield.
\end{proof}

In particular \eqref{refcopy} holds for $H$ and $J$, also
when $A$ is a singleton, as used in Lemma~\ref{finbounds}.

\subsection{Permutations in a tensor power}\label{ss:permutations-in-a-tensor-power}

\sectionopening{In this subsection, we specialize the permutation limit
of \cite[Lemma~16.6]{E} to a single additional index. We will apply
this result to the geometric functional over the residue field
of Section~\ref{simulsec}.}

For the rest of this section fix a finite field $k$ and a
planar geometric functional $J$ over $k$, for example the
restriction of the second functional of Lemma~\ref{simultower}
to $\F_q$. Let $V=(-1,1)$, $H_0=(-1,0)$ and $e_1=(1,0)$.
Let $S$ be a finite subset of the closed lower half-plane
containing $H_0,H_0\pm e_1/2$. For a finite set
$B\supseteq S\cup\{V\}$ put $I=B\sqcup\{v\}$, where
$v$ is an additional formal point.

For a tensor $U$ on $I$, permute only the $v$-indices of $U^n$
by $\pi$, with action $(\pi c)_h=c_{\pi^{-1}(h)}$. Write
$P^v_\pi U^n$ for the result with those indices placed in a
separate factor at $V$. On $B$ put
\[
 T_n(U)=\sum_{\pi\in\mathfrak S_n}
       \left(\bigotimes_{x\in S}e_\pi(x)\right)\otimes P^v_\pi U^n,
\]
where $e_\pi(x)$ is the basis vector at $x$.
Since $S\ne\varnothing$, projection onto one permutation gives
$U\ne0\Rightarrow T_n(U)\ne0$. For $U\ne0$ set
\[
 T_0(U)=1,\qquad t_0(U)=0,\qquad
 t_n(U)=J(T_n(U))-W(S)\log(n!).
\]

Translate by $-H_0$. The set $S-H_0$ lies in the closed lower
half-plane, contains $O$ and has positive diameter. Place $B-H_0$
in the first plane of \cite[Lemma~16.6]{E} and only the extra
index at $V-H_0=(0,1)$ in the second. The shared points are
$S-H_0$. Translation invariance gives precisely the above $t_n$.
The permutation and restriction arguments of that lemma apply
over any finite field. Thus
\[
 t(U)=\lim_{n\to\infty}t_n(U)/n=\sup_{n\ge1}t_n(U)/n<\infty .
\]
In particular $t(1)=0$ since $T_n(1)=D_S(n!)$.
The function $t$ is monotone under restriction and subadditive
under tensor products. For nonzero $X$ on $B$ and $Z$ on
$S\cup\{v\}$ the equality cases give
\[
 t(UXZ)=t(U)+J(X)+J(Z\text{ with }v\text{ at }V).
\]

\subsection{The full direct sum identity}\label{ss:the-full-direct-sum-identity}

\sectionopening{In this subsection, we apply the direct sum formula
of Section~\ref{powmasksec} to determine the constant $a$ for which
$\Phi(U)=\exp(t(U)/a)$, extended by $\Phi(0)=0$, is additive
on full direct sums.}

Put $b=W(B)$, $a=b+W(S,V)-W(S)$, where
$W(S,V)=W(S\cup\{V\})$, and set
\[
 \Phi(U)=e^{t(U)/a}\quad(U\ne0),\qquad \Phi(0)=0.
\]
We have $a\ge b>0$ and $\Phi(1)=1$. Since $t$ is monotone
and subadditive under tensor products, $\Phi$ is monotone
and submultiplicative.

\begin{lemma}\label{refsum}
For full direct sums on $I$,
\[
              \Phi(U\oplus_I X)=\Phi(U)+\Phi(X).
\]
\end{lemma}
\begin{proof}
Delete any zero summand by restriction and inclusion of its
unused local subspaces. For $U,X\ne0$, in $T_n(U\oplus_I X)$
let $c$ be the common binary sequence of block indices on the
original points and $d=\pi c$ its copy on the additional
factor at $V$. Index $U$ by $1$ and $X$ by $0$. Then
\[
              j:=\sum_{h=1}^n c_h=\sum_{h=1}^n d_h .
\]
At $V$ project away the pairs with unequal counts. They
have zero coefficients, so inclusion recovers the tensor.
Grouping by $j$ gives a full direct sum on $B$.

Order the positions on the original factors by $c$ and those
on the additional factor at $V$ by $d$, preserving order
within each block. The two orders at $V$ refer to separate
factors. At each point with the permutation index, the
bijection
\[
 (c,\pi)\ \longleftrightarrow\ (c,d,\pi_U,\pi_X),\qquad
 (\pi_U,\pi_X)\in\mathfrak S_j\times\mathfrak S_{n-j},
\]
uses the induced permutations of the two ordered blocks.
At fixed $j$ the four entries on the right vary independently.

With $M_j=\binom nj$ the summand is therefore locally
equivalent to
\[
              D_B(M_j)D_{S,V}(M_j)T_j(U)T_{n-j}(X).
\]

Both sequences are retained as indices, so the equivalence
introduces no scalar multiplicity in $k$. The normalized
value of the block is
\[
 \begin{aligned}
 &t_j(U)+t_{n-j}(X)+(b+W(S,V))\log M_j
                            -W(S)\log\frac{n!}{j!(n-j)!}\\
 &\qquad =t_j(U)+t_{n-j}(X)+a\log M_j .
 \end{aligned}
\]
The direct sum on $B$ has scale $b$. Hence
\[
 e^{t_n(U\oplus_I X)/b}
   =\sum_{j=0}^n M_j^{a/b} e^{(t_j(U)+t_{n-j}(X))/b}.
\]

For fixed $U$, the error $|t_j(U)-jt(U)|$ is bounded on each
initial segment and at most $\epsilon j$ beyond a sufficiently
large initial segment. Thus $t_j(U)=jt(U)+o(n)$ uniformly
for $0\le j\le n$, and likewise for $X$. Put
$u_j=M_j\Phi(U)^j\Phi(X)^{n-j}$ and $p=a/b\ge1$. Then
\[
 \begin{aligned}
 e^{t_n(U\oplus_I X)/a}&=e^{o(n)}\|(u_j)_{j=0}^n\|_p,\\
 \frac{(\Phi(U)+\Phi(X))^n}{n+1}
       &\le\|(u_j)_{j=0}^n\|_p
                \le(\Phi(U)+\Phi(X))^n .
 \end{aligned}
\]
The second line uses the binomial formula and comparison with
the $\ell^1$ norm. Taking $n$-th roots gives the assertion.
\end{proof}

\subsection{A common spectral extension}\label{ss:a-common-spectral-extension}

\sectionopening{In this subsection, we extend the planar functional
with prescribed values on two families of tensors. The position
of the additional point gives the reflection inequality for the
permutations of Section~\ref{packsec}.}

The next lemma is the existence assertion of Bug\'ar and Vrana
\cite[Corollary~3.24, (73)]{BV}. On $I=B\sqcup\{v\}$ the
corresponding data are
\[
 S_0=\mathcal R,\qquad g=\Phi,\qquad
 Q(X)=\max\{r\in\Z_{\ge0}:D_I(r)\le X\},\qquad Q(0)=0 .
\]
Here $D_I(0)=0$ and rank across a nontrivial cut bounds
the maximum. Direct sums and products of restrictions
give superadditivity and supermultiplicativity of $Q$.
It is monotone and fixes zero and one. Additivity gives
$\Phi(D_I(r))=r$. As $D_I(r)Y$ is a full direct sum
of $r$ copies of $Y$,
\[
 \Phi(XY)\ge\Phi(D_I(Q(X))Y)=Q(X)\Phi(Y).
\]
In the notation of that corollary take $\mathcal F=\{Q\}$.
For $X\ne0$ the bounds $1\le X\le D_I(\operatorname{rank}X)$
give the Archimedean condition. We include a direct proof for
this semiring using only \eqref{refstrict} and compactness.

\begin{lemma}\label{refcommon}
Suppose $\Phi$ is monotone, additive for full direct sums
and submultiplicative, and fixes zero and one.
If $\Phi$ is multiplicative on a unital subsemiring
$\mathcal R$, there is a spectral point satisfying
\[
             \varphi\le\Phi,\qquad
             \varphi|_{\mathcal R}=\Phi|_{\mathcal R}.
\]
\end{lemma}
\begin{proof}
Impose finitely many bounds
$\varphi(U_i)\le\Phi(U_i)$ for $U_i\ne0$ and
$\varphi(X_j)\ge\Phi(X_j)$ for $0\ne X_j\in\mathcal R$.
Include the $X_j$ among the $U_i$.
With the empty product equal to one, set
\[
 D=\prod_j X_j,\qquad
 \mathcal N=(DU_i)_i\ \sqcup\
                       \left(\prod_{l\ne j}X_l\right)_j .
\]
A failed upper or lower bound gives, respectively,
\[
 \begin{aligned}
 N=DU_i:\quad
  \frac{\varphi(N)}{\varphi(D)}
    &=\varphi(U_i)>\Phi(U_i)\ge\frac{\Phi(N)}{\Phi(D)},\\
 N=\prod_{l\ne j}X_l:\quad
  \frac{\varphi(N)}{\varphi(D)}
    &=\frac1{\varphi(X_j)}>\frac1{\Phi(X_j)}
                                  =\frac{\Phi(N)}{\Phi(D)}.
 \end{aligned}
\]
Use submultiplicativity in the first line and multiplicativity
on $\mathcal R$ in the second.

The denominators are positive
since every nonzero tensor restricts to the unit. If the
finite system has no solution, compactness and continuity give
\[
 \min_\varphi\max_{N\in\mathcal N}
       \frac{\varphi(N)\Phi(D)}{\varphi(D)\Phi(N)}
       \ge e^\epsilon>1.
\]

Choose an integer $K>2|\mathcal N|$ and take
$L\ge\max(\Phi(D),\max_{N\in\mathcal N}\Phi(N))$.
For $m\ge1$ form the integer multiples
\[
 A_m=K\lceil(L/\Phi(D))^m\rceil D^m,\qquad
 B_m=\bigoplus_{N\in\mathcal N}
                         \lceil(L/\Phi(N))^m\rceil N^m .
\]
The maximizing numerator at each $\varphi$, the bounds
$u\le\lceil u\rceil\le2u$ for $u\ge1$ and
$\Phi(N^m)\le\Phi(N)^m$ give
\[
 \begin{aligned}
 e^{m\epsilon}(L\varphi(D)/\Phi(D))^m
     &\le\varphi(B_m),\\
 \varphi(A_m)&\le 2K(L\varphi(D)/\Phi(D))^m,\\
 \Phi(B_m)&\le 2|\mathcal N|L^m .
 \end{aligned}
\]

Fix $m$ with $e^{m\epsilon}>2K$. Then
$\varphi(A_m)<\varphi(B_m)$ at every spectral point.
By \eqref{refstrict}, $A_m^l\le CB_m^l$ for a single $C$
independent of $l$.
Since $A_m\in\mathcal R$ and $\Phi(A_m)\ge KL^m$,
\[
 (KL^m)^l\le\Phi(A_m^l)\le C\Phi(B_m)^l
                             \le C(2|\mathcal N|L^m)^l.
\]
Taking $l$-th roots gives
\[
 K\le 2|\mathcal N|C^{1/l}\longrightarrow 2|\mathcal N|<K .
\]
Thus every finite system has a solution. The inequalities define
closed subsets of the compact spectrum, so they have a common solution.
\end{proof}

\begin{theorem}[Reflection of the permuted index]\label{refdirect}
Let $S$ be a finite subset of the closed lower half-plane
containing $H_0=(-1,0)$ and $H_0\pm e_1/2$, where
$e_1=(1,0)$. Put $V'=(-1,-1)$. There is a single geodesic spectral extension $J^\sharp$
of the plane containing $v$ with $H_0=[V,v]_{1/2}$ such that
for every nonzero tensor $U$ on finitely many planar points and $v$,
\[
 t(U)\ge J^\sharp(U)\ge J(U\text{ with }v\text{ at }V').
\]
\end{theorem}

\begin{proof}
For one prescribed $U$, \cite[Lemma~16.8]{E} in the translated
coordinates above gives $d(V,v)=2$, hence the midpoint $H_0$.
For the simultaneous assertion we first construct $J^\sharp$
independently of $U$, then locate the midpoint by diagonal increments.
For finite $B\supseteq S\cup\{V\}$ let $\mathcal R$ be the
unital subsemiring generated by tensors on $B$ and tensors
on $S\cup\{v\}$, extended by trivial factors on $I$.
For nonzero $X,Z$ on the respective sets the identities
for $t$ give
\[
            t(XZ)=J(X)+J(Z\text{ with }v\text{ at }V).
\]
Products stay in each family, so $\Phi$ is multiplicative
on products of generators. Distribute products over full
sums and apply Lemma~\ref{refsum} to obtain multiplicativity
on $\mathcal R$.

By Lemma~\ref{refcommon} there is a spectral functional
$J_B=a\log\varphi\le t$ with equality on both generator
families. Its diagonal function $\delta_B$ is $W$ on $B$
and is $W$ on $S\cup\{v\}$ with $v$ placed at $V$. Thus
\[
 \delta_B(v\mid B)=a-b=W(S,V)-W(S)=\delta_B(v\mid S)=:c_0>0 .
\]
Indeed $V$ lies above the convex hull of $S$, so the
support function increases on an open arc. In applying
\eqref{refcopy} on the metric quotient, coincident copies of a
diagonal index are equivalent to a single copy by the linear map
$e_i\mapsto e_i^{\otimes h}$ and a left inverse. In fact $c_0>0$
already excludes coincidence of $v$ with any point of $B$. For
$S\subseteq A\subseteq B$, decreasing increments give
\[
              c_0\le\delta_B(v\mid A)\le c_0.
\]

Take an ultrafilter containing every tail of these finite sets
ordered by inclusion. For fixed $B_0\supseteq S\cup\{V\}$
and every $B\supseteq B_0$,
\[
                  \delta_B(B_0,v)=W(B_0)+c_0>0 .
\]
Write $s_{B_0}=W(B_0)+c_0$. By compactness of the spectrum
on $B_0,v$ and the restriction to subsets proved above,
for $U\ne0$ on this set we may take
\[
 \varphi_{B_0}(U)=\lim_{\mathcal U}\exp\bigl(J_B(U)/s_{B_0}\bigr),
 \qquad
 J^\sharp(U)=s_{B_0}\log\varphi_{B_0}(U)
           =\lim_{\mathcal U}J_B(U),
\]
where $\mathcal U$ denotes the chosen ultrafilter.
The exponentials lie in $[1,\operatorname{rank} U]$, so the
logarithm commutes with the limit. Put $\varphi_{B_0}(0)=0$.

For $B_0\subseteq B_1$, adjoining trivial factors on
$B_1\setminus B_0$ preserves $J_B(U)$ for each $B\supseteq B_1$
and also preserves $t(U)$. Hence the unnormalized values
$J^\sharp$ agree for nested sets and give a single extension
$J^\sharp\le t$ on the plane with $v$ adjoined.
Equality holds on both generator families. In particular
the plane embeds isometrically.

Every finite placement is contained in some $B_0\cup\{v\}$.
Restriction to subsets as in Section~\ref{refsec} gives the
spectral rule on each subplacement of positive diameter.
Thus the metric quotient satisfies Definition~\ref{refspace}.
Pass to a complete geodesic spectral extension by
\cite[Proposition~3.3]{TensorGeom}, retaining every value of
$J^\sharp$. On the original plane we have
\begin{equation*}\tag{R}\label{reflectconst}
 \delta(v\mid S,X)=c_0\quad(X\text{ a finite set}),
 \qquad \rho(x):=d(x,v)\ge c_0\quad(x\text{ a point}).
\end{equation*}
Here a diagonal at a singleton is a nonzero local vector,
so $\delta(\{x\})=0$. Then decreasing increments give
$\rho(x)=\delta(v\mid x)\ge\delta(v\mid S,x)=c_0$.

\smallskip
\noindent\emph{Distances in a tangent space.}
Let $A$ be a differentiability point of $\rho$ in the open
upper half-plane. These points are dense. The triangle
inequality gives $|\rho(x)-\rho(y)|\le|x-y|$. Squared
distance comparison on the plane gives
\[
 \begin{aligned}
 \rho((1-t)x+ty)^2
 &\le (1-t)\rho(x)^2+t\rho(y)^2-t(1-t)|x-y|^2\\
 &\le ((1-t)\rho(x)+t\rho(y))^2
 \qquad(0\le t\le1),
 \end{aligned}
\]
so $\rho$ is convex. On any closed disc of radius $r_0$
and center $A_0$ in the upper half-plane,
$\rho(x)-K|x-A_0|^2$ has an interior maximum $P$ when
$K>1/r_0$, since the boundary value is at most
$\rho(A_0)+r_0-Kr_0^2<\rho(A_0)$. For small $h$,
maximality and convexity give
\[
 \begin{aligned}
 -K|h|^2
 &\le \rho(P+h)-\rho(P)-2K(P-A_0)\cdot h
 \le K|h|^2 .
 \end{aligned}
\]
The upper bound is maximality and the lower bound follows
from the same bound at $-h$ and
$\rho(P+h)+\rho(P-h)\ge2\rho(P)$. Thus $\rho$ is
differentiable at $P$.

Write $r=\rho(A)>0$ and $g=\nabla\rho(A)$, with $|g|\le1$.
Take a pointed ultralimit at $A$, scaling distances and
spectral values by $1/e$ along $e\downarrow0$. By
\cite[Proposition~3.3]{TensorGeom} this is a spectral space.
For any fixed finite list with $d(A,x_{i,e})=O(e)$ its
diagonal value is
\[
 \delta\big(\{[x_{i,e}]_{\mathcal V}\}_i\big)
   =\lim_{\mathcal V} e^{-1}\delta\big(\{x_{i,e}\}_i\big),
\]
where $\mathcal V$ is the ultrafilter in $e$. At a point
of multiplicity $h$ the copies of the common index are equivalent
to one copy by $e_j\mapsto e_j^{\otimes h}$ and its left inverse.

Geodesics and the squared distance inequality pass to the limit by
taking the same fraction of each segment. The points
$A+eu$ represent a Euclidean plane with origin $A$. Put
$Z_e=[A,v]_e$ and let $z$ be its limit point. Since
$d(A,Z_e)=er$, we have $d(z,0)=r$.
For each fixed $u$,
$\rho(A+eu)^2=r^2+2er\,g\cdot u+o(e)$. Squared distance
comparison on $[A,v]$ followed by division by $e^2$ gives
\[
 \begin{aligned}
 d(A+eu,Z_e)^2
    &\le (1-e)e^2|u|^2+e\rho(A+eu)^2-e(1-e)r^2,\\
 d(z,u)^2&\le |u|^2+2rg\cdot u+r^2=|\widehat z-(u,0)|^2,\\
 \widehat z&=r(-g_x,-g_y,\sqrt{1-|g|^2})\in\R^3 .
 \end{aligned}
\]

For each point $y$ of the limit space,
$u\mapsto d(y,u)^2-|u|^2$ is convex on the plane. The
correction term in squared distance comparison cancels
the correction term for the squared Euclidean norm.
Since $|\widehat z-(u,0)|^2-|u|^2$ is affine, the function
\[
           u\longmapsto d(z,u)^2-|\widehat z-(u,0)|^2
\]
is convex and bounded above by zero on the whole plane.
It is constant by restriction to lines and equals zero
at the origin.

If $\widehat z=(u,0)$ then $d(z,u)=0$. Otherwise take
\[
 y=[p,z]_t,\qquad \widehat y=(1-t)(p,0)+t\widehat z,
 \qquad p\in\R^2,\quad 0\le t\le1 .
\]
For $u$ in the plane, comparison on $[p,z]$ gives
\[
 \begin{aligned}
 d(y,u)^2&\le (1-t)|p-u|^2+t|\widehat z-(u,0)|^2
                          -t(1-t)|\widehat z-(p,0)|^2\\
         &=|\widehat y-(u,0)|^2 .
 \end{aligned}
\]
The difference is convex and bounded above by zero on the
plane, with equality at $p$. Hence $d(y,u)=|\widehat y-(u,0)|$
for all $u$. For $y'=[p',z]_{t'}$ with representative
$\widehat y'$, we also have
\[
 d(y,p')=|\widehat y-(p',0)|,\qquad
 d(y,z)=(1-t)d(p,z)=|\widehat y-\widehat z|.
\]

Comparison on $[p',z]$ then gives
$d(y,y')\le|\widehat y-\widehat y'|$. For unequal heights,
the line between the representatives meets the base plane
at $(u,0)$ outside the open segment, and
\[
 d(y,y')\ge|d(y,u)-d(y',u)|=|\widehat y-\widehat y'|.
\]
For equal heights vary $t'$ and pass to the limit.
Thus the convex hull of the plane and $\widehat z$ embeds
isometrically, as required for the Gaussian diagonal formula.

\smallskip
\noindent\emph{The vertical component.}
We use the thin triangle of \cite[\S16.2]{E} in this tangent
space. Take $p_1=(1/2,\epsilon)$ with $\epsilon>0$ so small
that $2\epsilon\max_{s\in S}|A_x-s_x|< A_y$. Put
$B_1=A+ee_1$ and $C_1=A+ep_1$.

For a direction $(u,w)$, the projection of $C_1$ exceeds
both projections of $A,B_1$ only if
$\epsilon w>|u|/2$, in particular $w>0$. Then
\[
              (u,w)\cdot(A-s)
                 \ge w A_y-|u|\,|A_x-s_x|>0
                              \qquad(s\in S).
\]
Thus the support increment of $C_1$ over $\{A,B_1\}$
equals its support increment over $\{A,B_1\}\cup S$
in every direction. Integrating gives the first equality in
\[
 \begin{aligned}
 \delta(C_1\mid A,B_1)
 &=\delta(C_1\mid A,B_1,S)\\
 &=\delta(C_1\mid A,B_1,S,v,Z_e)\\
 &\le\delta(C_1\mid A,B_1,Z_e)
 \le\delta(C_1\mid A,B_1).
 \end{aligned}
\]

For the second equality, \eqref{reflectconst} gives
the same increment by $v$ with or without $C_1$.
Once $A,v$ are present, adjoining $Z_e\in[A,v]$ preserves
both diagonal values. The two inequalities are decreasing
increments. Thus the first and penultimate expressions
coincide. The points $A,B_1,C_1,Z_e$ are within $O(e)$
of $A$. Division by $e$ and passage to the pointed limit give
\[
           \delta(p_1\mid 0,e_1,z)=\delta(p_1\mid 0,e_1).
\]

Apply \eqref{refwidth} with $D=3$ in the isometrically
embedded convex region above.
For $G\sim N(0,I_3)$ put $h=\max(0,G\cdot e_1)$, with
planar vectors embedded at height zero. The two increments
are the normalized integrals of
$(G\cdot p_1-\max(h,G\cdot\widehat z))_+$ and
$(G\cdot p_1-h)_+$. Their difference in the opposite order is
\[
       \sqrt{2\pi}\,\E\min\{(G\cdot p_1-h)_+,
                           (G\cdot\widehat z-h)_+\}=0 .
\]
Continuity, nonnegativity and full Gaussian support imply
that the minimum vanishes everywhere. At $G=(0,1,t)$
we obtain
\[
 \min\{\epsilon,r(-g_y+t\sqrt{1-|g|^2})_+\}=0
             \quad(t\in\R)
 \quad\Longrightarrow\quad |g|=1,\qquad g_y\ge0.
\]
Finally $X\mapsto \rho(X)^2-|X|^2$ is convex by squared
distance comparison. Its tangent at $A$ gives
\[
      \rho(X)^2\ge r^2+|X-A|^2+2r g\cdot(X-A).
\]

Take $A\to H_0$ through differentiability points from above,
passing to a subsequence with $g\to\gamma$. Agreement with
the placement at $V$ on $S\cup\{v\}$ gives
$\rho(H_0)=1$ and $\rho(H_0\pm e_1/2)^2=5/4$. At
$X=H_0\pm e_1/2$ the tangent inequalities give
\[
 \frac54\ge1+\frac14\pm\gamma_x
 \quad\Longrightarrow\quad
 \gamma_x=0,\qquad\gamma=(0,1),
\]
using $|\gamma|=1$ and $\gamma_y\ge0$. At $X=V$ the same
inequality gives $\rho(V)^2\ge1+1+2=4$. Since
$d(V,H_0)+d(H_0,v)=2$, we have $d(V,v)=2$ and
$H_0=[V,v]_{1/2}$.

Let $X$ list the planar points of $U$. Apply \eqref{refjoint}
in the extension to the all-$V$ placement, of value zero,
and $(X,v)$. Their midpoint lies in the original plane. Thus
\[
 t(U)\ge J^\sharp(U;X,v)
      \ge2J(U;(V+X)/2,H_0)=J(U;X,V').
\]
The last equality uses translation invariance (Lemma~\ref{powreduce}) and homogeneity
under $x\mapsto 2x-V$, which sends $(V+X)/2$ to $X$ and
$H_0$ to $V'$.
\end{proof}

\subsection{The diagonal tensor for the digits}\label{ss:the-diagonal-tensor-for-the-digits}

\sectionopening{In this subsection, we apply the reflection inequality
to a diagonal tensor. We express the leading constant in the lower
bound as the angular integral used in Section~\ref{filtsec}.}

For $w>T\ge3$ put
\[
 O=(0,0),\quad L=(-w,0),\quad C=(-wT,-w),\quad Z=(w,w),
 \qquad K_1=\operatorname{conv}\{O,L,C,Z\}.
\]
Include $O$ in $S$. Take the product of two diagonal tensors
with coefficient one and independent indices $Y\in k^n$ at
the vertices of $K_1$ and $\pi\in\mathfrak S_n$ at the points
of $S$. Write $C_n$ for the increment in $J$ on adjoining
$\pi Y$ at $V$, and put $q=|k|$.

\begin{proposition}\label{refseed}
One has
\[
 \lim_n\frac{C_n}{n\log q}\ge
 \frac{\sqrt2+\sqrt{(wT-1)^2+(w-1)^2}-w\sqrt{T^2+1}}2
 \ge\frac12\left(\sqrt2-\frac{T+1}{\sqrt{T^2+1}}\right).
\]
\end{proposition}
\begin{proof}
Take $U=D_{K_1,v}(q)$, with a polygon in the subscript
denoting its vertices. Use $B$ containing all planar points
of the construction. Then $T_n(U)$ consists of the two
diagonals and the additional index $\pi Y$ at $V$. Hence
\[
 \begin{aligned}
 J(T_n(U))&=nW(K_1)\log q+W(S)\log(n!)+C_n,\\
 \lim_n\frac{C_n}{n\log q}
      &=\frac{t(U)}{\log q}-W(K_1)
        \ge W(K_1\vee\{V'\})-W(K_1).
 \end{aligned}
\]
Use existence of $t(U)$ and Theorem~\ref{refdirect}, with
$V'=(-1,-1)$ and $\vee$ denoting the convex hull of the union.

The identities $L=(C+Z)/(T-1)$ and $2/(T-1)\le1$
give $K_1=\operatorname{conv}\{C,O,Z\}$. Since $O\in[V',Z]$,
the enlarged hull is $\operatorname{conv}\{C,V',Z\}$.
The difference of half-perimeters is
$(\sqrt2+|C-V'|-|C|)/2$. The first inequality follows
by inserting the coordinates in this expression. For the
second, project $C-V'$ onto $C/|C|$ to obtain
\[
       |C-V'|\ge |C|-\frac{T+1}{\sqrt{T^2+1}} .
\]
\end{proof}

Consequently, with $c_*=(\sqrt2-1)/2$,
$\lim_n \frac{C_n}{n\log q}\ge c_*-1/(2T)$. On the unit circle,
\[
 \int_{\{s>0,\ r>s\}}(r-s)\,d\mu(s,r)
     =\frac12\int_{\pi/4}^{\pi/2}(\sin\theta-\cos\theta)\,d\theta
     =c_* .
\]

\section{Finite additive decompositions and successive residue digits}
\label{finsec}

\sectionopening{In this section, we compare additive
decompositions in finite abelian groups for the two
characteristics of Section~\ref{carrysec}. For two
decompositions of the same element we complete a matrix
with prescribed sums, one residue digit at a time.}

The construction and the use of minima of support
functions follow \cite[Definition~6.2, Theorems~6.3
and 6.6 and Lemma~14.2]{E}. For the matrix completion we need only the prime-field
case of \cite[Lemma~6.5]{E}.

\subsection{The normalized increment of an additive decomposition}\label{ss:the-normalized-increment-of-an-additive-decomposition}

\sectionopening{In this subsection, we use the spectral system of
Section~\ref{refsec} to identify the normalization in
\cite[Theorem~6.3]{E} for finite additive decompositions.}

Let $A=\sum_e e_e(O)\otimes A_e\ne0$ be a centered tensor.
The index at $O$ specifies $e$, and the $A_e$ are arbitrary.
Fix a finite abelian group $G$, a function $x(e)\in G$
and a nonempty list $K=(K_i)_{i=1}^k$ of polytopes
containing $O$. A local index $i$ determines $x(e)$ if
there is a map $i\mapsto g_i\in G$ such that $g_i=x(e)$
for every nonzero coefficient with indices $e,i$.

In the \emph{finite additive decomposition}
$A[x;K]$ we sum for each $e$ over
\[
       u\in G^k,\qquad \sum_{i=1}^k u_i=x(e).
\]
The index at $O$ records $(e,u)$, and each vertex of
$K_i$ carries $u_i$. Successive decompositions have
separate summation variables. By \eqref{refcopy} we may
also adjoin $u_i$ at any point of $K_i$.

For a geometric functional $J$ on the plane over any
coefficient field put
\[
 \begin{gathered}
 f=\min_i h_{K_i},\qquad
 B_G(K)=\log|G|\int\Big(\sum_i h_{K_i}-f\Big)\,d\mu,\\
 R_A(x;K)=J(A[x;K])-J(A)-B_G(K).
 \end{gathered}
\]
For simultaneous decompositions we subtract the sum of
the individual terms $B_G$. The functions may depend
arbitrarily on the original index. For $n$ components
with the same list $K$ we may use $G^n$, since
$B_{G^n}(K)=nB_G(K)$.

To compute the value of the zero-sum tensor alone,
consider the subgroup
\[
 \left\{\left(u,(u_i)_{1\le i\le k,\ v\in\operatorname{vert} K_i}\right)
        : u\in G^k,\quad\sum_i u_i=0\right\}
\]
of the product of the coordinate groups. The tuple $u$
occurs at $O$ and the other coordinates at the indicated
vertices $v$. Group the factors at coincident points.

For a finite nonempty set $L$, finite abelian groups $G_j$
and a subgroup
$\mathcal C\le\prod_{j\in L}G_j$, put
\[
 T_{\mathcal C}=\sum_{c\in\mathcal C}\bigotimes_{j\in L}e_{c_j},
 \qquad L_g(t)=\{j:g\cdot x_j>t\},
\]
where the $j$th factor is placed at $x_j$. By
Lemma~\ref{refplane} of Section~\ref{refsec},
$J/\log 2$ is an ordinary spectral
system on the whole plane. Thus the Gaussian cut formula
\cite[Theorem~A.1]{TensorGeom} applies in every characteristic.
Multiplying the base-two identity by $\log 2$ gives
\[
 \begin{aligned}
 J(T_{\mathcal C})&=\frac{\sqrt{2\pi}}2\,
                  \E_g\int_{\R}\log r_g(t)\,dt,
                    \qquad g\sim N(0,I_2),\\
 r_g(t)&=\operatorname{rank}_{L_g(t)\mid L\setminus L_g(t)} T_{\mathcal C}
   =\frac{|\pi_{L_g(t)}\mathcal C|\,
           |\pi_{L\setminus L_g(t)}\mathcal C|}{|\mathcal C|},
 \end{aligned}
\]
with $\pi_U$ the coordinate projection onto $U$.
Indeed, for $U=L_g(t)$ put $H_U=\pi_{U^c}\ker(\pi_U|_{\mathcal C})$.
Fixing the coordinates in $U$ gives either zero or the
characteristic function of a coset of $H_U$ in $\pi_{U^c}\mathcal C$.
All cosets occur. Their characteristic functions have disjoint
supports, so the rank over any field is
\[
 [\pi_{U^c}\mathcal C:H_U]
 =\frac{|\pi_{U^c}\mathcal C|\cdot|\pi_U\mathcal C|}{|\mathcal C|}.
\]

For the zero-sum subgroup above and $t>0$, the side
containing $O$ specifies $u$.
The other side specifies, up to repetitions, $u|_I$ for
$I=\{i:h_{K_i}(g)>t\}$. Distinct restrictions give
disjoint nonempty sets of full tuples. Any proper subset
of coordinates varies freely, and the full tuple satisfies
one sum constraint. Thus
\[
 \begin{aligned}
 r_g(t)&=|G|^{|I|-\one_{I=\{1,\ldots,k\}}},\\
 \int_0^\infty\log r_g(t)\,dt
   &=(\log|G|)\left(\sum_i h_{K_i}(g)-f(g)\right).
 \end{aligned}
\]
Away from the finitely many cut thresholds,
$L_g(-t)=L_{-g}(t)^c$, so $r_g(-t)=r_{-g}(t)$.
Gaussian symmetry gives the same expectation for $t<0$.
In polar coordinates $\sqrt{2\pi}\,\E|g|/(2\pi)=1/2$,
so the value is $B_G(K)$, even in characteristic dividing
$|G|$. The subgroup formula applies here only to the
zero-sum tensor. We impose no subgroup condition on $A$.

\Needspace{7\baselineskip}
\begin{lemma}\label{finbounds}
The increment $R_A(x;K)$ depends on $K$ only through
$f=\min_i h_{K_i}$. Write it as $R_A(x;f)$.
For another minimum $g$ of such support functions,
\begin{equation}\label{finprofile}
 \begin{aligned}
 0\le R_A(x;f)&\le\log|G|\int f\,d\mu,\\
 R_A(x;g)-R_A(x;f)&\le\log|G|\int(g-f)_+\,d\mu .
 \end{aligned}
\end{equation}
The map $\tau\mapsto R_A(x;\tau f)$ is convex on
$[0,\infty)$, vanishes at zero and satisfies
$R_A(x;f)\ge R_A(x;\tau f)/\tau$ for $0<\tau\le1$.
\end{lemma}
These assertions follow from \cite[Theorem~6.3(1)--(4)]{E}.
The argument uses only the geometric functional rules and
the zero-sum value computed above, in either characteristic.
The full index $e$ is retained at $O$, and the subtracted
term is exactly $B_G(K)$. For the first upper bound take the
initial function to be zero. The last inequality is convexity
between $0$ and $1$.

We write $K_i\vee L_j=\operatorname{conv}(K_i\cup L_j)$.
For later use, if $x=\sum_i x_i$ with $x_i$ determined at
every vertex of $K_i$, the local translations
$u_i\mapsto u_i-x_i$ separate the zero-sum factor.
Thus $R_A(x;K)=0$.

\subsection{Comparison of linear forms over the prime field}\label{ss:comparison-of-linear-forms-over-the-prime-field}

\sectionopening{In this subsection, we compare the increments for
linear forms on a given tuple and on a free tuple. The comparison
gives the induction step in Subsection~\ref{ss:completing-a-matrix-one-digit-at-a-time}.}

Let $q$ be prime and work over a field of characteristic $q$.
Suppose the center of $A$ determines $z(e)\in\F_q^m$.
Let $\mathcal L,\mathcal L'$ be two lists of linear
forms over $\F_q$, each occurrence assigned a point.
The values $P(z)$ for $P\in\mathcal L$ are already
determined at their points. Adjoin the values $P(z)$
for $P\in\mathcal L'$ at their points to obtain $A'$.

Let $D,D'$ have a free tuple $y\in\F_q^m$ at $O$,
the occurrences $P(y)$ from the lists $\mathcal L$ and
$(\mathcal L,\mathcal L')$, respectively,
and no other indices. We use \cite[Lemma~6.5, $e=1$]{E},
whose proof uses polynomial interpolation as in \cite{Bini}.
Every $\F_q$-linear form here is the reduction of an integer
linear form, and the central index distinguishes the summands.
For any coefficient field of characteristic $q$ the interpolation
in the cited proof takes place over its algebraic closure.
Take the union of the four placement sets and insert trivial
factors. For positive diameter, \cite[Proposition~3.1]{TensorGeom}
gives one scalar extension for all four tensors. At a single
point all four nonzero tensors have value zero.

\begin{lemma}\label{finlinear}
With the above notation,
\[
                  J(A')-J(A)\le J(D')-J(D).
\]
\end{lemma}

\subsection{Completing a matrix one digit at a time}\label{ss:completing-a-matrix-one-digit-at-a-time}

\sectionopening{In this subsection, we combine two
decompositions by successive reduction to the prime field.
This applies in particular to the residue groups of
Section~\ref{lowsec}.}

\begin{theorem}\label{finjoin}
Let $G$ be a finite abelian $q$-group and work in
characteristic $q$. For two additive decompositions of
the same $x$ on lists $K,L$ we have
\begin{equation}\label{finjoinid}
 R_A(x;\max(f,g))=R_A(x;f)+R_{A[x;K]}(x;g),
 \qquad f=\min_i h_{K_i},\quad g=\min_j h_{L_j}.
\end{equation}
\end{theorem}
\begin{proof}
For cyclic $G$ the maximum rule is proved in
\cite[proof of Theorem~6.6]{E}. We give a derivation using
only the prime-field comparison of Lemma~\ref{finlinear},
then pass to products. Take $G=\Z/q^a\Z$. Let $r,s$ be the lengths of
$K,L$ and put $M_{ij}=K_i\vee L_j$. In $T_0$ adjoin
to $A$ two independent decompositions of $x$,
\[
           \sum_{i=1}^r u_i=x=\sum_{j=1}^s v_j .
\]
An index determined at all vertices of $M_{ij}$ may
also be adjoined at any vertex of $K_i$ or $L_j$ without
changing the value.

For $0\le d\le a$ form $T_d$ by summing, for each
$(u,v)$, over all matrices $P$ satisfying
\[
 P_{ij}\in\Z\cap[0,q^d),\qquad
 \sum_jP_{ij}\equiv u_i\pmod{q^d},\qquad
 \sum_iP_{ij}\equiv v_j\pmod{q^d}.
\]
The full matrix occurs at $O$ and $P_{ij}$ at every
vertex of $M_{ij}$. At $d=0$ only $P=0$ occurs.

Fix $d<a$. By \eqref{refcopy}, copy each $P_{ij}$ to
the vertices of $K_i$ and $L_j$ without changing $J$, since
$K_i,L_j\subseteq M_{ij}$. Each vertex of $K_i$ now determines
$u_i$ and $(P_{ij})_j$, and each vertex of $L_j$ determines $v_j$
and $(P_{ij})_i$. Thus the respective vertices determine
\[
 \rho_i=\frac{u_i-\sum_jP_{ij}}{q^d}\bmod q,\qquad
 \sigma_j=\frac{v_j-\sum_iP_{ij}}{q^d}\bmod q .
\]
Changing an integer representative changes the quotient
by a multiple of $q^{a-d}$. The sums include all previous
digits of $P$, and
\[
 \sum_i\rho_i-\sum_j\sigma_j
 \equiv\frac{\sum_i u_i-\sum_j v_j}{q^d}
 \equiv0\pmod q
\]
since the integer numerator belongs to $q^a\Z$.

Adjoin independent $w_{ij}\in\F_q$ for $i<r,j<s$
at $O$ alone. Projection to $w=0$ is a left inverse.
Apply Lemma~\ref{finlinear} to the tuple
\[
       (\rho_1,\ldots,\rho_r,\sigma_1,\ldots,\sigma_{s-1},
                                     (w_{ij})_{i<r,j<s}).
\]
The original forms are the prescribed sums, including
$\sigma_s=\sum_i\rho_i-\sum_{j<s}\sigma_j$.
The new forms, at the vertices of the respective $M_{ij}$,
are
\[
 \begin{aligned}
 Z_{ij}&=w_{ij} &&(i<r,\ j<s),\\
 Z_{is}&=\rho_i-\sum_{j<s} w_{ij} &&(i<r),\\
 Z_{rj}&=\sigma_j-\sum_{i<r} w_{ij} &&(j<s),\\
 Z_{rs}&=\rho_r-\sum_{j<s}Z_{rj}
          =\sigma_s-\sum_{i<r}Z_{is}.
 \end{aligned}
\]
Equality of the totals gives the last equality. These
formulas specify the unique matrix with the required sums
and submatrix $w$, including $r=1$ or $s=1$.

For the free tuple, the common total is unrestricted.
For each $j$ change the sign of $\sigma_j$ at every vertex of
$L_j$. At $O$ use the coordinates $(\rho,-\sigma,w)$, giving a bijection
onto the zero-sum tuples for $(K,L)$ times the free $w$-space.
The free $w$ at $O$ alone leaves its value unchanged.
In the original coordinates of the free tuple the inverse map is
\[
 Z\longmapsto
 \left(\Big(\sum_jZ_{ij}\Big)_{i\le r},
       \Big(\sum_iZ_{ij}\Big)_{j<s},(Z_{ij})_{i<r,j<s}\right),
\]
so each of the $q^{rs}$ matrices occurs once.

By \eqref{refcopy}, copy each $Z_{ij}$ to the vertices
of $K_i$ and $L_j$ without changing $J$. The prescribed
sums can now be computed at their vertices. Remove the
sums and then the extra copies. This leaves independent
diagonals on the $M_{ij}$. With $B_q=B_{\F_q}$ the
increment at this step is thus at most
\[
 \begin{aligned}
 &(\log q)\left(\sum_{ij}W(M_{ij})-\sum_iW(K_i)
                      -\sum_jW(L_j)+\int\min(f,g)\,d\mu\right)\\
 &\hspace{35mm}= B_q(M)-B_q(K)-B_q(L),
 \end{aligned}
\]
since $\min_{ij}h_{M_{ij}}=\max(f,g)$ and
$\min(f,g)+\max(f,g)=f+g$.

For the actual tuple, let $\widetilde Z_{ij}$ represent
$Z_{ij}$ in $\{0,\ldots,q-1\}$. Put
\[
 \begin{gathered}
 P'_{ij}=P_{ij}+q^d\widetilde Z_{ij},\\
 \sum_jP'_{ij}\equiv u_i\pmod{q^{d+1}},\qquad
 \sum_iP'_{ij}\equiv v_j\pmod{q^{d+1}}.
 \end{gathered}
\]
Indeed $\sum_j Z_{ij}=\rho_i$ and $\sum_i Z_{ij}=\sigma_j$
in $\F_q$. Conversely, for each lift $P'$,
\[
 P_{ij}=P'_{ij}\bmod q^d,\qquad
 \widetilde Z_{ij}=\lfloor P'_{ij}/q^d\rfloor .
\]
This recovers $w$ at $O$ and reverses the change of
indices at each vertex of $M_{ij}$. Discard the extra
copies of $P_{ij}$ by contraction against the all-ones
covector. Every lift occurs once, giving $T_{d+1}$.

At $d=a$ every matrix of total $x$ occurs once, since
its sums determine both decompositions. Contract the sum
indices against the all-ones covectors and remove the redundant
sums at $O$. Thus $J(A[x;M])\le J(T_a)$.
Summing over $0\le d<a$ and using $B_G=aB_q$, we get
\[
 J(A[x;M])-J(T_0)\le B_G(M)-B_G(K)-B_G(L).
\]
Subtracting the zero-sum terms proves $\le$ in
\eqref{finjoinid}. For $G=\prod_\ell G_\ell$ with cyclic
factors the sets of decompositions at each central index
are Cartesian products. Apply the comparison to one
factor at a time, retaining all others in the centered
tensor, and use $B_G=\sum_\ell B_{G_\ell}$.

For the reverse inequality let $T_0$ again have the two
decompositions on $K,L$, now for the full group $G$.
Let $T$ have all three decompositions on $M,K,L$,
independent for each central index. Adjoin the decomposition
on $M$ first. Copy each entry $Z_{ij}$ to the vertices
of $K_i$ and $L_j$. Since $\sum_{ij} Z_{ij}=x$, the local
translations
\[
    u_i\longmapsto u_i-\sum_j Z_{ij},\qquad
    v_j\longmapsto v_j-\sum_i Z_{ij}
\]
give two independent zero-sum decompositions.
The extra copies leave $J$ unchanged by \eqref{refcopy}.
Adjoining the decomposition on $M$ last gives a nonnegative
increment by Lemma~\ref{finbounds}.
Thus
\[
 J(A[x;M])+B_G(K)+B_G(L)=J(T)\ge J(T_0)+B_G(M),
\]
as required.
\end{proof}

\subsection{Operations on finite additive decompositions}\label{ss:operations-on-finite-additive-decompositions}

\sectionopening{In this subsection, we give the rules for
sums, products and changes of summands used for the residue
classes in Section~\ref{highsec}. We also compare increments
on two independent tensor factors.}

We say that $x$ is \emph{determined on} $f$ if
$R_{A'}(x;f)=0$ for every nonzero centered extension
$A'$ retaining the specified local data and their
identities. A refinement of the central index comes with
a map $e'\mapsto e$ pulling back $x$ and the specified data.
The extension may include additional factors and must preserve
the local maps determining these functions. In particular
we may adjoin further decompositions before applying
this property.

Determination at every vertex of $K$ gives determination
on $h_K$. By \eqref{finprofile} we may decrease the
bound. For the $q$-groups above in characteristic $q$,
determination on both
$f$ and $g$ gives determination on $\max(f,g)$ by
\eqref{finjoinid}.

Suppose $x,y$ are determined on $f=\min_i h_{K_i}$,
$g=\min_j h_{L_j}$, respectively. An additive map
preserves the bound $f$ for $x$. For $x+y$ we may take
$\min(f,g)$, and for a biadditive map applied to $(x,y)$
we may take
\begin{equation}\label{fincon}
 (f*g)(P)=\inf_{P_1+P_2=P}\big(f(P_1)+g(P_2)\big).
\end{equation}
Indeed, for decompositions $x=\sum_i u_i$, $y=\sum_j v_j$,
apply the additive map to the $u_i$. For $x+y$ take all
the summands of both sums. For a biadditive map $\beta$ use
\[
 \beta(x,y)=\sum_{i,j}\beta(u_i,v_j),\qquad
 f*g=\min_{i,j}(h_{K_i}*h_{L_j})=\min_{i,j}h_{K_i\cap L_j}.
\]
Finite minima commute with the infimum. Write
$K=\operatorname{conv}\{a_i\}$ and $L=\operatorname{conv}\{b_j\}$.
For each list of vertices let $\Delta_K,\Delta_L$ be the respective probability simplices. Linear programming duality gives
\[
\begin{aligned}
 (h_K*h_L)(P)
 &=\inf_{X+Y=P}\left(\max_i a_i\cdot X+\max_j b_j\cdot Y\right)\\
 &=\max\left\{u\cdot P:
 u=\sum_i\lambda_i a_i=\sum_j\gamma_j b_j,\quad
 \lambda\in\Delta_K,\ \gamma\in\Delta_L\right\}\\
 &=h_{K\cap L}(P).
\end{aligned}
\]
The primal problem is feasible and bounded below since $O\in K\cap L$.

Fix an admissible extension $A'$ and adjoin the decompositions
of the arguments to obtain $A''$. At every vertex of $K_i\cap L_j$
we may adjoin $u_i,v_j$, hence also $\beta(u_i,v_j)$.

In each case let $z$ denote the result and $h$ its asserted bound.
The argument decompositions have zero normalized increment, and
their summands give a decomposition of $z$ on the required polytopes.
Adjoining the decomposition of $z$ first and using \eqref{finprofile}
for the remaining increments gives
\[
 0\le R_{A'}(z;h)\le R_{A''}(z;h)=0 .
\]

If $e$ is determined on $f$, then
\begin{equation}\label{finreplace}
                     R_A(x+e;f)=R_A(x;f).
\end{equation}
First adjoin $e=\sum_i v_i$ on the same polytopes.
Local addition $(u_i,v_i)\mapsto(u_i+v_i,v_i)$ identifies
the decompositions of $x$ and $x+e$. In either system
the decomposition of $e$ may instead be adjoined last
with zero normalized increment. This proves equality
of the increments. Equality of all projection ranks after
removing the auxiliary decomposition does not follow.

\begin{lemma}\label{finpast}
Let $A=A_0\otimes A_1$ with $u\in\F_q^n$ a function
of the first central index and $x\in\F_q^n$ a function
of the second. Write $I_f=\int f\,d\mu$. If $0<\tau\le1$
and
\[
           R_{A_1}(x;\tau f)\ge n(\tau I_f\log q-\epsilon),
\]
then
\[
           R_A(u-x;f)
            \ge n(I_f\log q-\epsilon/\tau-\tau I_f\log q).
\]
\end{lemma}
\begin{proof}
We adapt \cite[Lemma~14.2]{E} to arbitrary $f$.
Adjoin a decomposition of $u$ on $\tau f$ to $A$, obtaining
$\widehat A$. Retain its summands $v_i$. At the same vertices
use the local involutions
\[
 (v_i,w_i)\longmapsto(v_i,v_i-w_i),\qquad
 \sum_i w_i=u-x\ \Longleftrightarrow\ \sum_i(v_i-w_i)=x .
\]
Independence and \eqref{finprofile} give
\[
 R_{\widehat A}(u-x;f)
 \ge \tau^{-1}R_{\widehat A}(u-x;\tau f)
 =\tau^{-1}R_{A_1}(x;\tau f).
\]
Let $A'$ be $A$ with $u-x$ decomposed on $f$. Adjoining
the two decompositions in opposite orders gives
\[
 \begin{aligned}
 R_A(u-x;f)
 &=R_{\widehat A}(u-x;f)+R_A(u;\tau f)-R_{A'}(u;\tau f)\\
 &\ge n(I_f\log q-\epsilon/\tau)-n\tau I_f\log q ,
 \end{aligned}
\]
since both increments for $u$ lie in $[0,n\tau I_f\log q]$.
\end{proof}

\section{From polynomial depths to finite additive decompositions}
\label{polsec}

\sectionopening{In this section, we compare prescribed
polynomial depths with the normalized increments of
finite additive decompositions. For Section~\ref{filtsec}
we interpolate the depths themselves and use one shell
per function. A single extra copy of the tensor at fixed
totals permits the final Vandermonde inversion.}

Fix a prime $q$, a geometric functional $J$ over $\F_q$
and a finite graph tensor $A$. We use the geometric case
of Section~\ref{powmasksec} and the polynomial decompositions
of \cite[\S\S7--8,12--15]{E}. See in particular
\cite[Definition 8.1 and Theorem 8.2]{E}.
For finite additive decompositions we use $R_A$.
For each polynomial decomposition we take separate
auxiliary indeterminates and subtract the normalized
supremum of its reference system, obtained by setting
the function to zero.

\subsection{Polynomial depth and finite calculations}\label{ss:polynomial-depth-and-finite-calculations}

\sectionopening{In this subsection, we derive rules for
polynomial depths from Section~\ref{atomsec} and control
the errors in a finite calculation when the affine
functions are perturbed.}

A polynomial $x$ has depth $g$ if it admits a
representation at depth $g$ as in Definition~\ref{atomcalculation}
of Section~\ref{atomops}, now over $\F_q$.
With $e$ ranging over the central
index set $E$, the identities hold in
$(\F_q^E)[Y_1,\ldots,Y_l]$. Thus $x^q=x$ for
$x\in\F_q^E$, with no such relation on an indeterminate.
The prescribed depths are nonnegative continuous
piecewise affine lower bounds on finite subdivisions.

Every continuous piecewise affine $g$ on such a
subdivision is a finite minimum of convex piecewise
affine functions \cite[Remark~7.5]{E}. For affine
equations $L_j=0$ of the subdivision lines choose
$c_j>0$ large enough that
\[
 Z=\sum_j c_j|L_j|=\max_i B_i,\qquad
 g+Z\ \text{is convex},\qquad g=\min_i(g+Z-B_i),
\]
where the $B_i$ are affine. Indeed the upward slope
jumps of $Z$ compensate for the downward jumps of $g$
on generic lines. Continuity gives convexity on all lines.

In a finite calculation lower the intercepts by small
generic amounts. In each decomposition the constituent
minimizing at zero is then unique, and each constituent
has a unique affine piece maximizing there. Assign the
minimizing constituent to the remaining difference and
each other constituent to an auxiliary indeterminate.

An error of at most $\epsilon$ is uniform on the entire
plane. At fixed $t$ a single perturbation of the finitely
many decompositions gives all required identities and
representations at depths $g-\epsilon$ for the respective
prescribed $g$. These bounds may have either sign.
For functions of the central index the occurrence at $O$
also gives depth zero, so we may use $(g-\epsilon)_+$.

The following rules hold with arbitrarily small errors.
For a system of finite normalized supremum, the increase
is at most the sum of the corresponding reference values.
For \textup{(O1)--(O6)} this is Lemma~\ref{powrules}.
Each decomposition \textup{(O7)} below uses
Theorem~\ref{powmask} on the current system, with fresh
indeterminates. Thus the polynomial being decomposed may
involve earlier indeterminates. The depths may be unbounded
and need not vanish at zero.
\begin{enumerate}
\item Determination at every vertex of $K$ gives depth
$h_K$. Addition takes the minimum of the two depths.
Bounds for the same polynomial combine by taking their
maximum. Any depth may be decreased.

\item Suppose $x$ has prescribed depth $g$ and
$\min_i g_i\le g$. For $g_i=\min_j K_{ij}$ with convex
constituents $K_{ij}$, use one decomposition and group
its summands as
\[
             x=\sum_{i,j}x_{ij}=\sum_i x_i,\qquad
             x_i=\sum_j x_{ij}.
\]
This assigns depth $g_i$ to $x_i$ up to the perturbation.
If the original
error is at most $\epsilon>0$, lower the intercepts of
the $K_{ij}$ by generic amounts between $2\epsilon$ and
$3\epsilon$. The perturbed constituents satisfy
\[
         \min_{i,j}\widetilde K_{ij}
               \le \min_i g_i-2\epsilon
               \le g-2\epsilon<g-\epsilon .
\]
Thus the inequality at zero is strict and
Theorem~\ref{powmask} gives
\[
  0\le p_1-p_0-p_d\le
   \int\big(\min_{i,j}\widetilde K_{ij}-g+\epsilon\big)_+
                        \,d\nu_t=0 .
\]
In particular the enlarged system still has finite supremum
and each $x_i$ has depth at least $g_i-3\epsilon$.
Keep the same polynomials $x_i$ at all subsequent occurrences.

\item Multiplication gives the infimal convolution
\eqref{fincon}, as in \cite[Remark~7.5]{E}. Apply rule
\textup{(2)} to each factor
in turn, taking the convex constituents of its depth
as the prescribed depths of the summands. For two
such constituents write
\[
 F_1(P)=\max_{(u,b)\in U}(u\cdot P+b),\qquad
 F_2(P)=\max_{(u',b')\in U'}(u'\cdot P+b'),
\]
where $U,U'$ are the convex hulls of the respective
lists of affine data. Linear programming duality gives
\[
 (F_1*F_2)(P)=
 \max_{\substack{(u,b)\in U\\(u,b')\in U'}}(u\cdot P+b+b').
\]
Indeed the primal problem takes the infimum over
$P_1+P_2=P$. It is feasible and bounded below since
the unperturbed constituents are nonnegative. The
constraint $u=u'$ on $U\times U'$ leaves a polytope
with finitely many vertices.

At each common point $u$ the convexity rule assigns the
two affine forms to the respective summands. Equating
the exponents gives the product at $(u,b+b')$. Distribute
over all pairs of summands and commute the finite minima
with the infimum. Uniform errors add.

\item If $x$ has depth $g$, then $x^{q^l}$ has depth
$q^l g(P/q^l)$. Frobenius preserves sums, and restriction
to exponents divisible by $q^l$ replaces $u\cdot P+b$
by $u\cdot P+q^l b$. The error increases by a factor
of at most $q^l$.
\end{enumerate}

These rules bound the total uniform error by a fixed
multiple of the initial perturbation. In simultaneous
calculations use separate indeterminates for the additional
decompositions and retain all previous polynomial
identities. Letting the finitely many perturbations tend
to zero gives the estimates also for ties at zero,
without requiring attainment there.

\subsection{The normalized increment for prescribed depths}\label{ss:the-normalized-increment-for-prescribed-depths}

\sectionopening{In this subsection, we apply the integral
estimates of Section~\ref{powmasksec} to define a normalized
increment for prescribed depths. We then prove convexity
under interpolation of these depths.}

Let $\mathcal P=((x_i,g_i))$ be a finite list of functions
of the central index with bounded nonnegative piecewise
affine depths vanishing near zero. At fixed $t>0$ take
one perturbed decomposition for each entry with disjoint
sets of auxiliary indeterminates. Write $p$ for the
normalized supremum for $J$ after these adjunctions
and $p_{d,i}$ for the individual reference suprema.
Define
\[
        C_t(\mathcal P)=\lim_{\text{perturbations}\to0}
                        \Big(p-J(A)-\sum_i p_{d,i}\Big).
\]

To see that the limit exists, compare two versions with
perturbed depths $\widetilde g_i,\widetilde g_i'$.
Both lists decompose only the original functions $x_i$,
independent of all auxiliary indeterminates. Adjoin them
in either order and apply \eqref{powenv} with initial
depth zero at the center. The absolute
difference of the normalized increments is at most
\[
       \sum_i\|(\widetilde g_i)_+
                  -(\widetilde g_i')_+\|_{L^1(\nu_t)} .
\]
Indeed, for repeated occurrences of $x$ the bound in
\eqref{powenv} uses the maximum over $i$ with $x_i=x$,
and $|\max_i a_i-\max_i b_i|\le\sum_i|a_i-b_i|$.

Since the perturbations lower the affine functions,
all these positive parts vanish with the original depths
on a common disk $U=\{|P|<\epsilon\}$. By the polar
formula of Section~\ref{atomsec},
\[
 \nu_t(\R^2\setminus U)\le\Lambda(\R^2\setminus U)
        =\pi\int_\epsilon^\infty\frac{dr}{r^2}
        =\frac{\pi}{\epsilon}.
\]
Thus for each perturbed depth
\[
 \|(\widetilde g)_+-g\|_{L^1(\nu_t)}
 \le \Lambda(\R^2\setminus U)\,\|\widetilde g-g\|_\infty
 \longrightarrow 0 .
\]
This proves existence and independence of the representations.
Passing to the limit in both orders gives
\[
 |C_t(\mathcal P)-C_t(\mathcal P')|
       \le \sum_i\|g_i-g_i'\|_{L^1(\nu_t)}
\]
for the same list of functions. In particular $C_t$ is
continuous in these distances. It is nonnegative and
vanishes when all depths are zero.

\begin{definition}[Depths after a prescribed list]\label{polavailable}
Each entry $(x,g)$ of $\mathcal P$ gives $x$ depth $g$ up to the initial
perturbation. Following \cite[Definition~8.1]{E} with this modification,
we call the depths $G_i$ \emph{obtained after $\mathcal P$} if, for
every $\epsilon>0$, a single downward perturbation of the prescribed
decompositions by at most $\epsilon$ gives all depths $G_i-\epsilon$
by the four rules of Section~\ref{ss:polynomial-depth-and-finite-calculations}.

In every subsequent application of \textup{(O7)}, the new minimum
$f$ and an available depth $g$ for the same polynomial must satisfy
\[
              f(P)\le g(P)\quad(P\in\R^2),\qquad f(0)<g(0).
\]
\end{definition}

By Theorem~\ref{powmask}, each such auxiliary decomposition
has zero increment after subtraction of its reference value.
Suppose a function $x$ of the central index has depth
$G$ obtained after $\mathcal P$. Let $f$
be a further admissible prescribed depth for $x$. Then
\[
 0\le C_t(\mathcal P,(x,f))-C_t(\mathcal P)
                   \le\int(f-G)_+\,d\nu_t .
\]
Indeed, first adjoin the auxiliary decompositions giving
depth $(G-\eta)_+$ for $x$. By Theorem~\ref{powmask}
the further increment is at most
\[
 \int\big(f-(G-\eta)_+\big)_+\,d\nu_t
 \le \int(f-G)_+\,d\nu_t+\eta\nu_t(\operatorname{supp} f).
\]
In reverse order the auxiliary decompositions contribute
at least their reference suprema. Now let $\eta\downarrow0$
with $t$ and the data fixed.

\begin{lemma}\label{polconv}
At fixed $t$ the increment is convex under pointwise
linear interpolation of the depths for a fixed list of
functions. Suppose each depth is bounded by the minimum
of the support functions for a finite additive decomposition
of the same field-valued function, with summands in
$\F_q$ componentwise. Then
\begin{equation}\label{polfinite}
          C_t(\mathcal P)\le
                 R_A(\text{joint finite additive decompositions}).
\end{equation}
\end{lemma}
\begin{proof}
For two depths of the same function let $A_i,B_j$ be
their perturbed convex constituents. In each list give
index zero to the unique minimizing constituent at zero.
Let $L_i,L_j'$ be the respective unique maximizing
affine pieces at zero. For $0<v<1$ use every pair of
affine pieces in forming
\[
 \begin{aligned}
 H_{ij}&=(1-v)A_i+vB_j,\\
 \min_{i,j}H_{ij}&=(1-v)\min_i A_i+v\min_j B_j .
 \end{aligned}
\]
The convexity rule allows redundant pieces. The unique
minimizing index at zero is $(0,0)$. For each other
index the maximizing piece there is
$L_{ij}=(1-v)L_i+vL_j'$.

At fixed totals the polynomial arrays are independent
of $v$, and their positions and weights are affine in
$v$. Joint convexity of $J$ gives convexity of each
normalized value and hence of their supremum. By
\eqref{powdummy} the reference integrand
\[
       \sum_{ij}H_{ij}-\min_{ij}H_{ij}
                          -\sum_{(i,j)\ne(0,0)}L_{ij}
\]
is affine in $v$ by the minimum identity above.
For one constituent it is zero. Subtract the reference
terms for the whole list and let the perturbations tend
to zero. The pointwise limit is convex on $0<v<1$.

For $\mathcal P_v$ with depths $(1-v)g_i+vg_i'$, the
continuity estimate gives
\[
 |C_t(\mathcal P_v)-C_t(\mathcal P_w)|
       \le |v-w|\sum_i\|g_i'-g_i\|_{L^1(\nu_t)}
                       \qquad(0\le v,w\le1).
\]
For $0<a<v<b<1$ we have
\[
 (b-a)C_t(\mathcal P_v)\le
 (b-v)C_t(\mathcal P_a)+(v-a)C_t(\mathcal P_b).
\]
By continuity we may let $a\downarrow0$, $b\uparrow1$,
or take both limits. This proves convexity on $[0,1]$
without choosing minimizing constituents at the endpoints.

For \eqref{polfinite} we use the comparison in the proof of
\cite[Theorem~8.2(3)]{E} before taking the upper limit in $t$.
The perturbed depths are strictly negative at zero and bounded
above by the prescribed minima. On $N$ copies the central
index retains the original tuple and the polynomial degrees
are separate indices. Thus the finite decompositions over
$G^N$ have unchanged scores and zero-sum terms
$B_{G^N}(K)=N B_G(K)$, even at coincident positions.
The cited comparison gives \eqref{polfinite} on letting the
perturbations tend to zero at fixed $t$.
\end{proof}

\subsection{One shell for each function}\label{ss:one-shell-for-each-function}

\sectionopening{In this subsection, we bound the change
of the geometric functional when a function is adjoined
at a point, as for the permuted vector in
Section~\ref{packsec}. Frobenius powers reduce the
integral estimate to one shell for each function.}

Let $z_i$ be field-valued functions of the central index
with depths $G_i\ge0$ obtained after $\mathcal P$ in the
sense of Definition~\ref{polavailable}. Fix points $V_i$ and positively
homogeneous piecewise linear gauges $\rho_i$, strictly
positive off zero. Let $A^+$ be $A$ with the basis
indices $z_i$ adjoined at $V_i$. For Frobenius and
the argument on one common shell see
\cite[Lemma~7.14, Theorem~8.2 and Corollary~8.3]{E}.

\begin{proposition}\label{polshell}
With these data,
\begin{equation}\label{polread}
 J(A^+)-J(A)\le\limsup_{t\to\infty}C_t(\mathcal P)
     +\sum_i\int_{\{1\le\rho_i\le q\}}
                          (V_i\cdot P-G_i(P))_+\,d\Lambda(P).
\end{equation}
\end{proposition}
\begin{proof}
For $0<\eta<1/2$ prescribe for $z_i$ the depth
\[
 \min\big\{(V_i\cdot P)_+,\,
       C(\rho_i(P)-1+\eta)_+,\,
       C(q+\eta-\rho_i(P))_+\big\}.
\]
Choose $C$ large enough that
$C\eta\ge\max_{1\le\rho_i\le q}(V_i\cdot P)_+$ for
every $i$. This depth equals $(V_i\cdot P)_+$ throughout
the closed shell $1\le\rho_i\le q$ and vanishes outside
$1-\eta<\rho_i<q+\eta$. All the enlarged closed
shells are compact and avoid zero. Their boundaries
have measure zero by polar integration.

By Theorem~\ref{powmask} and $\nu_t\le\Lambda$, after
subtraction of the reference terms the increment is
bounded by the sum of the integrals in \eqref{polread}
up to an error tending to zero with the perturbations
and the thickness $\eta$.

Choose $a_i>\max_{\rho_i\le1}(V_i\cdot P)_+$.
Since $z_i^{q^j}=z_i$ as functions of the central index,
the power rule and homogeneity give the depth
\[
 q^j(V_i\cdot(P/q^j))_+=(V_i\cdot P)_+
              \qquad(q^j\le\rho_i(P)\le q^{j+1})
\]
before perturbation.

Fix $t,\eta$ and $R>1$, and put
$J_R=\lfloor\log_q R\rfloor$. The intervals with
$0\le j\le J_R$ cover $1\le\rho_i\le R$. Let $\delta$ bound
the loss in the prescribed depths on the original closed
shells, uniformly in $i$. Such a bound tends to zero with
the perturbations, since the list is finite and the shells
are compact. Choose the perturbations so small that
\[
 \max_{0\le j\le J_R}q^j\delta=q^{J_R}\delta
             \le R\delta<\min_i a_i .
\]
For $q^j\le\rho_i(P)\le q^{j+1}$ in this cover the power
rule therefore gives a depth at least
\[
 q^j\big((V_i\cdot(P/q^j))_+-\delta\big)
 \ge (V_i\cdot P)_+-R\delta>V_i\cdot P-a_i .
\]
On $\rho_i\le1$ we have
$V_i\cdot P-a_i<0$. Use also the depth zero at $O$.
Theorem~\ref{powmask} with the single affine piece
$V_i\cdot P-a_i$ has reference value zero. Thus the
additional increment for an occurrence of $z_i$ at
$(V_i,-a_i)$ is bounded in the limit by
\[
                     \int_{\rho_i>R}(V_i\cdot P)_+\,d\nu_t(P).
\]

At fixed $t$ remove all perturbations in the finite
calculation, then let $\eta\downarrow0$ and finally
$R\to\infty$. The last integral tends to zero. Indeed
$\rho_i(P)\ll_i|P|$ and for $P=(P_1,P_2)$ and $u>0$,
\[
 |P|\one_{\{|P|>u\}}
   \le 2\sum_{j=1}^2 |P_j|\one_{\{|P_j|>u/2\}} .
\]
For $L>0$ the projected density in \eqref{powabel} gives
\[
 \int_L^\infty s g_t(s)\,ds
  =\frac{L/t}{e^{L/t}-1}-\log(1-e^{-L/t})
  \ll (1+L/t)e^{-L/t}\qquad(L\ge t).
\]
Indeed $g_t(s)=-t^{-1}\frac{d}{ds}(e^{s/t}-1)^{-1}$
for $s>0$. These tails tend to zero as $L\to\infty$
at fixed $t$. The convergence is not uniform in $t$,
since at fixed $L$ the integral grows like $\log t$.

The final occurrences alone have finite supremum by
Theorem~\ref{powmask} applied with one affine piece and depth
zero. Their intercepts are negative and the first moment away
from zero is finite at fixed $t$.
Now adjoin the final occurrences first and then the
polynomial decompositions in their original order.
This gives the same system, and each decomposition
contributes at least its reference value. Hence the
normalized supremum $p'_t$ for the final occurrences
alone satisfies
\[
 p'_t\le J(A)+C_t(\mathcal P)+
        \sum_i\int_{1\le\rho_i\le q}
                        (V_i\cdot P-G_i(P))_+\,d\Lambda(P).
\]

Fix a central index $e_*$ and put
\[
      \widetilde z_i=z_i+1-z_i(e_*),\qquad
      \widetilde z_i(e_*)=1 .
\]
A constant occurs at $V_i$ with intercept zero without
changing the normalized supremum. Lower its intercept to
$-a_i$ and apply the binomial formula in both directions.
Thus the translation preserves $p'_t$.

In this proof let $M_i$ be the number of distinct values
of $z_i$. Take $N+1$ copies with total exponent
$N(M_i-1)$ at each respective point. In the extra copy
fix the central index to $e_*$ and contract the other
indices of the graph tensor. Project in the first $N$
copies onto $0\le d_{i,j}\le M_i-1$. Every retained
list determines the last exponent locally, with
\[
 d_{i,N+1}=N(M_i-1)-\sum_{j=1}^N d_{i,j}\ge0,\qquad
 \widetilde z_i(e_*)^{d_{i,N+1}}=1 .
\]
For each original index $e$ the vector at $V_i$ is now
\[
 \big(1,\widetilde z_i(e),\ldots,\widetilde z_i(e)^{M_i-1}\big).
\]
For the distinct values $u_1,\ldots,u_{M_i}$ of $\widetilde z_i$,
\[
 \det(u_j^{d})_{\substack{1\le j\le M_i\\0\le d<M_i}}
   =\prod_{j<l}(u_l-u_j)\in\F_q^\times .
\]
Local inversion and translation back recover $(A^+)^N$
from this homogeneous component. Its weight is
$-Nt^{-1}\sum_i(M_i-1)a_i$, so
\[
 J(A^+)\le(1+1/N)p'_t+
                       t^{-1}\sum_i(M_i-1)a_i .
\]
Let $N\to\infty$ first and then take the upper limit
as $t\to\infty$.
\end{proof}

\section{An integral construction with one interval for each product}
\label{packsec}

\sectionopening{In this section, we construct the integer vectors
whose residues we estimate in Section~\ref{filtsec}. We divide the
slopes for each factor into geometric intervals and retain one
interval for each pair of factors.}

We take the permutation and the two pairs of factors from
\cite[\S\S13--17.3, in particular Definition~17.2]{E}.
For the integral and angular decompositions we adapt
\cite[Lemma~15.1 and Corollary~15.2]{E}. The angular summands
are differences of summands in two decompositions of the same
vector, with independent choices of the lattice points.

\subsection{An integral decomposition and its error}\label{ss:an-integral-decomposition-and-its-error}

\sectionopening{In this subsection, we bound the change in a
geometric functional by reducing an integral decomposition modulo
an integer and applying Section~\ref{finsec}.}

Let $K\ni O$ be a polytope. Suppose $X$ is a function of the
central index determined at each vertex of $K$, with values in
a fixed lattice of rank $r_0$ and $\|X\|\le e^h$, $h\ge0$.
We use $\Z$ with the absolute value or $\OO$ with the maximum
over the embeddings.

For $a\ge1$ let $L=\lceil e^{h+a}\rceil$.
In a fixed basis take an independent index $u$ at $O$ ranging
over $\mathcal U=[0,L)^{r_0}\cap\Z^{r_0}$.
For polytopes $A,B\ni O$ adjoin the two summands of
$X=u+(X-u)$ at the indicated vertices, with all required
repetitions,
\[
 \begin{array}{c|cc}
 \text{summand}&u&X-u\\ \hline
 \text{vertices}&\operatorname{vert}(K\vee A)&
                       \operatorname{vert}(K\vee B)
 \end{array}
 .
\]
Further tensor factors preserving these data are allowed if,
for each fixed choice of the preceding indices, they are
independent of $u$.

For either $H$ or $J$ on these graph tensors the increment
$\Delta$ lies in an
interval with left endpoint
\[
             \Delta_0=r_0\log L\,W(K\vee A\vee B)
\]
and length at most
\begin{equation}\label{packsplit}
 C(h+a+1)\int(\min(h_A,h_B)-h_K)_+\,d\mu
               + C e^{-a}\operatorname{rad}(B)
\end{equation}
where $\operatorname{rad}(B)=\max_{x\in B}|x|$ and $C$
depends only on the lattice, its norm and the fixed basis. This bound holds
for every $h\ge0$ and $a\ge1$. The restriction
$h\le\mathcal R$ below concerns the angular construction
alone. In particular Section~\ref{highsec} may use
\eqref{packsplit} with larger $h$, retaining the factor
$h+a+1$.

This is \cite[Lemma~15.1 and its proof]{E} with $U=K$, $g=a$
and lattice rank $r_0$. The box in that proof gives the common
lower endpoint $\Delta_0$ and logarithmic widths at most
$h+a+O(1)$ for both summands. The reduction there uses an
additive group of order $L^{r_0}$ with no restriction on $L$.

Now adjoin functions of the original indices or their finite
additive decompositions. For fixed original indices the new
variables are independent of the lattice points in the boxes.
Hence the two orders of adjunction yield tensors related by
local bijections. If box $i$ gives increments $\Delta_i,\Delta_i'$
in a common interval of length $\varepsilon_i$, then
\[
 \left|\sum_i\Delta_i'-\sum_i\Delta_i\right|
 \le\sum_i|\Delta_i'-\Delta_i|\le\sum_i\varepsilon_i .
\]
The same estimate compares the graph tensors in two
characteristics, since the integral operations on the finite
index sets precede the choice of coefficient field.

\subsection{Decomposition into angular intervals}\label{ss:decomposition-into-angular-intervals}

\sectionopening{In this subsection, we construct the angular
summands used in Section~\ref{lowsec}. The error estimate is
uniform in the distances between successive endpoints.}

Let $\mathcal R$ be a large auxiliary parameter independent of
the lattice rank $R$ in Section~\ref{sec:lattice}. Throughout
this section and Section~\ref{filtsec} put
$W_0=\mathcal R^{1000}$ and $L'=\mathcal R^{3000}$.
Subdivide the circle into $b_0<\mathcal R$ arcs, including
both vertical rays among the endpoints. For $h\le\mathcal R$
we construct $X=\sum_I X_I$ with one term for each arc $I$.
Its defining polytope $K_I$ satisfies
\[
 K_I\supseteq K,\qquad
 h_{K_I}(P)\ge W_0|P|\quad(P\text{ outside the open sector of }I).
\]
This includes both boundary rays. Each summand uses at most two
successive decompositions. The logarithmic width increases by
$O(\log\mathcal R)$ and the total error is $O(\mathcal R^{-16})$.

For $P=(s,r)$ start with $X=X_++X_-$. On $s>0$ adjoin the
triangle with vertices $O,(-2L',\pm2W_0)$, and on $s<0$ its
reflection. The smaller of the two additional support functions
in \eqref{packsplit} has integral
\[
 \int(2W_0|r|-2L'|s|)_+\,d\mu
       \ll W_0^2/L',
\]
since it vanishes unless $|s|\le (W_0/L')|r|$.

Let $K_+$ be the enlarged polytope for $X_+$. Order the angles
as $-\pi/2=\theta_0<\cdots<\theta_{d+1}=\pi/2$.
For $1\le i\le d$ put
\[
 n_i=(-\sin\theta_i,\cos\theta_i),\qquad
 p_i=L'n_i/\|n_i\|_\infty,\qquad E=[-W_0,W_0]^2.
\]
At each interior angle decompose the same $X_+$ as
$z_i+(X_+-z_i)$, using independent boxes and adjoining,
respectively, the polytopes
\[
 \begin{aligned}
 A_i&=\operatorname{conv}\big(\{O\}\cup
             (\operatorname{conv}\{p_j:j\ge i\}+E)\big),\\
 B_i&=\operatorname{conv}\big(\{O\}\cup
             (\operatorname{conv}\{-p_j:j\le i\}+E)\big).
 \end{aligned}
\]

The points $\pm p_j$ lie on the sides of a square, so the number
of vertices of each added polytope is bounded absolutely.
Set $z_0=0,\ z_{d+1}=X_+$ and $A_{d+1}=B_0=\{O\}$. Then
\[
 \begin{aligned}
 X_+&=\sum_{i=0}^d(z_{i+1}-z_i),\\
 z_{i+1}-z_i&=(X_+-z_i)-(X_+-z_{i+1}).
 \end{aligned}
\]
By nesting and \eqref{refcopy}, the two terms $z_i,z_{i+1}$
are available on $K_+\vee A_{i+1}$ and their complements
on $K_+\vee B_i$. The two differences therefore give the
same index at every vertex of $K_+\vee A_{i+1}\vee B_i$.

For $P=(\cos\phi,\sin\phi)$ on the open right semicircle,
\[
 \begin{aligned}
 \phi\ge\theta_{i+1},\ i<d&\ \Longrightarrow\
     h_{A_{i+1}}(P)\ge h_E(P)\ge W_0,\\
 \phi\le\theta_i,\ i>0&\ \Longrightarrow\
     h_{B_i}(P)\ge h_E(P)\ge W_0 .
 \end{aligned}
\]
Indeed $p_{i+1}\cdot P\ge0$ and $-p_i\cdot P\ge0$ in the
respective cases.
On $s\le0$ the triangle gives $2L'|s|+2W_0|r|\ge W_0|P|$.

To estimate the error at $\theta_i$, first take $s\le0$. Then
\[
 \begin{cases}
 h_{B_i}(P)&(r\ge0),\\
 h_{A_i}(P)&(r<0)
 \end{cases}
 \ \le\ L'|s|+W_0(|s|+|r|)\le h_{K_+}(P).
\]
On the open right semicircle, if $\phi\le\theta_i$ and $j\ge i$,
the minimum of the sine on $[\theta_i-\phi,\pi/2-\phi]$
occurs at an endpoint. Hence
\[
 p_j\cdot P\le -L'\min\{\sin(\theta_i-\phi),\cos\phi\}.
\]
For $\phi\ge\theta_i$ and $j\le i$ the same argument bounds
$-p_j\cdot P$ with $\phi-\theta_i$ in place of $\theta_i-\phi$.
Thus
\[
 \min(h_{A_i},h_{B_i})(P)
 \le\big(\sqrt2 W_0-L'\min\{\sin|\phi-\theta_i|,\cos\phi\}\big)_+ .
\]
The right side vanishes except on intervals of total length
$O(W_0/L')$ about $\theta_i$ and the endpoints, uniformly in
the spacing of the angles.

For $X_-$ reverse both coordinates. With $a=3\log L'$ at
each of the $b_0-1$ binary decompositions we obtain
\[
 \text{total error}\ll b_0\big((h+\log L')W_0^2/L'+(L')^{-2}\big)
                     \ll\mathcal R^{-16}.
\]
We retain all intermediate indices. The construction requires
no independence among the final summands.

\subsection{Two sums of products at each degree}\label{ss:two-sums-of-products-at-each-degree}

\sectionopening{In this subsection, we use the permutation of
Section~\ref{refsec} to form a difference of two sums of products.
The two lists of first factors are the same at every degree.}

Fix the odd prime $q$ of Lemma~\ref{simultower} and take
\[
 \begin{gathered}
 k=q^\ell,\qquad \ell\in\Z_{\ge1},\qquad k\le\mathcal R^{1/100},
 \qquad \chi=\mathcal R^{-1/2}/k,\\
 T=\mathcal R^8,\qquad U=\mathcal R^{12},\qquad g=\mathcal R^{-20}.
 \end{gathered}
\]
Put $D=(1,0)$, $V=(-1,1)$ and
\[
 \begin{aligned}
 S&=[-\mathcal R^{1200},\mathcal R^{1200}]\times[-\mathcal R^{1200},0],\\
 K_c&=\operatorname{conv}\{O,(-W_0,0),W_0(-T,-1)\},\\
 K_1&=K_c\vee\{W_0(1,1)\}.
 \end{aligned}
\]
Take independent indices $Y\in\{0,\ldots,q-1\}^n$ and
$\pi\in\mathfrak S_n$ at the vertices of $K_1$ and $S$,
respectively. For Proposition~\ref{refseed} with $w=W_0$ take
the finite permutation set
\[
 S_{\rm fin}=\operatorname{vert}(S)\cup\{O,H_0,H_0\pm e_1/2\},
 \qquad \operatorname{conv}(S_{\rm fin})=S,\quad h_{S_{\rm fin}}=h_S .
\]
Throughout, \eqref{refcopy} justifies repetitions of indices.
Since $K_c\subseteq K_1\cap S$, every vertex of $K_c$
determines $b=\pi Y$. We retain the full tuple at $O$.

Apply the integral decomposition at $K_c$, adjoining the
following segments for the upper and lower summands,
respectively,
\[
 A=[O,\mathcal R^{23}(3g,-1)],\qquad
 B'=[O,\mathcal R^{23}(3g,1)] .
\]
Then $K_c\vee A\subseteq S$ and, for $s>0$,
\[
 \begin{aligned}
 r/s\le 2g &\ \Longrightarrow\
    h_A(P)=\mathcal R^{23}(3gs-r)\ge\mathcal R^3s,\\
 r/s\ge-2g &\ \Longrightarrow\
    h_{B'}(P)=\mathcal R^{23}(3gs+r)\ge\mathcal R^3s .
 \end{aligned}
\]
Moreover
\[
 \int\min(h_A,h_{B'})\,d\mu
 =\int(3\mathcal R^3s-\mathcal R^{23}|r|)_+\,d\mu
 \ll\mathcal R^3g=\mathcal R^{-17}.
\]
For $a=100\log\mathcal R$ and $h\le\mathcal R$,
\eqref{packsplit} therefore gives error
$O(\mathcal R^{-16}+\mathcal R^{-100+23})=O(\mathcal R^{-16})$.

On the right semicircle use the endpoints
\[
 t_j=\min\{g(1+\chi/64)^j,U\}\quad(0\le j\le B),\qquad
 B=\left\lceil\frac{32\log\mathcal R}{\log(1+\chi/64)}\right\rceil .
\]
Since $U/g=\mathcal R^{32}$, we have $t_0=g$, $t_B=U$ and
$B=O(k\sqrt{\mathcal R}\log\mathcal R)$. Take the $B$ intervals
$[t_{j-1},t_j]$, their negatives, the central interval $[-g,g]$
and both unbounded intervals. Including the left semicircle
gives, uniformly for $k\le\mathcal R^{1/100}$,
\[
  2B+4=O(\mathcal R^{51/100}\log\mathcal R)<\mathcal R
\]
arcs for all sufficiently large $\mathcal R$.

Write $b=u+a_-$, with upper summand $u$ and lower summand
$a_-$, and set $v_1=u$. At each degree $2\le i\le k$ the
two pairs of factors are
\begin{equation}\label{packpair}
                  (Y,\pi^{-1}v_{i-1}),\qquad(a_-,v_{i-1}).
\end{equation}
Since $K_c\vee A\subseteq S$, we may adjoin $\pi^{-1}$ at
each vertex of the upper polytope by \eqref{refcopy}.
Decompose both factors in each pair, retaining the
same decompositions of $Y,a_-$ at every degree. For each pair
form the $B^2$ coordinatewise products $xy$ at the vertices of
$K_c$ with
\[
 I_x=[x_-,x_+]\subseteq[-U,-g],\qquad
 I_y=[y_-,y_+]\subseteq[g,U].
\]
Put $d'=y_--x_+\ge2g$. For the angular decomposition of $xy$
take the vertical rays and the two endpoints of
\begin{equation}\label{packinterval}
 I_w=\big[(1/i+\chi)x_-+(1-1/i-\chi)y_-,\
                    (1/i-\chi)x_++(1-1/i+\chi)y_+\big].
\end{equation}

Keep the indices of all four components. Only the component
$w$ corresponding to $I_w$ enters $R_i$. Each of the
three summands of $xy-w$ has support function at least
$W_0|P|$ on the closed sector of $I_w$. At the vertices
of $K_c$ form
\begin{equation}\label{packsum}
    R_i=\pi\sum_{\text{first pair}}w-
                       \sum_{\text{second pair}}w
\end{equation}
and put
\[
 v_i=\begin{cases}
        \text{upper summand of }R_i,&2\le i<k,\\
        R_k,&i=k .
      \end{cases}
 \qquad o=v_k .
\]
Thus only the selected component of each product enters $o$.

Assign $Y$ degree one. Decomposition, permutation and addition
in a common degree preserve it, and
$\deg(xy)=\deg x+\deg y$. Write $h_z$ for the support function
of the defining polytope of a component $z$, distinct from its
arithmetic height. The components of $Y$ retain $K_1$, those of
$a_-$ retain the lower polytope, and both lists of second
components retain the upper polytope. All contain $K_c$.
We keep the intermediate terms of every angular decomposition
for the exact sum and the stated polytopes.

Count each complete angular decomposition, vector sum,
permutation, subtraction, upper and lower decomposition, or
multiplication with selection as one step. Only the selected
component of a product is a main component. For the other
summands we use their actual defining polytopes.
Let $d_z$ be the maximum number of successive steps leading
to a main component $z$. Each new degree adds at most seven
steps, whence
\[
 d_Y=0,\qquad d_{v_1}=2,\qquad d_*:=\max_z d_z\le12k .
\]

\subsection{A restriction on closed angular sectors}\label{ss:a-restriction-on-closed-angular-sectors}

\sectionopening{In this subsection, we compare the horizontal
coordinate of the first summand with that of the sum. The
estimate at degree $q$ also gives the separation of intervals
used in Section~\ref{highsec}.}

\begin{lemma}\label{packrestrict}
For sufficiently large $\mathcal R$, take
$k=q^\ell\le\mathcal R^{1/100}$, $\ell\ge1$, and
$\chi=\mathcal R^{-1/2}/k$. At any degree $2\le i\le k$
let $x,y$ be components of either pair in \eqref{packpair}
with $I_x\subseteq[-U,-g]$ and $I_y\subseteq[g,U]$.
Write $h_x,h_y$ for the support functions of their defining
polytopes and $I_w$ for the interval in \eqref{packinterval}.
Suppose $P=(s,r)=P_x+P_y$, $P_\nu=(s_\nu,r_\nu)$ for
$\nu=x,y$, and
\[
 \mathcal R^{-1/4}\le s\le qk+1,\qquad r/s\in I_w,\qquad
 \max\{h_x(P_x),h_y(P_y)\}\le\mathcal R^2 .
\]
Then $P_x,P_y$ lie in their respective open angular sectors and
\begin{equation}\label{packratio}
      s_x,s_y>0,\qquad |s_x/s-1/i|\le65\chi/64 .
\end{equation}
The assertion also holds on the closed graph of addition in
$\mathcal M$.
\end{lemma}
\begin{proof}
The geometric subdivision gives
\[
 |I_x|+|I_y|\le\frac{\chi}{64}(-x_++y_-)=\frac{\chi d'}{64}.
\]
By monotonicity and connectedness,
\[
 I_w=\{\lambda a_x+(1-\lambda)a_y:
          a_x\in I_x,\ a_y\in I_y,\ |\lambda-1/i|\le\chi\}.
\]
In particular $|I_w|\le 2\chi d'+|I_x|+|I_y|\le3\chi d'$.
Fix $a_w\in I_w$ and a corresponding $\lambda$.
With $\lambda$ fixed, varying both slopes gives
\[
 |a_w-\lambda a_x-(1-\lambda)a_y|
       \le |I_x|+|I_y| \qquad(a_x\in I_x,\ a_y\in I_y).
\]

Since $a_y-a_x\ge d'$, for all three slopes in their closed
intervals we obtain
\begin{equation}\label{packtriple}
 \left|\frac{a_y-a_w}{a_y-a_x}-\frac1i\right|
                                             \le65\chi/64 .
\end{equation}
As $1/i,1-1/i\ge1/k$ and $k\chi=\mathcal R^{-1/2}$,
\[
 \min\{|a_y-a_w|,|a_w-a_x|\}
 \ge d'(1/k-65\chi/64)\ge d'/(2k)
\]
for large $\mathcal R$.

For $\nu=x,y$ the angular support bound gives
\[
 P_\nu\text{ outside its open sector}
 \quad\Longrightarrow\quad
 |P_\nu|\le\mathcal R^2/W_0=\mathcal R^{-998}.
\]
On the closed graph approximate by ordinary sums with both
support functions at most $2\mathcal R^2$. The lower bounds
$s_x,s_y\ge-2\mathcal R^{-998}$ and boundedness of $s_x+s_y$
give upper bounds for $s_x,s_y$. In the sectors
$|r_\nu|\le U s_\nu$, and outside we have
$|r_\nu|\le2\mathcal R^{-998}$.
The limiting equation is therefore ordinary addition.

If both vectors lie outside their open sectors,
$s\le2\mathcal R^{-998}<\mathcal R^{-1/4}$. If only $P_x$
lies outside, take $a_y=r_y/s_y$. Then
\[
      s d'/(2k)\le |r-a_y s|=|r_x-a_y s_x|
                         \le(1+U)\mathcal R^{-998},
\]
contrary to $s\ge\mathcal R^{-1/4}$, $d'\ge2g$,
$k\le\mathcal R^{1/100}$ and $U=\mathcal R^{12}$. The other
case is symmetric. Both horizontal coordinates are now positive.
With $a_w=r/s$ and $a_\nu=r_\nu/s_\nu$, we have
$s_x/s=(a_y-a_w)/(a_y-a_x)$, so \eqref{packtriple} gives
\eqref{packratio}.
\end{proof}

For $\mathcal R^{-1/4}\le s\le qk+1$, at most one summand of
an angular decomposition or an upper and lower decomposition
has support function below $\mathcal R^2$.
Indeed the open sectors are disjoint and
$W_0|P|\ge W_0s>\mathcal R^2$. For the upper and lower
summands the larger support function is at least
$3\mathcal R^3s>\mathcal R^2$. Also
\[
 h_S(P)=\mathcal R^{1200}(|s|+(-r)_+)\le\mathcal R^2
 \quad\Longrightarrow\quad |s|+(-r)_+\le\mathcal R^{-1198}.
\]
By continuity of the linear coordinates these assertions
extend to infinite vertical coordinates.

For $i=k=q$ the three interval lengths are at most $d'/q^2$
and the ratio in \eqref{packtriple} lies in $[1/(2q),2/q]$.
With $L_{\rm geom}=\mathcal R^{21}$ we have
\[
 L_{\rm geom}\ge\max(1000q,1/d',U),\qquad
 L_{\rm geom}^{10}\le W_0 .
\]
Count the negative bounded intervals once for each of the two
lists of first factors, since both lists are fixed throughout.
Integrating $\cos\theta$ from $-\arctan U$ to $-\arctan g$ gives
\begin{equation}\label{packangle}
 \sum_x\int_{\{s>0,\ r/s\in I_x\}}s\,d\mu
        =\frac{U}{\sqrt{1+U^2}}-\frac{g}{\sqrt{1+g^2}}<1 .
\end{equation}

\subsection{A second coordinate and the geometric bounds}\label{ss:a-second-coordinate-and-the-geometric-bounds}

\sectionopening{In this subsection, we extend the integral
construction to pairs of coordinates. For both versions we
compare the two geometric functionals of Section~\ref{simulsec}
and estimate the increment from adjoining the permuted vector.}

Fix $(\alpha)=\mathfrak q$ as before. At degree $i$ use,
coordinatewise,
\[
 X\in\Z,\qquad L\in\OO,\qquad Z=L+\alpha^iX .
\]
Initially $(X,L)=(Y,A_0)$ with $A_0$ an independent diagonal
in $\{0,\ldots,q-1\}^n$ at the vertices of $K_1$.
Decompose $X,L$ separately on the same polytopes with
independent boxes. Add and subtract pairs in a common degree
and permute the coordinates together. For degrees $a,b$ put
\begin{equation}\label{packpairmult}
 X'=X_1X_2,\qquad L'=L_1 Z_2+\alpha^a X_1L_2,\qquad
                   L'+\alpha^{a+b}X'=Z_1Z_2 .
\end{equation}

The $X$ coordinates thus give the original integer calculation
and the $Z$ coordinates satisfy the same sum and product
identities in $\OO$. In either version $o$ is the final
vector of $X$ coordinates.

Set $B_\alpha=\max(1,\max_\sigma|\sigma\alpha|)$.
For each component $z$ of degree $i$, including intermediate
terms, choose successive bounds before choosing the indices,
\[
 \begin{aligned}
 D_z&\ge\max(1,|X|,B_\alpha^{-i}\max_\sigma|\sigma L|),\\
 h_X&=\log D_z,\qquad h_L=\log D_z+i\log B_\alpha .
 \end{aligned}
\]
The two boxes use $h_X,h_L$, respectively. For a single
coordinate omit $L$ and its bound. Start with $D_z=q$.
For a signed sum use the sum of the bounds, and for a
permutation permute the bounds. For either summand in a
decomposition of $z$ into two terms take $C_K e^aD_z$, where $C_K$
accounts for the fixed bases and rounding. For a product
take $3D_{z_1}D_{z_2}$.

Since $|\sigma Z|\le2B_\alpha^iD_z$, \eqref{packpairmult}
gives for the product of components $z_1,z_2$
\[
 |X'|\le D_{z_1}D_{z_2},\qquad
 B_\alpha^{-a-b}|\sigma L'|
       \le 3D_{z_1}D_{z_2}.
\]
An angular decomposition has boundedly many successive steps,
so the logarithmic width increases by $O_{K,q,\alpha}(\log\mathcal R)$.
The first factors have this same bound throughout. A sum of
at most $2B^2$ components adds at most
$\log(2B^2)=O(\log\mathcal R)$ and permutations preserve the
bounds. Induction on $i$ gives
\begin{equation}\label{packsize}
      h_X,h_L,\log\max(1,\max_\sigma|\sigma Z|)
                              =O_{K,q,\alpha}(i\log \mathcal R)
\end{equation}
throughout. Since $i\le k\le\mathcal R^{1/100}$, this verifies
$h\le\mathcal R$ for all sufficiently large $\mathcal R$,
independently of $n$.

The two fixed first lists and the two second lists at each
degree $2,\ldots,k$ require $2+2(k-1)=2k$ angular decompositions.
Each has $2B+3$ binary decompositions. Each of the $2(k-1)B^2$
products requires three, and there are $k-1$ decompositions
into upper and lower summands. Thus the number of applications
of the lattice estimate per scalar coordinate is
\[
 2k(2B+3)+6(k-1)B^2+k-1=O(k^3\mathcal R\log^2\mathcal R).
\]
For pairs we count once for $X$ and once for $L$. In either
case the error over $n$ positions is
\[
 O_{K,q,\alpha}\big(nk^3\mathcal R\log^2\mathcal R
                              \cdot\mathcal R^{-16}\big)
       =O_{K,q,\alpha}(n\mathcal R^{-13}).
\]

Let $\mathcal T$ be the graph tensor with all box variables.
In the paired case adjoin $A_0$ also at $10kD$ to obtain
$\mathcal T^*$, and put
\[
 \mathcal B_0=n\log q\,\big(W(K_1\vee\{10kD\})-W(K_1)\big).
\]
In the single case $(\mathcal T^*,\mathcal B_0)=(\mathcal T,0)$.
We use $H,J$ of Lemma~\ref{simultower}, restricting $J$ to $\F_q$.

\begin{proposition}\label{packreveal}
There is $\mathcal R_0=\mathcal R_0(K,q,\alpha)$ such that
for each $\mathcal R\ge\mathcal R_0$ and fixed $H,J$ as
above, there is $n_0$ for which the following holds for
every $n\ge n_0$, every $k=q^\ell\le\mathcal R^{1/100}$,
$\ell\ge1$, and both constructions.
\begin{equation}\label{packgain}
 \begin{aligned}
 J(\mathcal T^*)&\ge H(\mathcal T)+\mathcal B_0-O(n\mathcal R^{-13}),\\
 J(\mathcal T^*,b@V)-J(\mathcal T^*)&\ge
                          n(c_*\log q-O(\mathcal R^{-8})).
 \end{aligned}
\end{equation}
Here $b@V$ denotes the basis index $b\in\{0,\ldots,q-1\}^n$
at $V$, and $c_*=(\sqrt2-1)/2$. The implied constants may depend
on $K,q,\alpha$.
\end{proposition}
\begin{proof}
Before the decompositions, the independent diagonals have equal
geometric values in both characteristics. For $Q=H,J$ we have
$Q(T\otimes U)=Q(T)+Q(U)$ also on different point sets.

In the paired case the diagonal for $A_0$ is a separate
factor before and after adjoining $b=\pi Y$ at $V$.
Its enlargement to $10kD$ contributes exactly $\mathcal B_0$,
and it cancels in the increment for $b$. Thus that increment
in $J$ is the same $C_n$ as for the two diagonals of
Proposition~\ref{refseed}. At fixed geometry, taking
$T=\mathcal R^8$ there gives
\[
 \lim_{n\to\infty}\frac{C_n}{n\log q}
 \ge c_*-\tfrac12\mathcal R^{-8},
 \qquad
 \frac{C_n}{n\log q}\ge c_*-\mathcal R^{-8}\quad(n\ge n_0).
\]

The same limit bound also follows directly from
\cite[Theorem~16.1]{E}. Take $w=W_0$, $Z=(w,w)$,
$C=(-wT,-w)$, $K_0=\{O,Z\}$, $K_1=\{O,C,Z\}$ and
$S_{\rm fin}$ as above. Indeed
\[
 h_{K_0}=\max(0,w(s+r)),\qquad C\cdot P=-w(Ts+r)\le0
 \quad(s>0,\ r\ge-Ts).
\]
The horizontal span contains $[-T,T]\cup[0,w]$ since
$T=\mathcal R^8<w=\mathcal R^{1000}<\mathcal R^{1200}$.
At fixed $\mathcal R$ there are finitely many admissible
$k$, so one threshold suffices for all of them. For finitely
many digit positions take the maximum of these thresholds.

Apply \eqref{packsplit} to each decomposition, first in the
two characteristics and then with and without $b$ at $V$.
The other functions are adjoined where determined, with the
original indices retained. These adjunctions and repetitions
inside the corresponding convex hulls preserve both geometric
values. Summing the interval lengths gives
\[
 \begin{aligned}
 J(\mathcal T^*)-H(\mathcal T)
        &\ge\mathcal B_0-O_{K,q,\alpha}(n\mathcal R^{-13}),\\
 J(\mathcal T^*,b@V)-J(\mathcal T^*)
        &\ge C_n-O_{K,q,\alpha}(n\mathcal R^{-13}).
 \end{aligned}
\]
The stated bounds follow.
\end{proof}

\section{The residue of the selected sum on an angular interval}
\label{filtsec}

\sectionopening{In this section, we prove a lower bound for the
normalized increment of the residue of the signed sum in
Section~\ref{packsec}. We group the products by their first
component and compare the sum with a power.}

The angular localization, comparison with a power and radial
cancellation follow the method of \cite[Theorem~17.1,
Lemmas~18.1--18.2 and Proposition~18.3]{E}. For each coordinate
of a retained first component we use the same auxiliary
indeterminate at every degree. Two expressions for a sum of
second components give a common depth before we take the
infimal convolution.

\begin{theorem}\label{filtmain}
Fix $H,J$ as in Proposition~\ref{packreveal}. After
increasing $\mathcal R_0=\mathcal R_0(K,q,\alpha)$ if
necessary, the following holds for all
$\mathcal R\ge\mathcal R_0$ and all $n\ge n_0$ of that
proposition. Take
\[
 k=q^\ell\le\mathcal R^{1/100},\quad \ell\ge1,\qquad
                 \mathcal R^{-1/2}\le\tau\le1 .
\]
Let $\mathcal T^*$ be either tensor of Section~\ref{packsec}.
For a finite additive decomposition as in Section~\ref{finsec}
let $F$ be the minimum of its support functions. Assume
\[
 0\le F\le s_+,\qquad
 F(s,r)>0\ \Longrightarrow\
          s>0,\quad 1.9\le r/s\le3.1 .
\]
Then
\begin{equation}\label{filtineq}
 \frac1n R_{\mathcal T^*}(o\bmod q\,;\tau F)
       \ge\tau(\log q) I_F-O_{K,q,\alpha}(\tau \mathcal R^{-1/2}),
                       \qquad I_F=\int F\,d\mu .
\end{equation}
Here the additive group is $\F_q^n$ and $J$ is restricted
to $\F_q$. The threshold $n_0$ is independent of
$k,\tau,F$. The implied constant is uniform in
$\mathcal R,k,\tau,n$ and the defining list of polytopes.
\end{theorem}

\subsection{A polynomial decomposition of each retained first component}\label{ss:a-polynomial-decomposition-of-each-retained-first-component}

\sectionopening{In this subsection, we use the polynomial
decompositions of Section~\ref{powmasksec} to separate each
retained first component into two terms. Convexity gives a
strict inequality when the horizontal coordinates are
sufficiently far from their mean.}

Reduce the first integer coordinates modulo $q$, retaining
their notation. Apply the polynomial rules of Section~\ref{polsec}
with coordinatewise products. For a permutation the formula
\[
        (\pi Y)_i=\sum_j\one_{\pi(j)=i}Y_j
\]
gives the infimal convolution with the support function of the
polytope defining $\pi$. Put
\[
 c=\mathcal R^{-3},\qquad C=\mathcal R^2,\qquad
 \zeta=\mathcal R^{-3/2},\qquad Q(x)=\frac{(x-1)^2}{2q}.
\]
Let $\psi$ interpolate $Q$ linearly on $[1,q]$ with mesh at
most $\mathcal R^{-2}$. Extend it by zero to the left and by
the tangent at $q$ to the right. Then $\psi$ is convex and
$1$-Lipschitz, with $0\le\psi(x)\le x/2$ on $[1,q]$.
Write $\Phi_i(s)=i\psi(s/i)$.

For $1\le i\le k$,
$\sum_{j=1}^i s_j=s=it$ and $1+\chi\le t\le q-\chi$, we have
\begin{equation}\label{filtgap}
 \sum_{j=1}^i\psi(s_j)\ge
 \Phi_i(s)+\zeta\,\one_{\max_j|s_j-t|\ge\chi}.
\end{equation}
Indeed, with $\ell_t(x)=Q(t)+Q'(t)(x-t)$ we have on $[1,q]$
\[
 \psi(x)-\ell_t(x)\ge Q(x)-\ell_t(x)=\frac{(x-t)^2}{2q},
 \qquad 0\le\psi(t)-Q(t)\le\frac{\mathcal R^{-4}}{8q}.
\]

By the slopes of the two exterior rays,
\[
 \psi(x)-\ell_t(x)\ge
 \begin{cases}
 (t-1)^2/(2q),&x\le1,\\
 (q-t)^2/(2q),&x\ge q .
 \end{cases}
\]
Both bounds are at least $\chi^2/(2q)$. Thus if
$\max_j|s_j-t|\ge\chi$, then
\[
 \begin{aligned}
 \sum_j\psi(s_j)-i\psi(t)
  &=\sum_j(\psi(s_j)-\ell_t(s_j))-i(\psi(t)-Q(t))\\
  &\ge\frac{\chi^2}{2q}-\frac{k\mathcal R^{-4}}{8q}>\zeta
 \end{aligned}
\]
for large $\mathcal R$, since $\chi^2=\mathcal R^{-1}/k^2$
and $k\le\mathcal R^{1/100}$. Otherwise convexity suffices.
Taking $s_1=s_x$ and $s_2=\cdots=s_i=(s-s_x)/(i-1)$ gives
\[
 \psi(s_x)+\Phi_{i-1}(s-s_x)
 \ge\Phi_i(s)+\zeta\,\one_{|s_x-t|\ge\chi}\qquad(i\ge2).
\]

Put
\[
 D_0(s)=(q/c)(q+c-s)_+,\qquad p(s)=\min(\psi(s),D_0(s)).
\]
Prescribe depth $c'p$ for $Y$, $0<c'\le c$. Until we
return to the original units in \eqref{filtdiff}, write
\[
  \operatorname{depth}_{c'}(z)=\operatorname{depth}(z)/c'.
\]
All depth bounds in this calculation, including
$H_Z,H_{z-Z},H_{\mathcal Y_0}$ below, are in these units.
Minima, maxima and infimal convolution commute with
division by $c'$. For $z$ given on its defining polytope
we may use the unscaled support function as a weaker bound,
\[
   \operatorname{depth}_{c'}(z)\ge h_z/c'\ge h_z
       \qquad(h_z\ge0,\ c'\le1).
\]
The Lipschitz bound for $p$ gives
\[
 |p(s)-p(s-s')|\le(q/c)|s'|
       \le h_S(s',r')=\mathcal R^{1200}(|s'|+(-r')_+).
\]
Hence $\operatorname{depth}_{c'}(b)\ge p$ for $b=\pi Y$.

For $1\le s\le q+c$ at most one summand of each decomposition
has support function below $C$, by Section~\ref{packsec}.
If $z=\sum_j z_j$ has $\operatorname{depth}_{c'}(z)\ge p$
and $h_{z_i}<C$, then
\[
 z_i=z-\sum_{j\ne i}z_j,\qquad
 \operatorname{depth}_{c'}(z_i)\ge\min(p,C)=p .
\]
For all other summands $h_{z_j}\ge C$ suffices. Thus $u,a_-$
and all first components have depth $p$, which vanishes outside
this range.

For every retained first component $x$ take a single polynomial
decomposition
\[
 x=X_x+E_x,\qquad
 \operatorname{depth}_{c'}(X_x)\ge\psi(s),\qquad
 \operatorname{depth}_{c'}(E_x)\ge\max(D_0(s),h_x(P)).
\]
Indeed,
\[
 \min\{\psi,\max(D_0,h_x)\}\le\max(p,h_x).
\]
At zero $\psi(0)=0<D_0(0)$ and the second convex function
has a unique maximizing affine form. Use one auxiliary
indeterminate per coordinate for that function, the same at
every degree, with the vanishing downward perturbations of
Section~\ref{polsec}.

For this split and the subsequent convolutions, lower the
intercepts as in Section~\ref{polsec}. The perturbed minimum $f$
and the available depth $g$ then satisfy Definition~\ref{polavailable},
\[
 f(P)\le g(P)\quad(P\in\R^2),\qquad f(0)<g(0).
\]
Apply Theorem~\ref{powmask} successively, allowing unbounded convex
functions and polynomials in earlier auxiliary indeterminates.
Each increment vanishes after subtraction of the reference value.
This avoids applying \eqref{powenv} to the auxiliary polynomials.

Since $X_x=x-E_x$ we have
$\operatorname{depth}_{c'}(X_x)\ge\max(\psi,h_x)$.
Write $S_1,S_2$ for the sums of the $X_x$ arising from the two pairs,
respectively. Then $\widehat u=\pi S_1-S_2$ has depth $\psi(s)$
everywhere, and
\begin{equation}\label{filterror}
 \operatorname{depth}_{c'}(u-\widehat u)\ge C
               \qquad(1\le s\le q-2q\chi).
\end{equation}
Indeed for $1/2\le s\le q-q\chi$,
\[
 D_0(s)\ge q^2\chi/c>C,\qquad
 h_x(P)<C\ \Longrightarrow\
 -U<-T-2\mathcal R^{-998}<r/s<-2g .
\]
The lower slope bound follows from $K_c$, the upper from $K_1$
or the lower polytope. The point is inside the open sector
of the first component, so every component with $h_x(P)<C$
is retained. Thus $Y-S_1$ and $a_--S_2$ have depth at least
$C$ there, by the bounds for the $E_x$ and the omitted terms.

Now $u-\widehat u=\pi(Y-S_1)-(a_--S_2)$. In the convolution
with $h_S$, a displacement $P'=(s',r')$ satisfies
\[
 h_S(P')<C\ \Longrightarrow\
 |s'|\le\mathcal R^{-1198},\qquad r-r'\le r+\mathcal R^{-1198}.
\]
This keeps $s-s'$ in the preceding interval for
$1\le s\le q-2q\chi$. If $h_S(P')\ge C$, this term alone
suffices for any required lower bound at most $C$.

\subsection{Grouping the second components}\label{ss:grouping-the-second-components}

\sectionopening{In this subsection, we prove the depth estimate
by induction on the degree. For each first component we apply
the multiplication rule of Section~\ref{polsec} to a sum of
second components selected by the slope.}

For $1\le i\le k$ set
\[
 \begin{aligned}
 a_i&=16q(k+i)\chi,& J_i&=[1+a_i,q-a_i],\\
 L_i&=10qkT(k-i+1),& e&=a_k=32q\mathcal R^{-1/2}.
 \end{aligned}
\]
Thus $L_1+2<U$. Jensen's inequality for the infimal
convolution gives everywhere
\[
 \operatorname{depth}_{c'}(\widehat u^i)(P)
 \ge\inf_{\sum P_\nu=P}\sum_{\nu=1}^i\psi(s_\nu)
 =\Phi_i(s).
\]
We prove
\begin{equation}\label{filtband}
 \operatorname{depth}_{c'}(v_i-\widehat u^i)\ge\Phi_i(s)+\zeta
                \qquad(s/i\in J_i,\ r\le L_i).
\end{equation}
Then \eqref{filtband} and
$v_i=(v_i-\widehat u^i)+\widehat u^i$ give $v_i$ depth
$\Phi_i(s)$ on the same set. For $i=1$ use $v_1=u$,
$J_1\subset[1,q-2q\chi]$ and \eqref{filterror}.

Let $i\ge2$. For the first pair take $\theta=\pi^{-1}$ and
in the second $\theta=\mathrm{id}$. Write
\[
 z=\theta v_{i-1}=\sum_{y\in\mathcal Y}y,\qquad
 Z=\theta\widehat u^{i-1},
\]
with $\mathcal Y$ the complete list of second components.
The depth $H_Z$ of $Z$ satisfies $H_Z(P_y)\ge\Phi_{i-1}(s_y)$
everywhere. By induction the depth $H_{z-Z}$ satisfies
$H_{z-Z}(P_y)\ge\Phi_{i-1}(s_y)+\zeta$ whenever
\[
 1+a_{i-1}+q\chi\le\frac{s_y}{i-1}\le q-a_{i-1}-q\chi,
 \qquad r_y\le L_{i-1}-1 .
\]
Indeed $\Phi_{i-1}$ is $1$-Lipschitz, so
$|\Phi_{i-1}(s_y-s')-\Phi_{i-1}(s_y)|\le h_S(P')$.
In the second estimate, $h_S(P')<C$ keeps the displaced point
within the induction range. If $h_S(P')\ge C$, then
$C>\Phi_{i-1}(s_y)+\zeta$ on the indicated set.

Fix a retained first component $x$. We claim that
\begin{equation}\label{filtgroup}
 \operatorname{depth}_{c'}\Big(\sum_{y\ {\rm retained}}w_{xy}
              -X_xZ\Big)\ge\Phi_i(s)+\zeta
\end{equation}
whenever
\[
 1+a_i-q\chi\le t=s/i\le q-a_i+q\chi,\qquad r\le L_i+1.
\]
At such a point put
\[
 \mathcal Y_0=\{y\text{ retained}:r/s\in I_{w_{xy}}\},
 \qquad A_{\mathcal Y_0}=\sum_{y\in\mathcal Y_0}y-Z ,
\]
including both endpoints of each interval. Since $x=X_x+E_x$,
\[
 \begin{aligned}
 \sum_{y\ {\rm retained}}w_{xy}-X_x Z
  ={}&\sum_{y\ {\rm retained},\,y\notin \mathcal Y_0}w_{xy}
       -\sum_{y\in \mathcal Y_0}(xy-w_{xy})\\
    &+\sum_{y\in \mathcal Y_0}E_x y+X_x A_{\mathcal Y_0} .
 \end{aligned}
\]

The first two sums have depth at least $C$ by the angular
support bounds. For $y\in\mathcal Y_0$ consider the convolution
for $E_x y$ at $P=P_x+P_y$. If both $h_x(P_x),h_y(P_y)<C$,
Lemma~\ref{packrestrict} gives
\[
 |s_x-t|\le65s\chi/64<3qi\chi,\qquad
 s_x\le q-q\chi,\qquad D_0(s_x)>C.
\]
If either support function is at least $C$, that term alone
suffices. Thus the third sum also has depth at least
$C>\Phi_i(s)+\zeta$.

For $L\subseteq\mathcal Y$ set
$m_L=\min(\{C\}\cup\{h_y:y\in L\})$, so $m_\varnothing=C$.
The polynomial identities
\[
 A_{\mathcal Y_0}
   =\sum_{y\in\mathcal Y_0}y-Z
   =(z-Z)-\sum_{y\in\mathcal Y\setminus\mathcal Y_0}y
\]
use the same indeterminates. By the maximum rule of
Section~\ref{polsec} they give the single depth
\[
 H_{\mathcal Y_0}=\max\big\{\min(H_Z,m_{\mathcal Y_0}),
               \min(H_{z-Z},m_{\mathcal Y\setminus\mathcal Y_0})\big\}.
\]
We take its infimal convolution with $\max(\psi,h_x)$
for $X_x$. It suffices to treat $h_x(P_x)<C$.

If $m_{\mathcal Y_0}(P_y)=C$ and $|s_x-t|\ge\chi$, the first
minimum and \eqref{filtgap} give
\[
 \begin{aligned}
 \psi(s_x)+H_{\mathcal Y_0}(P_y)
 &\ge\psi(s_x)+\min(\Phi_{i-1}(s_y),C)\\
 &\ge\min(\Phi_i(s)+\zeta,C)=\Phi_i(s)+\zeta .
 \end{aligned}
\]

Otherwise either $|s_x-t|<\chi$ or $m_{\mathcal Y_0}(P_y)<C$.
In the latter case apply Lemma~\ref{packrestrict} to a
$y\in\mathcal Y_0$ with $h_y(P_y)<C$. In either case
\[
 \begin{aligned}
 |s_x-t|&\le3qi\chi,\qquad 1\le s_x\le q-q\chi,\\
 \left|\frac{s_y}{i-1}-t\right|
      &=\frac{|s_x-t|}{i-1}\le6q\chi .
 \end{aligned}
\]
Since $a_i-a_{i-1}=16q\chi$, this leaves a margin of
$(16-1-6)q\chi=9q\chi$ inside $J_{i-1}$. In particular
$i-1\le s_y\le q(i-1)$, so uniqueness after
Lemma~\ref{packrestrict} applies. Also $K_c$ gives
\[
 r_x\ge-Ts_x-\mathcal R^{-998},\qquad
 r_y\le L_i+1+Tq+\mathcal R^{-998}<L_{i-1}-1 .
\]

We show $m_{\mathcal Y\setminus\mathcal Y_0}(P_y)=C$.
If $m_{\mathcal Y_0}(P_y)<C$, the unique component with
support function below $C$ belongs to $\mathcal Y_0$.
Otherwise $|s_x-t|<\chi$. If $y\notin\mathcal Y_0$ had
$h_y(P_y)<C$, the upper polytope would give
$2g<r_y/s_y\le L_1<U$. Hence $y$ belongs to a retained
positive interval. The two slopes lie in $I_x,I_y$ and
\[
 \frac rs=\frac{s_x}{s}\frac{r_x}{s_x}
             +\left(1-\frac{s_x}{s}\right)\frac{r_y}{s_y},
 \qquad
 \left|\frac{s_x}{s}-\frac1i\right|
       =\frac{|s_x-t|}{s}<\chi .
\]
By \eqref{packinterval} this puts $r/s$ in the closed interval
$I_{w_{xy}}$, contradicting $y\notin\mathcal Y_0$.

The second minimum now gives, by convexity,
\[
 \begin{aligned}
 \psi(s_x)+H_{\mathcal Y_0}(P_y)
 &\ge\psi(s_x)+\min(\Phi_{i-1}(s_y)+\zeta,C)\\
 &\ge\min(\Phi_i(s)+\zeta,C)=\Phi_i(s)+\zeta .
 \end{aligned}
\]
For each fixed subset of the retained second components,
the identity for $\sum_{y\ {\rm retained}}w_{xy}-X_xZ$
gives a depth on the entire plane. We may take the maximum
over these finitely many identities before evaluating at $P$.
Thus the choice of $\mathcal Y_0$ depending on $P$ proves
\eqref{filtgroup}.

Sum over $x$ and apply the outer permutation to the first sum.
For $s/i\in J_i$, $r\le L_i$ and $h_S(P')<C$, the bounds $|s'|\le\mathcal R^{-1198}$ and
$-r'\le\mathcal R^{-1198}$ keep $P-P'$ in the range of
\eqref{filtgroup}. Subtract the second sum. For each central index the same
auxiliary indeterminates give
\[
 \pi(S_1\,\pi^{-1}\widehat u^{i-1})-S_2\widehat u^{i-1}
 =(\pi S_1-S_2)\widehat u^{i-1}=\widehat u^i .
\]
This proves \eqref{filtband} with $R_i$ in place of $v_i$.
For $i=k$ we have $R_k=v_k$.

For $i<k$ write $R_i=v_i+(R_i-v_i)$. The support bounds give
\[
 \begin{aligned}
 r/s\ge-2g&\ \Longrightarrow\ \operatorname{depth}_{c'}(R_i-v_i)\ge C,\\
 r/s<-2g&\ \Longrightarrow\ \operatorname{depth}_{c'}(v_i)\ge C .
 \end{aligned}
\]
In the first case subtract the lower summand from $R_i$.
In the second we need the stronger depth for $\widehat u^i$.
Before convolution, combine the depth $\psi$ of $\widehat u$
with that from $\widehat u=u-(u-\widehat u)$.

Let $P=\sum_{\nu=1}^i P_\nu$. If
$\max_\nu|s_\nu-s/i|\ge\chi$, apply \eqref{filtgap}.
Otherwise $s_\nu\in[1,q-2q\chi]$ for every $\nu$ and
\[
  \min_\nu\frac{r_\nu}{s_\nu}
  \le \sum_{\nu=1}^i\frac{s_\nu}{s}\frac{r_\nu}{s_\nu}
   =\frac rs<-2g .
\]
At a minimizing index the upper polytope of $u$ and
\eqref{filterror} give depth at least $C$ for $\widehat u$.
The maximum taken before convolution therefore gives
$\widehat u^i$ depth at least $\Phi_i(s)+\zeta$ in the
second case. This completes \eqref{filtband}.

Put $I=[1+2e,q-2e]$. For $s/k\in I$ and $1.9\le r/s\le3.1$
we have $r\le3.1qk<L_k$. Since $k=q^\ell$, additivity of the
$\ell$th iterate of Frobenius gives
\[
 o-b=(o-\widehat u^k)+(\widehat u-u)^k-a_- .
\]
Here $u^k=u$ holds pointwise over $\F_q$, while $\widehat u^k$
is a power in the polynomial ring. By the power rule
and \eqref{filterror}, since $s/k\in I\subset[1,q-2q\chi]$,
\[
 \operatorname{depth}_{c'}((\widehat u-u)^k)(P)
 \ge k\,\operatorname{depth}_{c'}(\widehat u-u)(P/k)\ge kC .
\]
By \eqref{filtband} at $i=k$ and the lower polytope,
\[
 \operatorname{depth}_{c'}(o-\widehat u^k)\ge\Phi_k(s)+\zeta,
 \qquad \operatorname{depth}_{c'}(a_-)\ge\mathcal R^3s .
\]

Combine the calculations for all subsets, using the same $X_x,E_x$
at every degree. For fixed $\mathcal R,n,k,c'$ and polytopes, let
$C_{\rm amp}\ge1$ bound the amplification of the normalized error, including
the factor $k$ from Frobenius. Given $\epsilon>0$, take the initial
perturbations of size at most $\delta_0$ with
\[
 C_{\rm amp}\delta_0\le\min\{\epsilon/c',\zeta/2\}.
\]
The estimates hold simultaneously before evaluation at $P$.
Returning to the original normalization gives
\begin{equation}\label{filtdiff}
 \operatorname{depth}(o-b)\ge c'\big(k\psi(s/k)+\zeta/2\big)
        \qquad(s/k\in I,\ 1.9\le r/s\le3.1).
\end{equation}

\subsection{Cancellation in the radial integrals}\label{ss:cancellation-in-the-radial-integrals}

\sectionopening{In this subsection, we cancel the common radial
term in the upper and lower estimates. This yields the bound
for the normalized increment used in Section~\ref{carrysec}.}

\begin{proof}[Conclusion of Theorem~\ref{filtmain}]
For $d_j(x)=(\min(x-1-je,q-je-x))_+$ put
\[
 \begin{aligned}
 H_0(P)&=\min\{\Phi_k(s),(qk/e)d_1(s/k),(L_k-r)_+\},\\
 G(P)&=\min\{\tau F(P),(qk/e)d_2(s/k)\}.
 \end{aligned}
\]
Both functions are bounded and vanish near zero, with
$\operatorname{supp}H_0\subseteq\{s/k\in J_k,\ r\le L_k\}$.
Since $\Phi_k(s)\le s/2$ for $1\le s/k\le q$ and $\tau F\le s_+$,
\[
 \begin{aligned}
 G(P)>0&\ \Longrightarrow\
 s/k\in I,\quad r\le3.1qk,\quad H_0(P)=\Phi_k(s),\\
 1+3e\le s/k\le q-3e&\ \Longrightarrow\ G(P)=\tau F(P).
 \end{aligned}
\]
Indeed $d_1\ge e$ on $I$ and $d_2\ge e$ on the inner interval.

For all coordinates of $Y,o$ take the three lists of
prescribed polynomial depths
\[
 \mathcal P_0=(cp,cH_0),\qquad
 \mathcal P_1=(0,G),\qquad
 \mathcal P_v=((1-v)cp,(1-v)cH_0+vG).
\]
All these depths are bounded and vanish for $s\le1$.
For Lemma~\ref{polconv} the projection formula gives, even
with $r$ unrestricted,
\[
 \nu_t\{s\ge1\}\le\Lambda\{s\ge1\}=\int_1^\infty\frac{ds}{s^2}=1 .
\]
Put
\[
 \Gamma=\{s>0,\ r>s\},\qquad
 D_\psi=\left(\int_\Gamma s\,d\mu\right)
                         \int_1^q\psi(x)\frac{dx}{x^2}.
\]

For $\mathcal P_0$ use \eqref{filtband} with $c'=c$ to obtain
the prescribed depth of $o$. We may let the uniform error
tend to zero at fixed data since $H_0$ vanishes near zero.
Theorem~\ref{powmask} then gives
\[
       C_t(\mathcal P_0)/n\le\int(cp-h_{K_1})_+\,d\Lambda .
\]
For $s>0$ use $x=s$ on each ray of unit direction $\theta$.
The radial density is $s(\theta)\,dx/x^2$. For $r<-s$ bound
the integrand by $cp$ and reflect in the horizontal axis.
Since $p=\psi$ on $[1,q]$ and $p=0$ beyond $q+c$,
\[
 \int_{\{s>0,\ r<-s\}}cp\,d\Lambda
  =c\left(\int_\Gamma s\,d\mu\right)\int_1^{q+c}p(x)\frac{dx}{x^2}
  =cD_\psi+O_q(c^2).
\]

For $s>0,\ r\ge-s$, positivity requires
\[
      0\le W_0(s+r)\le h_{K_1}(P)<cp(s),
      \qquad 0\le 1+r/s\ll_q c/W_0 .
\]
This angular range contributes $O_q(c^2/W_0)$. Consequently
\[
 C_t(\mathcal P_0)/n\le cD_\psi+O_q(c^2),\qquad
 C_t(\mathcal P_1)\le R_{\mathcal T^*}(o\bmod q\,;\tau F).
\]

For the second inequality apply Lemma~\ref{polconv} with the
single polytope $\{O\}$ for each coordinate of $Y$ and the
prescribed joint decomposition for $o$. The former adds no
increment and the latter suffices since $G\le\tau F$.
Choose
\[
       v=\frac{c\zeta}{4qk\tau+c\zeta},\qquad
       c'=(1-v)c,\qquad vG\le vqk\tau=c'\zeta/4 .
\]

Apply \eqref{polread} to $\mathcal P_v$ for all components of
$b$ at $V=(-1,1)$, with
\[
 \rho(P)=k^{-1}\max(s,T^{-1}\|P\|_\infty),\qquad
 \Omega=\{1\le\rho\le q\}.
\]
The two radii on each ray have ratio $q$. On $s\le0$ the
common polytope gives depth at least $W_0(-s)_+$. Positivity
of the integrand requires $r>(W_0-1)|s|$, a set of angles of
length $O(W_0^{-1})$. The contribution is $O_q(W_0^{-1})$.
On $s>0$ the integral at depth zero is
\[
 \int_{\Omega\cap\{s>0\}}(r-s)_+\,d\Lambda
       =(\log q)\int_\Gamma(r-s)\,d\mu=c_*\log q.
\]

We subtract two terms. On $1+2c\le r/s\le T$, $s>0$,
the shell is $1\le x=s/k\le q$. The identity $b^k=b$
for residues and the power rule give depth
$c'k p(s/k)=c'k\psi(x)$ there. Where $G>0$,
$b=o-(o-b)$ and \eqref{filtdiff} give depth at least
\[
 \min\{c'k\psi(x)+vG,c'(k\psi(x)+\zeta/2)\}
                          =c'k\psi(x)+vG .
\]
Where $G=0$ the power rule suffices. Since $G>0$ implies
$s/k\in I$ and $1.9\le r/s\le3.1$, the finite identities
above give, on the whole plane, the following depth of $b$
after $\mathcal P_v$ in the sense of
Definition~\ref{polavailable},
\[
                  \max\{h_{K_c},c'k p(s/k)+vG\}.
\]

For large $\mathcal R$ every slope with $G>0$ lies in
$[1+2c,T]$. On this range with $P\in\Omega$ and $s>0$,
\[
 h_{K_c}=0,\qquad
 c'k\psi(x)+vG\le c's/2+c'\zeta/4\le2cs\le r-s .
\]

Write $\Gamma'=\{s>0,\ 1+2c\le r/s\le T\}$. The radial
density in $x=s/k$ is $s(\theta)\,dx/(kx^2)$. Since
$\mu(\Gamma\setminus\Gamma')\ll c+1/T$, the first term is
\[
 \begin{aligned}
 \int_{\Omega\cap\Gamma'}c'k\psi(s/k)\,d\Lambda
 &=c'\left(\int_{\Gamma'}s\,d\mu\right)
                         \int_1^q\psi(x)\frac{dx}{x^2}\\
 &\ge c'D_\psi-O_q(c'(c+1/T)).
 \end{aligned}
\]
For the second term use $F(\lambda\theta)=\lambda F(\theta)$
for $\lambda>0$. On the inner interval $1+3e\le x\le q-3e$
we have $G=\tau F$, so for $s(\theta)>0$,
\[
 G\big(kx\theta/s(\theta)\big)\frac{s(\theta)}{kx^2}
        =\frac{\tau F(\theta)}x .
\]
All directions with $F>0$ belong to $\Gamma'$, so
\[
 \int_\Omega vG\,d\Lambda
 \ge v\tau I_F\log\frac{q-3e}{1+3e}
 \ge v\tau I_F(\log q-O_q(e)).
\]

Combining \eqref{packgain}, \eqref{polread} and the convexity
in Lemma~\ref{polconv}, we obtain
\[
 \begin{aligned}
 c'D_\psi+v\tau I_F(\log q-O_q(e))-O(\mathcal R^{-8}+c^2)
    &\le\limsup_{t\to\infty} C_t(\mathcal P_v)/n\\
    &\le c'D_\psi+v R_{\mathcal T^*}(o\bmod q\,;\tau F)/n
                                                   +O_q(c^2).
 \end{aligned}
\]

Here the order of limits is that of Proposition~\ref{polshell}.
Fix $\mathcal R,n,k,\tau$ and the polytopes. With the
notation of its proof, let the perturbations tend to zero
at fixed $t,\eta,R$, then take $\eta\downarrow0$ and
$R\to\infty$ in this order. The tail estimate is needed
only at fixed $t$. Finally let the number of copies tend
to infinity before $t\to\infty$.

Cancel $c'D_\psi$ and divide by $v$. Since
$0\le I_F\le\int s_+\,d\mu=1$ and $e=O_q(\mathcal R^{-1/2})$,
the error from the logarithm is $O_q(\tau\mathcal R^{-1/2})$.
For the remaining errors use
\[
 \begin{aligned}
 \frac{\mathcal R^{-8}+c^2}{v}
 &= (\mathcal R^{-8}+c^2)
                 \left(1+\frac{4qk\tau}{c\zeta}\right)\\
 &= O_q(\mathcal R^{-6}+k\tau\mathcal R^{-3/2})
  = O_q(\tau\mathcal R^{-1/2})
 \end{aligned}
\]
by $k\le\mathcal R^{1/100}$ and $\tau\ge\mathcal R^{-1/2}$.
This proves \eqref{filtineq}.
\end{proof}

\Needspace{9\baselineskip}
\part{Integral interpolation and the successive digits}\label{part:digits}

\section{An integral norm correction for the higher positions}
\label{normcut}

\sectionopening{In this section, we construct the two polynomials
used at the higher digit positions in Section~\ref{highsec}.
The first is divisible by a prescribed power of a linear form.
The second interpolates the integers $0\le b<B_\circ$ with
multiplicity $k$, where $B_\circ$ increases with $m$.}

These polynomials replace the binary correction of
\cite[\S\S19--20]{E}. One conjugate linear form gives the
specified local condition. Truncating a reciprocal series
forces a lower bound on the degree in the auxiliary variables.
Their coefficients and the multiplier at each digit position
then absorb the denominators of Hermite interpolation.

Fix an odd prime $q$, $e\ge2$ and an integer $m\ge1$.
For a primitive $2^e$-th root
of unity $\zeta$ put
\[
 E=K(\zeta),\qquad g=[E:K],\qquad a=\operatorname{ord}_{2^e}(q).
\]
At the mixed residue place take $a$ independent auxiliary
residues with integer representatives $A_i\in\{0,\ldots,q-1\}$.
We use
\[
 L=\gamma b+T_{\rm pad}\sum_{0\le i<a}A_i\zeta^i,\qquad
 b\in\Z,\quad \gamma,T_{\rm pad}\in\OO\setminus\{0\}.
\]

\subsection{An optimal homogeneous correction}\label{ss:an-optimal-homogeneous-correction}

\sectionopening{In this subsection, we determine the least
degree compatible with the prescribed congruence and
divisibility by a power of the specified linear form.
This power will be used in the ideal filtration of
Section~\ref{atomsec}.}

Take independent variables $B,Z_0,\ldots,Z_{a-1}$, with
$B$ representing the integer to be corrected.
For $G_E=\operatorname{Gal}(E/K)$ put
\[
 Z_\sigma=\sum_{i<a}\sigma(\zeta)^i Z_i,\qquad
 N(T)=\prod_{\sigma\in G_E}(1+T Z_\sigma)^m,\qquad
 H_i=[T^i]N(T)^{-1}.
\]

The coefficients of $N,H_i$ are $G_E$-invariant algebraic
integers, hence belong to $\OO$. For $l\ge1$ set
$k=mg+l-1$ and define
\begin{align}
 U(B,\mathbf Z)&=\prod_\sigma(B+Z_\sigma)^m
                       \sum_{i=0}^{l-1}H_i B^{l-1-i},\label{normkeep}\\
 C(B,\mathbf Z)&=B^k-U(B,\mathbf Z)
                =\sum_{j=l}^k B^{k-j} C_j(\mathbf Z).
                    \label{normremove}
\end{align}

\begin{proposition}\label{normcutoptimal}
In \eqref{normremove}, $C_j$ is homogeneous of degree $j$.
At every embedding the coefficient norms satisfy
\[
              \|U\|_1+\|C\|_1\le\exp(O(k\log(2a))).
\]
For $a\ge2$, $k$ is the least degree $n$ of a homogeneous
$P\in K[B,\mathbf Z]$ satisfying
\[
 P\equiv B^n\pmod{(Z_0,\ldots,Z_{a-1})^l},\qquad
 (B+Z_{\rm id})^m\mid P\quad\text{in }E[B,\mathbf Z].
\]
\end{proposition}
\begin{proof}
Each $H_i$ is homogeneous of degree $i$ in $\mathbf Z$.
Homogenizing
\[
        N(T)\sum_{i=0}^{l-1}H_iT^i\equiv1\pmod{T^l}
\]
to degree $k$ gives the expansion of $C$. At every embedding,
$(1+aT)^{mg}$ and $(1-aT)^{-mg}$ majorize the coefficient
norms of $N(T)$ and its reciprocal. Hence
\[
 \begin{aligned}
 \|U\|_1&\le(1+a)^{mg}\sum_{i<l}\binom{mg+i-1}{i}a^i
       \le (1+a)^{mg}2^k a^{l-1},\\
 \|C\|_1&\le1+\|U\|_1.
 \end{aligned}
\]

For minimality assume $a\ge2$. Since $P\in K[B,\mathbf Z]$,
\[
 (B+Z_\sigma)^m\mid\sigma(P)=P\qquad(\sigma\in G_E).
\]
The monic linear forms are pairwise coprime in $E[B,\mathbf Z]$
since their $Z_1$ coefficients $\sigma(\zeta)$ are distinct. Hence
\[
 \begin{aligned}
 P&=\prod_{\sigma\in G_E}(B+Z_\sigma)^m\,R,\\
 R(1,Z_0,0,\ldots,0)&\equiv(1+Z_0)^{-mg}\pmod{Z_0^l}.
 \end{aligned}
\]
The coefficient of $Z_0^{l-1}$ is
$(-1)^{l-1}\binom{mg+l-2}{l-1}\ne0$ in characteristic zero.
Hence $n-mg=\deg R\ge l-1$.
\end{proof}

Take $l=m$ in \eqref{normkeep}. Under the substitution
\[
 B=b,\qquad Z_i=T_{\rm pad}A_i/\gamma,\qquad
 B+Z_{\rm id}=L/\gamma,
\]
$U$ retains $m$ factors $L/\gamma$, whereas every monomial
of $C$ has degree at least $m$ in the auxiliary variables.
Since \eqref{normremove} uses only the original coordinates
and coefficients in $K$, the integral decompositions of
distinct monomials need not respect the Galois action.

\subsection{The full cyclotomic resultant}\label{vthreeres}

\sectionopening{In this subsection, we replace the relative norm
of Subsection~\ref{ss:an-optimal-homogeneous-correction} by the full
cyclotomic resultant. The recurrence in Section~\ref{highsec}
then uses a polynomial over $\Z$ independent of
$K\cap\Q(\zeta)$.}

Write
\[
 g_{\rm cyc}=2^{e-1},\quad
 Z_{[u]}=\sum_{i=0}^{a-1}\zeta^{ui} Z_i,\quad
 \mathcal U_e=\{1\le u<2^e:u\ {\rm odd}\}.
\]
Thus $Z_{[1]}=Z_{\rm id}$. We use $e\ge2$.

\begin{proposition}[Integral cyclotomic correction]\label{vthreecyc}
For $l\ge1$ put $k_{\rm cyc}=mg_{\rm cyc}+l-1$ and
\[
 \begin{aligned}
 N_{\rm cyc}(T)
 &=\operatorname{Res}_X\left(X^{g_{\rm cyc}}+1,\
                   1+T\sum_{i<a}X^i Z_i\right)^m,\\
 H_i^{\rm cyc}&=[T^i]N_{\rm cyc}(T)^{-1},\\
 U_{\rm cyc}&=\prod_{u\in\mathcal U_e}(B+Z_{[u]})^m
                    \sum_{i=0}^{l-1}H_i^{\rm cyc}B^{l-1-i},
 \qquad C_{\rm cyc}=B^{k_{\rm cyc}}-U_{\rm cyc}.
 \end{aligned}
\]
Then $U_{\rm cyc},C_{\rm cyc}\in\Z[B,\mathbf Z]$ are homogeneous
of degree $k_{\rm cyc}$, and
\[
 (B+Z_{[1]})^m\mid U_{\rm cyc}\ \text{ over }E,\qquad
 C_{\rm cyc}\in(Z_0,\ldots,Z_{a-1})^l,\qquad
 \|U_{\rm cyc}\|_1+\|C_{\rm cyc}\|_1\le e^{O(k_{\rm cyc}\log(2a))}.
\]
If $a\ge2$, the minimum degree with rational coefficients
under the congruence and divisibility conditions of
Proposition~\ref{normcutoptimal} is $k_{\rm cyc}$.
\end{proposition}
\begin{proof}
Over $\Z[T,\mathbf Z]$ multiplication by the second polynomial
on the quotient by $X^{g_{\rm cyc}}+1$ has a square matrix
in the basis $1,X,\ldots,X^{g_{\rm cyc}-1}$. Its determinant
is the resultant in the indicated order. Over the fraction
field with $\zeta$ adjoined, evaluation at the distinct
roots $\zeta^u$ diagonalizes the matrix. Thus
\[
 N_{\rm cyc}(T)=\prod_{u\in\mathcal U_e}(1+T Z_{[u]})^m
            \in\Z[T,\mathbf Z],\qquad N_{\rm cyc}(0)=1 .
\]

The determinant identity remains valid under specialization,
even if the second degree drops. For $N_{\rm cyc}=\sum_i N_i T^i$,
\[
 H_0^{\rm cyc}=1,\qquad
 H_j^{\rm cyc}=-\sum_{i=1}^{\min(j,mg_{\rm cyc})}
                           N_iH_{j-i}^{\rm cyc}.
\]
This proves integrality and homogeneity of degree $j$ without
division. In the Laurent polynomial ring in $B$ we have
\[
 U_{\rm cyc}=B^{k_{\rm cyc}}N_{\rm cyc}(B^{-1})
                     \sum_{i<l}H_i^{\rm cyc}B^{-i}.
\]
Indeed, for $P(T)=N_{\rm cyc}(T)\sum_{i<l}H_i^{\rm cyc}T^i$,
\[
 P\equiv1\pmod{T^l},\quad \deg P\le k_{\rm cyc},\qquad
 C_{\rm cyc}=-\sum_{i=l}^{k_{\rm cyc}}[T^i]P\,B^{k_{\rm cyc}-i}.
\]
Each $[T^i]P\in\Z[\mathbf Z]$ is homogeneous of degree $i$,
so $C_{\rm cyc}\in(Z_0,\ldots,Z_{a-1})^l$. The factor
at $u=1$ gives the divisibility of $U_{\rm cyc}$.

Every embedding preserves $|\,\zeta^u\,|=1$. Put $d'=mg_{\rm cyc}$.
By the binomial series and the triangle inequality,
\[
 \begin{aligned}
 \|H_i^{\rm cyc}\|_1&\le\binom{d'+i-1}{i}a^i,\\
 \|U_{\rm cyc}\|_1&\le (1+a)^{d'}a^{l-1}
                        \binom{d'+l-1}{l-1},\\
 \|C_{\rm cyc}\|_1&\le1+\|U_{\rm cyc}\|_1.
 \end{aligned}
\]
Put $D=(B+Z_{[1]})^m$. Since $D$ is monic in $B$,
\[
 (D)E[B,\mathbf Z]\cap\Q(\zeta)[B,\mathbf Z]
       =(D)\Q(\zeta)[B,\mathbf Z]
\]
by uniqueness of the remainder. Apply Proposition~\ref{normcutoptimal}
to $\Q(\zeta)/\Q$. Distinctness in the minimality argument requires
$Z_1$, hence $a\ge2$.
\end{proof}

\paragraph{Dependence on the coefficient field.}
For $K=\Q(i)$, $e=3$, one has $[K(\zeta_8):K]=2$ and
$g_{\rm cyc}=4$. For instance $q=5$ gives
$a=\operatorname{ord}_8(5)=2$. With $l=m$ the two degrees are
$3m-1$ and $5m-1$. To see the cancellation explicitly, take
$m=l=2$. Since $\prod_{u\in\mathcal U_3}(X-\zeta_8^u)=X^4+1$,
\[
 \begin{aligned}
 N_{\rm cyc}(T)&=\big((1+TZ_0)^4+T^4Z_1^4\big)^2,\\
 H_0^{\rm cyc}&=1,\qquad H_1^{\rm cyc}=-8Z_0,\\
 U_{\rm cyc}&=\big((B+Z_0)^4+Z_1^4\big)^2(B-8Z_0)\\
 &\equiv (B^8+8B^7Z_0)(B-8Z_0)
                \equiv B^9\pmod{(Z_0,Z_1)^2}.
 \end{aligned}
\]
The factor with $u=1$ occurs twice before expansion. The
example concerns only the algebraic identity. For the digit
construction we use the growing $e$ of Section~\ref{lowsec}
and $l=m$ in the full product.

The substitution above gives, in $E$,
\[
 U_{\rm cyc}(b,T_{\rm pad}\mathbf A/\gamma)
       =(L/\gamma)^m
         \left.\frac{U_{\rm cyc}}{(B+Z_{[1]})^m}
                         \right|_{B=b,\ \mathbf Z=T_{\rm pad}\mathbf A/\gamma}.
\]
The quotient here is a polynomial evaluated after division,
so the formula includes $L=0$. Each term from $C_{\rm cyc}$
has the scalar factor $(T_{\rm pad}/\gamma)^d$ with $d\ge m$.
The next lemma supplies the interpolation polynomial to
which this correction will be applied.

\subsection{Hermite interpolation at the integer values}\label{ss:hermite-interpolation-at-the-integer-values}

\sectionopening{In this subsection, we find one denominator
for the interpolating polynomial and all its translates at
the prescribed integers. We fix this denominator before
the integer decompositions of Section~\ref{packsec}.}

We use Hermite's construction by reciprocal Taylor series
\cite[pp.~70--71]{Hermite}. In the convention of
\cite[\S2]{DKSS}, the Hasse derivatives of $P$ at $b$ are
$[Y^i]P(b+Y)$. We bound their common denominator at all
the prescribed integers.

\begin{lemma}\label{normcutcancel}
Let $k\ge1$ and $B_\circ\ge2$ be integers and set
\[
 D_0=k B_\circ-1,\qquad F_\circ=(B_\circ-1)!,
              \qquad D_{\rm int}=F_\circ^{2k}.
\]
There is a unique $P_0\in\Q[X]$ with $\deg P_0\le D_0$ and
$X^k\mid P_0$ such that
\[
 P_0(b+Y)=b+\sum_{f=k}^{D_0}D_f(b)Y^f
               \qquad(b\in\Z,\ 0\le b<B_\circ).
\]
It satisfies $D_{\rm int}P_0\in\Z[X]$ and
$D_{\rm int}D_f(b)\in\Z$ for all $b,f$. Moreover
\[
 \log\Big(1+\|D_{\rm int}P_0\|_1+
        \max_{b,f}|D_{\rm int}D_f(b)|\Big)
              =O(kB_\circ\log(2B_\circ)).
\]
\end{lemma}
\begin{proof}
For $b,u\in\{0,\ldots,B_\circ-1\}$ write
\[
 \begin{aligned}
 A_b(X)&=\prod_{u\ne b}(X-u)^k,\qquad
 c_{b,i}=[T^i]A_b(b+T)^{-1},\\
 P_0(X)&=\sum_b b A_b(X)\sum_{i=0}^{k-1}c_{b,i}(X-b)^i .
 \end{aligned}
\]
Modulo $(X-b)^k$ we have
\[
 A_u(X)\equiv0\quad(u\ne b),\qquad
 A_b(X)\sum_{i=0}^{k-1}c_{b,i}(X-b)^i\equiv1.
\]
Thus $P_0(b+Y)\equiv b\bmod Y^k$, in particular $X^k\mid P_0$,
and $\deg P_0\le k(B_\circ-1)+k-1=D_0$.
For any other solution $P$,
\[
 \prod_{b=0}^{B_\circ-1}(X-b)^k\mid P-P_0,\qquad
 \deg(P-P_0)\le D_0<kB_\circ\quad\Longrightarrow\quad P=P_0.
\]

For the denominators use
\[
 \begin{aligned}
 |A_b(b)|&=(b!(B_\circ-1-b)!)^k\mid F_\circ^k,\\
 A_b(b+T)^{-1}&=\frac1{A_b(b)}
       \prod_{u\ne b}\left(1+\frac{T}{b-u}\right)^{-k}.
 \end{aligned}
\]
Each term of degree $i$ in the product has integral binomial
coefficients and $i$ factors $(b-u)^{-1}$ counted with
multiplicity. Since $b-u\mid F_\circ$ for $u\ne b$,
\[
 F_\circ^{k+i}c_{b,i}\in\Z,\qquad
 i<k\ \Longrightarrow\ k+i<2k .
\]
Hence $D_{\rm int}P_0$ and its integer translates are integral.

For $0\le i<k$,
\[
 |c_{b,i}|\le[T^i](1-T)^{-k(B_\circ-1)}\le2^{kB_\circ}.
\]
Using $\|X-u\|_1\le1+B_\circ$ in each factor gives
\[
 \begin{aligned}
 \|P_0\|_1&\le k B_\circ^2\,2^{kB_\circ}(1+B_\circ)^{D_0},\\
 \max_{b,f}|D_f(b)|&\le(1+B_\circ)^{D_0}\|P_0\|_1 .
 \end{aligned}
\]
Together with $\log D_{\rm int}\le2kB_\circ\log B_\circ$
this proves the claimed bound.
\end{proof}

\section{A common choice of data and the lower digit positions}
\label{lowsec}

\sectionopening{In this section, we choose the data of
Section~\ref{uppersec} for both ranges of digit positions
and prove the local and geometric estimates in the lower range.}

The two pairs of factors, the initial pair of
coordinates and the division into lower and higher positions
follow \cite[\S\S13,17.3,18.1]{E}. In both ranges we apply
the joint estimate of Theorem~\ref{filtmain} to the same
integer arrays as in the arithmetic calculation.

\subsection{Fields and intervals}\label{ss:fields-and-intervals}

\sectionopening{In this subsection, we fix the intervals
and choose generators of the powers of the split prime ideal.
We also specify the cyclotomic extension in the norm
construction of Section~\ref{normcut}.}

In Sections~\ref{lowsec}--\ref{carrysec} fix
$K,q,\mathfrak q,d,\alpha,b,\delta,\xi$ as in
Section~\ref{sec:notation}, with $q\ge1000$.
Take $h,\theta$ as in Section~\ref{uppersec}.
Let $m$ be any digit order in \eqref{upperorder},
\[
 m=q^{u_m},\quad u_m\in\Z_{\ge1},\qquad
 q^{-1}X^{1/2-\delta}\le m\le X^{1/2-\delta/2}.
\]
For fixed $q,\delta$ put $\varepsilon_0=(1/2-\delta)(3-2\xi)-1>0$.
Uniformly in $m$ we have $\log m\asymp\log X$ and
\[
 \begin{aligned}
 m^{2+61\xi}/X&\le X^{-\delta+(1/2-\delta/2)61\xi}=o(1),\\
 Xm^{2\xi}/m^3&\le q^{3-2\xi} X^{-\varepsilon_0}=o(1).
 \end{aligned}
\]
Consequently
\[
 X\ge X_0(q,\delta)\quad\Longrightarrow\quad
              m<Xm^{-5\xi}\le Xm^{2\xi}<m^3.
\]

For the digit construction take finite unions of closed
intervals $L^\circ,L$ satisfying
\begin{equation}\label{lowtile}
 \begin{gathered}
 L^\circ\subset L\subset [m^{-\xi},m^\xi],\qquad
 \operatorname{dist}(L^\circ,\R\setminus L)\ge m^{-16},\\
 |L|_{\log}=b,\qquad\bigcup_{a\in\Z}q^a L=(0,\infty),
 \qquad \#\pi_0(L)+\#\pi_0(L^\circ)\le C_Lm^2
 \end{gathered}
\end{equation}
with ordinary distance in the first line and a fixed $C_L>0$.
The implied constants in the digit estimates may depend on $C_L$.

The order estimates for compact auxiliary algebras assume
the two hypotheses in \eqref{uppertest} for each $l\in L^\circ$.
The finite calculation in Lemma~\ref{carrypoly} uses the normalized
initial bounds directly. With the implied
constant in the component bound fixed, all estimates are
uniform in the digit order, the pair of interval sets and the local data.

We require no lower bound on $|L^\circ|_{\log}$ or on
individual interval lengths. The set $\mathcal H$, the
length condition
\eqref{upperlength} and the prime sum hypothesis
\eqref{upperprime} enter the upper estimate of
Theorem~\ref{uppermain}. The dependence on $L^\circ,L$ below is
only through \eqref{lowtile}.

Put
\[
 c=b/d,\quad N=\lfloor m^{1+2\xi}\rfloor,\qquad
 j_0=\lceil N/2\rceil,\qquad 1\le A\le\lfloor\sqrt{\log m}\rfloor,\quad A\in\Z .
\]

Uniformly for large $X$,
\[
 \frac{N}{m\log m}\longrightarrow\infty,\qquad
                     m+A<j_0<N .
\]
To choose generators of $\mathfrak q^j$, subtract the mean
$d^{-1}\log|\N_{K/\Q}\alpha^j|=cj$ from the logarithms
of the conjugate absolute values and reduce modulo the
unit lattice \cite[Proposition~15.11]{Suth}, as in
\cite[\S3.6]{E}. This gives
\[
 \beta_0=1,\qquad (\beta_j)=\mathfrak q^j,\qquad
       \max_\sigma\big|\log|\sigma\beta_j|-cj\big|\le C_K .
\]
By complete splitting,
$\mathfrak q^N\cap\Z=q^N\Z$ and $|\OO/\mathfrak q^N|=q^N$.
Hence the natural map gives
\[
          \Z/q^N\Z\xrightarrow{\ \sim\ }G_N:=\OO/\mathfrak q^N .
\]

Fix $H,J$ and the tower of Lemma~\ref{simultower} once
and for all. Take the least $e\ge2$ for which
$a=\operatorname{ord}_{2^e}(q)\ge4u_m$. Put
\[
 E=F_e=K(\zeta),\qquad \zeta=\zeta_{2^e},\qquad
 g_E=[E:K],\qquad Q=q^a.
\]
For odd $q$, the order modulo $2^e$ is a power of two and
at most doubles at each step. Factoring differences of
squares gives
\[
 v_2(q^{2^t}-1)=v_2(q^2-1)+t-1\quad(t\ge1).
\]
Thus $e$ exists and
\[
 4u_m\le a<8u_m,\qquad m^4\le Q<m^8,\qquad
 2^{e-1}\le 2^{v_2(q^2-1)-2}a=O_q(u_m).
\]

Since $K_{\mathfrak q}=\Q_q$ and reduction is injective on roots
of unity of order prime to $q$,
\[
 \bar\zeta\in\F_{q^f}\ \Longleftrightarrow\
 2^e\mid q^f-1\ \Longleftrightarrow\ a\mid f .
\]
The roots of $X^{2^e}-1$ lift uniquely in the unramified
extension of degree $a$ \cite[Lemmas~9.15--9.16 and Corollary~10.16]{Suth}.
Hence
\[
 k_e=\F_Q=\bigoplus_{i=0}^{a-1}\F_q\bar\zeta^i,\qquad
 a\le g_E\le2^{e-1}=O_q(\log m).
\]
Every odd prime unramified in $K$ is unramified in $E$.

For Section~\ref{highsec} specialize
Proposition~\ref{vthreecyc} at $l=m$. The size calculation is
unchanged since $a\le g_E\le g_{\rm cyc}=O_q(\log m)$.
More precisely, for all sufficiently large $m$,
\[
 B_\circ=\lfloor m^{\xi/4}\rfloor\ge2,\qquad
 k=mg_{\rm cyc}+m-1=O_q(m\log m).
\]
By Lemma~\ref{normcutcancel},
\[
 \begin{aligned}
 D_0+1&=kB_\circ=O_q(m^{1+\xi/4}\log m),\\
 (1+k/m)\log D_{\rm int}
 &\le 2(1+k/m)kB_\circ\log B_\circ\\
 &\ll_q m^{1+\xi/4}\log^3m=o(m^{1+\xi}).
 \end{aligned}
\]
Here $l,k$ refer only to interpolation and the norm
construction.

We use two reductions.
\begin{enumerate}
\item At $\mathfrak a_e$ reduce the auxiliary values
directly. An element of $k_e$ indexing a basis vector
need not be a coefficient. For arrays with entries in
$\{0,1\}$ we may restrict $J$ to $\F_q$ and retain every
index.
\item In \eqref{uppertest} fix any allowed $p,v,w,l$ and
any of the specified auxiliary algebras. Under the two
hypotheses, denote by $[f]$ the image of an $E$-valued
integral function after applying $h_w$ and reducing at $w$.
This is a ring map, with
\[
 h_w|_K=h,\qquad p>m,\qquad h_w(x)^p\equiv x\pmod w
                         \quad(x\in\mathcal O_E).
\]
For $f$ given on its defining polytope $U$,
\[
             h_U(P)>3/4\quad\Longrightarrow\quad \tau([f],P)=m.
\]
\end{enumerate}

\subsection{A common additive decomposition}\label{ss:a-common-additive-decomposition}

\sectionopening{In this subsection, we choose three segments
whose support functions give the angular restriction in
Section~\ref{filtsec}. We then specify the estimates to be
proved at every digit position.}

We use the three defining polytopes of \cite[\S14.1]{E}.
Put $L_y=m^{10}$, $A_y=L_y(2,-1)$, $B_y=L_y(-3,1)$ and
\[
 \begin{aligned}
 K_y&=\operatorname{conv}\{O,A_y,B_y\},\\
 D_1&=D,\qquad D_2=2D-A_y,\qquad D_3=2D-B_y,\\
 F&=\min_{1\le i\le3} h_{[O,D_i]},\qquad I_F=\int F\,d\mu .
 \end{aligned}
\]
For $P=(s,r)$ with $s>0$ put $u'=r/s$. Then
\[
 \frac{h_{K_y}}s=L_y\max(0,2-u',u'-3),\qquad
 \frac Fs=\min\{1,(2-h_{K_y}/s)_+\}.
\]
Thus $0\le F\le s_+$, and $F>0$ implies
\[
 s>0,\qquad 1.9\le2-2/L_y<u'<3+2/L_y\le3.1 .
\]

With $\Delta=\tfrac12(3/\sqrt{10}-2/\sqrt5)>0$ we obtain
\begin{equation}\label{lowangle}
 0\le I_F-\Delta\le 2m^{-10},\qquad
 \int\min(F,h_{K_y})\,d\mu\le2m^{-10}.
\end{equation}
Indeed $s\,d\mu=d\omega(u')$ on this semicircle, and
\[
 2\le u'\le3\ \Longrightarrow\ F=s,\quad h_{K_y}=0,\qquad
 \int_2^3\frac{du'}{2(1+u'^2)^{3/2}}=\Delta .
\]
The two adjacent intervals have length at most $2/L_y$
each and density at most $1/2$, giving a total error
$\le2/L_y$ in either integral.

For each $m\le j<N$ apply the construction of
Sections~\ref{packsec}--\ref{filtsec} with independent indices
at distinct positions. Fix an integer $b_*\ge q^{25}$
sufficiently large for all estimates with fixed $K,q,\alpha$.
Choose the parameters as follows.
\begin{equation}\label{lowschedule}
 \begin{array}{c|ccc}
                   &\mathcal R_j&k&\tau_j\\ \hline
     m\le j<j_0 & m^{100}&m&\mathcal R_j^{-1/2}\\
     j_0\le j<N &(b_*+N-j)^4&q&\mathcal R_j^{-1/2}
 \end{array}
\end{equation}
Here $\mathcal R=\mathcal R_j$ and $k$ is the degree in
Sections~\ref{packsec}--\ref{filtsec}. In both ranges $k$ is
a power of $q$ with $k\le\mathcal R_j^{1/100}$. Indeed, in the
second range, for all sufficiently large $m$,
\[
 q^{100}\le b_*^4\le\mathcal R_j\le (b_*+N)^4
            =O(m^{4+8\xi})\le m^5 .
\]
The choice of $b_*$ covers bounded $N-j$ as well.

For fixed $X,m$ the polytopes associated with the parameters in \eqref{lowschedule}
are independent of $L^\circ,L$. Choose
\[
       n\ge\max_{m\le j<N} n_0(\mathcal R_j)
\]
using the thresholds of Proposition~\ref{packreveal} and
Theorem~\ref{filtmain} for the fixed $H,J$. In the lower
range $k=\mathcal R_j^{1/100}$ is allowed. The error
bounds divided by $n$ are uniform in $n$ and the intervals.

At each position retain all indices at $O$ and adjoin the
specified data at every vertex of their defining polytope.
If an index is determined at all vertices of $U$, adjoining it
at any $P\in U$ leaves the value unchanged. Indeed
$U\vee\{P\}=U$ gives zero width increment in \eqref{refwidth}
and \eqref{refcopy}, and contraction gives the reverse inequality.

Write $T_j$ for the resulting tensor, $T_j^*$ for
its extension by the residue indices of the auxiliary
functions at $j$, and $\mathcal B_j$ for their contribution
to \eqref{upperineq}.

At each position $z_j$ denotes a vector of $n$ adjusted
digits, distinct from the conjugated functions of
Section~\ref{uppersec}. We require
\begin{equation}\label{lowgoals}
 \begin{aligned}
 J(T_j^*)-H(T_j)&\ge\mathcal B_j-n b_j,\\
 R_{T_j^*}(o_j\bmod q\,;\tau_j F)&\ge
                 n(\tau_j b I_F-\epsilon_j),\\
 \tau([z_j],P)&=m\quad(s=1),\\
 z_j-\beta_j o_j&\text{ is determined in }G_N^n\text{ on } F
                                      \text{ in }T_j^* .
 \end{aligned}
\end{equation}
Here $o_j$ is the integer vector $o$ of Section~\ref{packsec}.

The third line is conditional on both hypotheses of
\eqref{uppertest} for the given $p,v,w,l$ and auxiliary
algebra. It is required coordinatewise on the entire
fiber $s=1$, including both infinite vertical directions,
also after pullback to a larger index set. The last
assertion must hold in every admissible extension as in
Section~\ref{finsec}.

\subsection{Auxiliary functions at the lower digit positions}\label{ss:one-auxiliary-function-at-each-lower-position}

\sectionopening{In this subsection, we use the additive
decompositions of Section~\ref{finsec} to determine the
difference between the adjusted digit and the corresponding
multiple of the integer coordinate. The same induction
gives the required local order.}

\begin{proposition}\label{lowdigit}
Assume \eqref{upperorder} and \eqref{lowtile}. For all
sufficiently large $X$ and then all sufficiently large
$n$ at these data, \eqref{lowgoals} holds uniformly for
$m\le j<j_0$. For its third line take any admissible
$p,v,w,l$ and auxiliary algebra satisfying both hypotheses
of \eqref{uppertest}. The bounds are
\[
 b_j,\epsilon_j=O(m^{-100}),\qquad
       |\sigma z_j|\le\exp(cj+O(m\log m))
\]
at every embedding and in each coordinate. For the functions
at these positions, the sum in \eqref{upperbudget} satisfies
\[
             \sum_i(1+h_i)\alpha_i/s_i\ll nm^{2+3\xi}.
\]
\end{proposition}
\begin{proof}
Use $X$ for the first integer coordinate as in
Section~\ref{packsec} and $L'$ for the second coordinate
to distinguish it from the set $L$. Start with
$(X,L')=(Y,A_0)$ and at degree $i$ put $Z=L'+\alpha^iX$.
For each coordinate put
\[
 x_i=A_0+\alpha Y,\qquad
 (K_i,q_i,v_i,S_i,s_i)=(K_1,q,10m,L/m,m^{-1-\xi}).
\]
Since $0\le A_0,Y<q$, take
$h_i=\log((q-1)(1+B_\alpha))$. By \eqref{lowtile},
\[
 \begin{gathered}
 S_i\subset[s_i,\infty),\quad |S_i|_{\log}=b,\qquad
 \bigcup_{a\in\Z}q^aS_i=(0,\infty),\\
 J_i\ll_{q,C_L}m^2,\qquad 1/s_i=m^{1+\xi}.
 \end{gathered}
\]

There are at most $nN$ such functions. Using
$\alpha_i\le\int_{s>0}s\,d\mu=1$, we bound their
contribution to \eqref{upperbudget} by
\[
 \sum_i(1+h_i)\alpha_i/s_i\ll nNm^{1+\xi}\le nm^{2+3\xi}.
\]

At $\mathfrak a_e$,
\[
 \alpha\in\mathfrak q,\quad 0\le A_0<q
 \quad\Longrightarrow\quad
 x_i\equiv A_0\pmod{\mathfrak a_e}.
\]
The residue determines $A_0$ exactly. Thus, up to a permutation
of indices, $T_j^*$ is the starred tensor of
Proposition~\ref{packreveal}, with $\mathcal B_j=\mathcal B_0$.
Since $\mathcal R_j=m^{100}$, the first two bounds in
\eqref{lowgoals} follow from \eqref{packgain} and
\eqref{filtineq} with
\[
 b_j\ll\mathcal R_j^{-13}=m^{-1300},\qquad
 \epsilon_j\ll\tau_j\mathcal R_j^{-1/2}=m^{-100}.
\]

Put
\[
 z_j=(\beta_j/\alpha^m)Z_{\rm out}
       =\beta_j o_j+(\beta_j/\alpha^m)L'_{\rm out}.
\]
Since $(\beta_j/\alpha^m)=\mathfrak q^{j-m}$, the
multiplier is integral and
\[
 \log|\sigma(\beta_j/\alpha^m)|=cj+O(m),\qquad
 \log\max(1,|\sigma Z_{\rm out}|)=O(m\log\mathcal R_j)
\]
by the choice of $\beta_j$ and \eqref{packsize}. This
gives the asserted size bound and, coordinatewise,
\[
 \sum_{j=m}^{j_0-1}\max_\sigma|\sigma z_j|
 \le N\exp(cN/2+O(m\log m))=o(e^{cN}).
\]

Only the order calculation uses the local data and
algebra of the third line. In the independent calculation
in $G_N$, reduce the integer factors modulo $q^N$ using
$\Z/q^N\Z\simeq G_N$.
For each main component $z$ of
degree $i$ construct a homogeneous function $f_z\ge h_z$
of a finite additive decomposition on which $L'_z$ is
determined in $G_N$.
We prove simultaneously that
\begin{equation}\label{lowband}
 |s/i-1/m|\le3(12m-d_z)\chi
 \quad\Longrightarrow\quad
 \tau([Z_z],P)\ge i,\qquad f_z(P)\ge1 .
\end{equation}

The order assertion includes the compactification of
Section~\ref{atomtransfersec}. The bound on $f_z$ concerns
the ordinary plane. Here $\chi=\mathcal R_j^{-1/2}/m$ and
$d_z\le12m$. For any component $x$ used directly to form $z$,
$d_x\le d_z-1$. Thus on the band for $z$,
\[
 \begin{aligned}
 |t-s/i|\le3\chi
 &\ \Longrightarrow\ |t-1/m|\le3(12m-d_x)\chi,\\
 |s/i-1/m|&\le36m\chi=36m^{-50},\\
 \mathcal R_j^{-1/4}&\le1/(2m)\le s\le2\le qm+1 .
 \end{aligned}
\]

Initially $i=1$ and $Z=A_0+\alpha Y$. Uniformly in
$l\in L^\circ$,
\[
 \begin{aligned}
 |mls-l|&\le36m^{1+\xi}\mathcal R_j^{-1/2}
                =36m^{-49+\xi}\le\tfrac12m^{-16},\\
 \operatorname{dist}(ls,\R\setminus(L/m))
   &\ge (m^{-16}-|mls-l|)/m\ge\tfrac12m^{-17}.
 \end{aligned}
\]
Hence $ls\in\operatorname{int}(L/m)$ even at the endpoints
of $L^\circ$, independently of the component lengths.
Since $10ms\ge5>3/4$, the second hypothesis of
\eqref{uppertest} gives $\tau([Z],P)\ge1$. The additional
index gives $f_{\rm in}=h_{K_1}\vee10ms_+$.
Here $\vee,\wedge$ denote pointwise maximum and minimum.

Apply the rules of Section~\ref{finsec}. For a signed sum
$z=\sum_x\pm x$ take
\[
                f_z=h_z\vee\bigwedge_x f_x .
\]
The union rule gives the order bound. For a component $z$
in a decomposition of a function with associated bound $g$,
take
\[
          f_z=h_z\vee\Big(g\wedge\bigwedge_{z'\ne z}h_{z'}\Big).
\]
If $h_z(P)\ge1$, the defining polytope suffices for both
assertions. Otherwise the estimates after
Lemma~\ref{packrestrict} give
$h_{z'}(P)\ge\mathcal R_j^2$ for every other summand $z'$.
Subtracting these summands from the original component gives
both assertions for $z$.

Let $\lambda=\pi$ or $\pi^{-1}$. For $z=\lambda x$
and each coordinate $h$ take
\[
 z_h=\sum_{a=1}^n\one_{\lambda(a)=h}x_a,\qquad
 f_{z_h}=h_{z_h}\vee\bigwedge_{a=1}^n(h_S*f_{x_a}).
\]
Each indicator is determined at every vertex of $S$.
For each term apply the product rule and the infimal
convolution \eqref{fincon}. Write $P=P_1+P_x$ with $P_1$ assigned
to the indicator. If $h_S(P_1)>\mathcal R_j^2$, the
convolution sum exceeds one and $P_1$ lies outside the
last spectrum of the indicator. Otherwise, for a
permutation in degree $i$,
\[
 \mathcal R_j^{1200}|s_1|\le h_S(P_1)\le\mathcal R_j^2
 \quad\Longrightarrow\quad
 |s_x/i-s/i|\le |s_1|\le\mathcal R_j^{-1198}<3\chi .
\]

This holds also on the closed graph of addition, since
$s,s_1$ are finite. Thus $P_x$ lies in the preceding band.
It follows that $(h_S*f_x)(P)\ge1$, and no decomposition in the
product rule has sum of orders below $i$. Since
$s>0$, the exception for two zero points does not arise.

Finally, suppose the first and second factors have degrees
$1,i-1$ and $z$ is the selected summand of their product.
By \eqref{packpairmult} the product satisfies
\[
 Z_{xy}=Z_xZ_y,\qquad L'_{xy}=L'_x Z_y+\alpha X_x L'_y .
\]
Both $Z_y$ and $X_x$ are determined at every vertex of
their respective defining polytopes. Thus in the
decomposition formula take
\[
             g=(f_x*h_y)\wedge(h_x*f_y).
\]

Suppose $h_z(P)<1$. Outside the angular interval of $z$,
$h_z(P)\ge\mathcal R_j^{1000}|P|$ and
$s\ge\mathcal R_j^{-1/4}$, a contradiction. This also
excludes infinite vertical coordinates. For
$P=P_x+P_y$ with $h_x(P_x),h_y(P_y)\le\mathcal R_j^2$,
Lemma~\ref{packrestrict} gives $s_x,s_y>0$ and
\[
 \begin{aligned}
 |s_x-s/i|&\le65s\chi/64\le130\chi/64,\\
 |s_y/(i-1)-s/i|&=|s_x-s/i|/(i-1),\\
 \max\{|s_x-s/i|,\ |s_y/(i-1)-s/i|\}
                    &\le130\chi/64<3\chi .
 \end{aligned}
\]
Both factors therefore lie in their respective bands.
In either convolution, a larger support value alone
suffices since $f_x\ge h_x$ and $f_y\ge h_y$. Hence
$g(P)\ge1$.

For the order bound, points in the last spectra of the
two factors satisfy $h_x(P_x),h_y(P_y)\le3/4$.
Every such decomposition has $s_x,s_y>0$ and
\[
       \tau([Z_x],P_x)+\tau([Z_y],P_y)\ge1+(i-1)=i .
\]
Thus $P$ lies outside the $i$th spectrum of the product.
The other summands have support functions at least
$\mathcal R_j^2$ there. Subtracting them proves
\eqref{lowband} for $z$.

At degree $m$ the band contains all of $s=1$, including
both infinite vertical directions. Put $u=\beta_j/\alpha^m$.
Since $h_w|_K=h$ and $w$ lies over $p>m\ge q$,
\[
 (h_w(u))=(h\mathfrak q)^{j-m}\mathcal O_E,\qquad
 v_w(h_w(u))=0,\qquad c_w=\overline{h_w(u)}\in k^\times .
\]
In the auxiliary algebra $[z_j]=c_w[Z_{\rm out}]$. Applying
the scalar axiom at each level gives
\[
 \Sigma_i([z_j])=\Sigma_i([Z_{\rm out}])\quad(1\le i\le m),
 \qquad \tau([z_j],P)=m\quad(s(P)=1).
\]
If the auxiliary algebra is zero, all these spectra are
empty since $\Sigma_i(0)\subseteq\Sigma_m(0)=\varnothing$.

On the ordinary plane
homogeneity and nonnegativity give $f_{\rm out}\ge s_+\ge F$.
On $G_N$ we use only additivity of multiplication by $u\in\OO$,
which need not be a unit modulo $\mathfrak q^N$.
The successive finite additive decompositions therefore
determine
$z_j-\beta_j o_j=(\beta_j/\alpha^m)L'_{\rm out}$ on $F$,
as required in the last two assertions of \eqref{lowgoals}.
\end{proof}

\section{The higher digit positions and degree-dependent hyperplanes}
\label{highsec}

\sectionopening{In this section, we construct the higher
digits of Section~\ref{lowsec}. For $j_0\le j<N$ the initial degree is $q$.
We use the norm of Section~\ref{normcut} and the interpolation
formula of Lemma~\ref{normcutcancel} to correct the final
products. Translation of polynomials then gives the prescribed
order and a finite additive decomposition of the same digits.}

For the separation of small displacements we follow
\cite[\S\S19--20]{E}. Compare Lemma~19.3 and Theorem~20.1
there for the binary correction and the separation of
terms of high degree in the auxiliary variables.

For the factorization with a fixed decomposition see also
\cite[Theorems~3.6--3.7]{EGK}. Here the hyperplane
depends on the total degree.

For $j_0\le j<N$ specialize the parameters
$\mathcal R,L_{\rm geom}$ of Section~\ref{packsec}
according to \eqref{lowschedule}, with
\[
 \mathcal R_j=(b_*+N-j)^4,\qquad
 L_{\rm geom,j}=\mathcal R_j^{21},\qquad
 \tau_j=\mathcal R_j^{-1/2}.
\]

\begin{proposition}\label{highdigit}
Take the field, generators and finite additive decomposition
of Section~\ref{lowsec}. Let $m$ range over the powers
of $q$ in \eqref{upperorder}. For each choice of local data in
\eqref{uppertest}, assume its two hypotheses when asserting
the order in the third line of \eqref{lowgoals}. We need only
\[
 X^{1/2-\delta}/q\le m\le X^{1/2-\delta/2},\qquad
 l\in L^\circ\subseteq[m^{-\xi},m^\xi].
\]
For all sufficiently large $X$ and then all sufficiently
large $n$ at the fixed data, \eqref{lowgoals} holds for
every $j_0\le j<N$ with
\[
 \begin{gathered}
 b_j=O(\mathcal R_j^{-13})+m^{-200},\qquad
 \epsilon_j=O(\mathcal R_j^{-1})+m^{-200},\\
 |\sigma z_j|\le\exp\big(cj+O(1+\log\mathcal R_j)\big)
 \quad\text{coordinatewise at every embedding } \sigma .
 \end{gathered}
\]
For the auxiliary functions at these positions, the count
and the sum in \eqref{upperbudget} satisfy
\[
 \sum_i1\le nm^4,\qquad
 \sum_i(1+h_i)\alpha_i/s_i\ll nm^{2+4\xi+\xi/4}\log m.
\]
The bounds are uniform in
$m,j,L^\circ$ and require no hypothesis on $\mathcal H$
or on the prime sum.
\end{proposition}

\begin{proof}
The local calculation uses $X$ only through the lower
bound for the primes under consideration. Uniformly in \eqref{upperorder},
\[
 \frac pm\ge\frac{Xm^{-5\xi}}m
        \ge X^{1-(1/2-\delta/2)(1+5\xi)}\longrightarrow\infty .
\]
The remaining estimates use only $m\to\infty$ through powers
of $q$. At fixed $m$ take $n$ above the maximum of the
finitely many thresholds in Proposition~\ref{packreveal}
and Theorem~\ref{filtmain} for the geometries in
\eqref{lowschedule}. These thresholds do not depend on
$L^\circ$.

\subsection{The last multiplication and the residue coordinates}\label{ss:the-last-multiplication-and-the-residue-coordinates}

\sectionopening{In this subsection, we decompose the first
factors in the last multiplication of Section~\ref{packsec}.
The Chinese remainder theorem expresses each retained
entry in terms of a fixed number of residues and one quotient.
Each integer so obtained defines an auxiliary function.}

Use the single integer construction at degree $q$ and
keep its signed sum $o_j$. Here $k$ denotes the degree
of the correction. For all sufficiently large $m$,
the choice of $b_*$ gives
\[
 q^{100}\le\mathcal R_j\le (b_*+N)^4\le m^5 .
\]
In particular the estimates for degree $q$ in
Section~\ref{packsec} hold even when $N-j$ stays bounded.
Put
\[
 \begin{aligned}
 k&=mg_{\rm cyc}+m-1,\quad r_0=\lfloor m^\xi\rfloor,\quad
              \gamma=\beta_{r_0},\\
 Z&=(mL_{\rm geom,j})^{60},\quad V_0=(mL_{\rm geom,j})^{40},\quad
              B_0=(mL_{\rm geom,j})^{35},\\
 \kappa&=\xi/4,\quad B_\circ=\lfloor m^\kappa\rfloor\ge2,
                        \quad D_0=kB_\circ-1,\\
 v&=(100q(D_0+1))^{-1},\qquad s_*=\tfrac18 v m^{-\xi},\\
 L'&=\exp(5\log^4m),\qquad L'_{\rm init}=m^{20000}.
 \end{aligned}
\]
In \eqref{packsplit} use parameter $3\log\lambda$, with
\[
 \lambda=\begin{cases}
 L'_{\rm init}&\text{for both initial decompositions of each }x,\\
 L'&\text{in all subsequent decompositions}.
 \end{cases}
\]
For a unit normal $u$ and a given polytope $K'$ use
$K'\vee T(u)$ on $u\cdot P>0$ and $K'\vee T(-u)$ on
$u\cdot P<0$, where
\[
 T(u)=\operatorname{conv}\{O,-\lambda u+2Zu^\perp,
                                 -\lambda u-2Zu^\perp\}.
\]
Both polytopes contain $K'$. Since
$Z\le m^{6360}\le\min(L',L'_{\rm init})$ for large $m$,
\[
 u\cdot P\le0
 \quad\Longrightarrow\quad
 h_{T(u)}(P)=\lambda|u\cdot P|+2Z|u^\perp\cdot P|\ge Z|P|.
\]
Replacing $u$ by $-u$ treats the other side.
For a sector of angle $<\pi$ decompose successively
along its two boundary lines, each time retaining
the side containing the sector. On the closed sector
both complementary summands have support function
$\ge Z|P|$. Outside the open sector the retained summand
has the same bound.

For each retained entry $x$ of the two lists of first
factors in the last multiplication, apply this construction
once to $I_x$, starting with the defining polytope of $x$.
Take the independent nonnegative box variable as the
retained summand $x^+$ in the second decomposition.

The initial logarithmic width is $O_{K,q}(1+\log\mathcal R_j)$
at degree $q$. By \eqref{packsplit} each decomposition adds
$O(\log m)$, so $0\le x^+\le m^{C_{\rm box}}$ with
$C_{\rm box}$ independent of $j,n,m$.

Fix an integer $t_\circ>(C_{\rm box}+1)/\kappa$ and
distinct primes $p_1,\ldots,p_{t_\circ}$.
Let $P_i$ be the largest power of $p_i$
at most $B_\circ-1$. For all sufficiently large $m$,
\[
 P_i>(B_\circ-1)/p_i,\qquad
 P_*=\prod_{i=1}^{t_\circ} P_i>
       \frac{(B_\circ-1)^{t_\circ}}{\prod_{i=1}^{t_\circ} p_i}
             >m^{C_{\rm box}}.
\]
Define
\[
 \begin{aligned}
 b_i&\equiv x^+(P_*/P_i)^{-1}\pmod{P_i},
               \quad 0\le b_i<P_i\quad(1\le i\le t_\circ),\\
 b_{t_\circ+1}&=\frac{\sum_{i=1}^{t_\circ}(P_*/P_i)b_i-x^+}{P_*}.
 \end{aligned}
\]
For every $i\le t_\circ$,
\[
 \sum_{h=1}^{t_\circ}(P_*/P_h)b_h
     \equiv (P_*/P_i)b_i\equiv x^+\pmod{P_i}.
\]
Pairwise coprimality gives $b_{t_\circ+1}\in\Z$. Since
\[
 -1<-\frac{x^+}{P_*}\le b_{t_\circ+1}
       =\sum_{i=1}^{t_\circ}\frac{b_i}{P_i}-\frac{x^+}{P_*}<t_\circ
\]
and $t_\circ$ is fixed, for large $m$ we obtain
\[
 \begin{aligned}
 x^+&=\sum_{h=1}^{t_\circ+1} w_h b_h,\qquad 0\le b_h<B_\circ,\\
 (w_1,\ldots,w_{t_\circ+1})
    &=(P_*/P_1,\ldots,P_*/P_{t_\circ},-P_*).
 \end{aligned}
\]
We have $\log|w_h|=O(\log m)$ for every $h$. Each $b_h$ is a function of $x^+$, hence is determined at
every vertex of its defining polytope $U$.

With $F_\circ,D_{\rm int}$ as in Lemma~\ref{normcutcancel}
we put
\[
 a_q=\operatorname{ord}_q(F_\circ),\qquad
 u_\circ=F_\circ/\alpha^{a_q},\qquad
 T_{\rm pad}=u_\circ^{\lceil 2k/m\rceil}.
\]
As $q$ splits completely and $(\alpha)=\mathfrak q$,
\[
 \operatorname{ord}_{\mathfrak p}u_\circ
 =\begin{cases}
 \operatorname{ord}_{\mathfrak q}F_\circ-a_q=0
                     &(\mathfrak p=\mathfrak q),\\
 \operatorname{ord}_{\mathfrak p}F_\circ\ge0
                     &(\mathfrak p\ne\mathfrak q).
 \end{cases}
\]
Thus $u_\circ\in\OO$ is a unit at $\mathfrak q$. By
$a_q=\sum_{i\ge1}\lfloor(B_\circ-1)/q^i\rfloor\le B_\circ/(q-1)$
and $\log F_\circ\le B_\circ\log B_\circ$,
\[
 \max_\sigma\log^+|\sigma T_{\rm pad}|
     =O_{K,q}\big(kB_\circ\log(2B_\circ)/m\big)
     =o(m^\xi).
\]
For each $b_h$ at each entry and coordinate take an independent
tuple $(A_i)_{0\le i<a}\in\{0,\ldots,q-1\}^a$, determined
at every vertex of $U$. Assign one auxiliary function
\begin{equation}\label{highlow}
 \begin{aligned}
 L_h&=\gamma b_h+T_{\rm pad}\sum_{i<a}\zeta^i A_i,\\
 (K_i,q_i,v_i,S_i,s_i)&=(U,Q,V_0,[s_*,Qs_*],s_*).
 \end{aligned}
\end{equation}
All products with second factors at this entry and
coordinate use the same $b_h$ and tuple. At $\mathfrak a_e$,
$\bar\gamma=0$ and $\overline{T_{\rm pad}}\ne0$. By
the basis in Section~\ref{lowsec},
\[
 \{0,\ldots,q-1\}^a\xrightarrow{\ \sim\ }\F_Q,\qquad
 (A_i)_{i<a}\longmapsto
 \overline{L_h}=\overline{T_{\rm pad}}\sum_{i<a}\bar\zeta^i\bar A_i
\]
is independent of $b_h$. Thus $\overline{L_h}$ determines
the digits $A_i\in\{0,\ldots,q-1\}$. We reduce these integer
representatives in $G_N$ without choosing a ring section
from $\F_q$ to $\Z/q^N\Z$.

The interval in \eqref{highlow} has logarithmic length
$\log Q$ and $\bigcup_{r\in\Z}Q^r[s_*,Qs_*]=(0,\infty)$.
For every $l\in L^\circ$,
\begin{equation}\label{highinterior}
 l[v/4,2]\subset [2s_*,2m^\xi]\subset(s_*,Qs_*),
                            \qquad V_0 v/4>3/4 .
\end{equation}
Indeed $lv/4\ge2s_*$, $2l\le2m^\xi$ and
$Q\ge m^4>1600q(D_0+1)m^{2\xi}$ for large $m$.
Also $V_0v/4=V_0/(400q(D_0+1))\to\infty$.
Only $m^{-\xi}\le l\le m^\xi$ enters these bounds,
irrespective of the lengths and number of components
of $L^\circ$.

\subsection{Linear forms for a selected product}\label{ss:linear-forms-for-a-selected-product}

\sectionopening{In this subsection, we choose the linear
forms that distinguish the two factors and their selected
product. Their degree increments will control translation
in the local calculation of Section~\ref{uppersec}.}

Fix $w$ selected from $xy$ at degree $q$ in either pair.
Here $w$ denotes the product component and $v$ the degree
increment, independently of the places in \eqref{uppertest}.
As in Lemma~\ref{packrestrict}, let $x_+$ be the right
endpoint of $I_x$ and $d'=y_--x_+$. Put
\[
 \begin{aligned}
 \ell(P)&=(r-x_+s)/d',&
 F_i(P)&=s-(1+1/(4q)-iv)\ell(P)\qquad(0\le i\le D_0),\\
 E_w&=\{0.9\le s\le1.1,\ r/s\in I_w\}.&&
 \end{aligned}
\]
Identify each slope interval with its sector in $s>0$.
The lengths in Section~\ref{packsec} give
\[
 \frac{\ell}{s}\in
 \begin{cases}
 [-q^{-2},0] &\text{on } I_x,\\
 [1,1+q^{-2}] &\text{on } I_y .
 \end{cases}
\]
On $I_w$ the endpoints in \eqref{packinterval} and
$\chi=\mathcal R_j^{-1/2}/q\le q^{-51}$ yield
\[
 \begin{aligned}
  \ell/s&\ge 1-(1/q+\chi)(1+q^{-2})\ge1-2/q,\\
  \ell/s&\le(1-1/q+\chi)(1+q^{-2})\le1-1/(2q).
 \end{aligned}
\]
Since $D_0v<1/(100q)$,
$1+1/(4q)-iv>1+6/(25q)$ throughout. Hence
\[
 F_i<0\text{ on }I_y,\qquad F_0\ge s/(4q)\text{ on }I_w,\qquad
 F_i-F_{i-1}=v\ell\quad(i\ge1).
\]
By Section~\ref{ss:places}, $q\ge1000$, so
\[
 P\in E_w\quad\Longrightarrow\quad
 \ell(P)\ge\tfrac9{10}(1-2/q)\ge0.8982>0.89 .
\]
Set $C=1+4L_{\rm geom,j}^2$ and
$\eta=(1+2L_{\rm geom,j}^2)/Z$. By Section~\ref{packsec},
$L_{\rm geom,j}\ge\max(1000q,1/d',U_s)$, where
$U_s=\mathcal R_j^{12}$ bounds the absolute slopes.
The Euclidean dual norm satisfies
\[
 \|\ell\|=\sqrt{1+x_+^2}/d'\le
 L_{\rm geom,j}\sqrt{1+L_{\rm geom,j}^2}\le 2L_{\rm geom,j}^2,
 \qquad \|F_i\|\le C.
\]
We shall use
\begin{equation}\label{highscale}
 \begin{gathered}
 2CL_{\rm geom,j}^{-10}<0.9/(4q),\qquad
 2L_{\rm geom,j}^{-8}+(D_0+1)\eta<0.01,\\
 C/Z<v/3,\qquad 2-L_{\rm geom,j}^{-10}-(D_0+1)/Z>1.1,\\
 Z>2V_0,\qquad Z\ge B_0,\qquad
 V_0/\sqrt{1+L_{\rm geom,j}^2}\ge B_0>10C/v .
 \end{gathered}
\end{equation}
Indeed $C\le5L_{\rm geom,j}^2$ and $L_{\rm geom,j}\ge1000q$
give $2CL_{\rm geom,j}^{-10}\le10(1000q)^{-8}$.
For the remaining inequalities use
\[
 \begin{aligned}
 D_0+1&=kB_\circ=O_q(m^{1+\kappa}\log m),&
 C/Z&\le5m^{-60}L_{\rm geom,j}^{-58},\\
 \frac{V_0}{B_0}&=(mL_{\rm geom,j})^5,&
 \frac{10C}{vB_0}&\ll_q
       m^{1+\kappa-35}(\log m)L_{\rm geom,j}^{-33}.
 \end{aligned}
\]
These estimates are uniform even for the last position.

\subsection{An integral recurrence for the correction}\label{ss:an-integral-recurrence-for-the-correction}

\sectionopening{In this subsection, we decompose the
monomials in the correction of Section~\ref{normcut}
by multi-index degree. The lower bound on the degree
in the auxiliary variables ensures that the resulting
multipliers are integral.}

For truncation length $m$, put $U_*=U_{\rm cyc}$ and
$C_*=C_{\rm cyc}$ in Proposition~\ref{vthreecyc}. We have
\[
 B^k=U_*+C_*,\qquad
 C_*=\sum_\nu c_\nu B^{k-d_\nu}\mathbf Z^\nu,
 \qquad d_\nu=|\nu|\in[m,k],\qquad c_\nu\in\Z .
\]
For $f\ge k$ multiply by $B^{f-k}$. The exponent of $B$ in
the correction is then $f-d_\nu\ge0$. No additional
coordinate is needed for an odd $u$ that does not come
from an automorphism over $K$. Each $Z_{[u]}$ is already a
linear combination of the same $a$ variables over $E$.

Take $P_0,D_f$ from Lemma~\ref{normcutcancel}. Fix $b_h$
and put $\mathbf a=(b_h,A_0,\ldots,A_{a-1})$.
For each $k\le f\le D_0$ and $c_\nu\ne0$ use a separate array
\[
 \mu=(f-d_\nu,\nu),\qquad |\mu|=f,\qquad 0\le\theta\le\mu .
\]
The order is componentwise, $<$ excludes equality and
$\binom{\theta}{\rho}=\prod_i\binom{\theta_i}{\rho_i}$.
For $\theta<\mu$ we have $1\le f-|\theta|\le D_0$.
Write $\operatorname{neg}_t$ for the summand on $F_t<0$
in a new integer decomposition along $F_t=0$.

The preceding tuple at $O$ determines each integer to be decomposed.
Use $\{O\}$ as its polytope, adding the indicated triangles
for the two summands. In increasing order of $|\theta|$ put
\begin{equation}\label{highsubsetrec}
 \begin{aligned}
 H^\mu_0&=\operatorname{neg}_f(D_{\rm int}D_f(b_h)y),\\
 G^\mu_\theta&=\sum_{\rho<\theta}\binom{\theta}{\rho}
       \mathbf a^{\theta-\rho}H^\mu_\rho
                                      &&(0<\theta\le\mu),\\
 H^\mu_\theta&=-\operatorname{neg}_{f-|\theta|}(G^\mu_\theta)
                                      &&(0<\theta<\mu),\\
 H^\mu_\mu&=-G^\mu_\mu .
 \end{aligned}
\end{equation}

For each $\theta<\mu$ perform the decomposition once, even
when the integer is zero. Choose the independent box variable
once and use
the same summands thereafter. At $\theta=\mu$ decompose
$H^\mu_\mu$ along the two boundary lines of $I_w$ and
retain $R_{h,f,\nu}$. The second decomposition starts
with the enlarged polytope of the first.

Keep the full tuple at $O$ and both summands at the vertices
of their respective polytopes. After forming all the integers
in \eqref{highsubsetrec}, introduce the multipliers
\[
 \begin{aligned}
 u_\mu&=c_\nu\frac{\beta_j T_{\rm pad}^{d_\nu}}
                            {\gamma^{d_\nu}D_{\rm int}}\\
      &=c_\nu\frac{\beta_j}{\gamma^{d_\nu}\alpha^{2ka_q}}\,
             u_\circ^{\lceil 2k/m\rceil d_\nu-2k}.
 \end{aligned}
\]

Here $D_{\rm int}=F_\circ^{2k}$ and
$\lceil 2k/m\rceil d_\nu-2k\ge0$ since $d_\nu\ge m$.
The remaining denominator is supported at $\mathfrak q$.
Using $d_\nu\le k=O_q(m\log m)$ and $\kappa<\xi$, we get
\[
 \begin{aligned}
 \operatorname{ord}_{\mathfrak q}
    (\gamma^{d_\nu}\alpha^{2ka_q})
 &=d_\nu r_0+2ka_q\\
 &=O_{K,q}(m^{1+\xi}\log m+m^{1+\kappa}\log m)\\
 &=o(N)<N/2\le j=\operatorname{ord}_{\mathfrak q}\beta_j
 \end{aligned}
\]
for all sufficiently large $m$. Hence $u_\mu\in\OO$,
including at the other primes above $q$. Define
\begin{equation}\label{highadjust}
 z_w=\beta_j w+\sum_{h,f,\nu}w_h u_\mu R_{h,f,\nu}.
\end{equation}
We form $z_j$ from these $z_w$ by \eqref{packsum}
with the original signs and permutation.

\subsection{Translation of the integral coefficients}\label{ss:translation-of-the-integral-coefficients}

\sectionopening{In this subsection, we combine the
recurrences in a single polynomial identity. Its
coefficients separate the two half-planes in each
degree and retain the support bounds needed for
Section~\ref{finiteapplication}.}

Fix a product and one integer $b_h$ for its first factor.
On polynomials of degree at most $D_0$ in
$\mathbf W=(B,\mathbf Z)$ write
\[
  (\Theta_{\mathbf a}P)(\mathbf W)=P(\mathbf W+\mathbf a),
  \qquad \nabla_{\mathbf a}=\Theta_{\mathbf a}-1.
\]
For each array set
\[
 V^\mu_0=D_{\rm int}D_f(b_h)y,\qquad
 V^\mu_\theta=-G^\mu_\theta\quad(0<\theta\le\mu).
\]
For $\theta<\mu$ the pair
$(H^\mu_\theta,V^\mu_\theta-H^\mu_\theta)$ gives the
negative and positive summands for $F_{f-|\theta|}=0$,
both negated when $\theta\ne0$. At $\theta=\mu$,
$V^\mu_\mu=H^\mu_\mu$.

Use subscripts $\lambda$ for coefficients of
$\mathbf W^\lambda$. Over the ring of $\OO$-valued
functions of the full central tuple of $T_j$, including
the new boxes and auxiliary tuples, define
\[
 \begin{aligned}
 \mathcal P&=\sum_\mu u_\mu\mathbf W^\mu V^\mu_0,\\
 \mathcal X_\lambda&=\sum_{\mu\ge\lambda}u_\mu
             \binom{\mu}{\lambda} V^\mu_{\mu-\lambda},\\
 \mathcal N_\lambda&=\sum_{\mu\ge\lambda}u_\mu
             \binom{\mu}{\lambda} H^\mu_{\mu-\lambda}
                    \quad(\lambda\ne0),\qquad \mathcal N_0=0 .
 \end{aligned}
\]
Then
\begin{equation}\label{hightranslate}
            \mathcal X=\mathcal P-\nabla_{\mathbf a}\mathcal N .
\end{equation}
Indeed, for $\lambda<\lambda'\le\mu$,
\[
 \binom{\lambda'}{\lambda}\binom{\mu}{\lambda'}
 =\binom{\mu}{\lambda}\binom{\mu-\lambda}{\mu-\lambda'}.
\]
With $\theta=\mu-\lambda$, the index $\rho=\mu-\lambda'$
runs over $0\le\rho<\theta$. By \eqref{highsubsetrec},
\[
 \begin{aligned}
 (\nabla_{\mathbf a}\mathcal N)_\lambda
 &=\sum_{\mu>\lambda}u_\mu\binom{\mu}{\lambda}
       \sum_{\rho<\theta}\binom{\theta}{\rho}
              \mathbf a^{\theta-\rho} H^\mu_\rho\\
 &=\sum_{\mu>\lambda}u_\mu\binom{\mu}{\lambda}G^\mu_\theta
 =\mathcal P_\lambda-\mathcal X_\lambda .
 \end{aligned}
\]
Here $V^\mu_\theta=-G^\mu_\theta$ for $\theta>0$,
and $\mu=\lambda$ gives $\mathcal P_\lambda$ in
$\mathcal X_\lambda$. The calculation uses no division
and includes $\lambda=0$, since only $\lambda'>\lambda$
enters the difference.

For $t=|\lambda|>0$ we have
$f-|\mu-\lambda|=t$. The summands of $\mathcal N_\lambda$
and $\mathcal X_\lambda-\mathcal N_\lambda$ therefore come
from $F_t<0$ and $F_t>0$, respectively. Write $h_t^-,h_t^+$
for the support functions of the corresponding triangles
with vertex $O$. Each defining polytope contains the
respective triangle. Its lower bound on the support
function passes to sums by the union rule for spectra
and the minimum rule for finite additive decompositions.

At $\lambda=0$, $\binom{\mu}{0}=1$, so
\[
 R_h=\sum_\mu u_\mu R_{h,f,\nu},\qquad
 \mathcal X_0=R_h+E_{h,1}+E_{h,2},\qquad
 z_w=\beta_j w+\sum_h w_h R_h ,
\]
where $E_{h,i}$ sums the $i$th complementary summands of
the final decompositions with weights $u_\mu$. These sums
require no further integer decomposition.

\subsection{Translation in the auxiliary algebra}\label{ss:translation-in-the-auxiliary-algebra}

\sectionopening{In this subsection, we use the common
linear maps of Section~\ref{atomtransfersec} to
invert the polynomial translation identity. The
norm factors then control the order of terms whose
translations lie in the middle interval.}

Fix local data as in Section~\ref{lowsec}. Apply the inverse
Frobenius at the chosen lift to every coefficient and
function before reduction. We suppress the brackets.
For $1\le t\le D_0$ use a single pair $J_t,1-J_t$
throughout the product, for $F_t\le0$ and $F_t\ge0$
respectively. Put
\[
 J_0=0,\qquad
 (\mathcal J P)_\lambda=J_{|\lambda|}P_\lambda,\qquad
 \varepsilon P=P_{\mathbf 0}.
\]
For any translation vector $\mathbf c$ over the algebra set
\[
 \mathcal K_{\mathbf c}
   =\varepsilon(1+\nabla_{\mathbf c}\mathcal J)^{-1}
   =\varepsilon\sum_{i=0}^{D_0}(-\nabla_{\mathbf c}\mathcal J)^i .
\]
Indeed $\nabla_{\mathbf c}\mathcal J$ lowers degree,
so $(\nabla_{\mathbf c}\mathcal J)^{D_0+1}=0$.
The identity $\Theta_{\mathbf c}=1+\nabla_{\mathbf c}\mathcal J+
\nabla_{\mathbf c}(1-\mathcal J)$ gives
\begin{equation}\label{highoperator}
 \mathcal K_{\mathbf c}\Theta_{\mathbf c}
   =\varepsilon+\mathcal K_{\mathbf c}
                      \nabla_{\mathbf c}(1-\mathcal J).
\end{equation}
Let $L$ be a possibly rectangular matrix over the
residue field and $S_L P(\mathbf W)=P(L\mathbf W)$.
Homogeneity of the substitution and residue-field
linearity give
\[
 \Theta_{\mathbf c}S_L=S_L\Theta_{L\mathbf c},\qquad
 \mathcal J S_L=S_L\mathcal J,\qquad
 \varepsilon S_L=\varepsilon .
\]
Consequently
\[
 (\nabla_{\mathbf c}\mathcal J)^i S_L
 =S_L(\nabla_{L\mathbf c}\mathcal J)^i,\qquad
 \mathcal K_{\mathbf c}S_L=\mathcal K_{L\mathbf c}.
\]
Thus we may repeat a translation entry or split it into a sum
in separate variables. The factor $D_f(b_h)y$ stays inside each
coefficient throughout.

Write $\Sigma=\Sigma_m$. For a
triple $(P_1,P_2,P_3)$ in the closed addition relation
choose a net $(P_{1,\alpha},P_{2,\alpha},
P_{1,\alpha}+P_{2,\alpha})$ in the ordinary plane
converging to the triple. For linear forms $L,L_1,L_2$
and finite $a_1,a_2$ we have
\[
 \begin{aligned}
 L(P_i)\le a_i\ (i=1,2)&\ \Longrightarrow\
                       L(P_3)\le a_1+a_2,\\
 L_i(P)\le a_i\ (i=1,2)&\ \Longrightarrow\
                       (L_1+L_2)(P)\le a_1+a_2 .
 \end{aligned}
\]
For the first implication add the bounds $a_i+\varepsilon'$
on a tail of the net and let $\varepsilon'\downarrow0$.
For the second use one net tending to $P$ for both forms.
Reversing signs gives the lower bounds and avoids
subtraction of infinite coordinates.

For a net tending to a point outside the ordinary plane,
$|P_\alpha|\to\infty$, since a bounded subnet would have
a convergent subnet in the plane. By compactness the
directions $P_\alpha/|P_\alpha|$ have a cluster point $u$.
Two distinct cluster points would give opposite signs for
some linear form, contradicting convergence of that coordinate.
Thus the directions converge to $u$ and
\[
        L(u)\gtrless0\quad\Longrightarrow\quad
                 L(P_\alpha)\longrightarrow\pm\infty
\]
with corresponding signs.

Suppose $f$ is given on $K'$ and $h_{K'}(P)\ge Z|P|$
outside an open sector $I$. By \eqref{uppertest},
\[
           \Sigma(f)\subseteq I\cup\{|P|\le1/Z\}.
\]
At infinity membership in $I$ is decided by the limiting
direction. On its boundary the support function is positive
on the unit circle, so continuity and homogeneity imply
$h_{K'}(P_\alpha)\to\infty$.

For $K'=U$ we have $\ell\le0$, $s>0$ on the open sector
of $I_x$, and $\|\ell\|/Z\le\eta$ on using the norm bound.
Hence the $b_h$, the auxiliary residues, their scalar
linear combinations and all further half-plane
decompositions of these elements satisfy
\begin{equation}\label{highletter}
                  \ell\le\eta,\qquad s\ge-1/Z
                  \qquad\text{on }\Sigma .
\end{equation}

For the original angular decompositions
$W_0=\mathcal R_j^{1000}\ge L_{\rm geom,j}^{10}$.
Consequently
\[
 \Sigma(y)\subseteq I_y\cup\{|P|\le L_{\rm geom,j}^{-10}\},
 \qquad
 \Sigma(x-x^+)\subseteq\{|P|\le L_{\rm geom,j}^{-10}\}.
\]
Indeed, each of the two complementary summands of $x-x^+$
inherits the bound $L_{\rm geom,j}^{10}|P|$ from $x$
off $I_x$ and has the bound $Z|P|$ on $I_x$. Since
$F_0<0$ on $I_y$, the product rule gives
\[
 F_0\le2CL_{\rm geom,j}^{-10}
       \quad\text{on }\Sigma((x-x^+)y).
\]
On $E_w$ each original complementary summand of $xy-w$
has support function $>3/4$.
Using \eqref{highscale} and $F_0\ge0.9/(4q)$ there, we get
\[
 \begin{gathered}
 \Sigma\Big(w-\sum_h w_h b_h y\Big)
 \subseteq \Sigma(w-xy)\cup\Sigma((x-x^+)y),\\
 \Sigma\Big(w-\sum_h w_h b_h y\Big)\cap E_w=\varnothing .
 \end{gathered}
\]

Set
\[
 \mathbf a_*=(b_h,(T_{\rm pad}A_i/\gamma)_{i<a}),\qquad
 Q_y(B)=\sum_{f=k}^{D_0}B^{f-k}D_f(b_h)y .
\]
Since $F_\circ=(B_\circ-1)!$ and $(\gamma)=\mathfrak q^{r_0}$,
\[
 p>m\ge q,\quad p>B_\circ
 \quad\Longrightarrow\quad
 \operatorname{ord}_{w_0}\bigl(h_{w_0}(D_{\rm int}\gamma T_{\rm pad})\bigr)=0 ,
\]
where $w_0$ denotes the chosen place over $p$.
We divide by $\gamma$ in the translation vector only in
this calculation. By scalar substitution and
Lemma~\ref{normcutcancel},
\[
 \begin{aligned}
 \mathcal K_{\mathbf a}\mathcal P
       &=\beta_j\mathcal K_{\mathbf a_*}(C_*Q_y),\\
 \Theta_{\mathbf a_*}(P_0(B)y)
       &= b_h y+(U_*+C_*)Q_y .
 \end{aligned}
\]
For the first equality, $D_{\rm int}$ cancels and
\[
 Z_i\longmapsto T_{\rm pad}Z_i/\gamma,\qquad
 B^{k-d_\nu}\mathbf Z^\nu B^{f-k}
 \longmapsto (T_{\rm pad}/\gamma)^{d_\nu}
                    B^{f-d_\nu}\mathbf Z^\nu .
\]
For the second use
$P_0(b_h+B)y=b_hy+B^kQ_y(B)$ for every value of $b_h$
and $B^k=U_*+C_*$. Clearing $D_{\rm int}$ gives
polynomial identities, so reduction requires no division
by $f!$.

Since $P_0(0)=0$ and $\mathcal K_{\mathbf a_*}$ fixes
constants, applying \eqref{highoperator} to
$P_0(B)y$ gives
\begin{equation}\label{highsign}
 \begin{aligned}
 b_h y+\mathcal K_{\mathbf a_*}(C_*Q_y)
     &=\mathcal K_{\mathbf a_*}\nabla_{\mathbf a_*}
                    (1-\mathcal J)(P_0(B)y)\\
     &\quad-\mathcal K_{\mathbf a_*}(U_*Q_y).
 \end{aligned}
\end{equation}
For the first term on the right, every nonzero coefficient
of $P_0(B)y$ is a scalar multiple of $y$ in some degree
$f>0$. Since $F_f<0$ on $I_y$,
\[
 \Sigma((1-J_f)y)\subseteq\{|P|\le L_{\rm geom,j}^{-10}\}
                      \subseteq\{\ell\le2L_{\rm geom,j}^{-8}\}.
\]
A degree decrease of $i$ introduces $i$ translation
entries. By \eqref{highletter}, the first term therefore
satisfies $\ell\le 2L_{\rm geom,j}^{-8}+D_0\eta<0.01$
on its spectrum $\Sigma$, which is disjoint from $E_w$.

In Proposition~\ref{vthreecyc} keep the $m$ factors $B+Z_{\rm id}$
of $U_*$ before expanding the others. Restoring brackets
$[x]=\overline{h_{w_0}(x)}$ for $w_0$-integral $x$, we have
\[
             [B+Z_{\rm id}]([\mathbf a_*])=[L_h]/[\gamma],
             \qquad [\gamma]\ne0 .
\]
Here brackets on a polynomial act coefficientwise.
In $L_h$ the subscript indexes the component $b_h$ of the
integer decomposition. For $pj'\equiv1\bmod 2^e$ we have
\[
 h_{w_0}(\zeta)=\zeta^{j'},\qquad
 \frac{[L_h]}{[\gamma]}=[b_h]+
       \sum_{i<a}[\zeta]^i\frac{[T_{\rm pad}][A_i]}{[\gamma]} .
\]
Thus the same substitution acts on the coefficients and the
entries. We use $[\gamma]\ne0$ at $w_0$ here. The digit
bijection in \eqref{highlow} instead uses the original coefficients
at $\mathfrak a_e$, where $\bar\gamma=0$.

Decompose each translation entry at $s=v/4$, then decompose
the upper summand at $s=2$. Since each pair of operators
sums to the identity, the three summands add up to the
original entry. Their spectra $\Sigma$ lie respectively in
\[
           s\le v/4,\qquad v/4\le s\le2,\qquad s\ge2 .
\]
Expand each inverse coefficient $H_i^{\rm cyc}$ into coordinate
monomials, keeping the $m$ factors $B+Z_{[1]}$ intact.
Index the $f$ linear factors of a term of $U_*Q_y$ by a set
$A$ of cardinality $f$. Before substitution the term has the form
$aW^A=a\prod_{\nu\in A}W_\nu$, where $a$ includes the coefficient
of $Q_y$.

The identity $\mathcal K_{\mathbf c}S_L=\mathcal K_{L\mathbf c}$
holds for any linear substitution. We may therefore use distinct
variables for equal factors, including the powers of $B$.
Apply the identity again to $W_\nu\mapsto W_\nu^-+W_\nu^0+W_\nu^+$
and expand before applying the inverse operator. We obtain
\[
 a\prod_{\nu\in A}(W_\nu^-+W_\nu^0+W_\nu^+)
   =\sum_{\sigma:A\to\{-,0,+\}}\mathcal P_\sigma,
 \qquad
 \mathcal P_\sigma=a\prod_{\nu\in A}W_\nu^{\sigma(\nu)} .
\]
Let $\mathbf c=(c_\nu^-,c_\nu^0,c_\nu^+)_{\nu\in A}$ be the
corresponding translation vector. By linearity,
\[
 (1+\nabla_{\mathbf c}\mathcal J)^{-1}
       \sum_\sigma\mathcal P_\sigma
   =\sum_\sigma\mathcal X_\sigma,\qquad
 \mathcal X_\sigma=(1+\nabla_{\mathbf c}\mathcal J)^{-1}
                                      \mathcal P_\sigma .
\]
For fixed $\sigma$ only the selected variables occur, since
translation and coefficient maps introduce no new variables.
Denote them by $W_\nu$ and their entries by $c_\nu$.

For every subset $H\subseteq A$ and coefficient $a'$ we have
\begin{equation}\label{labelleddecrease}
 (\nabla_{\mathbf c}\mathcal J)(a'W^H)
   =\sum_{H'\subsetneq H}
       \left(J_{|H|}(a')\prod_{\nu\in H\setminus H'}c_\nu\right)
       W^{H'} .
\end{equation}
Indeed the term $H'=H$ in the translated product cancels
the untranslated monomial. Consequently a contribution to
$\varepsilon(\nabla_{\mathbf c}\mathcal J)^r(aW^A)$ follows
a chain
\[
 A=H_0\supsetneq H_1\supsetneq\cdots\supsetneq H_r=\varnothing .
\]
The last equality follows from evaluation at zero. In particular
\[
 A=\bigsqcup_{j'=1}^r(H_{j'-1}\setminus H_{j'}),
 \qquad \sum_{j'=1}^r |H_{j'-1}\setminus H_{j'}|=f .
\]
Thus each $\nu\in A$ contributes exactly one translation
entry, including the $m$ indices of the distinguished factors.
At the next step $J_{|H'|}$ acts on the entire coefficient in parentheses
in \eqref{labelleddecrease}. No factor has been moved through
a half-plane map.

All entries satisfy \eqref{highletter}, including the
other forms $Z_{[u]}$ by scalar linearity over the residue
field. Indeed each $\zeta^{ui}$ is a unit at $w_0$.
Applying inverse Frobenius to a coefficient still gives a
scalar, and the $u=1$ factor uses the same transformed
coefficients as $L_h$.

If one factor belongs to the upper interval, then
\[
             s\ge2-L_{\rm geom,j}^{-10}-(D_0+1)/Z>1.1 .
\]
Indeed, before the first half-plane map, $y$ contributes
at worst $-L_{\rm geom,j}^{-10}$ and $D_f(b_h)$ contributes
at worst $-1/Z$ as one function given on $U$.
The remaining translation entries each contribute
at worst $-1/Z$.

Suppose all $m$ distinguished factors come from the middle
interval. For each such factor $\chi'$,
\eqref{highinterior} and \eqref{uppertest} give
$\tau(\chi',P)\ge1$ on $v/4\le s\le2$. The closed
half-plane maps exclude every other point from its last
spectrum. Hence the bound holds globally, with
$0\notin\Sigma(\chi')$.

At each degree decrease multiply by one entry at a time.
For a middle factor the second point in the product rule of
Section~\ref{atomtransfersec} satisfies $s\ge v/4>0$, so the
orders add. Otherwise even the exceptional maximum preserves
the previous bound. Thus a global lower bound $j'$ becomes
\[
 \begin{cases}
 \min(m,j'+1)&\text{for a middle factor},\\
 j'&\text{otherwise}.
 \end{cases}
\]
The half-plane maps preserve these bounds. After $m$ middle
factors the order is $m$.

It remains to treat terms with a factor from the lower interval.

\subsection{Elimination of translation variables}\label{ss:elimination-of-translation-variables}

\sectionopening{In this subsection, we eliminate selected
variables in the auxiliary algebra and in the finite
group. The same translation identity gives a bound on
the spectrum $\Sigma_m$ and a finite additive decomposition
in the sense of Section~\ref{finsec}.}

Use \eqref{hightranslate} in the following two settings.
\begin{enumerate}
 \item Fix $\sigma$ with $\sigma^{-1}(-)\ne\varnothing$.
 Use the selected translation entries in place of $\mathbf a$
 and put
 \[
 \mathcal P=\mathcal P_\sigma,\qquad
 \mathcal X=\mathcal X_\sigma,\qquad
 \mathcal N=\mathcal J\mathcal X_\sigma .
 \]
 Eliminate $W_\nu^-$ for each $\nu\in\sigma^{-1}(-)$.
 The identity
 $\mathcal X_\sigma+\nabla_{\mathbf c}\mathcal J\mathcal X_\sigma
 =\mathcal P_\sigma$ holds for the full inverse applied to
 this summand. Individual chains in \eqref{labelleddecrease}
 need not satisfy it.
 \item In the finite calculation on $T_j^*$ use the original
 weighted coefficients of \eqref{hightranslate} in every
 extension preserving the stipulated data. Form $u_\mu$
 in $\OO$ before reducing in $G_N$, without conjugation.
 Reduce all integer arguments, including $A_i$ and $b_h$,
 modulo $q^N$ using $\Z/q^N\Z\simeq G_N$. Multiplication there is
 biadditive, and the multipliers act additively without
 division by $\gamma$. Eliminate all variables of the
 auxiliary tuple.
\end{enumerate}
Write $\pi$ for setting the eliminated variables to zero,
$\rho$ for evaluating them at the eliminated entries
$\mathbf e$, and $\Theta_0=1+\nabla_0$ for translation
in the remaining variables. In both settings
$\pi\mathcal P=0$, by the lower-interval factor in the
first and $d_\nu\ge m$ in the second. Put
\[
 \mathcal V=\rho\mathcal N,\qquad
 \mathcal A=\mathcal V-\pi\mathcal N,\qquad
 \mathcal G=-\nabla_0\mathcal V .
\]

For the full translation $\Theta$ we have
$\pi\Theta=\Theta_0\rho$. Hence \eqref{hightranslate} gives
\[
 \pi\mathcal X=-\pi(\Theta-1)\mathcal N
              =-\Theta_0\mathcal V+\pi\mathcal N .
\]
Consequently
\begin{equation}\label{highpair}
 \pi\mathcal X=\mathcal G-\mathcal A,\qquad
 \pi\mathcal N=\mathcal V-\mathcal A,\qquad
 \pi(\mathcal X-\mathcal N)=\mathcal G-\mathcal V .
\end{equation}

For a remaining exponent $\lambda$ of degree $t$ write
\[
 \mathcal A_\lambda=
    \sum_{1\le|\nu'|\le D_0-t}
             \mathbf e^{\nu'}\mathcal N_{\lambda,\nu'},
                \qquad r'=|\nu'| .
\]
First consider $F_t\ge0$. For each eliminated entry $e$ the
bound on $U$, scalar linearity and the restriction to $s\le v/4$ give
\[
 \Sigma(e)\subseteq\{h_U\le3/4\}\cap\{s\le v/4\}
 \subseteq (I_x\cup\{|P|\le1/Z\})\cap\{s\le v/4\}.
\]
The slopes in $I_x$ are bounded, so $s\le v/4$ excludes
points at infinity in this sector.
On this sector we have $\ell/s\in[-q^{-2},0]$,
and in the ball we use the dual norm. Thus
\[
 F_{t+r'}\le
 \begin{cases}
 (1+2/q^2)v/4<v/3 &\text{in the sector},\\
 C/Z<v/3 &\text{in the ball}.
 \end{cases}
\]
On $\Sigma(\mathcal N_{\lambda,\nu'})$ we have
$F_{t+r'}\le0$ by the half-plane decomposition.
The product rule gives $F_{t+r'}\le r'v/3$ on the spectrum
of each summand. At a point of this spectrum with $F_t\ge0$,
choose a net of points $P_\alpha$ in the plane tending to that
point. For every $\varepsilon>0$ and all sufficiently large $\alpha$,
\[
 \begin{gathered}
 F_{t+r'}(P_\alpha)\le r'v/3+\varepsilon,\qquad
 -F_t(P_\alpha)\le\varepsilon,\\
 r'v\ell(P_\alpha)=F_{t+r'}(P_\alpha)-F_t(P_\alpha)
              \le r'v/3+2\varepsilon .
 \end{gathered}
\]
Passing to the limit and then letting $\varepsilon\downarrow0$
gives $\ell\le1/3$ even at infinity.
Thus $\ell\le1/3$ on $\Sigma(\mathcal A_\lambda)\cap\{F_t\ge0\}$
by the union rule.

In the finite calculation put $\Phi=10\ell_+$.
The bijection following \eqref{highlow} gives each
auxiliary residue on $U\vee\{V_0D\}$ in $T_j^*$.
Its support function satisfies
\[
 h_{U\vee\{V_0D\}}(P)\ge
 \begin{cases}
 Z|P|&\text{off }I_x,\\
 V_0|P|/\sqrt{1+L_{\rm geom,j}^2}&\text{on }I_x
 \end{cases}
 \quad\ge B_0|P|.
\]
On $F_{t+r'}\ge0$ the negative summand has
$h_{t+r'}^-\ge Z|P|$. By \eqref{highscale},
\[
 h_{U\vee\{V_0D\}}\wedge h_{t+r'}^-
     \ge\psi_{t+r'},\qquad
 \psi_{t+r'}=(10/v)(F_{t+r'})_+ .
\]
As the support function of a segment,
$\psi_{t+r'}*\psi_{t+r'}=\psi_{t+r'}$.
Applying \eqref{fincon} to the $r'$ entries and
$\mathcal N_{\lambda,\nu'}$ gives determination of the
product on $\psi_{t+r'}$.

On $F_t\ge0$,
$\psi_{t+r'}=(10/v)(F_t+r'v\ell)_+\ge10r'\ell_+\ge\Phi$.
Thus $\mathcal A_\lambda$ is determined on the minimum
$a_\lambda$ of these bounds over its summands, with
$a_\lambda\ge\Phi$ in that region. Use $a_\lambda=\Phi$
for an empty sum.

Descend from $t=D_0$ to $1$. The two global assertions
for $|\lambda|=t$ are
\[
 \begin{aligned}
 \ell&\le1/3+(D_0-t)\eta &&\text{on }\Sigma(\mathcal V_\lambda),\\
 \mathcal V_\lambda&\text{ is determined on }\Phi
                              &&\text{in the finite calculation}.
 \end{aligned}
\]
Both hold first for $\mathcal G_\lambda$, since
$-\nabla_0\mathcal V$ uses only higher degrees and
starts with an empty sum. For a decrease from $t+i$ to
$t$, \eqref{highletter} gives
\[
      1/3+(D_0-t-i)\eta+i\eta=1/3+(D_0-t)\eta .
\]
For the remaining integer in the finite calculation
$h_U\ge\Phi$ by the sector and support bounds, and
$\Phi*\Phi=\Phi$.

In the formal calculation $\pi$ preserves the degree
of each surviving term, so
$(\pi\mathcal N)_\lambda=J_t(\pi\mathcal X)_\lambda$.
Substitution from \eqref{highpair} yields
\[
 \mathcal V_\lambda=\mathcal A_\lambda+
 J_t(\mathcal G_\lambda-\mathcal A_\lambda)
 =J_t\mathcal G_\lambda+(1-J_t)\mathcal A_\lambda .
\]
The last term uses only $F_t\ge0$. No commutation of $J_t$
with evaluation at $\mathbf e$ is required.

In the finite calculation \eqref{highpair} gives two
expressions for the same coefficient,
\[
 \mathcal V_\lambda=\mathcal A_\lambda+(\pi\mathcal N)_\lambda
 =\mathcal G_\lambda-\big(\pi(\mathcal X-\mathcal N)\big)_\lambda .
\]
Here $G_N\simeq\Z/q^N\Z$ is a $q$-group and $J$ is over a
field of characteristic $q$. Addition in each expression
and \eqref{finjoinid} together
give determination on
\[
        (a_\lambda\wedge h_t^-)\vee(\Phi\wedge h_t^+)\ge\Phi .
\]
Indeed the dual norm estimate for $\ell$ and
$Z=(mL_{\rm geom,j})^{60}$ give
\[
 \Phi(P)\le10\|\ell\||P|\le20L_{\rm geom,j}^2|P|\le Z|P|.
\]
On $F_t\ge0$ both $a_\lambda$ and $h_t^-$ dominate $\Phi$,
and on $F_t\le0$ so does $h_t^+$. Both arguments apply
on the line.

At degree zero the same decrease estimate holds for
$\mathcal G_0$. Use $\mathcal X_0=\mathcal G_0-\mathcal A_0$
on $F_0\ge0$ without any further decomposition by degree.
In the formal calculation \eqref{highscale} gives
\[
 P\in\Sigma(\mathcal X_0)\cap E_w
 \quad\Longrightarrow\quad
 0.89<\ell(P)\le1/3+(D_0+1)\eta<1/3+0.01 ,
\]
a contradiction.

In the finite calculation $\mathcal X_0$ is determined
on $g_0=\Phi\wedge a_0$. On $I_w$,
\[
 F_0\ge0,\qquad g_0=\Phi=10\ell\ge10(1-2/q)s\ge s_+ .
\]
Let $h_R,h_1,h_2$ be the respective minima of the support
functions for the retained summands and the two complementary
summands in the final sums. The retained expression for
$R_h$ and $R_h=\mathcal X_0-E_{h,1}-E_{h,2}$ hold on the
whole plane in every admissible extension. Taking the
maximum of their bounds gives determination on
\[
                  h_R\vee(g_0\wedge h_1\wedge h_2)\ge s_+ .
\]
Indeed $h_1,h_2\ge s_+$ on the closed sector, and
$h_R\ge s_+$ outside the open sector.

\subsection{Comparison with the integral coefficients}\label{ss:comparison-with-the-integral-coefficients}

\sectionopening{In this subsection, we compare the
formal inverse with the integral recurrence and
obtain the two assertions on the adjusted digits
used in Section~\ref{carrysec}.}

Return to the conjugated images of the weighted integral
coefficients. Put
$\widehat{\mathcal X}=(1+\nabla_{\mathbf a}\mathcal J)^{-1}\mathcal P$.
For $t=|\lambda|>0$,
\[
 \begin{aligned}
 \mathcal N_\lambda-J_t\widehat{\mathcal X}_\lambda
    &=J_t(\mathcal X_\lambda-\widehat{\mathcal X}_\lambda)\\
    &\quad+(1-J_t)\mathcal N_\lambda
                -J_t(\mathcal X_\lambda-\mathcal N_\lambda).
 \end{aligned}
\]
By the support bounds on the opposite closed half-planes,
including their boundary line,
\[
 \Sigma((1-J_t)\mathcal N_\lambda)
   \cup\Sigma(J_t(\mathcal X_\lambda-\mathcal N_\lambda))
      \subseteq\{|P|\le1/Z\}\subseteq\{\ell\le\eta\}.
\]
Subtract the translation identities to obtain
\[
 \mathcal X-\widehat{\mathcal X}
  =-\nabla_{\mathbf a}
       (\mathcal N-\mathcal J\widehat{\mathcal X}).
\]
The left side vanishes in degree $D_0$. Suppose the
difference in parentheses satisfies
$\ell\le(D_0-t-i+1)\eta$ in each higher degree $t+i$.
A decrease by $i$ bounds $\ell$ on the spectrum $\Sigma$
of the left side in degree $t$ by
\[
               (D_0-t-i+1)\eta+i\eta=(D_0-t+1)\eta .
\]
For $t>0$ the preceding identity for
$\mathcal N_\lambda-J_t\widehat{\mathcal X}_\lambda$
then gives the same bound. The descent starts with
an empty sum at $D_0$ and ends with $(D_0+1)\eta$
at degree zero.

Consequently the spectra $\Sigma$ of
$\mathcal X_0-\mathcal K_{\mathbf a}\mathcal P$,
$E_{h,1}$ and $E_{h,2}$ are disjoint from $E_w$. Hence
\[
 \Sigma\big(R_h-\beta_j\mathcal K_{\mathbf a_*}(C_*Q_y)\big)
                      \cap E_w=\varnothing .
\]
In \eqref{highsign} the spectrum of the first term on the right
is disjoint from
$E_w$ and the second has order $m$ there by the three
cases above. Thus $\tau(R_h+\beta_j b_h y,P)=m$
for $P\in E_w$. In
\[
 z_w=\beta_j\Big(w-\sum_h w_h b_h y\Big)
          +\sum_h w_h(R_h+\beta_j b_h y)
\]
the first parenthesis also has order $m$ on $E_w$.
This proves the order assertion for \eqref{highadjust}
on that sector in $0.9\le s\le1.1$.

On the rest of the strip the support bounds for $w$
and the retained summands suffice, including at infinite
vertical coordinates. For each permutation indicator $f$
in \eqref{packsum}, its defining polytope gives
\[
 P_1\in\Sigma(f)\quad\Longrightarrow\quad
 |s(P_1)|\le\frac{3}{4\mathcal R_j^{1200}}<0.1 .
\]
In the closed addition relation, $s(P)=1$ therefore
forces $0.9<s(P_2)<1.1$ for the other point. Thus
$\tau(z_j,P)=m$ on $s=1$. This argument uses only
the given functions, their polytopes and the two
hypotheses of \eqref{uppertest}, so it persists under
pullback to any larger index set.

In the finite calculation the same indicators are determined
on $s_+$ and $s_+*s_+=s_+$. Since the integral multipliers
in \eqref{highadjust} act additively on $G_N$, the difference
$z_j-\beta_j o_j$ is determined on $s_+\ge F$.

\subsection{Number of decompositions, heights and angular bounds}\label{ss:number-of-decompositions-heights-and-angular-bounds}

\sectionopening{In this subsection, we sum the errors
from the integer decompositions in the two comparisons
of Section~\ref{filtsec}. We then bound the heights
and angular integrals for the higher digits.}

In \eqref{highsubsetrec} fix each box length from the
preceding width bound before choosing any indices.
By \eqref{packsize}, $x,y$ start with logarithmic width
$O_{K,q}(1+\log\mathcal R_j)$, and each of the two initial
decompositions adds $O(\log m)$.
For the initial coefficient Lemma~\ref{normcutcancel} gives
\[
 D_{\rm int}D_f(b_h)\in\Z,\qquad
 \log(1+|D_{\rm int}D_f(b_h)|)\ll kB_\circ\log(2B_\circ).
\]
For $\rho<\theta$ put $i=|\theta-\rho|$. We have
\[
 \binom{\theta}{\rho}\le(D_0+1)^i,\qquad
 |\mathbf a^{\theta-\rho}|\le(B_\circ q)^i,\qquad
 \#\{\rho:\rho<\theta\}\le(D_0+1)^{a+1}.
\]
Let $w_\theta=\log(1+\max|H^\mu_\theta|)$, taking the
maximum over the central indices, and put
$L_0=\log((D_0+1)B_\circ q)$. Since $a=O_q(\log m)$,
summing over predecessors adds $O_q(\log^2 m)$ and each
decomposition adds $O(\log^4m)$. Thus for $\theta\ne0$,
\[
 \begin{aligned}
 w_\theta&\le\max_{\rho<\theta}
       \{w_\rho+|\theta-\rho|L_0\}+C_1\log^4m\\
 &\le w_0+|\theta|(L_0+C_1\log^4m).
 \end{aligned}
\]
The second line follows by induction since
$|\rho|+|\theta-\rho|=|\theta|$ and $|\theta-\rho|\ge1$.
Including the two final
decompositions, the widths are uniformly
\[
 O_{K,q,\xi}\big((D_0+1)\log^4m\big)
       =O_{K,q,\xi}(m^{1+\kappa}\log^5m)=o(m^{1+\xi})=o(m^4).
\]
The bound in \eqref{packsplit} is affine in $h$,
with a constant depending only on the lattice, norm and fixed basis.
It applies also when $h>\mathcal R_j$.

Let $\lambda=L'_{\rm init}$ for an initial decomposition
and $\lambda=L'$ for any subsequent one. The two triangles
$P_1,P_2$ added along a line with unit normal $u$ satisfy
\[
 \min(h_{P_1},h_{P_2})(P)
       =(2Z|u^\perp\cdot P|-\lambda|u\cdot P|)_+ .
\]
Since $d\mu=d\theta/2$, the integral on the unit circle is
\[
 2\int_0^{\arctan(2Z/\lambda)}
            (2Z\cos\theta-\lambda\sin\theta)\,d\theta
 =2\big(\sqrt{\lambda^2+4Z^2}-\lambda\big)
 \le 4Z^2/\lambda .
\]
Since $Z\le m^{6360}\le\lambda$ for large $m$, the radius
term in \eqref{packsplit} with parameter $3\log\lambda$ satisfies
\[
       \lambda^{-3}\operatorname{rad}(P_2)
       =\lambda^{-3}\sqrt{\lambda^2+4Z^2}\le3\lambda^{-2}.
\]
For the initial and subsequent interval lengths, respectively,
this gives
\[
 \begin{aligned}
 O\big((1+\log m)m^{12720-20000}+m^{-40000}\big)
         &=O(m^{-7000}),\\
 O\big((m^4+\log L') Z^2/L'+(L')^{-2}\big)
         &\le \exp(-\log^4m).
 \end{aligned}
\]

At degree $q$ put
\[
 B=\left\lceil\frac{32\log\mathcal R_j}{\log(1+\chi/64)}
                                           \right\rceil
  =O_q(\sqrt{\mathcal R_j}\log\mathcal R_j),\qquad
 \chi=\mathcal R_j^{-1/2}/q .
\]
At each coordinate \eqref{packpair} gives two lists of $B$
first factors. The two decompositions of one first factor
serve all $B$ second factors. Thus we have $4B$ initial
decompositions and $2B^2$ products per coordinate.
For each product,
\[
 1\le h\le t_\circ+1,\qquad k\le f\le D_0,\qquad
 \#\{\nu:c_\nu\ne0\}\le(k+1)^a .
\]
Each array in \eqref{highsubsetrec} uses
\[
 \sum_{\theta<\mu}1+2=\prod_i(\mu_i+1)+1\le(D_0+1)^{a+1}+1
\]
decompositions, including two at $\mu$.
The $b_h$ are functions of $x^+$ and the auxiliary tuples
give diagonals. The multipliers and signed sum use only
the integers already formed. Thus the number of subsequent
decompositions per coordinate is at most
\[
 2B^2(t_\circ+1)(D_0-k+1)(k+1)^a\big((D_0+1)^{a+1}+1\big)
 \le\exp\big(O_{K,q,\xi}(\log^2m)\big),
\]
since $a=O_q(\log m)$ and $\log(D_0+1)=O_q(\log m)$.
As $\mathcal R_j\le m^5$, the sum of the interval lengths
per coordinate is at most
\[
 O_q(m^{5/2-7000}\log m)
 +\exp\big(O_{K,q,\xi}(\log^2m)-\log^4m\big)\le m^{-200}
\]
for all sufficiently large $m$, uniformly in $j,n$.

At every embedding,
\[
 \begin{aligned}
 \log|\sigma(\beta_j/\gamma^{d_\nu})|
      &=cj-cd_\nu r_0+O_K(1+d_\nu),\\
 k\max_\sigma\log^+|\sigma T_{\rm pad}|
      &=O_{K,q}(k^2B_\circ\log(2B_\circ)/m)=o(m^{1+\xi}).
 \end{aligned}
\]
The denominator $D_{\rm int}\ge1$ only decreases the bound.
By Proposition~\ref{vthreecyc},
$\log^+|\sigma c_\nu|=O(k\log(2a))=o(m^{1+\xi})$.
Since $m\le d_\nu\le k$,
\[
 \log|\sigma u_\mu|\le cj-cmr_0+o(m^{1+\xi}).
\]
The widths of the retained summands are $o(m^{1+\xi})$,
the weights satisfy $\log|w_h|=O(\log m)$ and the logarithm
of the number of summands is $O_{K,q,\xi}(\log^2m)$.
Each permutation selects one entry. Thus \eqref{highadjust}
gives, coordinatewise,
\[
 |\sigma(z_j-\beta_j o_j)|
 \le\exp\big(cj-cmr_0+o(m^{1+\xi})\big)
 \le\exp(cj-cmr_0/2).
\]
The width assertion follows by \eqref{packsize} at degree $q$.

Let $\mathcal T$ denote the original tensor at degree $q$
of Section~\ref{packsec} and put $\bar o_j=o_j\bmod q$.
Adjoin the finite additive decomposition of $\bar o_j$
on $\tau_j F$ to $\mathcal T$ before the new operations.
Once the indices of $\mathcal T$ are fixed, $o_j$ is fixed.
Thus the decomposition variables are independent of
every new box, and the comparison following
\eqref{packsplit} applies in both orders.

Adjoin each auxiliary tuple after forming $x^+$ and
before its use in \eqref{highsubsetrec}. It gives an
independent diagonal even with the finite decomposition
present. By \eqref{highlow} the additional residue index
is a fixed bijection of the tuple. The contributions
to $H$ and $J$ are therefore
\[
     (\log Q)W(U),\qquad
     (\log Q)W(U\vee\{V_0D\}),
\]
respectively. Since $h_{U\vee\{V_0D\}}=\max(h_U,V_0s)$,
the differences sum to
\[
 \mathcal B_j=\sum_{\rm tuples}(\log Q)
                      \int(V_0s-h_U)_+\,d\mu .
\]
Each new box decomposes one integer $X_i$. Write $K_i'$
for its polytope before decomposition, $P_i,Q_i$ for the added triangles
and $L_i'$ for the integer side length. Let $K_x$ be the
original polytope for $x$, and $T_x,T_w$ the first retained
triangles of the two sectors. For $K_i'$ use
\[
 \begin{array}{c|cc}
   & \text{first boundary} &\text{second boundary}\\ \hline
 I_x & K_x & K_x\vee T_x\\
 I_w & \{O\} & T_w
 \end{array}
\]
at the boundaries. In \eqref{highsubsetrec} use
$K_i'=\{O\}$ for every $\theta<\mu$, including $\theta=0$.
Each added index at $V_0D$ depends only on its auxiliary tuple.
Thus the polytopes $K_i'$ are unchanged and every subsequent
box variable remains free. The lattice is $\Z$.
Section~\ref{packsec} places both increments in
\[
 [c_i,c_i+\varepsilon_i],\qquad
 c_i=(\log L_i')W(K_i'\vee P_i\vee Q_i),
\]
with $\varepsilon_i$ given by \eqref{packsplit} for the
same width and polytopes in both characteristics.
Set $\varepsilon_i=0$ for each diagonal.

For the second comparison write $\mathcal T_i$ for the tensor after
$i$ operations, including the extra residue indices.
Let $\mathcal T_i^+$ use the same operations after first adjoining
the decomposition of $\bar o_j$. Denote the value of the
corresponding zero-sum tensor of Section~\ref{finsec}
by $J_{\mathrm{zero}}$. Put
\[
                    d_i=J(\mathcal T_i^+)-J(\mathcal T_i)-J_{\mathrm{zero}} .
\]
For an original index $e$, let $\mathcal D(e)$ consist
of the tuples of finite summands with sum $\bar o_j(e)$,
and $\mathcal U_i(e)$ of the choices in the first $i$
operations. Interchanging the two orders gives
\[
 \mathcal D(e)\times\mathcal U_i(e)
       \longrightarrow \mathcal U_i(e)\times\mathcal D(e),
 \qquad (d,u)\longmapsto(u,d).
\]
This bijection permutes the central indices. At each other point it
permutes the factors, since the new operations
do not use $d$. The local maps are invertible, so $\mathcal T_i^+$
has the same value as $\mathcal T_i$ with the joint decomposition
adjoined last.

Each diagonal contributes $(\log Q)W(U\vee\{V_0D\})$ in
both orders. Since fixing $e,d$ leaves the next box
variable free, the same box interval applies to $\mathcal T_i^+$.
Consequently
\[
 \begin{aligned}
 |d_i-d_{i-1}|
 &=\big|(J(\mathcal T_i^+)-J(\mathcal T_{i-1}^+))-(J(\mathcal T_i)-J(\mathcal T_{i-1}))\big|
 \le\varepsilon_i,\\
 \sum_i\varepsilon_i&\le nm^{-200}.
 \end{aligned}
\]
In particular, if $i_*$ is the number of operations, then
\[
 d_0=R_{\mathcal T}(\bar o_j\,;\tau_j F),\qquad
 d_{i_*}=R_{T_j^*}(\bar o_j\,;\tau_j F).
\]
Both differences subtract the same $J_{\mathrm{zero}}$.
The two comparisons give
\[
 \begin{aligned}
 J(T_j^*)-H(T_j)
 &\ge J(\mathcal T)-H(\mathcal T)+\mathcal B_j-nm^{-200},\\
 R_{T_j^*}(\bar o_j\,;\tau_j F)
 &\ge R_{\mathcal T}(\bar o_j\,;\tau_j F)-nm^{-200}.
 \end{aligned}
\]
Applying Proposition~\ref{packreveal} and
Theorem~\ref{filtmain} to $\mathcal T$ gives the first two
inequalities of \eqref{lowgoals}, since
$\tau_j\mathcal R_j^{-1/2}=\mathcal R_j^{-1}$.

For the auxiliary functions take
\[
 \begin{aligned}
 h_i&=\log\big(B_\circ\exp(cr_0+C_K)
             +a(q-1)\max_\sigma|\sigma T_{\rm pad}|\big)
                                    =O_{K,q}(m^\xi),\\
 1/s_*&=800q(D_0+1)m^\xi,\qquad V_0\le m^{4240}.
 \end{aligned}
\]
Since $Z>2V_0$, only $I_x$ contributes to the angular
integral for a tuple at $x$. Count each first entry once.
By \eqref{packangle} and the fixed number $t_\circ+1$ of
integers in its representation,
\[
 \begin{aligned}
 \sum_{i\text{ at }j}\alpha_i
 &\le n(t_\circ+1)\sum_x\int_{\{s>0,\ r/s\in I_x\}}s\,d\mu
     <n(t_\circ+1),\\
 \sum_{i\text{ at }j}(1+h_i)\alpha_i/s_*
 &=O_{K,q,\xi}(nm^{1+2\xi+\kappa}\log m).
 \end{aligned}
\]
Summing over fewer than $N\le m^{1+2\xi}$ positions
and taking $\kappa=\xi/4$ gives the stated bound in
\eqref{upperbudget}. The number of first entries per
coordinate at $j$ is $2B=O_q(\sqrt{\mathcal R_j}\log\mathcal R_j)$.
Hence the total number of auxiliary functions satisfies
\[
   2n(t_\circ+1)\sum_{j_0\le j<N}B
       =O_{K,q,\xi}(nNm^{5/2}\log m)\le nm^4
\]
for large $m$, where $B$ is taken at position $j$.
Each function has a single interval, and $V_0,1/s_*$
are polynomially bounded in $m$.
\end{proof}

\section{Exact additive decomposition and successive carries}
\label{carrysec}

\sectionopening{In this section, we combine the digit constructions
of Sections~\ref{lowsec} and~\ref{highsec} in a single tensor and estimate its value
by successive additive decompositions.}

We follow \cite[\S14]{E}. For the bounded loss we use
\cite[Lemma~19.1]{LiuCov}, keeping $A$ variable as in
\cite[\S14.4]{E}.
The exact difference at the unit endpoint $D_1=D$ includes
the entire integral carry. For the decomposition on $F$ we
use the ordered list $\mathcal K_D=([O,D_1],[O,D_2],[O,D_3])$.

\subsection{The integral graph tensor}\label{ss:the-integral-graph-tensor}

\sectionopening{In this subsection, we construct the integral graph tensor
from the factors of Sections~\ref{lowsec} and~\ref{highsec}.
An identity in $\OO^n$ determines its first summand.}

Take $m$ as in \eqref{upperorder} and $L^\circ,L$ as in
\eqref{lowtile}. Fix the pair $H,J$ throughout. At each $X$
construct the independent factors $T_j$ of
Propositions~\ref{lowdigit} and~\ref{highdigit} with one
common $n$ as in \eqref{lowschedule}. Put
\[
 \operatorname{Dig}_t=\left\{\sum_{l=0}^{t-1}\beta_l u_l:
                           u_l\in\{0,\ldots,q-1\}\right\}.
\]
For two distinct digit tuples,
\[
 \operatorname{ord}_{\mathfrak q}
   \Big(\sum_{l<t}\beta_l(u_l-u_l')\Big)
           =\min\{l:u_l\ne u_l'\},
\]
since a nonzero digit difference is a unit at $\mathfrak q$.
Thus reduction gives a bijection
$\operatorname{Dig}_t\to G_t=\OO/\mathfrak q^t$, both sets of size $q^t$.
At every embedding the bound of Section~\ref{lowsec} gives
\[
 \max_{u\in\operatorname{Dig}_t}|\sigma u|
 \le(q-1)e^{C_K}\sum_{l<t}e^{cl}
 \le \frac{(q-1)e^{C_K}}{e^c-1}e^{ct},\qquad c=b/d.
\]

Let $y\in\operatorname{Dig}_{m+A}^n$ vary freely, with all digits
determined at each vertex of $K_y$. Write
\[
 y=\sum_{l<m+A}\beta_l y_l,\qquad
 Y_0=\sum_{l<m}\beta_l y_l,\qquad
 Y_1=(y_l)_{m\le l<m+A}.
\]
For independent $U_2,U_3\in\operatorname{Dig}_N^n$ at $O$, set
\begin{equation}\label{carryexact}
 U_1=y-\sum_{j=m}^{N-1}z_j-U_2-U_3\in\OO^n .
\end{equation}
Adjoin the index $U_i$ at $D_i$ for $1\le i\le3$ and
retain the full tuple at $O$. This defines $T$.
Use the auxiliary functions and residues of the factors
and take $V=1/100$ for $y$ in the construction of $T^+$
in Section~\ref{uppersec}. The indices for $U_1$ and $y$
in $T^+$ retain their integral values.

The logarithmic width of $y$ is at most
$c(m+A)+O(1)=mb/d+o(\log m)$. By the two propositions
the left side of \eqref{upperbudget} satisfies
\[
 \sum_i(1+h_i)\alpha_i/s_i
 \ll nm^{2+3\xi}+nm^{2+4\xi+\xi/4}\log m=o(nm^{2+50\xi}).
\]
In particular the required bound holds for large $m$.
The same constructions give the remaining size and tiling
conditions.

For any local data in \eqref{uppertest} pull the functions of
each factor back to the full index set by projection.
Their defining polytopes and identities persist, so
$\tau([z_j],P)=m$ for $s=1$ by \eqref{lowgoals}.
If $h_{K_y}(P)>3/4$, the support inequality gives
$\tau([y],P)=m$. On $s=1$ this includes both infinite vertical
directions, since $B_y\cdot P=+\infty$ at $r=+\infty$ and
$A_y\cdot P=+\infty$ at $r=-\infty$. At the remaining points of $s=1$,
\[
 D_1\cdot P=1,\qquad
 \min(D_2\cdot P,D_3\cdot P)\ge2-h_{K_y}(P)\ge5/4 .
\]
In this case each $[U_i]$ has order $m$. Conjugating and reducing
\eqref{carryexact} gives
$[y]=\sum_j[z_j]+\sum_{i=1}^3[U_i]$.
The sum rule proves \eqref{uppertest}, including the boundary.

\subsection{The bound for the exact difference}\label{ss:the-bound-for-the-exact-difference}

\sectionopening{In this subsection, we bound the number of possible
values of $U_1$ at all embeddings and apply \eqref{refcopy}
of Section~\ref{refsec} to estimate $H(T)$.}

Choose constants $C_{\rm lo},C_{\rm hi}$ independent of $n,X,j$ in
the two width estimates. Applying the triangle inequality
coordinatewise and putting $r=N-j$ in the higher range gives
\[
 \begin{aligned}
 e^{-cN}|\sigma U_1|
 &\ll 1+e^{-c(N-m-A)}+N e^{-cN/2+C_{\rm lo} m\log m}\\
 &\qquad+\sum_{r=1}^\infty e^{-cr}(b_*+r)^{4C_{\rm hi}}=O(1).
 \end{aligned}
\]
Indeed $c=b/d>0$ is fixed, and $N/(m\log m)\to\infty$ gives
\[
 N e^{-cN/2+C_{\rm lo} m\log m}\le e^{-cN/4}
\]
for large $m$. The infinite series converges for each fixed $K,q$.

For a fixed integral basis $\omega_1,\ldots,\omega_d$, the inverse
embedding matrix gives, for each coordinate $u$ of $U_1$,
\[
 u=\sum_{\nu=1}^d a_\nu\omega_\nu,\qquad a_\nu\in\Z,\qquad
 \max_\nu |a_\nu|\ll_K\max_\sigma|\sigma u|\ll e^{cN}.
\]
Thus $u$ takes at most $Ce^{dcN}=Cq^N$ values with $C$ independent
of $X,n,A$, and
\[
 \log|\operatorname{im} U_1|\le nNb+n\log C .
\]
Put
\[
 S_D=\sum_{i=1}^3 |D_i|,\qquad P_y=n(m+A)bW(K_y).
\]
The independent diagonal for $y$ contributes $P_y$.
Here and below we use tensor additivity of $H,J$ from
Lemma~\ref{simultower}, also for factors on different sets of
points.

Adjoining $U_2,U_3$ at $O$ preserves the value by local
restriction in both directions, fixing one pair for the
reverse restriction. By \eqref{refcopy}, copying $U_i$ to
$D_i$ increases the value by at most
$|D_i|\log|\operatorname{im} U_i|$. Since $|D_1|=1$ and
$|\operatorname{im}U_2|=|\operatorname{im}U_3|=q^{nN}$,
we obtain
\begin{equation}\label{carrycost}
       H(T)\le\sum_j H(T_j)+P_y+nNbS_D+O(n).
\end{equation}

\subsection{Reduction and successive digit decompositions}\label{ss:reduction-and-successive-digit-decompositions}

\sectionopening{In this subsection, we apply the replacement
identity of Section~\ref{finsec} after reducing the integral indices.}
Put
\[
 \Delta_V=\int(Vs-h_{K_y})_+\,d\mu,\qquad
 I_0=\int\min(F,h_{K_y})\,d\mu .
\]
For $s>0$ and $2\le r/s\le3$ we have $h_{K_y}=0$.
Consequently $\Delta_V\ge V\Delta$.

In $T^+$ reduce the three summand indices to $G_N^n$ and
keep only $Y_1$ at $VD$. These are local maps on basis
vectors. The indices at $O$ remain distinct in characteristic
$q$. For fixed $y$ and fixed indices of the $T_j^*$, the
resulting triples run once through
\[
 \left\{(u_1,u_2,u_3)\in(G_N^n)^3:
                         \sum_i u_i=y-\sum_j z_j\right\},
\]
since $U_2,U_3$ reduce bijectively and determine $u_1$.
This is the finite additive decomposition on $F$ over the
product of the $T_j^*$ and the diagonals for $y$. The
height uses $c=b/d$ per embedding, whereas each independent
digit takes $q$ values. The diagonals therefore have value
\[
 nmbW(K_y)+nAbW(K_y\vee\{VD\})=P_y+nAb\Delta_V .
\]

Let $B$ be the product of the $T_j^*$ and these two diagonals.
Put $x=y-\sum_jz_j$ and $e=\sum_j(z_j-\beta_j o_j)$ in $G_N^n$.
Since $B$ retains the indices of the original factors, the last
line of \eqref{lowgoals} determines $e$ on $F$ in every extension
preserving these indices. Both decompositions have the same
term $B_{G_N^n}(\mathcal K_D)$.
Thus the local maps and \eqref{finreplace} give
\[
 J(T^+)\ge J(B[x;\mathcal K_D])=J(B[x+e;\mathcal K_D]).
\]
The new sum is
\begin{equation}\label{carrychanged}
             y-\sum_j\beta_j o_j\pmod{\mathfrak q^N}.
\end{equation}

Reduction of the integral summands precedes replacement
because \eqref{lowgoals} gives determination in $G_N^n$.

Reduction identifies $\operatorname{Dig}_m^n$ bijectively with
$G_m^n$, and the first $m$ digits vary independently of $Y_1$.
Starting with the diagonals for $y$, decompose $Y_0$ in $G_m^n$
on the three segments defining $F$. Call the result $A_m$. With $-Y_0$ on $K_y$,
the four summands run through all zero-sum quadruples,
independently of $Y_1$. By the formula for the zero-sum tensor
in Section~\ref{finsec},
\[
 \begin{aligned}
 J(A_m)&=nAb\big(W(K_y)+\Delta_V\big)
         +nmb\big(S_D+W(K_y)-I_0\big)\\
       &=P_y+nAb\Delta_V+nmb(S_D-I_0).
 \end{aligned}
\]

For $m\le j<N$ write $V_i^{(<j)}\in\operatorname{Dig}_j^n$ for
the three truncations through position $j-1$. Put
\begin{equation}\label{carryprocess}
 \begin{aligned}
 C_j&=\frac{y-\sum_{m\le l<j}\beta_l o_l
                        -\sum_i V_i^{(<j)}}{\beta_j}\in\OO^n,\\
 A_{j+1}&=(A_j\otimes T_j^*)[\bar C_j-\bar o_j\,;\mathcal K_D].
 \end{aligned}
\end{equation}
The brackets denote a joint additive decomposition in
$\F_q^n$ and the bars reduction modulo $\mathfrak q$.

The initial decomposition gives
$\sum_i V_i^{(<m)}\equiv Y_0\equiv y\pmod{\mathfrak q^m}$,
so $C_m$ is integral and includes the full carry from
the first $m$ digits. For the three next digit vectors
$u_{i,j}\in\{0,\ldots,q-1\}^n$ we have
\[
 \begin{aligned}
 V_i^{(<j+1)}&=V_i^{(<j)}+\beta_j u_{i,j},\\
 C_{j+1}&=\frac{C_j-o_j-\sum_i u_{i,j}}{\beta_{j+1}/\beta_j}.
 \end{aligned}
\]
Since $(\beta_{j+1}/\beta_j)=\mathfrak q$,
\[
 C_{j+1}\in\OO^n
 \quad\Longleftrightarrow\quad
 \sum_i\bar u_{i,j}=\bar C_j-\bar o_j\quad\text{in }\F_q^n .
\]

Fix $y$ and the indices of all $T_j^*$. At position $j$ we have
\[
 \bar u_{1,j}=\bar C_j-\bar o_j-\bar u_{2,j}-\bar u_{3,j}.
\]
The last two summands are free, initially in $G_m^n$ and then
in $\F_q^n$ at each position. The number of choices is
\[
 |G_m^n|^2\prod_{j=m}^{N-1}q^{2n}
 =q^{2mn+2n(N-m)}=|G_N^n|^2 .
\]
Since
\[
 \beta_N C_N=y-\sum_{m\le j<N}\beta_j o_j-\sum_i V_i^{(<N)},
\]
the sole condition at the last step, $C_N\in\OO^n$, is
\eqref{carrychanged}. Conversely, reducing any such triple
successively modulo $\mathfrak q^j$ recovers each step.
At each $D_i$ the change of basis is the bijection
\[
 \big(V_i^{(<m)},(u_{i,j})_{m\le j<N}\big)
 \longmapsto V_i^{(<m)}+\sum_{j=m}^{N-1}\beta_j u_{i,j}
                         \pmod{\mathfrak q^N}.
\]
Its inverse reads only the digits of that summand. The full
tuple at $O$ determines the carries. These local bijections
give $J(T^+)\ge J(A_N)$.

\subsection{Comparison of the bounds}\label{ss:comparison-of-the-bounds}

\sectionopening{In this subsection, we sum the increments from
the decomposition in Section~\ref{finsec} and compare with
the upper bound for the integral tensor.}

\begin{lemma}[Lower bound from the successive carries]\label{carrygainlemma}
For the graph tensor \eqref{carryexact}, with the independent
factors of Propositions~\ref{lowdigit} and~\ref{highdigit}
and the parameters in \eqref{lowschedule}, we have
\begin{equation}\label{carrygain}
 \frac{J(T^+)-H(T)-\sum_j\mathcal B_j}{n}
 \ge Ab\Delta_V-mb I_0-O(1)
      -\sum_{j=m}^{N-1}(b_j+\epsilon_j/\tau_j+\tau_j b I_F).
\end{equation}
The sum on the right is $O(1)$, and that side is at least
$(b\Delta/100)A-O(1)$,
uniformly in $m,n$ and the pairs in \eqref{lowtile}.
\end{lemma}
\begin{proof}
In \eqref{carryprocess} the central index of $A_j$ records
$y$, all earlier $o_l$ and the three $V_i^{(<j)}$. Hence $C_j$
is a function of this index before the independent factor
$T_j^*$ is adjoined. Apply Lemma~\ref{finpast} with
$u=\bar C_j$, $x=\bar o_j$, $\tau=\tau_j$ to obtain
\[
 \begin{aligned}
 R_{A_j\otimes T_j^*}(\bar C_j-\bar o_j\,;F)
 &\ge \tau_j^{-1}R_{T_j^*}(\bar o_j;\tau_jF)-n\tau_j b I_F\\
 &\ge n(bI_F-\epsilon_j/\tau_j-\tau_j b I_F).
 \end{aligned}
\]
Adding $B_{\F_q^n}(\mathcal K_D)=nb(S_D-I_F)$ gives
\[
 J(A_{j+1})-J(A_j)-J(T_j^*)
       \ge n(bS_D-\epsilon_j/\tau_j-\tau_j b I_F).
\]

Sum from $j=m$ to $N-1$ and use the first line of
\eqref{lowgoals} and $J(T^+)\ge J(A_N)$. This gives
\[
 \begin{aligned}
 J(T^+)&\ge P_y+nAb\Delta_V-nmbI_0+nNbS_D\\
 &\quad+\sum_j\big(H(T_j)+\mathcal B_j
           -n(b_j+\epsilon_j/\tau_j+\tau_j b I_F)\big).
 \end{aligned}
\]
Subtracting \eqref{carrycost} cancels $P_y$ and $nNbS_D$
exactly, giving \eqref{carrygain}. In particular the
remaining contribution of the exact difference is $O(n)$, by
$|\operatorname{im}U_1|\le (C q^N)^n$ with $C$ independent
of $m,n$.

For $m\le j<j_0$ we have $\tau_j=m^{-50}$ and
$b_j,\epsilon_j\ll m^{-100}$. For $j_0\le j<N$ put
$r=N-j$, so $\tau_j=(b_*+r)^{-2}$ and
\[
 b_j+\epsilon_j/\tau_j+\tau_j b I_F
       \ll (b_*+r)^{-2}+m^{-200}\big(1+(b_*+r)^2\big).
\]
Thus the sum is bounded by a constant times
\[
 Nm^{-50}+\sum_{r=1}^{\infty}(b_*+r)^{-2}
               +Nm^{-200}\big(1+(b_*+N)^2\big).
\]
For fixed $b_*$ this is
\[
 \ll m^{-49+2\xi}+b_*^{-1}+m^{-197+6\xi}=O(1)
\]
by $N\le m^{1+2\xi}$ and integral comparison.
By \eqref{lowangle}, $mb I_0\le2bm^{-9}=o(1)$.
Finally $\Delta_V\ge V\Delta=\Delta/100$. The constants in \eqref{carrycost} and \eqref{carrygain}
are independent of the interval pair once the common thresholds
in \eqref{lowschedule} hold. The auxiliary functions themselves
may use the tiling.
\end{proof}

\subsection{Verification by finite polyhedral calculations}
\label{finiteapplication}

\sectionopening{In this subsection, we verify the local hypothesis
of Section~\ref{uppersec} by the finite calculation of
Section~\ref{directcells}.}

\begin{lemma}[Finite calculation for the integral indices]\label{carrypoly}
Under the hypotheses of Lemma~\ref{carrygainlemma} fix a
choice of $p,v,w_0,l$ as in \eqref{uppertest}. For the exact
index set of $T$, the two initial bounds of
Section~\ref{directcells} in normalized coordinates give,
for each coordinate $y^{(r)}$ of $y$,
\[
 \mathcal D_m([y^{(r)}])\subseteq B,\qquad B\cap\{s=1\}=\varnothing
\]
by a finite calculation on the ordinary plane. Under the
strip and depth hypotheses of Corollary~\ref{vthreeplane},
Theorem~\ref{directstrip} then gives \eqref{atomdec} on the
whole strip, with order $m$.
\end{lemma}
\begin{proof}
\emph{Calculation in normalized coordinates.}
Write $P$ for the normalized variable. At $w_0\mid v$,
put $[f]=\overline{h_{w_0}(f)}$ in the ring of residue-field-valued
functions on the central index set, before passage to an auxiliary
algebra. Since $h_{w_0}|_K=h$, we have
$[y^{(r)}]=\overline{h(y^{(r)})}$.
For this first assertion take as initial bounds
\[
 \begin{aligned}
 \mathcal D_m(f)&\subseteq\{P:h_U(P)\le3/4\},\\
 \mathcal D_1(h_{w_0}(x_i))&\subseteq
 \R^2\setminus\{P:ls(P)\in\operatorname{int}S_i,\
                                  v_i s(P)>3/4\},
 \end{aligned}
\]
with the notation of Corollary~\ref{vthreeplane}.
Only the bounding sets must be polyhedral. Their verification
may use sectors, balls and strict inequalities.

For each expression $x$ use bounds
$\mathcal D_i(x)\subseteq B_i(x)$ at every $1\le i\le m$.
Intersect the bound at each level with all higher ones,
so $B_i(x)\subseteq B_{i+1}(x)\subseteq B_m(x)$ for $i<m$.
For a product take
\[
 B_i(xy)=\bigcup_{\substack{a_1,a_2\ge0\\ a_1+a_2<i}}
     \big(B_{a_1+1}(x)+B_{a_2+1}(y)\big).
\]
For the chosen nested bounds define
\[
 b_x(P)=\max\bigl(\{0\}\cup
      \{r:1\le r\le m,\ P\notin B_r(x)\}\bigr).
\]
For $1\le r\le m$ we have
$b_x(P)\ge r$ precisely when $P\notin B_r(x)$.
Enlarging the sets $B_r(x)$ can only decrease $b_x(P)$,
and intersecting two such families can only increase it.

If $P\in B_i(xy)$, the product formula above gives a decomposition
\begin{equation}\label{finitewitness}
 \begin{aligned}
 P&=P_1+P_2,\qquad
 P_1\in B_{a_1+1}(x),\quad P_2\in B_{a_2+1}(y),\\
 b_x(P_1)+b_y(P_2)&\le a_1+a_2<i .
 \end{aligned}
\end{equation}
Both points belong to the corresponding level-$m$ bounds.
Thus we need only consider such pairs when excluding $P$.
For example, if $b_x\ge r$ and $b_y\ge1$ everywhere, the
product has $b_{xy}\ge\min(m,r+1)$ everywhere. With $b_y\ge0$
we still retain $b_{xy}\ge r$ for $0\le r\le m$.

\emph{Induction for the lower positions.}
For each main component $z$ of degree $i$ put
\[
 C_z=\{P:h_z(P)\le3/4\},\qquad
 T_z=\{P:|s(P)/i-1/m|\le3(12m-d_z)\chi\}.
\]
Write $B_r^z=B_r([Z_z])$ coordinatewise. We construct bounds
satisfying simultaneously
\begin{equation}\label{finitebandinvariant}
 B_m^z\subseteq C_z,\qquad B_i^z\cap T_z=\varnothing .
\end{equation}
At every level intersect the calculated bound with $C_z$
using the vertex data of $z$. Hence it suffices to exclude
$P\in C_z\cap T_z$ at level $i$. For a component $x$ of degree $e$ used
directly to form $z$, the inequality $d_x\le d_z-1$ gives
\[
 \left|\frac{s(P_x)}e-\frac{s(P)}i\right|\le3\chi
 \quad\Longrightarrow\quad
 \left|\frac{s(P_x)}e-\frac1m\right|
 \le3(12m-d_z+1)\chi\le3(12m-d_x)\chi .
\]
Thus $P_x\in T_x$ and the induction hypothesis gives
$b_{[Z_x]}(P_x)\ge e$.

Initially $i=1$ and $Z=A_0+\alpha Y$. The estimates following
\eqref{lowband} give, throughout $T_z$,
\[
 \operatorname{dist}(ls,\R\setminus(L/m))\ge\tfrac12m^{-17},
 \qquad 10ms\ge5>3/4 .
\]
The level-one initial bound in the normalized coordinates
therefore misses $T_z$. For a signed sum take the union of
the bounds of its summands at each level and intersect with
$C_z$. Each summand has degree $i$ and we take $P_x=P$,
so every level-$i$ set in the union misses $T_z$.

For a decomposition $u=\sum_{z'}z'$ use the identity for the
corresponding $Z$-coordinates obtained by subtracting the other
summands. With $B_r^u$ the bound before decomposition take
\[
 B_r^z=C_z\cap\left(B_r^u\cup\bigcup_{z'\ne z}C_{z'}\right).
\]
On $C_z\cap T_z$ we have $h_z(P)<1$ and
$\mathcal R_j^{-1/4}\le s(P)\le2$. The separation estimates
following Lemma~\ref{packrestrict} give
$h_{z'}(P)\ge\mathcal R_j^2>3/4$ for all other summands.
For a degree-preserving decomposition of a preceding main
component we also have $P\in T_u$, so $P\notin B_i^u$.
For selection from a product we verify this last exclusion
directly below.

For a permutation of the coordinates of $x$, take the union of the product bounds for
each indicator times the corresponding coordinate of $x$.
For $P\in C_z\cap T_z$ in one of these product bounds, write $P=P_1+P_x$,
where $P_1$ corresponds to the indicator. Its vertex bound gives
\[
 \mathcal R_j^{1200}|s(P_1)|\le h_S(P_1)\le3/4,
 \qquad
 |s(P_x)/i-s(P)/i|\le3/(4\mathcal R_j^{1200})<3\chi .
\]
Since $x$ has degree $i$, induction gives $b_{[Z_x]}(P_x)\ge i$,
contrary to \eqref{finitewitness}.

Finally suppose $z$ is selected from $u=xy$ with degrees
$1,i-1$. Since $Z_u=Z_xZ_y$, membership in $B_i^u$ implies
$P=P_x+P_y$ with $P_x\in C_x$ and $P_y\in C_y$.
For $P\in C_z\cap T_z$ the hypotheses of
Lemma~\ref{packrestrict} hold as in the proof of \eqref{lowband}.
Writing $s_x=s(P_x)$ and $s_y=s(P_y)$ gives
\[
 |s_x-s/i|\le65s\chi/64\le130\chi/64<3\chi,
 \qquad
 |s_y/(i-1)-s/i|=|s_x-s/i|/(i-1)<3\chi .
\]
Thus $P_x\in T_x$ and $P_y\in T_y$, whence
\[
 i=1+(i-1)\le b_{[Z_x]}(P_x)+b_{[Z_y]}(P_y)
          \le a_1+a_2<i .
\]
This excludes the product and completes the selection step.
At degree $m$, $T_{\rm out}$ contains $s=1$. Multiplication
by the residue scalar of $\beta_j/\alpha^m$ preserves the
exclusion by the scalar rule. This proves the required
level-$m$ assertion for each lower position.

\emph{Induction for the higher positions.}
Write $w$ for the selected
product component as in Section~\ref{highsec}. Use one pair
$J_t,1-J_t$ for each cut $F_t=0$ throughout the calculation.
The common finite arrangement in the proof of
Theorem~\ref{directstrip} allows all these cuts together.
The translation in \eqref{hightranslate} uses polynomial
identities on the original index set. The inverse of
$1+\nabla_{\mathbf c}\mathcal J$ in \eqref{highoperator}
is a finite sum. Since $S_L$ preserves homogeneous degrees
and the maps are linear over the residue field $k$,
\[
 (\nabla_{\mathbf c}\mathcal J)^i S_L
       =S_L(\nabla_{L\mathbf c}\mathcal J)^i,\qquad
       \mathcal K_{\mathbf c} S_L=\mathcal K_{L\mathbf c}.
\]

For the three intervals in Section~\ref{highsec} write
$L^{(1)}_\pm,L^{(2)}_\pm$ for the maps at $s=v/4,2$,
respectively, with $v$ the degree increment there. Use
\[
 L^{(1)}_-+L^{(2)}_-L^{(1)}_+
              +L^{(2)}_+L^{(1)}_+=\operatorname{id}.
\]
Thus \eqref{highsign} and \eqref{highpair} follow by the
ring identities and these linear operations. The initial
vertex bounds give \eqref{highletter} on $B_m$ for all
translation entries. For weighted sums take unions at
each level, retaining both closed sides at equality.

For a term with a lower entry, use the elimination of
Section~\ref{highsec}. The lower cut gives
\[
 B_m(e)\subseteq\{h_U\le3/4,\ s\le v/4\}
 \subseteq (I_x\cup\{|P|\le1/Z\})\cap\{s\le v/4\}
\]
for each eliminated entry $e$. Since $\pi$ retains the degree
of every surviving term, $(\pi\mathcal N)_\lambda
=J_t(\pi\mathcal X)_\lambda$ for $t=|\lambda|>0$.
By \eqref{highpair} take for $1\le i\le m$
\[
 \begin{aligned}
 \mathcal V_\lambda
   &=J_t\mathcal G_\lambda+(1-J_t)\mathcal A_\lambda,\\
 B_i(\mathcal V_\lambda)
   &=\big(B_i(\mathcal G_\lambda)\cap\{F_t\le0\}\big)\\
   &\quad{}\cup\big(B_i(\mathcal A_\lambda)\cap\{F_t\ge0\}\big).
 \end{aligned}
\]
Here $B_i(\mathcal A_\lambda)$ is the union of the product
bounds for $\mathbf e^{\nu'}\mathcal N_{\lambda,\nu'}$.
For $r'=|\nu'|\ge1$ each eliminated entry contributes
at most $v/3$ to $F_{t+r'}$, and the coefficient contributes
at most zero. Thus on the second set
\[
                 r'v\ell=F_{t+r'}-F_t\le r'v/3 .
\]

For $B_i(\mathcal G_\lambda)$ take the product bounds
from $-\nabla_0\mathcal V$. In a decrease from $t+h$
to $t$, the higher coefficient uses a level at most $m$
and the $h$ entries add at most $h\eta$ to $\ell$.
Descending from the empty sums at $D_0$ gives
$\ell\le1/3+(D_0-t)\eta$ on every $B_i(\mathcal V_\lambda)$.
At zero put $B_i(\mathcal X_0)=B_i(\mathcal G_0)\cup
B_i(\mathcal A_0)$ by \eqref{highpair}. Then
\[
 B_i(\mathcal X_0)\cap\{F_0\ge0\}
       \subseteq\{\ell\le1/3+(D_0+1)\eta\}
       \subseteq\{\ell<0.89\},
\]
which excludes $E_w\subseteq\{F_0\ge0,\ \ell>0.89\}$.

In a chain in \eqref{labelleddecrease} with an upper entry,
the contributions of $y$, $D_f(b_h)$ and all other entries give
\[
 s\ge2-L_{\rm geom,j}^{-10}-(D_0+1)/Z>1.1
\]
by \eqref{highscale}. The partition of the variable indices follows from the
polynomial identity and the common linear maps.
If all $m$ distinguished entries are middle pieces, each has empty level-one
bound by \eqref{highinterior} and the two cuts. Multiplying
by them successively gives an empty last bound, since
the intervening half-plane maps only shrink the bounds.
The first term on the right of \eqref{highsign} starts
with $\ell\le2L_{\rm geom,j}^{-8}$ after the cut on $y$,
so its last bound misses $E_w$ by \eqref{highscale}.

To compare the integral and formal coefficients put
$\mathcal Y=\mathcal X-\widehat{\mathcal X}$ and
$\mathcal Z=\mathcal N-\mathcal J\widehat{\mathcal X}$.
Use $\mathcal Y=-\nabla_{\mathbf a}\mathcal Z$ and, for
$t=|\lambda|>0$, use
\[
 \mathcal Z_\lambda=J_t\mathcal Y_\lambda
 +(1-J_t)\mathcal N_\lambda-J_t(\mathcal X_\lambda-\mathcal N_\lambda).
\]
Thus we may take
\[
 \begin{aligned}
 B_i(\mathcal Z_\lambda)
    &=\big(B_i(\mathcal Y_\lambda)\cap\{F_t\le0\}\big)\\
    &\quad{}\cup B_i((1-J_t)\mathcal N_\lambda)
        \cup B_i(J_t(\mathcal X_\lambda-\mathcal N_\lambda)).
 \end{aligned}
\]
Use the triangle bound for each summand before taking unions.
On the second and third sets, respectively, we have
\[
 F_t\ge0,\quad Z|P|\le h_t^-\le3/4,
 \qquad
 F_t\le0,\quad Z|P|\le h_t^+\le3/4 .
\]
Both estimates include $F_t=0$, so both sets lie in $|P|\le1/Z$. At $D_0$ the bounds
for $\mathcal Y_\lambda$ are empty. In descending from degree
$t+h$ to $t$ the increase in $\ell$ is at most $h\eta$, and
\[
 (D_0-t-h+1)\eta+h\eta=(D_0-t+1)\eta .
\]
Thus descending induction gives $\ell\le(D_0-t+1)\eta$ at every
level for $\mathcal Y_\lambda$ and, if $t>0$, for $\mathcal Z_\lambda$.
In particular $B_m(\mathcal Y_0)\cap E_w=\varnothing$.

The complementary terms $E_{h,1},E_{h,2}$ are excluded
there by their vertex bounds. For $w-\sum_h w_h b_h y$
the complementary summands of $xy-w$ are excluded in
the same way, and the bound for $(x-x^+)y$ satisfies
$F_0\le2CL_{\rm geom,j}^{-10}<0.9/(4q)$. Substitution in
\eqref{highsign} and \eqref{highadjust} now excludes $E_w$
from the last bound for $[z_w]$. The retained vertex bounds
exclude the rest of $0.9\le s\le1.1$.

Write $B^{(j)}=B_m([z_j])$ for the last bound after
permutation and reduction. For $j<j_0$ the final band in
\eqref{lowband} already contains $s=1$ after permutation.
For $j\ge j_0$ the permutation indicators shift $s$ by at most
$3/(4\mathcal R_j^{1200})<0.1$. Since the preceding bound
misses $0.9\le s\le1.1$, in either case
$B^{(j)}\cap\{s=1\}=\varnothing$.

The support inequality for $K_y$ and \eqref{carryexact} give, coordinatewise,
\[
 \mathcal D_m([y])\subseteq
 \{h_{K_y}\le3/4\}\cap
 \left(\bigcup_j B^{(j)}\ \cup\,
       \bigcup_{i=1}^3\{P:D_i\cdot P\le3/4\}\right).
\]
For $s=1$ and $h_{K_y}(P)\le3/4$ we have $D_1\cdot P=1$
and $D_2\cdot P,D_3\cdot P\ge5/4$, so the intersection misses
this line. The arrays in \eqref{highsubsetrec}, the
expansions through degree $D_0$ and the lists of cuts
are all finite at fixed data.
This proves the first assertion.

\emph{Passage to the strip.}
Now assume the strip and depth hypotheses of
Corollary~\ref{vthreeplane}, with $I=[a_1,a_2]$ and
$0<G\le3a_1/4$. Fix $\sigma\in I$ and write $P=\sigma Q'$. For a function
given at the vertices of $U$ the initial bound at every
level in the $Q'$ coordinates follows from
\[
 h_U(\sigma Q')\le G\le3\sigma/4
       \quad\Longrightarrow\quad h_U(Q')\le3/4.
\]

For the order-one bound use the depth hypothesis on
$ls(Q')\in\operatorname{int}S_i,\ v_i s(Q')>3/4$. There
\[
          L_i(p\sigma Q')\ge p\sigma v_i s(Q')>pG .
\]

These give the two initial bounds of Section~\ref{directcells}.
Dilate the regions and cutting hyperplanes by $\sigma\in I$.
The order remains $m$ since
\[
 \sigma(B_1+B_2)=\sigma B_1+\sigma B_2,\qquad
 \sigma B\cap\{s=\sigma\}=\sigma(B\cap\{s=1\})=\varnothing.
\]
For all $\sigma$ use the same $w_0$-integral lift $h(y^{(r)})$.
Theorem~\ref{directstrip} combines the finitely selected
arrangements before projection and gives
\eqref{atomdec} on the entire strip in each multiplicity-$m$
application of Proposition~\ref{matchfacets} with
$\Frob_v=\theta$ and $ps_*\in L^\circ$. The separate
multiplicity-one assignment uses Lemma~\ref{vthreesplit}. This replaces the local
implication \eqref{uppertest} in Corollary~\ref{atomstrip}.
Only the ordinary plane is used in this calculation.
The assertion including infinite vertical directions follows
separately from \eqref{lowgoals} and \eqref{carryexact}.
\end{proof}

\subsection{The estimate at a variable digit order}\label{ss:the-estimate-at-a-variable-digit-order}

\sectionopening{In this subsection, we state the estimate from
the preceding construction in the form used in
Sections~\ref{sec:tensor}, \ref{sec:dirsplit} and~\ref{nf:arithmetic}.}

\begin{proposition}[Digit estimate at a variable order]\label{carryfree}
Fix $K,q,\mathfrak q,d,b,\delta,\xi$ as in
Section~\ref{ss:weights}, with $q\ge1000$. Fix any
$h\in\operatorname{Gal}(K/\Q)$ and put $\theta=h^{-1}$ as
in Section~\ref{uppersec}.

At each $X$ choose a power $m$ of $q$ satisfying \eqref{upperorder}
and an integer $1\le A\le\lfloor\sqrt{\log m}\rfloor$.
Use the pair $H,J$ of Lemma~\ref{simultower} and the field and
generators of Section~\ref{lowsec} at order $m$. Let $L^\circ,L$
be finite unions of closed intervals satisfying \eqref{lowtile}
with a fixed implied constant in the component bound.
The error constants are uniform in $A$.

For all sufficiently large $X$ and each
$n\ge\max_{m\le j<N} n_0(\mathcal R_j)$ as in \eqref{lowschedule},
there exist graph tensors $T,T^+$ on $n$ coordinates with the
residue and exact indices of Section~\ref{uppersec} and
$V=1/100$. They satisfy the size, tiling and local polynomial
conditions of that section, including \eqref{upperbudget}
and the normalized finite criterion of Corollary~\ref{vthreeplane}.
They also satisfy \eqref{uppertest}. With $\mathcal B=\sum_j\mathcal B_j$
and $U_{\rm low}$ as in \eqref{upperold},
\begin{equation}\label{carryfreesummary}
 \begin{aligned}
 H_*&\le (m+A)b/d+O_{K,q}(1),\\
 U_{\rm low}&\le n m^{2+60\xi},\\
 J(T^+)-H(T)-\mathcal B
     &\ge n\big((b\Delta/100)A-O(1)\big).
 \end{aligned}
\end{equation}
Fix $K,q,\mathfrak q,\alpha,\delta,C_L$, the tower, the functionals,
the auxiliary integer $b_*$ and the choices in the Chinese
remainder construction. The constants and threshold for $X$ are uniform
in the allowed $m,A$ and interval pairs. The common $n$
may depend on the data at $X$. The estimate uses $L^\circ,L$
only through \eqref{lowtile} and precedes the choice of
dilation centers and their intervals.
\end{proposition}

\begin{proof}
Uniformly in the allowed orders, $m\to\infty$ as
$X\to\infty$ and
\[
 p\ge Xm^{-5\xi}\quad\Longrightarrow\quad
 \frac{p}{m}\ge Xm^{-1-5\xi}
 \ge X^{1-(1/2-\delta/2)(1+5\xi)}\longrightarrow\infty .
\]
Hence all primes in \eqref{uppertest} exceed $m$ and are prime
to $2d_K$ for large $X$, where $d_K=\operatorname{disc}(K)$.
Use the compatible primes $\mathfrak a_e$
and one pair $H,J$ of Lemma~\ref{simultower} for all $m$.

\proofstep{The field and the local estimates}
For $E=F_e$ chosen in Section~\ref{lowsec} we have
\[
 a=\ord_{2^e}(q)\le g_E=[E:K]\le g_{\rm cyc}=2^{e-1}\ll_q\log m,
 \qquad m^4\le Q=q^a<m^8 .
\]
The resultant of Proposition~\ref{vthreecyc} uses all odd exponents
modulo $2^e$, even if $K\cap\Q(\zeta_{2^e})\ne\Q$.
The $m$th power $N_{\rm cyc}(T)$ of the resultant has $T$-degree
$mg_{\rm cyc}$. At $l=m$ the homogeneous correction $U_{\rm cyc}$
has degree $k=mg_{\rm cyc}+m-1$.
For $w\mid v\mid p$ in \eqref{uppertest},
\[
 h_w|_K=h,\qquad h_w(\zeta_{2^e})=\zeta_{2^e}^{\,p^{-1}\bmod 2^e}.
\]
Multiplication by $p^{-1}$ permutes the odd exponents.
To compare the two reductions of \eqref{highlow}, write
$[x]_w=\overline{h_w(x)}$ at $w$ and $\bar x$ for reduction
at $\mathfrak a_e$. Then
\[
 \begin{aligned}
 [\gamma]_w&\ne0,&
 [L_h]_w/[\gamma]_w
   &=[b_h]_w+\frac{[T_{\rm pad}]_w}{[\gamma]_w}
                         \sum_{i<a}[\zeta]_w^i[A_i]_w,\\
 \bar\gamma&=0,&
 \overline{L_h}&=\overline{T_{\rm pad}}\sum_{i<a}\bar\zeta^i\bar A_i .
 \end{aligned}
\]
Here the subscript $h$ on $L_h,b_h$ indexes the integer
summands. In the second line $\overline{T_{\rm pad}}\ne0$
and $(\bar\zeta^i)_{i<a}$ is an $\F_q$-basis of $k_e$.
Thus the original tuple of integer representatives is recovered
without applying $h_w$ or dividing by $\bar\gamma$.

At the lower positions, Proposition~\ref{lowdigit} uses
the separation in \eqref{lowtile} for each $l\in L^\circ$. Thus
\[
 |mls-l|\le36m^{1+\xi}m^{-50}<m^{-16}
    \quad\Longrightarrow\quad ls\in\operatorname{int}(L/m).
\]
The covering and logarithmic length for $L/m$ follow
by dilation from those for $L$.
At the higher positions \eqref{highinterior} uses
$l\in L^\circ\subseteq[m^{-\xi},m^\xi]$ and $m^4\le Q<m^8$.
With $N=\lfloor m^{1+2\xi}\rfloor$ and $r_0=\lfloor m^\xi\rfloor$,
the denominator and coefficient bounds of Section~\ref{highsec}
give, uniformly in the higher positions and the terms indexed by $\nu$,
\[
 \begin{aligned}
 \frac{d_\nu r_0+2ka_q}{N}
 &\ll_{K,q}m^{-\xi}\log m=o(1),\\
 \frac{(D_0+1)\log^4m}{mr_0}
 &\ll_q m^{-3\xi/4}\log^5m=o(1).
 \end{aligned}
\]
Here $d_\nu\le k$, $a_q=O(m^{\xi/4})$ and
$D_0+1=k\lfloor m^{\xi/4}\rfloor$. In particular
\[
 D_0+1\ll_q m^{1+\xi/4}\log m=o(m^{2+56\xi}),\qquad
 \frac{m^{2+56\xi}}p\le\frac{m^{2+61\xi}}X=o(1).
\]
For the denominators at $w$ only $p>B_\circ$ and $p\ne q$
are needed.

\proofstep{Common choice of the number of coordinates}
Fix $b_*$ as in \eqref{lowschedule}, with
$b_*^4\ge\max\{q^{100},\mathcal R_0\}$ for the thresholds of
Proposition~\ref{packreveal} and Theorem~\ref{filtmain}.
For sufficiently large $m$ the degree $k_j$ used at position $j$
in those two results satisfies
\[
 k_j=\begin{cases}
 m,&m\le j<j_0,\\
 q,&j_0\le j<N ,
 \end{cases}
 \qquad k_j\le\mathcal R_j^{1/100}.
\]
Use $\tau_j=\mathcal R_j^{-1/2}$. For fixed $m$ take
\[
 n_*(m)=\max\left\{n_0(m^{100}),
             \max_{1\le r\le N-j_0}n_0((b_*+r)^4)\right\}.
\]
For every $n\ge n_*(m)$ both estimates hold simultaneously
at all positions, including $r=N-j=1$. The threshold is
independent of $A,L^\circ,L$ and of the support function
minimum $F$. No estimate for its growth with $m$ is required. The arrays with entries in $\{0,1\}$
use $J|_{\F_q}$ even when their basis indices range over $k_e$.

There is one lower auxiliary function per coordinate and position.
Counting the higher ones as in Proposition~\ref{highdigit} gives
\[
 \frac1n\sum_i1\le (j_0-m)+O_{K,q,\xi}(Nm^{5/2}\log m)\le N+m^4,
 \qquad \max_i\{J_i,v_i,1/s_i\}\le m^{O(1)} .
\]
Thus $C_0=2$ suffices in Section~\ref{uppersec} for large $m$.
For \eqref{upperbudget} we obtain
\[
 \frac1n\sum_i(1+h_i)\alpha_i/s_i
 \ll m^{2+3\xi}+m^{2+4\xi+\xi/4}\log m=o(m^{2+50\xi}).
\]
Hence \eqref{upperold} gives the bound on $U_{\rm low}$
uniformly in all additional elementary systems. The exact identity
\eqref{carryexact} and the orders in \eqref{lowgoals} imply
\eqref{uppertest}. Lemma~\ref{carrypoly} supplies the finite
calculation for each local assignment. Its number of pieces need
not be bounded uniformly in $p$ or $m$.

\proofstep{Uniformity in the digit count}
At fixed \(m,N,j_0\), only the range of \(y\), its decomposition
and the exact difference depend on \(A\). Uniformly in the stated range,
\[
 m+A\le m+\sqrt{\log m}<j_0,\qquad
 e^{-c(N-m-A)}\le e^{-cN/2}.
\]
The additional term from \(Y_1\) is
\(nAb\big(W(K_y\vee\{VD\})-W(K_y)\big)=nAb\Delta_V\).
The bound on $\operatorname{Dig}_{m+A}$ gives the first estimate
of \eqref{carryfreesummary}, with coefficient $c=b/d$
exactly. The auxiliary lists at distinct positions are
disjoint, so their contributions sum to $\mathcal B$.
Lemma~\ref{carrygainlemma} and $\Delta_V\ge\Delta/100$ give
\[
 J(T^+)-H(T)-\mathcal B\ge n(Ab\Delta_V-O(1))
                   \ge n\big((b\Delta/100)A-O(1)\big).
\]
\end{proof}

\Needspace{9\baselineskip}
\part{Unitary Hecke characters of the rational field}
\section{The characterwise trace before the arithmetic estimate}\label{sec:chi}
In this section, we compute the global and local traces on each
isotypic component for the norm-one group \(K\), extending
Sections~\ref{sec:trace} and~\ref{sec:local}. We return to the
notation of Part~I. The cyclotomic field used in
Section~\ref{sec:dirsplit} will be denoted there by the same letter.
We write \(P_{{\rm geom},\chi}\) for the projection on the theta
space in a fixed isotypic component and \(\omega\) for the smoothing density.

\subsection{The projected trace for a nontrivial character of the norm-one group}
\label{sec:chiglobal}

In this subsection, we identify the Mellin transform of the
projected theta space and apply the strip argument of
Section~\ref{sec:trace} to the completed Dirichlet \(L\)-function.

For an idèle \(x\), the unique rational multiplier giving a
positive real coordinate and finite unit coordinates is
\[
 r=\operatorname{sgn}(x_\infty)\prod_p p^{-\operatorname{ord}_p x_p}.
\]
Thus \(K=\widehat{\Z}^{\,\times}\) in the coordinates
\((k,u)\) of Section~\ref{sec:trace}.

Fix a nontrivial continuous unitary character \(\nu\) of \(K\). An open subgroup maps into
an arc about \(1\) containing no nontrivial subgroup, so \(\nu\)
factors through a finite congruence quotient. Write \(N>1\) for
its conductor and \(\chi\) for the primitive Dirichlet character
induced on \((\Z/N\Z)^\times\), extended by zero on nonunits.
Write \(\chi(-1)=(-1)^a\), \(a\in\{0,1\}\).

For \(\phi(k,u)=\nu(k)f(u)\), orthogonality on \(K\) gives
\[
 \begin{aligned}
 A(\phi)(\eta\otimes v)(k,u)
 &=\int_C\phi(l,t)\eta(l^{-1}k)v(u-t)\,dl\,dt\\
 &=\one_{\nu=\eta}\,\eta(k)(A_fv)(u).
 \end{aligned}
\]
With the Mellin convention \(\int_C\phi(g)c(g)\,dg\) the
quasi-character \(c_s(k,u)=\overline{\nu(k)}e^{su}\)
gives \(L(s,\chi)\). Its shifted test value is
\[
 \int_C\phi(g)c_s(g)|g|^{-1/2}\,dg=m_f(s-1/2).
\]

Write \(\nu=\prod_p\nu_p\) by the Chinese remainder theorem.
At \(p\nmid N\) the idèle with uniformizer \(p\) in position
\(p\) has unit coordinates \(p^{-1}\) at all primes dividing
\(N\), so its compact character value under \(\bar\nu\)
is \(\chi(p)\).

Put
\[
 X_\chi(z)=
 \left(\frac N\pi\right)^{(s+a)/2}
 \Gamma\left(\frac{s+a}{2}\right)L(s,\chi),
 \qquad s=\tfrac12+z .
\]
Use \(\lambda_\rho=\rho-1/2\) and \(m_{\chi,\rho}\) for the
shifted zeros of this completion and their multiplicities.
Admissibility means \eqref{eq:width} for these zeros.
Let \(V_{j,\chi}\subset H_j\) be the closure of the coefficients
\[
 v_{\Phi,\chi}(\log t)
   =\int_K\overline{\nu(k)}\,\Theta_\Phi(k,\log t)\,dk,
 \qquad j=0,4,
\]
with the same two vanishing conditions as before. Denote the
orthogonal projection onto \(V_{4,\chi}\) by \(P_{{\rm geom},\chi}\).
Indeed the orthogonal character projection is
\[
 E_\nu w(k,u)=\nu(k)\int_K\overline{\nu(l)}w(l,u)\,dl,\qquad
 E_\nu\Theta_\Phi=\Theta_{\Phi_\nu},\quad
 \Phi_\nu(x)=\int_K\overline{\nu(l)}\Phi(lx)\,dl .
\]
The last integral is a finite average by local constancy on the
compact unit group. It preserves the two vanishing conditions
since \(|l|=1\). Thus \(E_\nu\) preserves the closed theta space
and, by self-adjointness, its orthogonal complement. Hence
\[
 E_\nu P_{\rm geom}=P_{\rm geom}E_\nu,\qquad
 E_\nu M_L=M_LE_\nu,\qquad A(\phi)=E_\nu A_f E_\nu,
\]
where \(A_f\) acts in \(u\). Both cutoff traces therefore reduce
to the \(\nu\)-isotypic component.

\begin{theorem}\label{thm:chiglobal}
For every admissible width and \(f\in C_c^\infty(\R)\) with
\(f(0)=0\), in either order
\(D=P_{{\rm geom},\chi}A_f\) or \(A_fP_{{\rm geom},\chi}\),
\[
 \tr(M_LD)=G_{\alpha,\chi}(f)+O_{\alpha,\chi,f}((1+L)^{-2}),
 \qquad
 G_{\alpha,\chi}(f)=-
 \sum_{|\Rea\lambda_\rho|<\alpha}
 m_{\chi,\rho}m_f(\lambda_\rho).
\]
\end{theorem}

\begin{proof}
At \(p\mid N\) unit projection gives a finite linear combination of
functions supported on \(p^j\Z_p^\times\) with value
\(\nu_p(p^{-j}x)\) there. Local constancy at zero and nontriviality
of \(\nu_p\) exclude all sufficiently large \(j\).

At \(p\nmid N\) we use the ball indicators of
Section~\ref{sec:trace}. For one such product put
\(d_0=\prod_p p^{j_p}\), using the ball exponents at unramified
places and the shell exponents at ramified places. The rational arguments and their ramified factors are
\[
 d_0n,\quad n\in\Z\setminus\{0\},\quad (n,N)=1,\qquad
 \prod_{p\mid N}\nu_p(p^{-j_p}d_0n)
 =\chi(n)\prod_{p\mid N}\nu_p(p^{-j_p}d_0).
\]
Pairing \(n,-n\) selects the part \(b\) of parity \(a\) at infinity.
Up to a constant the Mellin transform for \(\Rea s>1\) is
\[
 d_0^{-s} L(s,\chi)\int_0^\infty b(t)t^{s-1}\,dt .
\]
Poisson summation gives rapid decay at both ends for the projected
sum. Continuation to \(0<\Rea s<1\) gives all the required jets.

Conversely choose \(b(t)=t^a e^{-\pi t^2/N}\), the ramified
unit functions \(\nu_p\one_{\Z_p^\times}\) extended by zero,
and the unramified ball indicators \(\one_{\Z_p}\).
A ramified factor vanishes at zero and has additive integral zero.
For this tensor the coefficient and transform are exactly
\[
 v_{\Phi,\chi}(\log t)=2\sqrt t\sum_{n\ge1}\chi(n)b(nt),
 \qquad \M v_{\Phi,\chi}=X_\chi .
\]
Indeed pairing \(n,-n\) gives the factor two, and
\[
 2\int_0^\infty t^{s+a-1}e^{-\pi t^2/N}\,dt
   =(N/\pi)^{(s+a)/2}\Gamma((s+a)/2).
\]

The Gaussian gives the first bound below. Its adelic Fourier
transform vanishes at zero, has Gaussian decay at infinity and
has compact finite support. Its rational arguments thus lie in
a fixed fractional lattice. Poisson summation gives the second bound,
after decreasing \(c_\chi>0\) to absorb powers of \(t\). We obtain
\[
 |v_{\Phi,\chi}(\log t)|\ll_\chi
 \begin{cases}
  e^{-c_\chi t^2},&t\ge1,\\
  e^{-c_\chi/t^2},&0<t\le1.
 \end{cases}
\]
Thus \(X_\chi\) is entire and, for \(R\ge0\),
\[
 \max_{|z|\le R}|X_\chi(z)|
 \ll_\chi\int_1^\infty e^{-c_\chi t^2}t^R\,\frac{dt}{t}
 \le \exp\!\big(O_\chi((1+R)\log(2+R))\big).
\]

We next verify the estimates used in Section~\ref{sec:trace}.
The primitive functional equation and nonvanishing on the
line \(\Rea s=1\) give
\[
 X_\chi(z)=\varepsilon_\chi X_{\bar\chi}(-z),\quad
 |\varepsilon_\chi|=1,\qquad |\Rea\lambda_\rho|<1/2
\]
by the Euler product and reflection
\cite[Corollary~10.8 and Theorem~11.3]{MV}.

To determine the root number, put
\[
 e(x)=e^{2\pi i x},\qquad
 S_j=\sum_{r\bmod N}\chi(r)e(jr/N),\qquad \tau(\chi)=S_1 .
\]
If \((j,N)>1\), primitivity gives a unit \(u\equiv1\bmod N/(j,N)\)
with \(\chi(u)\ne1\). Then \(S_j=\chi(u)S_j=0\).
For \((j,N)=1\) substitute \(r\mapsto j^{-1}r\). Thus
\[
 S_j=\bar\chi(j)\tau(\chi),\qquad
 \varphi(N)|\tau(\chi)|^2=\sum_{j\bmod N}|S_j|^2=N\varphi(N)
\]
by Parseval.
With the negative Fourier sign the real transform of \(b\) is
\((-iN y)^a\sqrt N\,e^{-\pi Ny^2}\). Poisson summation on each
residue class gives, writing \(v_\chi\) for the Gaussian coefficient,
\[
 v_\chi(\log t)=
 \frac{(-i)^a\tau(\chi)}{\sqrt N}\,v_{\bar\chi}(-\log t).
\]
In particular \(\varepsilon_\chi=(-i)^a\tau(\chi)/\sqrt N\).
We allow real zeros inside the strip.

Hadamard factorization of this entire function of order at most one
gives, at \(z_0=3/2+iy\),
\[
 \sum_\rho m_{\chi,\rho}\Rea\frac1{z_0-\lambda_\rho}
 =\Rea\frac{X_\chi'}{X_\chi}(z_0)+O_\chi(1)
 \ll_\chi\log(2+|y|).
\]
Indeed the real parts of the genus-one correction terms are
absolutely summable since \(\sum_{\lambda_\rho\ne0}
m_{\chi,\rho}|\lambda_\rho|^{-2}<\infty\), and a possible central
zero is factored separately. The last estimate uses Stirling and
the absolutely convergent logarithmic derivative at \(\Rea s=2\).

For \(z=x+iy\), \(|x|\le3/2\), we have
\[
 \Rea\frac{1}{z_0-\lambda_\rho}\asymp\frac{1}{1+|y-\Ima\rho|^2},
 \qquad
 \left|\frac{1}{z-\lambda_\rho}-\frac{1}{z_0-\lambda_\rho}\right|
 \le\frac{3}{|y-\Ima\rho|^2}\quad (|y-\Ima\rho|>1).
\]
Subtracting the logarithmic derivatives gives
\[
 \frac{X_\chi'}{X_\chi}(z)
 =\sum_{|\Ima\rho-y|\le1}\frac{m_{\chi,\rho}}{z-\lambda_\rho}
 +O_\chi(\log(2+|y|)).
\]
This proves the local zero count, hence also admissibility for
almost all widths. Integration from \(z_0\), where
\(\log|X_\chi(z_0)|=-\pi|y|/4+O_\chi(\log(2+|y|))\),
gives the reciprocal bounds following \eqref{eq:short-product}
on edge disks and separated horizontals. The Mellin integral
bounds the first two derivatives of \(X_\chi\) on the closed strip.

Let \(B_\chi\) be the strip Blaschke product for the interior zeros.
The proof of \eqref{eq:theta} now applies with \(X_\chi,B_\chi\).
The vanishing jets give inclusion in
\(\mathcal H_j\cap B_\chi\mathcal H_0\) by finite Blaschke
division, including at a possible central zero. Conversely,
translations of the Gaussian theta vector give
\(X_\chi\mathcal H_j\subset\M V_{j,\chi}\). For \(F\) in the
intersection,
\[
 e^{\epsilon z^2}F=X_\chi
 \left[\frac{e^{\epsilon z^2}B_\chi}{X_\chi}\frac F{B_\chi}\right]
 \in\M V_{j,\chi}.
\]
The bracket lies in \(\mathcal H_j\) by the edge derivative
bounds, and the left side tends to \(F\) in that space.
Thus \(\M V_{j,\chi}=\mathcal H_j\cap B_\chi\mathcal H_0\).
The proof of \eqref{eq:rows} uses only the local count and edge
separation. Hence \eqref{eq:tracezero} and the degree-four
factorization hold with precisely these zeros. Applying
\eqref{eq:localized-quotient} to the two localized kernels and
summing as in \eqref{eq:comm} gives the asserted scalar error.
In fact for \(P_\chi=1-P_{{\rm geom},\chi}\),
\[
 \tr(P_\chi A_f)=\tr(A_fP_\chi)=
 \sum_{|\Rea\lambda_\rho|<\alpha}m_{\chi,\rho}m_f(\lambda_\rho).
\]
Subtract these traces in the limit from the bare cutoff trace
\(f(0)\int M_L=0\). No symmetry of the zeros under
complex conjugation within a single character has been used.
\end{proof}

\subsection{The local trace in a character space}
In this subsection, we adapt the orbital integrals of
Section~\ref{sec:local} to a primitive character. The Fourier
transform at the ramified primes accounts for the conductor
in \eqref{eq:ramifiedcollapse}.

Let \(\chi\) be primitive of conductor \(N>1\), with
\(\chi(-1)=(-1)^a\), \(a\in\{0,1\}\).
Require \(S\) to be finite and to contain infinity and all primes dividing \(N\).
Write \(\chi\) also for its inflation \(\nu\) to the units. On \(K_S=\prod_{p\in S_f}\Z_p^\times\) write
\(\chi(k)=\prod_{p\in S_f}\chi_p(k_p)\), where \(\chi_p=\nu_p\) is
trivial for \(p\nmid N\). We use the positive real section.
For \(f\in C_c^\infty(\R)\) the lift of \(\phi(k,u)=\chi(k)f(u)\)
and its inverted weight are
\[
 \begin{aligned}
 \widetilde\phi_{\chi,f}(y)
 &=\one_{y_\infty>0}f(\log|y|_S)
                      \prod_{p\in S_f}\overline{b_p(y_p)},\\
 g_{\chi,f}(y)&=|y|_S^{-1/2}\widetilde\phi_{\chi,f}(y^{-1})
          =g_\infty(y_\infty)\prod_{p\in S_f} b_p(y_p),\\
 b_p(x)&=\begin{cases}\overline{\chi_p(x)},&x\in\Z_p^\times,\\
                       0,&\text{otherwise}.\end{cases}
 \end{aligned}
\]
Indeed the unique representative in \(\mathcal D\) determines
the finite character since all its ramified primes belong to \(S\).
Use the same additive measures, Fourier transform and smooth cutoffs
as in Section~\ref{sec:local}. We denote the cutoff function by \(\kappa\).

Write \(\mathcal I_{\chi,S}(M;f)\) for the series in
Proposition~\ref{prop:local} with \(g_{\chi,f}\) in place of \(g\).
For \(f(0)=0\) the local sum is
\[
 \begin{aligned}
 W_{\chi,S}(f)
 &=\int_0^\infty
    \frac{e^{-(a+1/2)u}}{1-e^{-2u}}f_+(u)\,du\\
 &\quad+\sum_{\substack{p\in S_f\\p\nmid N}}\log p
       \sum_{j\ge1}p^{-j/2}
       \big(\chi(p)^j f(j\log p)+\overline{\chi(p)}^{\,j} f(-j\log p)\big).
 \end{aligned}
\]

\begin{proposition}\label{prop:chilocal}
The periodized operator of \eqref{eq:local-kernel} for this lift
annihilates the orthogonal complement of the functions
\(\chi(k)H(x_\infty)\) on \(\mathcal D\). Its restriction in unitary
logarithmic coordinates is trace class. Denote this restriction by
\(\mathcal T_{\chi,S,\lambda,\lambda'}(f)\) and its kernel by
\(\mathcal L_{\chi,f}^{\lambda,\lambda'}\).
For \(f(0)=0\) and every \(B>0\), as \(M=\lambda\lambda'\to\infty\),
\[
 \begin{aligned}
 \mathcal I_{\chi,S}(M;f)&=W_{\chi,S}(f)+O_{B,\chi,S,f}(M^{-B}),\\
 \tr\mathcal T_{\chi,S,\lambda,\lambda'}(f)
 &=\iint\omega(b)\omega(b')\mathcal I_{\chi,S}(bb'M;f)\,db\,db'\\
 &=W_{\chi,S}(f)+O_{B,\chi,S,f}(M^{-B}).
 \end{aligned}
\]
The series converges absolutely in its scalar terms for every \(M>0\).
For fixed \(h\) and \(f(h)=0\), without assuming \(f(0)=0\),
\[
 \int_\R \mathcal L_{\chi,f}^{\lambda,\lambda'}(u+h,u)\,du
 = W_{\chi,S}(f_h)+O_{B,\chi,S,f,h}(M^{-B}).
\]
\end{proposition}

\begin{proof}
For \(p\mid N\) put \(n_p=\operatorname{ord}_p N\).
Ball orthogonality and the exact conductor give, for \(k\in\Z\),
\[
 \begin{aligned}
 \int_{|w|_p\le p^k}\widehat b_p(w)\psi_p(-zw)\,dw
 &=p^k\int_{|x-z|_p\le p^{-k}} b_p(x)\,dx
   =\one_{k\ge n_p} b_p(z),\\
 \int_{|w|_p=p^k}\widehat b_p(w)\psi_p(-zw)\,dw
 &=\one_{k=n_p} b_p(z).
 \end{aligned}
\]
For \(k\le0\) the ball of integration in \(x\) contains either all
units or none. For \(0<k<n_p\) its intersection with the units,
if nonempty, is a coset of \(1+p^k\Z_p\) on which the character
averages to zero. For \(k\ge n_p\) the function is constant on the
ball. The second identity follows by subtraction.

In particular the conductor enters the sharp cutoff exactly.
Let \(S^0=S\setminus\{p:p\mid N\}\) and write
\(\mathcal I_{S^0,r}\) for the individual summand indexed by
\(r\) in Proposition~\ref{prop:local} over \(S^0\).
For \(M>0\) and \(f(0)=0\) we have
\begin{equation}\label{eq:ramifiedcollapse}
 \mathcal I_{\chi,S}(M;f)=
 \sum_{r\in U_{S^0}}\left(\prod_{p\mid N} b_p(r)\right)
                    \mathcal I_{S^0,r}(M/N;f).
\end{equation}
Indeed integrate the ramified shells at fixed \(r\) first.
The logarithmic weight is integrable against the absolute value
of the Fourier transform. By the shell identities the surviving terms satisfy
\[
 \operatorname{ord}_p r=0,\quad |w_p|_p=p^{n_p}\quad(p\mid N),
 \qquad \frac{M}{\prod_{p\mid N}|w_p|_p}=\frac MN .
\]
For \(f(0)=0\) the resulting scalar series converges absolutely
by Proposition~\ref{prop:local}.

Remove the positive part for each \(r\in U_S\) separately as in
Proposition~\ref{prop:local}. Assume first \(f(0)=0\).
The constant term still vanishes. The real logarithm has \(r=\pm1\)
with respective finite weights \(1,(-1)^a\). Thus the real integral is
\[
 \frac12\int_0^\infty g_\infty(x)
             \left(\frac1{|1-x|}+\frac{(-1)^a}{1+x}\right)\,dx .
\]
After \(x=e^{-u}\) the density multiplying \(f(u)\) is even and,
for \(u>0\), equals \(e^{-(a+1/2)u}/(1-e^{-2u})\).

For the logarithm at \(p\) only \(r=p^j\), \(j\in\Z\setminus\{0\}\),
can contribute. At a ramified prime the shell identity gives zero
since \(b_p(p^j)=0\). Otherwise the other finite factors give
\[
 \prod_{\ell\in S_f\setminus\{p\}} b_\ell(p^j)
       =\overline{\chi(p)}^{\,j}.
\]
The \(p\)-integral times the real factor is
\((\log p)p^{-|j|/2}f(-j\log p)\) as before. Pairing \(j\) and
\(-j\) proves the asserted signs and conjugations.

To restore the positive part, write \(r=A/D\) in lowest terms
and \(H=\prod_{p\in S_f}p^{j_p}\) on \(|w_p|_p=p^{-j_p}\).
At ramified primes a contributing shell requires
\(\operatorname{ord}_p r=0\) and \(j_p=-n_p\).
Elsewhere \(j_p\ge\operatorname{ord}_p D-1\). Hence
\[
 H\ge D/C_{\chi,S},\qquad
 C_{\chi,S}=N\prod_{\substack{p\in S_f\\p\nmid N}}p.
\]
The finite shell integrals have product \(O_{\chi,S}(H^{-1})\),
also with \(r\) multiplied by arbitrary local units.
In particular the real threshold \(MH\) is at least
\(MD/C_{\chi,S}\). For \(M\ge1\), the two integrations by parts
of Proposition~\ref{prop:local} and the finite \(L^1\) norms
of the transforms give the summable error
\[
 \ll_{b,\chi,S,f}(MD)^{-b}(1+|A|/D)^{-2}
 \qquad(b>\max(2,B))
\]
per \(r\). At fixed \(0<M<1\) the same proof permits a constant
depending on \(M\). The untruncated terms have finite support
in \(r\).

For \(t\in\Z_p^\times\) we have
\(\widehat b_p(tw)=\chi_p(t)\widehat b_p(w)\).
In \eqref{eq:local-kernel} change \(w_p\) to \(x_p w_p/y_p\)
on \(\mathcal D\times\mathcal D\). This extracts the factor
\(\chi(x_f)\overline{\chi(y_f)}\) from every lift, where
\(x_f,y_f\) denote the finite coordinates.
The unitary map \(\chi(k)H(e^u)\mapsto c_S^{-1/2}e^{u/2}H(e^u)\)
therefore gives, with \(d=e^{v-u}\) and \(\underline d=(d,(1)_p)\),
\[
 \mathcal L_{\chi,f}^{\lambda,\lambda'}(u,v)
 =\kappa(e^u/\lambda)d^{1/2}\sum_{r\in U_S}
 \int_{\mathbb A_S}\widehat g_{\chi,f}(w)\psi(-r\underline d w)
       \kappa\left(\frac{|w|_S}{\lambda'e^u}\right)\,dw .
\]

Write \(\mathcal L_{S^0,f;r}\) for the single \(r\)-summand
of the normalized kernel of Section~\ref{sec:local} over \(S^0\).
Integrating the ramified shells at fixed \(r\) as in
\eqref{eq:ramifiedcollapse} annihilates \(r\notin U_{S^0}\) and gives
\[
 \mathcal L_{\chi,f}^{\lambda,\lambda'}(u,v)=
 \sum_{r\in U_{S^0}}\left(\prod_{p\mid N}b_p(r)\right)
 \mathcal L_{S^0,f;r}^{\lambda,\lambda'/N}(u,v).
\]
There is no further volume ratio since
\(c_S\prod_{p\in S_f}(1-p^{-1})=1\) before this reduction.
The descent on compactly supported tests in
Section~\ref{sec:local} applies with the same unit character
factor on every lift.

For any \(f\), the contributing shells satisfy
\(\sum H^{-7/8}\ll_{\chi,S}D^{-7/8}\) by geometric summation.
The real derivative bounds of Proposition~\ref{prop:quotient-local}
with \(Y=\lambda'e^uH\) thus give the same majorant
\[
 C\,\one_{u\le\log\lambda}(\lambda'e^u)^{1/8}e^{-|v-u|/4}
\]
for each fixed derivative order after summing absolute values
of the shell integrals over shells and lifts. The localized
Fourier expansions in that proof give trace class and justify
diagonal integration. For \(f(0)=0\), integrate first for each
\(r\), then use the scalar error bound uniformly for \(bb'\ge1/4\)
to obtain the trace formula.

Finally the translation in the real variable leaves each \(b_p\)
fixed. The change \(w=d_h w'\) of Theorem~\ref{thm:shift} yields
\[
 \mathcal L_{\chi,f}^{\lambda,\lambda'}(u+h,v)
   =\mathcal L_{\chi,f_h}^{e^{-h}\lambda,\lambda'}(u,v).
\]
Apply the trace formula to \(f_h\), which vanishes at zero,
at product \(e^{-h}M\). The reduced product is \(e^{-h}M/N\),
with \(h,N\) fixed in the limit.
\end{proof}

\subsection{Two boundary characters and the omitted zeros}

In this subsection, we compare the trace of
Theorem~\ref{thm:chiglobal} with the local sum of
Proposition~\ref{prop:chilocal}. As in Section~\ref{sec:diagonal},
the difference involves the zeros outside the strip.

For a primitive character write \(W_\chi(f)\) for \(W_{\chi,S}(f)\)
with all primes included. For conductor one use
\(W_1=W_{\rm rad}\), \(X_1=X\), \(G_{\alpha,1}=G_\alpha\),
\(\mathcal L_{1,f}=\mathcal L_f\) and \(k_{1,f}=k_f\) or \(k'_f\)
according to the operator order.
Write \(\delta_\chi=\one_{\chi=1}\). For every \(f\in C_c^\infty(\R)\)
with \(f(0)=0\) we have
\begin{equation}\label{eq:chifull}
 W_\chi(f)=\delta_\chi R(f)
       -\sum_\rho m_{\chi,\rho}m_f(\rho-1/2).
\end{equation}
Here and below the zeros for a primitive character are those of
its completion in \(0<\Rea s<1\), counted by the displayed
multiplicities. For admissible \(\alpha\) put
\[
 \Delta_{\alpha,\chi}(f)=
 \sum_{|\Rea\lambda_\rho|>\alpha}m_{\chi,\rho}m_f(\lambda_\rho).
\]
Then
\begin{equation}\label{eq:chicorrect}
 G_{\alpha,\chi}(f)=W_\chi(f)-\delta_\chi R(f)+\Delta_{\alpha,\chi}(f).
\end{equation}

\begin{proof}
For conductor one these are the analytic identities of
Corollary~\ref{cor:analytic} and its proof. For \(N>1\) let
\(D_\chi=X_\chi'/X_\chi\). The functional equation gives
\(D_\chi(-z)=-D_{\bar\chi}(z)\), so the same widths are
admissible for both characters. Take \(1/2<b<1\).
For \(c=b,\alpha\), substitute \(z\mapsto-z\) on the left edge.
With the displayed line oriented upwards the residue theorem gives
\[
 \begin{aligned}
 \mathcal B_\chi(c)
 &:=\frac1{2\pi i}\int_{\Rea z=c}
   \big(m_f(z)D_\chi(z)+m_f(-z)D_{\bar\chi}(z)\big)\,dz\\
 &=\sum_{|\Rea\lambda_\rho|<c}m_{\chi,\rho}m_f(\lambda_\rho).
 \end{aligned}
\]
Indeed choose horizontal edges at distance
\(\gg_\chi1/\log(2+|y|)\) from the ordinates of both functions.
The local partial fractions in Theorem~\ref{thm:chiglobal}
give \(O_\chi(\log^2(2+|y|))\) there and
\(O_{\alpha,\chi}(\br y^2\log(2+|y|))\) on the inner edges.
Rapid decay justifies the limit. In particular
\[
 G_{\alpha,\chi}(f)=-\mathcal B_\chi(\alpha),\qquad
 \mathcal B_\chi(b)-\mathcal B_\chi(\alpha)=\Delta_{\alpha,\chi}(f).
\]

The conjugate character accounts for the left edge of the
original character's strip. On the outer edge,
\[
 D_\chi(z)=\tfrac12\log(N/\pi)
 +\tfrac12\psi\big((1/2+a+z)/2\big)
 -\sum_{p\nmid N}\sum_{j\ge1}
      (\log p)\chi(p)^j p^{-j(1/2+z)} .
\]
The constant term contributes \(\log(N/\pi)f(0)=0\).
The digamma calculation of \eqref{eq:outer} uses denominators
\(z+1/2+a+2n\), \(n\ge0\). After inversion the two integrals
combine to give
\[
 -\int_0^\infty
  \frac{e^{-(1/2+a)u}}{1-e^{-2u}}f_+(u)\,du .
\]
The sum is absolutely integrable since \(f_+(u)=O(u^2)\) at
zero. The absolutely convergent Euler series on this edge give
the negatives of the two prime terms of \(W_\chi\), with
\(\chi(p)^j\) at \(j\log p\) and \(\bar\chi(p)^j\) at \(-j\log p\).
This proves \eqref{eq:chifull}. Subtract the exterior zeros
from the full sum and use Theorem~\ref{thm:chiglobal} to obtain
\eqref{eq:chicorrect}.
\end{proof}

With the real normalization of Section~\ref{sec:local} these
are the orbital terms for \cite[Thm.~12.5.1.1]{Masullo}.
Compact orthogonality gives
\(\int_K\nu(k)\,dk=\delta_\chi\), hence the two pole evaluations
sum to \(\delta_\chi R(f)\). At the real place the two signs
have weights \(1,(-1)^a\). For \(u\ne0\) the resulting density is
\[
 \frac{e^{u/2}}2\left(\frac1{|1-e^u|}
                  +\frac{(-1)^a}{1+e^u}\right)
 =\frac{e^{-(a+1/2)|u|}}{1-e^{-2|u|}} .
\]
For \(p\nmid N\), let \(g_{p,j}\) have \(p\)-coordinate
\(p^{-j}\) and all other coordinates one. Multiplication by
\(p^j\) normalizes the representative. For \(j\in\Z\),
\[
 \log|g_{p,j}|=j\log p,\qquad
 \phi(g_{p,j})=\chi(p)^j f(j\log p).
\]
At \(p\mid N\) every nonunit shell has zero unit average.
The unit shell contributes zero everywhere since \(f(0)=0\).

Now fix an admissible width $\alpha$, $h\in\R$ and
$f\in C_c^\infty(\R)$ with $f(h)=0$. Only $f_h(0)=0$ is needed,
so $f(0)$ is unrestricted when $h\ne0$. The argument of
Theorem~\ref{thm:shift} applies on this isotypic component to the Haar
kernel \(k_{\chi,f}\) of \(A_fP_{{\rm geom},\chi}\) or
\(P_{{\rm geom},\chi}A_f\) on the coefficient space. The compact
factor on the diagonal is \(\nu(k)\overline{\nu(k)}=1\).
If the finite set \(S\) contains infinity, the conductor primes and
\(\mathscr S_h(f)\), then, for \(B>0\),
\begin{align*}
 \int_\R k_{\chi,f}(x+h,x)\,dx
 &=G_{\alpha,\chi}(f_h)\\
 &=\int_\R\mathcal L_{\chi,f}^{\lambda,\lambda'}(x+h,x)\,dx
   -\delta_\chi R(f_h)+\Delta_{\alpha,\chi}(f_h)
   +O_{B,\chi,S,f,h}\big((\lambda\lambda')^{-B}\big).
\end{align*}
Indeed \(U_hA_f=A_fU_h=A_{f_h}\), the complementary projection
gives trace-class products in both orders for arbitrary \(f\),
and the bare diagonal is \(f(h)=0\). Cyclicity as in
Theorem~\ref{thm:shift} gives the same integral for both orders. For \(N>1\) use Proposition~\ref{prop:chilocal}
and \eqref{eq:chicorrect} for the last line. For \(N=1\) this is
Theorem~\ref{thm:shift}. No arithmetic bound
has entered these identities.

\section{Residue classes and the zeros of Dirichlet L-functions}
\label{sec:dirsplit}

In this section, we apply the estimates of
Sections~\ref{uppersec} and~\ref{carrysec} to each reduced
residue class. Fourier inversion in the explicit formula
\eqref{eq:chifull} then relates the prime sums to the zeros of
Dirichlet \(L\)-functions.

\begin{theorem}\label{thm:dirrh}
For every Dirichlet character \(\chi\), every zero of \(L(s,\chi)\)
in \(0<\Rea s<1\) has real part \(1/2\).
\end{theorem}

Fix \(M\ge1\) and consider all characters modulo \(M\).
Their primitive conductors divide \(M\). The digit length
\(N=\lfloor m^{1+2\xi}\rfloor\) in
Sections~\ref{lowsec}--\ref{carrysec} is a separate parameter. Put
\[
 K=\Q(\zeta_M),\qquad G=\operatorname{Gal}(K/\Q)
   \simeq(\Z/M\Z)^\times,\qquad d=\varphi(M).
\]
The class \(\theta\) acts by \(\zeta_M\mapsto\zeta_M^\theta\).
Choose \(q\ge1000\) outside the prime divisors of \(M\), split
completely in the normal closure of the Hilbert class field of
\(K\), as in Section~\ref{ss:places}. In particular \(q\equiv1\bmod M\).
Fix one principal prime \(\mathfrak q\mid q\).
For \(0<\delta<10^{-3}\) write
\[
 a=1/2-\delta,\quad \xi=\delta/1000,\quad b=\log q,\quad
 T=\log X,\quad m=q^{\lfloor aT/b\rfloor}.
\]

\begin{proposition}[Bound for each reduced residue class]\label{prop:classes}
For fixed \(M,q,\mathfrak q,\delta,\ell_0,C_L\) with
\(\ell_0,C_L>0\) there exist \(B_0\in\Z_{\ge1}\) and
\(C_{\rm add},X_0>0\) with the following property. For \(X\ge X_0\)
let \(L^\circ,L\) be finite unions of closed intervals satisfying
\eqref{lowtile}, with
\[
 \#\pi_0(L)+\#\pi_0(L^\circ)\le C_Lm^2,\qquad
 |L^\circ|_{\log}\ge b-m^{-3}.
\]
Suppose \(\mathcal H\subset[m^{-\xi},m^\xi]\) contains \(B_0\)
disjoint closed intervals of logarithmic length at least \(\ell_0\).
Then
\begin{equation}\label{eq:dirclassbound}
 \max_{\theta\in G}\ \inf_{s\in\mathcal H} m S_s(\theta)
 \le \frac{mb}{d}+C_{\rm add},\qquad
 S_s(\theta)=\sum_{\substack{sp/X\in L^\circ\\
                 p\equiv\theta\bmod M}}D_p\log p .
\end{equation}
The infimum is taken separately for each class. There is no
assertion of a common dilation or of uniformity in \(M\).
\end{proposition}

\begin{proof}
\proofstep{The weights at nonsplit primes}
For sufficiently large \(X\),
\[
 Xm^{-5\xi}>\max(M,q,m),\qquad
 s\in\mathcal H,\ sp/X\in L^\circ\ \Longrightarrow\ p\ge Xm^{-2\xi}.
\]
Thus every test prime in \eqref{uppertest} is prime to \(2Mq\),
hence unramified in \(F_e=K(\zeta_{2^e})\). For \(p\nmid M\)
put \(f_p=\operatorname{ord}_{M}(p)\), taking \(f_p=1\) for \(M=1\).
At all \(d/f_p\) places above \(p\), arithmetic Frobenius is
\(p\bmod M\). Consequently
\[
 \sum_{v\mid p}n_{v,K}\one_{\Frob_v=\theta}
 =\frac d{f_p}\frac{f_p}d\one_{p\equiv\theta\bmod M}
 =\one_{p\equiv\theta\bmod M}.
\]
Since \(D_p=d_p\), this gives precisely \eqref{prime}.
Equivalently, Theorem~\ref{index} gives
\[
 \inf_{s\in\mathcal H}m S_s(\theta)
 =\inf_{s\in\mathcal H}\frac{\log[\OO^{\mathcal E}:\Lambda_s]}{dR}
       +O_{K,q,\delta}(X^{-1/2})
\]
for the lattice attached to \(\theta\). We use the prime sum directly.

\proofstep{The two reductions}
Fix \(\theta\) and take \(h=\theta^{-1}\).
For a test prime \(p\ge Xm^{-5\xi}\) and \(w\mid v\mid p\)
with \(\Frob_v=\theta\), the automorphism
\(h_w=\Frob_{w/p}^{-1}\) satisfies
\[
 h_w|_K=h,\qquad h_w(x_i)^p\equiv x_i\bmod p\mathcal O_{F_e,w},
 \qquad h_w(y_j)=h(y_j).
\]
All conjugates of the generators of \(\mathfrak q^j\) are
units at \(w\). The digit expansions at \(\mathfrak a_e\mid\mathfrak q\)
use the original generators, so \(h\) need not fix \(\mathfrak q\).

Since \(K_{\mathfrak q}=\Q_q\), even if the cyclotomic fields
intersect nontrivially we have
\[
 (F_e)_{\mathfrak a_e}=\Q_q(\zeta_{2^e}),\qquad
 f(\mathfrak a_e/\mathfrak q)=\operatorname{ord}_{2^e}(q).
\]
The map \(y_j\mapsto h(y_j)\) is bijective on its image and
\(\max_\sigma|\sigma h(y_j)|=\max_\sigma|\sigma(y_j)|\),
where \(\sigma\) runs over the embeddings of \(K\).

\proofstep{Application of the tensor estimates}
We use the comparison of two bounds for the same functionals
from \cite[\S5.4]{E}. Suppose no constants work for this class. For integers
\(A\to\infty\), take counterexamples with
\[
 B_0=A^2,\qquad C_{\rm add}=(b+2)A,\qquad
 X=X_A\to\infty,\qquad \log m\ge (1+\ell_0/\xi)A^2,
\]
raising the threshold for \(X\) at each step. Then
\[
 A\le\lfloor\sqrt{\log m}\rfloor,\qquad
 2\xi\log m>A^2\ell_0 .
\]
Let \(\mathcal H'_A\) be the union of \(A^2\) qualifying intervals.
The digit order satisfies \eqref{upperorder}, and
\(m(b-|L^\circ|_{\log})_+\le m^{-2}\) gives \eqref{upperlength}.

Fix the pair \(H,J\) of Lemma~\ref{simultower} once for the
sequence. At \(X_A\) use Proposition~\ref{carryfree} with this
\(h\), digit count \(A\) and the same \(L^\circ,L\). In Theorem~\ref{uppermain}
use its field \(F_e\), tensors \(T,T^+\), common \(n\) and
auxiliary list. Indeed \(m^4\le Q<m^8\), the size bounds hold
with \(C_0=2\), and the tiling and local conditions hold at
every required place. The disjoint lists by position give
exactly \(\mathcal B=\sum_j\mathcal B_j\) in both estimates.
By \eqref{carryfreesummary},
\[
 H_*\le (m+A)b/d+O_{K,q}(1)\le mb/d+(b+1)A .
\]
In particular the hypothesis \eqref{upperprime} holds since
\[
 m\inf_{s\in\mathcal H'_A} S_s(\theta)
 \ge m\inf_{s\in\mathcal H} S_s(\theta)
 > mb/d+(b+2)A\ge H_*+A .
\]
Only the first group of Lemma~\ref{upperlater} needs this
inequality. Later groups retain the class \(\theta\) at
multiplicity \(m\) and use completely split primes at
multiplicity one on disjoint intervals for each piece.
Their prime limits are taken at fixed \(X\).
For the same \(T,T^+,n\), Theorem~\ref{uppermain} and
\eqref{carryfreesummary} now give
\[
 (b\Delta/100)A-C_1
 \le \frac{J(T^+)-H(T)-\mathcal B}{n}\le \frac{C_2}{A}
\]
for all sufficiently large \(A\), with \(C_1,C_2\) independent
of \(A,X_A,n\). This contradicts \(\Delta>0\). Taking maxima of the constants
over the finite group \(G\) proves \eqref{eq:dirclassbound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dirrh}]
For each character \(\chi\bmod M\) let \(\chi^*\) be its primitive
inducing character, including the character of conductor one.
For \(\Rea s>0\),
\[
 L(s,\chi)=L(s,\chi^*)\prod_{p\mid M}(1-\chi^*(p)p^{-s}),
 \qquad |\chi^*(p)p^{-s}|\le p^{-\Rea s}<1 .
\]
Thus the zeros in this half-plane agree with multiplicity.

\proofstep{Fourier inversion over the characters}
We adapt the class selection and common fundamental domain
of \cite[\S\S3.2--3.4]{E} to the cyclotomic family.
We use Dirichlet orthogonality and the compact tests of
Section~\ref{sec:compact}.
Let \(\rho\) range over the distinct strip zeros of the primitive
functions in this family. With
\(m_\chi(\rho)=\operatorname{ord}_\rho L(s,\chi^*)\) we have
\(m_{\bar\chi}(\bar\rho)=m_\chi(\rho)\). Put
\[
 M_\theta(\rho)=\sum_{\chi\bmod M}\overline{\chi(\theta)}m_\chi(\rho),
 \qquad M_1(\rho)=\sum_{\chi\bmod M}m_\chi(\rho)>0 .
\]
Then \(|M_\theta(\rho)|\le M_1(\rho)\) and
\(M_\theta(\bar\rho)=\overline{M_\theta(\rho)}\) by conjugation.

For \(w,f_t,U\) as in Lemma~\ref{lem:weight}, with \(U>M\), set
\[
 S_{w,\theta}(t)=
 \sum_{p\equiv\theta\bmod M}D_p\log p\,w(\log p-t).
\]
For \(p\nmid M\) and \(j\ge1\) orthogonality gives
\[
 \sum_{\chi\bmod M}\overline{\chi(\theta)}\chi^*(p)^j
  =d\,\one_{p^j\equiv\theta\bmod M}.
\]
Multiply \eqref{eq:chifull} for \(\chi^*\) by
\(\overline{\chi(\theta)}\) and sum over the characters. Since
\(f_t\) is supported in positive time, only terms at \(j\log p\)
occur. Thus
\begin{equation}\label{eq:dirweighted}
 dS_{w,\theta}(t)-b
 =-\sum_{\rho} M_\theta(\rho)m_{f_t}(\rho-1/2)
       +O_{M,b}(U^{-1/2}).
\end{equation}
Only the principal character contributes poles. For parity
\(a\in\{0,1\}\) the relevant estimates are
\[
 \begin{aligned}
 R(f_t)&=\int_0^\infty(1-e^{-2u})w(u-t)\,du=b+O(bU^{-2}),\\
 \int_0^\infty\frac{e^{-(a+1/2)u}}{1-e^{-2u}}f_t(u)\,du
 &=\int_0^\infty\frac{e^{-(a+1)u}}{1+e^{-u}}w(u-t)\,du\le b/U .
 \end{aligned}
\]
For \(j=1\) the support gives \(p\ge U>M\), hence
\(\chi^*(p)=\chi(p)\). All powers \(j\ge2\), including those
at \(p\mid M\), contribute \(O(dU^{-1/2})\) by the absolute
estimate in Lemma~\ref{lem:weight}.

\proofstep{Selection of a zero and of the residue class}
Suppose a zero lies off the critical line. By the functional equations
the family has a zero \(\rho_*\) with \(\Rea\rho_*>1/2\).
Fix \(\delta\) as above with \(12\delta<\Rea\rho_*-1/2\).
Use the convolution construction of Proposition~\ref{prop:smooth}
on the entire family of zeros. Write \(H_r\) for the scaled
smoothing density denoted by \(h_r\) there, and \(k=\lfloor cT\rfloor\)
for the number of convolutions. With \(z=\rho-1\), its rates are
\[
 d_z(v)=v\Rea z+c\log|F(rz)|,\qquad
 w=\one_{[0,b]}*H_r^{*k},\quad cr<a\xi/4 .
\]
The same Taylor coefficient separates distinct nonconjugate zeros
of equal real part, including a real zero and a nonreal one.
Choose \(r\) avoiding the countable exceptional set and then
\(c>0\) avoiding the remaining ties at \(1\), with
\(d_{\rho_*-1}(1)>-1/2+11\delta\).

The summed zero count through height \(Y\ge2\), with weights
\(M_1\), is \(O_M(Y\log(2Y))\). Rapid decay of \(F\) leaves a
single maximizing conjugacy orbit \(\mathcal O\) of zeros,
possibly a singleton, throughout a neighborhood of \(v=1\).
For \(\rho_0\in\mathcal O,\ z_0=\rho_0-1\), shrinking the
neighborhood gives
\[
 d_{z_0}(v)>-1/2+10\delta,\qquad
 d_{\rho-1}(v)\le d_{z_0}(v)-\eta\quad(\rho\notin\mathcal O)
\]
for some \(\eta>0\). Put \(t=T-\log s,\ U=Xm^{-2\xi}\).
For \(|\log s|\le\min(\epsilon T,\xi\log m)\) with \(\epsilon>0\)
sufficiently small, \eqref{eq:dirweighted} becomes
\[
 dS_{w,\theta}(t)-b
 =-\sum_{\rho\in\mathcal O}M_\theta(\rho)e^{tz}I_b(z)F(rz)^k
 +O\big(U^{-1/2}+\exp(T(d_{z_0}(t/T)-\eta))\big),
 \qquad z=\rho-1 .
\]

The density, \(r\) and \(c\) are fixed before \(X\) tends to
infinity. The implied constants may depend on these choices
and on \(M,q\). The support bound gives
\[
 t+\inf\operatorname{supp}w
 \ge T-\tfrac32\xi\log m\ge\log U,\qquad U>M
\]
for large \(X\). Two integrations
by parts as in Proposition~\ref{prop:smooth} give a total
\(O(U^{-1})\) for the terms with \(z-1\).

For \(T'=(k-2)/c=T+O(1)\) take \(\epsilon\) small enough
that \(t/T'\) stays in the neighborhood of the gap. Then
\begin{align*}
 &\sum_{\rho\notin\mathcal O}
   |M_\theta(\rho)e^{tz}I_b(z)F(rz)^k|\\
 &\quad\le b\exp\big(T'(d_{z_0}(t/T')-\eta)\big)
          \sum_\rho M_1(\rho)|F(rz)|^2
 \ll \exp\big(T(d_{z_0}(t/T)-\eta)\big).
\end{align*}
The series converges by rapid decay and the zero count.
The leading scale is
\[
 e^{t\Rea z_0}|F(rz_0)|^k
   =\exp\big(Td_{z_0}(t/T)+O(1)\big).
\]
Uniformly in the indicated range of \(s\),
\[
 \frac{U^{-1/2}+\exp(T(d_{z_0}(t/T)-\eta))}
 {e^{t\Rea z_0}|F(rz_0)|^k}
 \ll X^{-10\delta+a\xi}+e^{-\eta T}=o(1).
\]

If the orbit is nonreal, choose \(\rho_0\) with
\(\gamma_0=\Ima\rho_0>0\) and take \(\theta=1\).
Since \(\Rea z_0<0\), we have \(I_b(z_0)\ne0\). The pair contributes
\[
 2M_1(\rho_0)|I_b(z_0)| e^{t\Rea z_0}|F(rz_0)|^k
 \cos\big(\arg(-I_b(z_0)F(rz_0)^k)+\gamma_0 T-\gamma_0\log s\big).
\]
Take all complete intervals in this range on which the cosine
is at least \(1/2\). Their logarithmic length is
\(2\pi/(3\gamma_0)\) and their spacing between left endpoints
is \(2\pi/\gamma_0\).

If \(\rho_0\) is real, all \(M_\theta(\rho_0)\) are real and
\[
 \sum_{\theta\in G} M_\theta(\rho_0)
 =d\,\operatorname{ord}_{\rho_0}\zeta=0 .
\]
Indeed orthogonality retains only the principal character, and
\[
 \zeta(s)=\frac{\sum_{n\ge1}(-1)^{n-1}n^{-s}}{1-2^{1-s}}<0
 \qquad(0<s<1).
\]
Since \(M_1(\rho_0)>0\), we have \(d>1\). Choose \(\theta\ne1\)
with
\[
 M_\theta(\rho_0)=\min_{\vartheta\ne1}M_\vartheta(\rho_0)
 \le\frac1{d-1}\sum_{\vartheta\ne1}M_\vartheta(\rho_0)
 =-\frac{M_1(\rho_0)}{d-1}<0 .
\]
Now \(I_b(z_0),F(rz_0)>0\), so the
leading contribution is positive throughout this range. Take all
complete intervals \(2j\le\log s\le2j+1\), \(j\in\Z\), in it.
This is the case in which restriction to completely split primes
alone would give the wrong sign.

In either case the resulting union \(\mathcal H\) has
\(\asymp\log m\) components of fixed positive logarithmic length
\(\ell_0\), and for all sufficiently large \(X\)
\[
 dS_{w,\theta}(T-\log s)\ge b+E,\qquad
 E=X^{-1/2+7\delta},\qquad s\in\mathcal H .
\]
The weight has the same support, periodization and derivative
bounds as in Proposition~\ref{prop:smooth}.

\proofstep{One fundamental domain}
The conjugacy orbit and the chosen class \(\theta\) are independent of \(X\).
Apply the proof of Proposition~\ref{prop:round} to this class with
\(a_p=d\one_{p\equiv\theta\bmod M}D_p\log p\).
For \(v\in\log\mathcal H\), the expectation of the prime sum
over \(B_2\) is at least \(b+E-O((\ell+\tau/\ell)\log X)\ge b+3E/4\), since
\[
 \frac{(\ell+\tau/\ell)\log X}{E}
 \ll X^{-1/2-5\delta}\log X=o(1).
\]
Changing either of the two variables at \(j\) alters the
sum by at most \(A_{j,\theta}\), where
\[
 A_{j,\theta}\le d A_j,\qquad
 \sum_j A_{j,\theta}^2\le d^2\max_j A_j\sum_j A_j
        \ll_q d^2m^{-2}(\log X)^3 .
\]

The probability that the sum is below \(b+E/2\) at some
point of the \(\tau/2\)-net is therefore
\[
 \ll m^{12}\log m\,
 \exp\!\left(-c_1 X^{12\delta}/(d^2(\log X)^3)\right)=o(1).
\]
One choice gives a sum of at least \(b+E/2\) at every net point.
A displacement of at most \(\tau/2\) leaves distance at least
\(3\tau/2\) from the ends of each counted cell in log coordinates.
Thus the same lower bound holds throughout \(\mathcal H\) when
we remove a length \(\tau\) at each end in logarithmic coordinates.
The interval estimates of Proposition~\ref{prop:round} hold
with \(C_L=2(b+1)\).
Since \(E/(2m^{-1+\xi})\to\infty\), \(L^\circ,L\) satisfy
\[
 m\inf_{s\in\mathcal H}\sum_{\substack{sp/X\in L^\circ\\
          p\equiv\theta\bmod M}}D_p\log p
 \ge mb/d+m^\xi/d .
\]

For the fixed \(\ell_0,C_L\), the number of intervals eventually
exceeds \(B_0\) of Proposition~\ref{prop:classes}. Applying
\eqref{eq:dirclassbound} to this particular \(\theta\) yields
\[
  \frac{mb}{d}+\frac{m^\xi}{d}
  \le m\inf_{s\in\mathcal H} S_s(\theta)
  \le \frac{mb}{d}+C_{\rm add} .
\]
This contradicts \(m^\xi/d\to\infty\) at fixed \(M\).
\end{proof}

\section{All unitary characters over the rationals}\label{sec:allQ}

In this section, we deduce the result for unitary Hecke
characters of \(\Q\) from Theorem~\ref{thm:dirrh} by a vertical
translation, as in \cite[Cor.~21.10]{LiuCov}.
We then complete the trace comparison of
Section~\ref{sec:chi}.

\begin{theorem}\label{thm:allQ}
Every unitary Hecke character of \(\Q\) has all its nontrivial
\(L\)-function zeros on \(\Rea s=1/2\). For each primitive
\(\chi\), every \(0<\alpha<1/2\), and every \(f\in C_c^\infty(\R)\)
with \(f(0)=0\), take a finite \(S\) containing infinity, all conductor
primes and \(\mathscr S_0(f)\). For either order \(D\) of
\(P_{{\rm geom},\chi}\) and \(A_f\) we have
\begin{align*}
 \lim_{L\to\infty}\tr(M_L D)
 &=\lim_{\lambda,\lambda'\to\infty}
     \tr\mathcal T_{\chi,S,\lambda,\lambda'}(f)-\delta_\chi R(f)\\
 &=W_\chi(f)-\delta_\chi R(f)
 =-\sum_\rho m_{\chi,\rho}m_f(\rho-1/2).
\end{align*}
For \(\chi=1\) use the operators of Theorem~\ref{thm:comparison}.
With the real-place convention
on p.~\pageref{par:realnorm}, linearity gives the scalar comparison for all
\(\phi\in\mathcal D(C)\) of \cite[Theorem~12.5.1.1]{Masullo}
over \(\Q\) with \(\phi|_K=0\).
\end{theorem}

\begin{proof}
Write the unitary character uniquely as
\(\eta(k,u)=\overline{\nu(k)}e^{i\tau u}\), \(\tau\in\R\),
using the compact character of Section~\ref{sec:chiglobal},
now allowing \(\nu=1\). At unramified primes the uniformizer
value is \(\chi(p)p^{-i\tau}\). Thus
\[
 L(s,\eta)=L(s+i\tau,\chi),\qquad
 \rho_\eta=\rho_\chi-i\tau .
\]
Hence \(\Rea\rho_\eta=\Rea\rho_\chi=1/2\) by
Theorem~\ref{thm:dirrh}. In the zero sum the corresponding test is
\[
 f^{(\tau)}(u)=e^{-i\tau u}f(u),\qquad
 m_{f^{(\tau)}}(z)=m_f(z-i\tau).
\]
For \(\nu=1\) the pole contribution is
\[
 R(f^{(\tau)})=m_f(1/2-i\tau)+m_f(-1/2-i\tau).
\]

Every width is now admissible with \(c_\alpha=\alpha\), and
\(\Delta_{\alpha,\chi}=0\). The asserted identities follow from
\eqref{eq:chicorrect}, Theorem~\ref{thm:chiglobal} and
Proposition~\ref{prop:chilocal}, with the conductor-one case
given in Part~I.

By \cite[Definition~D.1.5.3(1) and Remark~D.1.5.5]{Masullo},
at order zero \(\phi\) is invariant under a good compact subgroup
\(K_0\subset K\), since \(\R\) has no nontrivial compact subgroup.
Since \(C/K_0\) is a Lie group, its closed profinite subgroup
\(K/K_0\) is finite. Smoothness and compact support give
\[
 f_\nu(u)=\int_K\phi(k,u)\overline{\nu(k)}\,dk
          \in C_c^\infty(\R),\qquad
 \phi(k,u)=\sum_{\nu\in\widehat{K/K_0}}\nu(k)f_\nu(u).
\]
By orthogonality, \(\phi|_K=0\) if and only if all \(f_\nu(0)=0\).
Writing \(N_\nu\) for the conductor of \(\nu\), sum the identities
with the single finite set
\[
 S=\{\infty\}\cup
 \bigcup_{\nu\in\widehat{K/K_0}}
 \bigl(\{p:p\mid N_\nu\}\cup\mathscr S_0(f_\nu)\bigr).
\]
\end{proof}

\Needspace{9\baselineskip}
\part{Finite-order Hecke characters over number fields}\label{part:fields}
\section{A uniform bound for a Frobenius class}\label{nf:arithmetic}

\sectionopening{In this section, we apply Theorem~\ref{uppermain}
and Proposition~\ref{carryfree} to each Frobenius class of a finite
Galois extension of $\Q$. We extend Proposition~\ref{prop:classes}
to the class weights of Section~\ref{sec:notation}.
In Section~\ref{sec:nf-detection} we combine this bound with
Lemma~\ref{ef} to prove the Dedekind case of Theorem~\ref{nf:main}.}

For a number field $F$ put
\[
 C_F=\mathbb A_F^\times/F^\times,\qquad
 C_F^1=\ker\big(|\cdot|\colon C_F\longrightarrow\R_{>0}\big).
\]
For a finite-order Hecke character $\chi$ of $C_F$ denote its
primitive $L$-function by $L=L_F(\cdot,\chi)$, so $L_F(s,1)=\zeta_F(s)$. For $f\in C_c^\infty((0,\infty))$
and $0<\alpha<1/2$ write
\[
 m_f(z)=\int_{\R}f(u)e^{zu}\,du,\qquad
 \Delta_{\alpha,L}(f)=
 \sum_{\substack{0<\Re\rho<1\\|\Re\rho-1/2|>\alpha}}
       \ord_\rho L\,m_f(\rho-1/2).
\]
Absolute convergence follows from rapid vertical decay and the
zero count in Lemma~\ref{ef}, applied to the Galois closure of
the class field of $\chi$ via \eqref{finite:abelian} and
\eqref{nf:descent}.
When no zero lies on the boundary, this is the omitted sum in
the strip comparison of Section~\ref{finite:scalar}.

\begin{theorem}\label{nf:main}
For every number field $F$ and every finite-order Hecke
character $\chi$ of $F$,
\[
 L_F(\rho,\chi)=0,\quad 0<\Re\rho<1
        \quad\Longrightarrow\quad \Re\rho=\tfrac12 .
\]
In particular, $\chi=1$ gives the assertion for $\zeta_F$. For every
$\chi$ as above,
\[
 \Delta_{\alpha,L}(f)=0\qquad
 (f\in C_c^\infty((0,\infty)),\quad 0<\alpha<1/2).
\]
\end{theorem}

By the abelian factorization \eqref{finite:abelian} it suffices
to consider Dedekind zeta functions.

\paragraph{Frobenius weights.}
As in Section~\ref{sec:notation}, fix a finite Galois extension
$K/\Q$ with group $G$ of order $d$, and a prime
$q\ge1000$ split completely in the normal closure over $\Q$ of
the Hilbert class field of $K$. Fix $\mathfrak q\mid q$ in $K$.
For $0<\delta<10^{-3}$ put
\[
 b=\log q,\quad a=\tfrac12-\delta,\quad \xi=\delta/1000,\quad
 T=\log X,\quad m=q^{\lfloor aT/b\rfloor},\quad D_p=d_p=(p-1)/p^2 .
\]
For $p$ unramified in $K$, take $g\in\Frob_p$ and put
$f_p=\ord(g)$. Each $v\mid p$ accounts for $f_p$ residue embeddings.
By \eqref{prime} and \cite[\S3.1]{E}, for every $\theta\in G$
and $F_e=K(\zeta_{2^e})$,
\[
 \begin{aligned}
 \sum_{\substack{v\mid p\\\Frob_v=\theta}}\ \sum_{w\mid v}n_{w,F_e}
 &=\frac{f_p}d\,\#\{v\mid p:\Frob_v=\theta\}\\
 &=\frac1d\#\{x\in G:x^{-1}gx=\theta\}
 =\frac{\one_{g\in[\theta]}}{|[\theta]|}=W_p(\theta).
 \end{aligned}
\]
Indeed,
\[
 \sum_{w\mid v}n_{w,F_e}
 =\frac{[K_v:\Q_p]}{[F_e:\Q]}\sum_{w\mid v}[F_{e,w}:K_v]
 =\frac{f_p}{d}.
\]
Thus $p$ need not split in either field.
Set $W_p(\theta)=0$ at primes ramified in $K$.

\begin{lemma}\label{bound}
Fix $\ell_0,C_L>0$. There exist an integer $B_0\ge1$ and
$C_{\rm add},X_0>0$, depending only on the fixed field and prime
data, $\delta,\ell_0,C_L$, with the following property.
For $X\ge X_0$ let $L^\circ\subset L\subset[m^{-\xi},m^\xi]$
be finite unions of closed intervals with $L$ a fundamental
domain for $q^\Z$ up to endpoints and
\[
 \#\pi_0(L^\circ)+\#\pi_0(L)\le C_Lm^2,\qquad
 |L^\circ|_{\log}\ge b-m^{-3},\qquad
 \operatorname{dist}(L^\circ,\R\setminus L)\ge m^{-16}.
\]
If $\mathcal H\subset[m^{-\xi},m^\xi]$ contains $B_0$ disjoint
closed intervals of logarithmic length at least $\ell_0$, then
\begin{equation}\label{ineq}
 \max_{\theta\in G}\ \inf_{s\in\mathcal H} m\sum_{sp/X\in L^\circ}W_p(\theta)D_p\log p
 \le mb/d+C_{\rm add} .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Choice of the sequence}
Suppose no triple $(B_0,C_{\rm add},X_0)$ works. For successive
integers $A\ge1$ take
\[
 B_0=A^2,\qquad C_{\rm add}=(b+3)A .
\]
Raising $X_0$ at each step, choose counterexamples with strictly
increasing $X=X_A$ such that
\[
 a\log X-b\ge(1+\ell_0/\xi)A^2 .
\]
Then $\log m\ge a\log X-b$, so
\[
 A\le\lfloor\sqrt{\log m}\rfloor,\qquad 2\xi\log m>A^2\ell_0.
\]
Choose $A^2$ qualifying intervals and write $\mathcal H'_A$ for
their union. Restriction to $\mathcal H'_A$ can only increase
each infimum. Since $G$ is finite, on a subsequence one fixed
$\theta\in G$ satisfies
\begin{equation}\label{nf:fixedtheta}
 m\inf_{s\in\mathcal H'_A}
 \sum_{sp/X\in L^\circ}W_p(\theta)D_p\log p>mb/d+(b+3)A .
\end{equation}
We retain the original values of $A$ along this subsequence.

The translates of $\log L$ by $b\Z$ form a locally finite family
of closed sets covering $\R$ up to a null set. Their union is
therefore $\R$, and
\[
 |L|_{\log}=\int_0^b\sum_{k\in\Z}\one_{\log L}(t+kb)\,dt=b.
\]
Together with the distance and component bounds this gives
\eqref{lowtile} with the same $C_L$ throughout. For
\eqref{upperorder} and \eqref{upperlength} we have
\[
 X^a/q<m\le X^a,\qquad
 m(b-|L^\circ|_{\log})_+\le m^{-2},\qquad
 \frac{m^{2+61\xi}}X\le X^{-2\delta+61a\xi}=o(1).
\]

\proofstep{The two reductions}
Fix $h=\theta^{-1}$. Splitting in the Hilbert class field gives
$\mathfrak q=(\alpha)$ of norm $q$. Fix the generators of
Section~\ref{lowsec}, a compatible sequence $\mathfrak a_e\mid
\mathfrak q$ in $F_e=K(\zeta_{2^e})$, and one pair $H,J$ from
Lemma~\ref{simultower}. For every embedding $\sigma$ of $K$,
\[
 (\beta_j)=\mathfrak q^j,\qquad
 \log|\sigma h(\beta_j)|=jb/d+O_K(1).
\]

For $p\ge Xm^{-5\xi}$ we have $p/m\ge X^{1-a(1+5\xi)}\to\infty$.
Hence for large $X$ we have $p>q$ and $p\nmid 2d_K$, so $p$ is
unramified in every $F_e$. For $w\mid v\mid p$ with $\Frob_v=\theta$,
\[
 h_w=\Frob_{w/p}^{-1},\qquad h_w|_K=h,\qquad
 h_w(x)^p\equiv x\pmod{p\mathcal O_{F_e,w}}
                 \quad(x\in\mathcal O_{F_e}).
\]
In particular $h_w(\beta_j/\alpha^m)$ is a unit at $w$ since
its fractional ideal is $(h\mathfrak q)^{j-m}\mathcal O_{F_e}$.
No invariance of $\mathfrak q$ under $h$ is required.

The reduction defining $J$ instead uses $\mathfrak a_e\mid\mathfrak q$.
For $m=q^u$ choose the least $e\ge2$ with
$f_e=\ord_{2^e}(q)\ge4u$. Since $K_{\mathfrak q}=\Q_q$,
the unramified local cyclotomic extension has degree $f_e$.
The orders $f_e$ are unbounded since no fixed $q^r-1$, $r\ge1$,
is divisible by every $2^e$. As $f_e/f_{e-1}\in\{1,2\}$ for $e\ge3$,
\[
 4u\le f_e\le2f_{e-1}<8u,\qquad
 m^4\le |k_e|=q^{f_e}<m^8 .
\]
Indeed $(F_e)_{\mathfrak a_e}=\Q_q(\zeta_{2^e})$ even when
$K\cap\Q(\zeta_{2^e})\ne\Q$. Thus $Q=|k_e|$ satisfies
$\log Q<8\log m$.

\proofstep{Common tensor data}
Apply Proposition~\ref{carryfree} with this $h$, this level $e$
and the pair $L^\circ,L$ at $X_A$. Fix $b_*$ of
\eqref{lowschedule} throughout the sequence. At each $X_A$ use
\[
 N=\lfloor m^{1+2\xi}\rfloor,\qquad
 n=n_A\ge\max_{m\le j<N}n_0(\mathcal R_j).
\]
There are finitely many thresholds at each $X_A$. Use the resulting
$\mathcal T,\mathcal T^+$ and the same $n$ in Theorem~\ref{uppermain}.
Write $y^{(r)}$ for coordinate $r$ of
$y\in\operatorname{Dig}_{m+A}^n$ in \eqref{carryexact}.
The additional indices of $\mathcal T^+$ are precisely
\[
 \bar x_i=x_i\bmod\mathfrak a_e\ \text{ at }v_iD,\qquad
 y^{(r)}\ \text{ at }VD\quad(1\le r\le n),\qquad V=1/100 .
\]
For $w\mid v\mid p$ as above,
\[
 h_w(y^{(r)})=h(y^{(r)}),\qquad
 \max_\sigma|\sigma h(y^{(r)})|=\max_\sigma|\sigma y^{(r)}|.
\]
Since $h$ is injective, the exact index is unchanged up to a
permutation of its values. At $\mathfrak a_e$ we reduce $x_i$ directly.

For the auxiliary list, the estimates in the proof of
Proposition~\ref{carryfree} give
\[
 \begin{aligned}
 \frac1n\sum_i1&\le N+m^4,&
 \max_i\{v_i,J_i,1/s_i\}&\le m^{O(1)},\\
 \frac1{nm^{2+50\xi}}\sum_i\frac{(1+h_i)\alpha_i}{s_i}
 &\ll m^{-47\xi}+m^{-183\xi/4}\log m=o(1),&
 U_{\rm low}/n&\le m^{2+60\xi}.
 \end{aligned}
\]
Thus the size exponent in Section~\ref{uppersec} is $C_0=2$,
and \eqref{upperbudget} holds. Proposition~\ref{carryfree} gives
\eqref{uppertile} and \eqref{uppertest} for every required choice
of $p,v,w,l$ and auxiliary algebra, including both infinite
directions on $s(P)=1$.

Let $\mathcal I_j$ index the auxiliary functions at digit position
$j$, counted with multiplicity. These lists are disjoint. In
\eqref{upperineq} and \eqref{carryfreesummary} the same term occurs,
\[
 \mathcal B=\sum_{j=m}^{N-1}\sum_{i\in\mathcal I_j}
 (\log q_i)\bigl(W(K_i\cup\{v_iD\})-W(K_i)\bigr)
 =\sum_{j=m}^{N-1}\mathcal B_j .
\]
The exact indices $y^{(r)}$ do not enter this sum.

\proofstep{The prime sums and the two bounds}
For large $A$, \eqref{carryfreesummary} gives
\[
 H_*\le(m+A)b/d+O_{K,q}(1)\le mb/d+(b+1)A .
\]
If $sp/X\in L^\circ$ and $s\in\mathcal H'_A$, then $p\ge Xm^{-2\xi}$.
Summing first over $w\mid v$ gives $\sum_{w\mid v}n_{w,F_e}=n_{v,K}$.
Thus \eqref{prime} and \eqref{nf:fixedtheta} give \eqref{upperprime},
\[
 m\inf_{s\in\mathcal H'_A}
 \sum_{sp/X\in L^\circ}d_p\log p
 \sum_{v\mid p}n_{v,K}\one_{\Frob_v=\theta}
 >mb/d+(b+3)A\ge H_*+A .
\]

Only the first group in Lemma~\ref{upperlater} needs this bound,
and $B_1\ll_{d,b,\ell_0} A$ so $B_1\le A^2$ eventually.
For each subsequent group fix $X$ and all preceding intervals
before choosing the new centers. The fixed-set limit following
Lemma~\ref{ef} applies to $L^\circ$ and $E_{g-1}$ with errors
less than $1/(2m)$ and $R_g$, respectively. For the second set,
splitting in $K$ suffices since $h(y^{(r)})\in\OO$.

Each $y^{(r)}$ ranges over $\operatorname{Dig}_{m+A}$, so
$M_*=q^{m+A}$. In the notation of Section~\ref{uppersec},
\[
 \log(M_*m^2)=(m+A)b+2\log m,\qquad
 B_g\rho_g=4^{g-1}B_1\rho_1 .
\]
Thus $G_*$ is finite at each $X_A$, though it may grow with $A$.
With $X_A,n_A$ and all groups fixed, let $t\to\infty$ in the
proof of Theorem~\ref{uppermain}. Lemma~\ref{upperlater} gives
\[
 \frac1n\sum_{g=k}^{G_*}\limsup_{t\to\infty} B_t^{(g)}
 \ll_{d,b,\ell_0}\frac{2^{1-k}}A\qquad(1\le k\le G_*).
\]
Consequently the estimate is independent of $G_*$ and requires
no bound on the growth of $n_A$. The threshold in
Theorem~\ref{uppermain} may depend on the sequence. For all
sufficiently large $A$ along it, \eqref{carryfreesummary} and
\eqref{upperineq} give
\[
 \frac{b\Delta}{100}A-C_1
 \le\frac{J(\mathcal T^+)-H(\mathcal T)-\mathcal B}{n}
 \le\frac{C_2}{A},
\]
with $C_1,C_2$ independent of $A,X_A,n_A$ and the intervals.
This contradicts $\Delta>0$.
\end{proof}

\section{A logarithmic derivative for a fixed Frobenius class}\label{sec:nf-logder}

\sectionopening{In this section, we express the Frobenius weights
of Section~\ref{nf:arithmetic} in terms of logarithmic derivatives
of Hecke $L$-functions for cyclic extensions, following
\cite[\S3.2]{E}. The residues determine the choice of a
Frobenius element in Section~\ref{sec:nf-detection}.}

\paragraph{Reciprocity and the functional equation.}
For a finite abelian extension $D/E$, we normalize reciprocity by
\[
 C_E/N_{D/E}C_D\xrightarrow{\ \sim\ }\operatorname{Gal}(D/E),
 \qquad \varpi_v\longmapsto\Frob_v\qquad(v\text{ unramified}),
\]
where $\Frob_v$ is arithmetic Frobenius. Open subgroups of finite
index occur as such norm groups. Thus every finite-order character
occurs in this way \cite[Chap.~VI, (5.5), (5.6), (6.1)]{N}.

A finite-order Hecke character $\eta$ of $E$ is trivial on the
identity component. Hence
\[
 \eta_v(x)=
 \begin{cases}
 \operatorname{sgn}(x)^{a_v},\quad a_v\in\{0,1\},&v\text{ real},\\
 1,&v\text{ complex}.
 \end{cases}
\]

Put $Q_\eta=|d_E|\N\mathfrak f_\eta$, using the discriminant
and the finite conductor, and set
\[
 \Gamma_\R(z)=\pi^{-z/2}\Gamma(z/2),\qquad
 \Gamma_\C(z)=2(2\pi)^{-z}\Gamma(z),
\]
\[
 \Lambda_E(s,\eta)=Q_\eta^{s/2} L_E(s,\eta)
     \prod_{v\ {\rm real}}\Gamma_\R(s+a_v)
     \prod_{v\ {\rm complex}}\Gamma_\C(s).
\]
By \cite[Chap.~VII, Corollary (8.6)]{N} and
\cite[Theorems 5.16 and 5.22]{TateNotes}, this product continues
meromorphically and satisfies
\[
 \Lambda_E(s,\eta)=\varepsilon_\eta\Lambda_E(1-s,\bar\eta),
                  \qquad |\varepsilon_\eta|=1 .
\]
The only poles occur for $\eta=1$ and are simple at $0,1$.
Put
\[
 Y_\eta(s)=[s(s-1)]^{\one_{\eta=1}}\Lambda_E(s,\eta).
\]
To check that $Y_\eta$ has order at most one, take the following
local factors in the adelic zeta integral
\[
 \Phi_v(x)=
 \begin{cases}
 x^{a_v}e^{-\pi x^2},&v\text{ real},\\
 e^{-2\pi|x|_{\rm usual}^2},&v\text{ complex},\\
 \one_{\mathcal O_v}(x),&v\text{ finite},\ \eta_v\text{ unramified},\\
 \overline{\eta_v(x)}\one_{\mathcal O_v^\times}(x),
      &v\text{ finite},\ \eta_v\text{ ramified},
 \end{cases}
\]
extending the last function by zero. At a real place,
$x^{a_v}\eta_v(x)=|x|^{a_v}$.

Split the zeta integral at norm one and apply Poisson summation
to the part of norm less than one. The two theta integrals over
norm at least one converge rapidly. The constant terms give the
possible poles. Thus $Y_\eta$ has at most polynomial growth in
$-1\le\Re s\le2$. For $\Re s\ge2$ use the absolutely convergent
Euler product and Stirling's formula, and for $\Re s\le-1$ use
the functional equation. Together these bounds give
\[
 \log\max_{|s|\le R}|Y_\eta(s)|\ll_\eta R\log(2+R)\qquad(R\ge2).
\]

\paragraph{Abelian factorization.}
For a finite abelian extension $E/B$, reciprocity gives
\begin{equation}\label{finite:abelian}
 \zeta_E(s)=\prod_{\psi\in\widehat{\operatorname{Gal}(E/B)}}
 L_B(s,\psi).
\end{equation}
Each factor is holomorphic in $0<\Re s<1$ by the preceding
continuation theorem. To check the product at every finite place put
$A=\operatorname{Gal}(E/B)$ and let $I_v$ be inertia at $v$,
$g\in A/I_v$ the arithmetic Frobenius of order $f_v$, and
$Y=(\N v)^{-s}$. Local reciprocity maps $\mathcal O_v^\times$
onto $I_v$ and a uniformizer to $g$ modulo $I_v$.
Restriction of characters of $A/I_v$ to
$\langle g\rangle$ is onto with equal fibers. Thus
\[
 \prod_{\psi\mid_{I_v}=1}(1-\psi(g)Y)^{-1}
 =(1-Y^{f_v})^{-|A|/(|I_v|f_v)}
 =\prod_{w\mid v}(1-(\N w)^{-s})^{-1}.
\]
The remaining characters are ramified at $v$ and their
primitive local factors are one. This proves the identity
first in the half-plane of absolute convergence and then
by continuation.

\paragraph{The coefficients of a class.}
Following \cite[\S3.2]{E}, fix $\theta\in G$ and put
$H=\langle\theta\rangle$, $B=K^H$.
For the primitive Hecke $L$-functions attached to $K/B$ put
\[
 \begin{aligned}
 D_\theta(z)&=-\frac1d\sum_{\chi\in\widehat H}
 \overline{\chi(\theta)}\frac{L_B'}{L_B}(z,\chi),\\
 a_\theta(\rho)&=\frac1d\sum_{\chi\in\widehat H}
 \overline{\chi(\theta)}\ord_\rho L_B(\cdot,\chi).
 \end{aligned}
\]
Thus $a_\theta(\rho)=-\operatorname{Res}_{z=\rho}D_\theta(z)$
in the open strip. At an unramified prime $\mathfrak p$ of $B$ the Euler factor is
$(1-\chi(\Frob_{\mathfrak p})(\N\mathfrak p)^{-z})^{-1}$.
By \eqref{finite:abelian}, the trivial character accounts for
the simple pole of $\zeta_K$ at $1$, so
$\operatorname{Res}_{z=1}D_\theta(z)=1/d$.
For $p$ unramified in $K$, choose $g\in\Frob_p$. The coefficient
of $p^{-kz}$ in $D_\theta(z)$ is $W_{p,k}(\theta)\log p$, where
\[
 W_{p,k}(\theta)=\frac{|H|}{d}\#\{xH:x^{-1}g^kx=\theta\},
 \qquad W_{p,1}(\theta)=W_p(\theta).
\]
Indeed, fix $w\mid p$ in $K$ with $\Frob_w=g$. If the orbit of
$xH$ has length $f$, the corresponding prime of $B$ is
$\mathfrak p=(x^{-1}w)\cap\mathcal O_B$, with
\[
 \N\mathfrak p=p^f,\qquad \Frob_{\mathfrak p}=x^{-1}g^fx\in H .
\]
The prime contributes only if $f\mid k$. In this case
\[
 \log\N\mathfrak p=f\log p,\qquad
 \sum_{\chi\in\widehat H}\overline{\chi(\theta)}
 \chi(\Frob_{\mathfrak p})^{k/f}
 =|H|\one_{x^{-1}g^kx=\theta}.
\]
The $f$ cosets in the orbit give the same $x^{-1}g^kx$ since
$H$ is abelian. Counting conjugators gives
\[
 \frac{|H|}d\#\{xH:x^{-1}g^kx=\theta\}
  =\frac1d\#\{x\in G:x^{-1}g^kx=\theta\}
  =\frac{\one_{g^k\in[\theta]}}{|[\theta]|}.
\]

For any intermediate field $E=K^J$, put
$c_J(g)=\#\operatorname{Fix}(g:G/J\to G/J)$. Counting the
points on orbits of length dividing $k$ gives
\[
 \sum_{\theta\in G}c_J(\theta)W_{p,k}(\theta)
 =c_J(g^k)
 =\sum_{\substack{\mathfrak p\mid p\ {\rm in}\ E\\ f_{\mathfrak p}\mid k}}
      f_{\mathfrak p},\qquad
 f_{\mathfrak p}=[\mathcal O_E/\mathfrak p:\F_p].
\]
Thus
\[
 -\frac{\zeta'_E}{\zeta_E}(z)
 =\sum_{\theta\in G}c_J(\theta)D_\theta(z)+R_J(z),
 \qquad R_J\text{ holomorphic for }\Re z>0 .
\]
Indeed, $R_J$ consists of finitely many local logarithmic
derivatives at ramified primes, with possible poles only on
$\Re z=0$. For $0<\Re\rho<1$ it follows that
\[
 \ord_\rho\zeta_E=\sum_\theta c_J(\theta)a_\theta(\rho),
 \qquad
 a_1(\rho)=\frac{\ord_\rho\zeta_K}d,\qquad
 \sum_\theta a_\theta(\rho)=\ord_\rho\zeta_{\Q}.
\]

For $\theta'\in[\theta]$ the differences
\[
 D_{\theta'}(z)-D_\theta(z),\qquad
 \overline{D_\theta(\bar z)}-D_\theta(z)
\]
have zero coefficients at every unramified prime power.
On $\Re z>1$ only the finitely many ramified local logarithmic
derivatives remain, and these are holomorphic on $\Re z>0$.
Continuation and comparison of residues give
\[
 a_{\theta'}(\rho)=a_\theta(\rho),\qquad
 a_\theta(\bar\rho)=\overline{a_\theta(\rho)} .
\]
In particular all $a_\theta(\rho)$ are real for real $\rho$.
By open-strip holomorphy and \eqref{finite:abelian},
\[
 |a_\theta(\rho)|\le \frac1d\sum_{\chi\in\widehat H}
 \ord_\rho L_B(\cdot,\chi)=\frac{\ord_\rho\zeta_K}d=a_1(\rho).
\]
Hence all open-strip poles of $D_\theta$ are zeros of $\zeta_K$.

Counting stabilizers gives
$\sum_{\theta\in G}c_J(\theta)=|G/J|\cdot|J|=d$.
Thus for every intermediate field
\begin{equation}\label{nf:descent}
 0\le\ord_\rho\zeta_{K^J}
 \le\frac{\ord_\rho\zeta_K}d\sum_{\theta\in G}c_J(\theta)
 =\ord_\rho\zeta_K .
\end{equation}

\section{Detecting zeros with a single Frobenius element}\label{sec:nf-detection}

\sectionopening{In this section, we apply the residue identities of
Section~\ref{sec:nf-logder} to the compact tests of
Section~\ref{sec:compact}. We select one $\theta$ for which a
zero off the critical line would contradict Lemma~\ref{bound}.}

\begin{lemma}\label{ef}
Fix a finite Galois extension $K/\Q$ and $\theta\in G$.
Let $w\in C_c^\infty(\R)$, $t\in\R$ and $U\ge2$ satisfy
\[
 t+\supp w\subset[\log U,\infty),\qquad
 \|w\|_\infty+\sum_{j=0}^3\|w^{(j)}\|_1\le C.
\]
Write $\widehat w(z)=\int_\R e^{zv}w(v)\,dv$ and $z_\rho=\rho-1$.
Then, uniformly in $\theta,w,t,U$,
\[
 \sum_p W_p(\theta)D_p\log p\,w(\log p-t)
 = \frac{\widehat w(0)}d-\sum_\rho a_\theta(\rho)e^{tz_\rho}
       \widehat w(z_\rho)+O_{K,C}(U^{-1/2}).
\]
The sum runs over the distinct zeros of $\zeta_K$ in $0<\Re\rho<1$.
More precisely, the error is
\[
 O_K\bigl(\mathcal N(w)U^{-1/2}\bigr),\qquad
 \mathcal N(w)=\|w\|_\infty+\sum_{j=0}^3\|w^{(j)}\|_1 .
\]
\end{lemma}
\begin{proof}
Write $D_\theta(z)=\sum_n b_\theta(n)n^{-z}$ for $\Re z>1$.
Only prime powers occur. Even at ramified primes, the Euler
factors over $B=K^H$ give
\[
 |b_\theta(p^k)|\le
 \frac{|H|}{d}\log p\sum_{\mathfrak p\mid p} f_{\mathfrak p}
 \le\log p ,
\]
since $\sum_{\mathfrak p\mid p}f_{\mathfrak p}\le[B:\Q]$.
Put $H_t(z)=e^{tz}\widehat w(z)$. Mellin inversion gives
\[
 \int_{(2)}D_\theta(z)\big(H_t(z-1)-H_t(z-2)\big)\frac{dz}{2\pi i}
 =\sum_{n\ge U} b_\theta(n)(n^{-1}-n^{-2})w(\log n-t).
\]
By dyadic summation of
$\sum_{j<p\le2j}\log p\le\log\binom{2j}{j}\le2j\log2$,
\[
 \sum_{p\le y}\log p\ll y,\qquad
 \sum_{\substack{p^k\le y\\k\ge2}}\log p
 \ll\sum_{k=2}^{\lfloor\log_2 y\rfloor} y^{1/k}\ll\sqrt y .
\]
Partial summation and geometric summation, respectively, give
\[
 \sum_{\substack{p^k\ge U\\k\ge2}}\frac{\log p}{p^k}\ll U^{-1/2},
 \qquad
 \sum_{p\mid d_K}\ \sum_{p^k\ge U}\frac{\log p}{p^k}\ll_K U^{-1}.
\]
Thus the integral equals the asserted prime sum up to
$O_{K,C}(U^{-1/2})$.

The preceding estimates discard terms only in the inverted sum.
We shift to $\Re z=-1/2$ with all Euler factors of the primitive
$L$-functions in $D_\theta$ intact. As in Section~\ref{sec:nf-logder},
the following functions are entire of order at most one
\[
 Y(z)=[z(z-1)]^{\one_{\chi=1}}\Lambda_B(z,\chi),
 \qquad \chi\in\widehat H.
\]
For $\sigma>1$ and $y\ne0$, nonnegativity
of $3+4\cos u+\cos(2u)=2(1+\cos u)^2$ in the Euler logarithms gives
\[
 \zeta_K(\sigma)^3|\zeta_K(\sigma+iy)|^4
                   |\zeta_K(\sigma+2iy)|\ge1.
\]
A zero at $1+iy$ would make the product tend to zero. In the
cyclic factorization only the trivial factor has a pole at $1$,
of the full order one. Thus the completed factors have no zeros
on the 1-line, and reflection gives the corresponding statement
on the 0-line. In particular $Y(0)Y(1)\ne0$.

The Hadamard product gives
\[
 \sum_\rho \frac{2-\Re\rho}{(2-\Re\rho)^2+(y-\Im\rho)^2}
   =\Re\frac{Y'}Y(2+iy)+O_K(1)\ll_K\log(2+|y|).
\]
In this display we count the zeros of $Y$ with multiplicities.
Here $\sum_\rho|\Re(1/\rho)|\le\sum_\rho|\rho|^{-2}<\infty$,
and the last bound follows from Stirling's formula and absolute
convergence of the Euler series. Each zero with $|\Im\rho-y|\le1$
contributes at least $1/5$. Summing over $\chi\in\widehat H$ and
using \eqref{finite:abelian} gives
\begin{equation}\label{nf:unitcount}
 \sum_{\substack{\zeta_K(\rho)=0,\ 0<\Re\rho<1\\|\Im\rho-y|\le1}}
       \ord_\rho\zeta_K\ll_K\log(2+|y|),
\end{equation}
where each distinct zero occurs once.

Subtracting the logarithmic derivative at $2+iy$ gives, for
$-1/2\le\sigma\le2$ and $|y|\ge2$ away from zeros of $Y$,
\[
 \frac{Y'}Y(\sigma+iy)
 =\sum_{\substack{Y(\rho)=0\\|\Im\rho-y|\le1}}
   \frac{\ord_\rho Y}{\sigma+iy-\rho}
   +O_K(\log(2+|y|)).
\]
Indeed the differences for the remaining zeros are
$O((y-\Im\rho)^{-2})$. In $[R,R+1]$ delete intervals of
radius $c_K/\log R$ around the ordinates of zeros of $\zeta_K$
in $[R-1,R+2]$. For small fixed $c_K$ their total length
is less than one for large $R$. Use a remaining height and its
negative for the horizontal edges. All cyclic factors then have
logarithmic derivatives $O_K(\log^2 R)$ there, by Stirling
and \eqref{finite:abelian}. The functional equation gives
$O_K(\log(2+|y|))$ on the new vertical line.

For $-5/2\le\Re z\le0$ and $0\le j\le3$,
\[
 z^je^{tz}\widehat w(z)=(-1)^j\int_\R e^{z(t+v)}w^{(j)}(v)\,dv,
 \qquad |e^{tz}\widehat w(z)|\ll_C U^{\Re z}(1+|\Im z|)^{-j}.
\]
For $0\le\Re z\le1$ the transform instead has the bound
$O_{w,t,j}((1+|\Im z|)^{-j})$ by compact support and the same
integrations by parts. First let the heights tend to infinity for
fixed $w,t$. The horizontal integrals tend to zero. The integral on
the new line is $O_{K,C}(U^{-3/2})$, independently of the upper
endpoint of $t+\supp w$.

In $-1/2\le\Re z\le0$ the functional equation, the Euler product
and the preceding boundary nonvanishing exclude zeros of the
completed factors. The only possible pole of
a gamma factor there is at zero. Hence $D_\theta$ has at most a
simple pole at zero in this region, with
\[
 \operatorname{Res}_{z=0} D_\theta(z)
 =-\frac1d\sum_{\chi\in\widehat H}\overline{\chi(\theta)}
       \ord_0 L_B(\cdot,\chi)=O_K(1).
\]
Its contribution is $O_{K,C}(U^{-1})$.
At $1$ and the distinct open-strip zeros the contributions are
\[
 \frac{H_t(0)-H_t(-1)}d=\frac{\widehat w(0)}d+O_C(U^{-1}),
 \qquad -a_\theta(\rho)\big(H_t(z_\rho)-H_t(\rho-2)\big),
\]
respectively. For $\ell=1,2$, use $|a_\theta(\rho)|\le
\ord_\rho\zeta_K/d$, the bound with $j=3$ and \eqref{nf:unitcount}.
For $R\ge0$ this gives
\[
 \begin{aligned}
 \sum_{|\Im\rho|>R}|a_\theta(\rho)H_t(\rho-\ell)|
 &\ll_{K,C} U^{1-\ell}
 \sum_{k\ge\lfloor R\rfloor}\frac{\log(2+k)}{(1+k)^3}\\
 &\ll_{K,C} U^{1-\ell}\frac{\log(2+R)}{(1+R)^2}.
 \end{aligned}
\]
The real zeros contribute $O_{K,C}(U^{1-\ell})$ by the same
unit-interval bound. Thus the $\ell=1$ sum converges absolutely
and the $\ell=2$ sum is $O_{K,C}(U^{-1})$.
All estimates are uniform in $\theta$ since $G$ is finite.

For $w\ne0$ apply the estimate with $C=1$ to $w/\mathcal N(w)$
and use linearity. For $w=0$ the identity is immediate.
\end{proof}

\paragraph{The prime theorem used in the arithmetic comparison.}
For a fixed finite Galois extension $K/\Q$ and a fixed nonzero
$g\in C_c^\infty(\R)$, apply Lemma~\ref{ef} with $w=g$ and
$U_g=\exp(t+\inf\supp g)$ as $t\to\infty$. Each zero term tends to
zero since $\Re\rho<1$, and is dominated for $t\ge0$ by
\[
 C_g\ord_\rho\zeta_K\,(1+|\Im\rho|)^{-2}.
\]
The unit-interval estimate and dominated convergence give
\[
 \lim_{t\to\infty}\sum_p W_p(\theta)D_p\log p\,g(\log p-t)
 =\frac1d\int_\R g(u)\,du .
\]

For a fixed finite union $E$ of bounded
intervals bounded away from zero in $(0,\infty)$, choose
$g_\pm\in C_c^\infty(\R)$ with
\[
 0\le g_-\le\one_{\log E}\le g_+,\qquad
 \int_\R(g_+-g_-)<\varepsilon .
\]
Take $t=-\log s_*$. By positivity, letting $s_*\downarrow0$ first
and then $\varepsilon\downarrow0$ gives
\[
 \lim_{s_*\downarrow0}\sum_{ps_*\in E}
     W_p(\theta)D_p\log p=\frac{|E|_{\log}}d .
\]
Let $K'$ be the normal closure over $\Q$ of the Hilbert class field
of $K$. Taking the identity class for $K'/\Q$ and $E=[1,2]$ gives
\[
 \lim_{x\to\infty}
 \sum_{\substack{x\le p\le2x\\p\text{ splits completely in }K'}}
 D_p\log p=\frac{\log 2}{[K':\Q]}>0 .
\]
This supplies the prime $q$ of Section~\ref{nf:arithmetic}.

In Lemma~\ref{upperlater} fix $X$, hence $m$, and the preceding
intervals before letting the new centers tend to zero. Apply the
limit to $L^\circ$ with the selected $\theta$ and to $E_{g-1}$
with $\theta=1$. The respective errors can be made smaller than
$1/(2m)$ and $R_g$ at this stage. This use of Lemma~\ref{ef}
requires no uniformity in the number of components of $E$.

\begin{proof}[Proof of Theorem~\ref{nf:main} for Dedekind zeta functions]
Suppose $\zeta_K$ has an open-strip zero off the critical line.
By the functional equation we may choose
\[
 \zeta_K(\rho_*)=0,\quad \tfrac12<\beta_*=\Re\rho_*<1,\quad
 z_*=\rho_*-1,\quad
 0<\delta<\min\{10^{-3},(\beta_*-1/2)/12\}.
\]
Fix a split prime $q$ as in Section~\ref{nf:arithmetic} and keep
$q,\delta$ fixed as $X\to\infty$.

As in Section~\ref{sec:compact}, take a smooth even
probability density $h$ supported on $[-1,1]$ with positive variance,
$h_r(v)=h(v/r)/r$ and $N=\lfloor cT\rfloor$. Put
\[
 w=\one_{[0,b]}*h_r^{*N},\qquad
 \widehat w(z)=I_b(z)F(rz)^N,\quad
 I_b(z)=\int_0^b e^{zv}\,dv,\quad F(z)=\int h(v)e^{zv}\,dv .
\]
For fixed $r,c>0$ with $cr<\min(a\xi/4,\delta)$ take $X$ large
enough that $N\ge3$. Since $\log m=aT+O(b)$, we have
\[
 \begin{gathered}
 \supp w\subset[-Nr,b+Nr]\subset[-\xi\log m/2,\xi\log m/2],\\
 \sum_{k\in\Z}w(v+kb)=1,\quad 0\le w\le1,\quad
 \int_\R w=b,\quad \|w^{(j)}\|_1\le b\|h_r^{(j)}\|_1 .
 \end{gathered}
\]
For $t=T-\log s$, $|\log s|\le\xi\log m$ and $U=Xm^{-2\xi}$,
\[
 t+\inf\supp w\ge T-\tfrac32\xi\log m\ge\log U .
\]
All derivatives may be taken on a single convolution factor.
By Young's inequality,
\[
 \mathcal N(w)\le1+b\sum_{j=0}^3 r^{-j}\|h^{(j)}\|_1,\qquad
 \|w'\|_\infty\le r^{-1}\|h'\|_1 .
\]
Thus the error in Lemma~\ref{ef} is $O_{K,q,h,r}(U^{-1/2})$
uniformly in $N,s,\theta$ in these ranges.

\proofstep{Choice of the dominant zero}
Choose the test parameters once for the full zero set of $\zeta_K$.
For $v$ near 1 put
\[
 d_z(v)=v\Re z+c\log|F(rz)|.
\]
For distinct $z,z'$ of equal real part with $z'\ne\bar z$,
\[
 |F(rz)|^2-|F(rz')|^2
 =r^2\big((\Im z')^2-(\Im z)^2\big)\int u^2h(u)\,du
   +O_{z,z'}(r^4).
\]
The quadratic coefficient is nonzero. As $F(0)=1$, real
analyticity excludes only a countable set of $r>0$ to ensure
$F(rz_\rho)\ne0$ for all $\rho$ and to avoid all such ties.
Fix one remaining $r$. For unequal real parts a tie at $v=1$
excludes at most one $c$. Choose $c>0$ outside this countable
set with $cr<\min(a\xi/4,\delta)$ and
$d_{z_*}(1)>-1/2+11\delta$.

As $|\Im z|\to\infty$ in $-1\le\Re z\le0$, rapid decay gives
$d_z(1)\to-\infty$ along the shifted zeros. Thus a unique
conjugation orbit $\mathcal O$ of distinct zeros maximizes
$d_{\rho-1}(1)$. Choose $\rho_0\in\mathcal O$ with
$\Im\rho_0\ge0$ and put $z_0=\rho_0-1$.
Only finitely many orbits have $d_z(1)\ge d_{z_0}(1)-1$.
Thus the maximum is separated from all other values by a positive
constant. Since $|d_z(v)-d_z(1)|\le|v-1|$, some $\epsilon,\eta>0$ give
for $|v-1|\le\epsilon$
\[
 d_{z_0}(v)>-\tfrac12+10\delta,\qquad
 d_{z_\rho}(v)\le d_{z_0}(v)-\eta\quad(\rho\notin\mathcal O).
\]
In particular $\Re\rho_0>1/2$, since $\log|F(rz_0)|\le r$.

For $|t/T-1|\le\epsilon/2$ put
\[
 A_T(s)=e^{t\Re z_0}|I_b(z_0)F(rz_0)^N|
       \asymp\exp\!\big(Td_{z_0}(t/T)\big).
\]
Here $I_b(z_0)\ne0$ since $\Re z_0<0$.
With $T'=(N-2)/c=T+O(1)$ we have $|t/T'-1|\le\epsilon$
for large $T$. Keeping two factors for absolute convergence gives
\[
 \begin{aligned}
 &\sum_{\rho\notin\mathcal O}
 |a_\theta(\rho)e^{tz_\rho}I_b(z_\rho)F(rz_\rho)^N|\\
 &\quad\le b\exp\!\big(T'(d_{z_0}(t/T')-\eta)\big)
          \sum_\rho |a_\theta(\rho)|\,|F(rz_\rho)|^2\\
 &\quad\ll A_T(s)e^{-\eta T}.
 \end{aligned}
\]
Indeed, by \eqref{nf:unitcount} and rapid decay,
\[
 \sum_\rho |a_\theta(\rho)|\,|F(rz_\rho)|^2
 \ll_{K,h,r}\sum_{k\ge0}\frac{\log(2+k)}{(1+k)^2}<\infty .
\]
The comparison is uniform in $\theta,s$ since
\[
 \exp\!\big(T'd_{z_0}(t/T')\big)
 =\frac{A_T(s)}{|I_b(z_0)|\,|F(rz_0)|^2},\qquad
 2/c\le T-T'<3/c .
\]

\proofstep{Choice of the Frobenius element}
Write $R_T=\min(\xi\log m,\epsilon T/2)$. We choose one
$\theta$ independent of $X$ and closed intervals in
$[-R_T,R_T]$ for $\log s$.

\emph{Nonreal pair.}
Let $\gamma=\Im\rho_0>0$. Take $\theta=1$ and put
\[
 \phi_T=\arg\!\left(-e^{iT\gamma}I_b(z_0)F(rz_0)^N\right).
\]
The two terms in Lemma~\ref{ef}, including their minus sign, give
\[
 -2a_1(\rho_0)\Re\!\left(e^{tz_0}I_b(z_0)F(rz_0)^N\right)
 =2a_1(\rho_0)A_T(s)\cos(\phi_T-\gamma\log s).
\]
For $j\in\Z$ retain the intervals
\[
 \frac{\phi_T+2\pi j}{\gamma}
 +\left[-\frac{\pi}{3\gamma},\frac{\pi}{3\gamma}\right]
 \subset[-R_T,R_T].
\]
On these intervals the cosine is at least $1/2$. Their length is
$\ell_0=2\pi/(3\gamma)$ and their number is
$\gamma R_T/\pi+O(1)$ uniformly in $\phi_T$.
The contribution is at least $c_*A_T(s)$ with
$c_*=a_1(\rho_0)=\ord_{\rho_0}\zeta_K/d>0$.

\emph{Real zero.}
Let $\rho_0=\beta\in(1/2,1)$, so $z_0=\beta-1$. Since
\[
 (1-2^{1-\beta})\zeta_\Q(\beta)
 =\sum_{k\ge1}\big((2k-1)^{-\beta}-(2k)^{-\beta}\big)>0 ,
\]
we have $\sum_{\theta\in G}a_\theta(\beta)=0$ but
$a_1(\beta)=\ord_\beta\zeta_K/d>0$. This excludes $d=1$.
The coefficients are real, so choose $\theta\ne1$ with
\[
 a_\theta(\beta)\le-\frac{\ord_\beta\zeta_K}{d(d-1)}<0 .
\]
Both $I_b(z_0)$ and $F(rz_0)$ are positive. The contribution is
\[
 -a_\theta(\beta)e^{t(\beta-1)}I_b(\beta-1)F(r(\beta-1))^N
 =c_*A_T(s),\qquad c_*=-a_\theta(\beta)>0 .
\]
Retain $[2j,2j+1]\subset[-R_T,R_T]$ for $j\in\Z$, so $\ell_0=1$.

In both cases let $\mathcal H$ be the set of dilations with
$\log s$ in the retained intervals. Their number is
$\asymp R_T\asymp\log m$. With $\ell_0$ as above and $C_L=2(b+1)$,
fix $B_0,C_{\rm add},X_0$ from Lemma~\ref{bound}. All these constants
are independent of $X$. Put $E=X^{-1/2+7\delta}$. Uniformly on
$\mathcal H$,
\[
 \frac{A_T(s)}E\gg X^{3\delta},\qquad
 \frac{U^{-1/2}}E\le X^{-7\delta+a\xi}=o(1).
\]
Hence Lemma~\ref{ef} gives
\[
 \begin{aligned}
 \sum_p W_p(\theta)D_p\log p\,w(\log p+\log s-T)-b/d
 &\ge (c_*-O(e^{-\eta T}))A_T(s)-O(U^{-1/2})\\
 &\ge E .
 \end{aligned}
\]

\proofstep{One domain for all dilations}
Apply the construction of Section~\ref{sec:bands} with
$a_p=W_p(\theta)D_p\log p$. Put $J=\lceil bm^2\rceil$, $\ell=b/J$ and
$\tau=m^{-12}$. For $0\le j<J$ choose all $2J$ variables
$c_j,k_j$ independently with distributions
\[
 c_j-j\ell\sim\operatorname{Unif}[-\ell/10,\ell/10],\qquad
 \Prob(k_j=k)=w((j+1/2)\ell+kb)\quad(k\in\Z).
\]
The second distribution has finite support and total mass one by
periodization. Extend $c_{j+J}=c_j+b$ and set
\[
 \mathscr D_i=\bigcup_{j=0}^{J-1}
 [c_j+k_jb+i\tau,c_{j+1}+k_jb-i\tau]\qquad(i=0,1,2).
\]
Set $\log L=\mathscr D_0$, $\log L^\circ=\mathscr D_1$.
For large $X$,
\[
 c_J=c_0+b,\qquad 4\tau<4\ell/5\le c_{j+1}-c_j\le6\ell/5 .
\]
The intervals of $\mathscr D_0$ therefore partition $\R/b\Z$
up to endpoints. Each lies within $3\ell/5$ of its chosen point
$(j+1/2)\ell+k_jb\in\supp w$ almost surely. Thus
\[
 \begin{aligned}
 L^\circ\subset L&\subset[m^{-\xi},m^\xi],&
 b-|L^\circ|_{\log}&=2J\tau\le m^{-3},\\
 \#\pi_0(L)+\#\pi_0(L^\circ)&\le 2J\le C_Lm^2,&
 \operatorname{dist}(L^\circ,\R\setminus L)&\ge m^{-\xi}\tau/2\ge m^{-16}.
 \end{aligned}
\]

For fixed $s\in\mathcal H$, condition on the endpoints $c_j$. Write
\[
 y=\log p+\log s-T\in[c_j+kb,c_{j+1}+kb),\quad
 0\le j<J,\quad k\in\Z .
\]
The pair $(j,k)$ is unique and $|y-(j+1/2)\ell-kb|\le3\ell/5$.
If $\min_i\operatorname{dist}(y-c_i,b\Z)>2\tau$, then
\[
 \Prob(y\in\mathscr D_2\mid c_0,\ldots,c_{J-1})
 =w((j+1/2)\ell+kb).
\]
At most one $0\le i<J$ satisfies
$\operatorname{dist}(y-i\ell,b\Z)\le\ell/10+2\tau$.
The density of $c_i$ on its interval is $5/\ell$, so
\[
 \Prob\!\left(\min_{0\le i<J}\operatorname{dist}(y-c_i,b\Z)
 \le2\tau\right)\le20\tau/\ell .
\]
Averaging gives
\[
 \E\one_{\mathscr D_2}(y)\ge
 w(y)-\tfrac35\ell\|h_r'\|_1-O(\tau/\ell),
 \qquad \|w'\|_\infty\le\|h_r'\|_1 .
\]
Only $U\le p\le Xm^{2\xi}$ can contribute, by the range of
$s$ and the translated intervals. Dyadic summation as in Lemma~\ref{ef}
gives $\sum_{U\le p\le Xm^{2\xi}}a_p\ll\log X$. Hence
\[
 \E\sum_p a_p\one_{\mathscr D_2}(\log p+\log s-T)
 \ge b/d+E-O((\ell+\tau/\ell)\log X).
\]
Here
\[
 \ell\asymp m^{-2},\qquad \tau/\ell\ll m^{-10},\qquad
 \frac{(\ell+\tau/\ell)\log X}{E}\ll_q X^{-1/2-5\delta}\log X=o(1).
\]
In this finite range define
\[
 A_j=\sum_{\substack{U\le p\le Xm^{2\xi}\\
 \operatorname{dist}(\log p+\log s-T-j\ell,b\Z)\le2\ell}} a_p .
\]
Varying $k_j$ affects only the $j$th interval, and varying $c_j$
affects at most the two adjacent intervals, cyclically for $j=0$.
Their projections modulo $b$ lie within $2\ell$ of $j\ell$.
Thus each change alters the sum by at most $A_j$. Every prime in
the indicated range occurs in at least one and at most five $A_j$.

For fixed $j$ the distance condition cuts out $O_b(\log X)$
intervals in $[U,Xm^{2\xi}]$. Each has logarithmic length at most
$4\ell$. If its left endpoint is $P$, its contribution is
\[
 \ll(P\ell+1)\frac{\log X}{P}\le(\ell+U^{-1})\log X .
\]
Since $m^2/U\le X^{-2\delta+2a\xi}=o(1)$,
\[
 \sum_j A_j\ll\log X,\qquad
 \max_j A_j\ll (\ell+U^{-1})\log^2 X\ll m^{-2}\log^2 X,
 \qquad
 \sum_j 2A_j^2\ll m^{-2}\log^3 X.
\]

Put $Z=\sum_p a_p\one_{\mathscr D_2}(\log p+\log s-T)$.
For large $X$ we have $\E Z\ge b/d+3E/4>0$, so
$\sum_j A_j^2>0$. The bounded differences
inequality \cite{McD}, with the same bound $A_j$ for each of
$c_j,k_j$, gives
\[
 \Prob(Z-\E Z\le-u)\le\exp\!\left(-\frac{2u^2}{\sum_j 2A_j^2}\right)
 \qquad(u>0).
\]
Thus $\Prob(Z<b/d+E/2)$ is at most
\[
 \exp\!\left(-\frac{2(E/4)^2}{\sum_j 2A_j^2}\right)
 \le\exp\!\left(-\kappa X^{12\delta}/\log^3 X\right),
 \qquad m^2E^2\ge q^{-2}X^{12\delta},
\]
where $\kappa>0$ is independent of $s,X$.
For a maximal $\tau/2$-separated set $S\subset\log\mathcal H$,
\[
 \#S\le1+4\xi\tau^{-1}\log m,\qquad
 \#S\exp\!\left(-\kappa X^{12\delta}/\log^3 X\right)=o(1).
\]
By the union bound, one choice of intervals gives
$Z\ge b/d+E/2$ for every $s$ with $\log s\in S$. Now
\[
 \log\mathcal H\subset S+[-\tau/2,\tau/2],\qquad
 \mathscr D_2+[-\tau/2,\tau/2]\subset\mathscr D_1,
\]
so each prime counted at a point of $S$ with $\mathscr D_2$ is
still counted within distance $\tau/2$ with $\mathscr D_1$.
Since $a_p\ge0$, the same domain satisfies
\[
 m\inf_{s\in\mathcal H}\sum_{sp/X\in L^\circ}a_p
 \ge mb/d+mE/2\ge mb/d+X^{6\delta}/(2q).
\]
For large $X$, $X^{6\delta}/(2q)>C_{\rm add}$ and $\mathcal H$ contains
at least $B_0$ disjoint intervals of logarithmic length $\ell_0$. This contradicts
Lemma~\ref{bound} for the selected $\theta$.

This proves the assertion for Galois fields. For an arbitrary
number field $E$, apply \eqref{nf:descent} to its Galois closure.
\end{proof}

\section{Finite-order Hecke characters and the trace comparison}
\label{finite:comparison}

\sectionopening{In this section, we deduce the finite-order
case of Theorem~\ref{nf:main} from the Dedekind case by
\eqref{finite:abelian}. We then average the prime sums of
Lemma~\ref{ef} and extend the trace calculations of
Sections~\ref{sec:trace} and~\ref{sec:local} to number fields.}

\begin{proof}[Proof of Theorem~\ref{nf:main} for finite-order characters]
For $\chi$ of finite order on $C_B$, take the finite abelian
extension $E/B$ corresponding to $\ker\chi$. By
\eqref{finite:abelian} we have for $0<\Re\rho<1$
\[
 0\le \ord_\rho L_B(\cdot,\chi)
    \le \sum_{\psi\in\widehat{\operatorname{Gal}(E/B)}}
                       \ord_\rho L_B(\cdot,\psi)
    =\ord_\rho\zeta_E .
\]
By the Dedekind case of Theorem~\ref{nf:main}, the last order
vanishes if $\Re\rho\ne1/2$.
This is the finite-order deduction of
\cite[Corollary 21.9]{LiuCov}. Deleting Euler factors can add
zeros only on $\Re s=0$.
\end{proof}

\subsection{A common dilation average for finite-order characters}\label{finite:bands}

\sectionopening{In this subsection, we apply Lemma~\ref{ef} of
Section~\ref{sec:nf-detection} to the character induced from a class field.
Following \cite[\S3.5]{E}, we average the prime sums for $1$ and $\chi$
over the same dilations to estimate their difference.}

Let $F$ be a number field of degree $n$ and $\chi$ a finite-order
character of $C_F$. Write $\epsilon_\eta=\one_{\eta=1}$ for any
character $\eta$ of $C_F$. Fix a finite set $\Sigma$
of rational primes containing those ramified in $F$ and those below
the conductor of $\chi$. For $p\notin\Sigma$ put
\[
 P_\eta(p)=\sum_{\substack{\mathfrak p\mid p\\\N\mathfrak p=p}}
                   \eta(\mathfrak p)\quad(\eta=1,\chi),\qquad
 A_\chi(p)=\frac{P_1(p)-\Re P_\chi(p)}{2n}.
\]
All three weights vanish by convention on $\Sigma$. Since $P_1$
counts degree-one primes outside $\Sigma$,
\[
 |P_\chi(p)|\le P_1(p),\qquad 0\le A_\chi(p)\le P_1(p)/n\le1 .
\]
Write
\[
 S_C(v)=\sum_{e^vp/X\in L^\circ} C(p)D_p\log p,\qquad
 b^\circ=|L^\circ|_{\log},\qquad U=Xm^{-2\xi}.
\]

\begin{theorem}\label{finite:average}
Assume the Dedekind case of Theorem~\ref{nf:main}.
Fix a prime $q\ge1000$, $0<\delta<10^{-3}$ and $\ell_0>0$.
Use $b,a,\xi,T,m,D_p$ of Section~\ref{nf:arithmetic}, without
any splitting condition on $q$. Take
\[
 \psi_0\in C_c^\infty((0,\ell_0)),\qquad
 \psi_0\ge0,\qquad \int_\R\psi_0=1 .
\]
For any interval $I\subset[-\xi\log m,\xi\log m]$ of length $\ell_0$
put $\psi(v)=\psi_0(v-\inf I)$. Uniformly in $I$ and measurable
$L^\circ\subset[m^{-\xi},m^\xi]$ with $b^\circ\le b$, as $X\to\infty$,
\[
 \int_I\psi(v)S_{P_\eta}(v)\,dv
 =\epsilon_\eta b^\circ+
 O_{F,\chi}\bigl(b^\circ\mathcal N(\psi_0)U^{-1/2}\bigr)
 \qquad(\eta=1,\chi).
\]
Here $\mathcal N$ is as in Lemma~\ref{ef}. In particular, with
$\mathcal E_X=b^\circ\mathcal N(\psi_0)X^{-\delta+a\xi}$,
\[
 \begin{aligned}
 m\inf_{v\in I} S_{P_1/n}(v)&\le mb^\circ/n+O_{F,\chi}(\mathcal E_X),\\
 m\inf_{v\in I} S_{A_\chi}(v)&\le
 (1-\epsilon_\chi)mb^\circ/(2n)+O_{F,\chi}(\mathcal E_X).
 \end{aligned}
\]
For the fixed data $\mathcal E_X=o(1)$ uniformly in $I,L^\circ$.
\end{theorem}

\begin{proof}
\proofstep{The induced characters}
Let $E/F$ correspond to $\ker\chi$ by reciprocity and let $K/\Q$
be its Galois closure. Put
\[
 G=\operatorname{Gal}(K/\Q),\qquad d=|G|,\qquad
 J=\operatorname{Gal}(K/F),\qquad [G:J]=n.
\]
Regard $1,\chi$ as characters of $J$ via $J\to\operatorname{Gal}(E/F)$.
For $\eta=1,\chi$ put
\[
 C_\eta(g)=(\operatorname{Ind}_J^G\eta)(g)
 =\sum_{xJ:\,gxJ=xJ}\eta(x^{-1}gx).
\]
For $p\notin\Sigma$ unramified in $K$, fix $w\mid p$ in $K$
and $g=\Frob_w$. As in Section~\ref{sec:nf-logder}, the fixed cosets
correspond bijectively to the degree-one primes of $F$ above $p$.
With arithmetic Frobenius,
\[
 \mathfrak p=(x^{-1}w)\cap\mathcal O_F,\qquad
 \eta(\mathfrak p)=\eta(x^{-1}gx),\qquad
 P_\eta(p)=C_\eta(g)=\sum_{\theta\in G} C_\eta(\theta)W_p(\theta).
\]
Summing first over $g\in xJx^{-1}$ for each coset gives
\[
 \frac1d\sum_{\theta\in G}C_\eta(\theta)
 =\frac1{|J|}\sum_{h\in J}\eta(h)=\epsilon_\eta,\qquad
 \sum_{\theta\in G}|C_\eta(\theta)|\le\sum_{\theta\in G}C_1(\theta)=d .
\]

\proofstep{The common average}
Put $B=\log L^\circ$ and
\[
 g_0(y)=\int_I\psi(v)\one_B(y+v)\,dv=\int_B\psi(t-y)\,dt .
\]
Thus $g_0\in C_c^\infty(\R)$ and
\[
 \begin{aligned}
 \supp g_0&\subset[-2\xi\log m,2\xi\log m],&
 \int_\R g_0&=b^\circ,\\
 g_0^{(j)}(y)&=(-1)^j\int_B\psi^{(j)}(t-y)\,dt,&
 \|g_0^{(j)}\|_1&\le b^\circ\|\psi_0^{(j)}\|_1 .
 \end{aligned}
\]
In particular $\|g_0\|_\infty\le b^\circ\|\psi_0\|_\infty$ and
$\mathcal N(g_0)\le b^\circ\mathcal N(\psi_0)$, even if $b^\circ=0$.

For $v\in I$,
\[
 e^vp/X\in L^\circ\ \Longrightarrow\quad
 X^{1-2a\xi}\le U\le p\le Xm^{2\xi}.
\]
For large $X$ these primes lie outside $\Sigma$ and are unramified
in $K$. Interchanging the finite sum and the integral gives
\[
 \int_I\psi(v)S_{P_\eta}(v)\,dv
 =\sum_{\theta\in G} C_\eta(\theta)
   \sum_p W_p(\theta)D_p\log p\,g_0(\log p-T).
\]
Apply Lemma~\ref{ef} with $t=T$, $w=g_0$, since
$T+\supp g_0\subset[\log U,\infty)$. The main term after summing
over $\theta$ is $\epsilon_\eta b^\circ$.

By the Dedekind case for $K$, $z_\rho=-1/2+i\Im\rho$.
Two integrations by parts and the order bound of
Section~\ref{sec:nf-logder} give
\[
 \left|e^{Tz_\rho}\widehat g_0(z_\rho)\right|
 \le\frac{b^\circ\|\psi_0''\|_1 U^{-1/2}}{1/4+(\Im\rho)^2},
 \qquad
 \sum_{\theta\in G}|C_\eta(\theta)a_\theta(\rho)|
 \le\ord_\rho\zeta_K .
\]
Since $\sum_\rho\ord_\rho\zeta_K/(1+|\Im\rho|)^2\ll_K1$,
the zero sum and the error in Lemma~\ref{ef} together contribute
$O_{F,\chi}(b^\circ\mathcal N(\psi_0)U^{-1/2})$.

\proofstep{The two infima}
Writing $\langle S\rangle=\int_I\psi(v)S(v)\,dv$, we have
\[
 \inf_I S_{P_1/n}\le\frac{\langle S_{P_1}\rangle}{n},\qquad
 \inf_I S_{A_\chi}\le
 \frac{\langle S_{P_1}\rangle-\Re\langle S_{P_\chi}\rangle}{2n}.
\]
Thus the subtraction precedes the infimum. Finally,
\[
 mU^{-1/2}=m^{1+\xi}X^{-1/2}
 \le X^{-\delta+a\xi}\le X^{-1999\delta/2000}.
\]
\end{proof}

The two bounds use the same interval and density. The minimizing
dilations may differ. For $\chi=1$, $A_1=0$ identically.
If $b^\circ=0$, both nonnegative sums have zero average and
hence zero infimum. Section~\ref{sec:nf-detection} proves the
Dedekind case of Theorem~\ref{nf:main} using \eqref{ineq} for one
Frobenius class at a time. Theorem~\ref{finite:average} is a
consequence of that case.

\subsection{The normalized trace formula on finite-order components}\label{finite:scalar}

\sectionopening{In this subsection, we compute the local
integrals with the Haar measures of \cite[Appendix A.3]{Masullo}.
We first prove \eqref{finite:identity} independently of
Theorem~\ref{nf:main}. Section~\ref{finite:projector} identifies
the strip sum with the projected trace.}

For the idèle norms in the rest of this section we use the
local module. If $\|\cdot\|_v$ denotes the absolute value of
Section~\ref{ss:norms} and $v\mid v_0$ over $\Q$, then
\[
 |x|_v=\|x\|_v^{[F_v:\Q_{v_0}]},\qquad
 |\varpi_v|_v=q_v^{-1}\quad(v\nmid\infty),\qquad
 q_v=\N v .
\]

Write $g=k\tau(e^u)$, $k\in C_F^1$, with $\tau$ a continuous
multiplicative section of the norm, and give $C_F^1$ Haar probability
$dk$. Such a section is obtained using the positive reals at one
archimedean place, with the square root at a complex place.
In the notation of \cite[Remark 9.2.0.1, Definition A.3.2.1 and (A.3.2.1)]{Masullo},
\[
 d\bar\mu=V_F\,dk\,du,\qquad
 V_F=\bar\mu_1(C_F^1)=
 \frac{2^{r_1}(2\pi)^{r_2}h_FR_F}{\sqrt{|d_F|}\,w_F},\qquad
 M^0(\phi)(c)=V_F^{-1}\int_{C_F}\phi(g)c(g)\,d\bar\mu(g).
\]

Here $h_F,R_F,d_F,w_F$ denote the class number, regulator,
discriminant and number of roots of unity. For finite-order $\chi$ put
\[
 \phi(g)=\overline{\chi(g)} f(u),\quad
 f\in C_c^\infty(\R),\quad f(0)=0.
\]
We allow both signs of $u$ in $m_f$ and $\Delta_{\alpha,L}$.
Since $\chi\circ\tau=1$, for every character $\eta$ of $C_F^1$
extended trivially over $\tau$,
\[
 M^0(\phi)(\eta|\cdot|^z)
 =m_f(z)\int_{C_F^1}\eta(k)\overline{\chi(k)}\,dk
 =\one_{\eta=\chi|_{C_F^1}}m_f(z).
\]

At complex places $|x|_v=|x|_{\rm usual}^2$, as in
\cite[(12.4.1.26)]{Masullo}. Define the orbital sum by ordinary integrals
\[
 W_\chi(f)=\sum_v c_v\int_{F_v^\times}
 \frac{|x|_v^{1/2}\overline{\chi_v(x)}f(\log|x|_v)}
 {|1-x|_v}\,d\mu_v(x),\qquad
 c_v=\begin{cases}
 1/2&v\text{ real},\\
 1/(2\pi)&v\text{ complex},\\
 \log q_v/\mu_v(\mathcal O_v^\times)&v\text{ finite}.
 \end{cases}
\]
Here $\mu_v$ is the local
multiplicative measure of \cite[Definition A.3.2.2]{Masullo}.
The factors $c_v$ give the canonical measures
\cite[(B.4.4.3)--(B.4.4.4)]{Masullo}.
Let $\lambda_\rho=\rho-1/2$, $n_\rho=\ord_\rho L_F(\cdot,\chi)$,
and put
\[
 R_\chi(f)=\epsilon_\chi(m_f(1/2)+m_f(-1/2)),\qquad
 G_{\alpha,\chi}(f)=-\sum_{|\Re\lambda_\rho|<\alpha}
 n_\rho m_f(\lambda_\rho).
\]
All zero sums here run over the distinct open-strip zeros.

\begin{theorem}\label{finite:trace}
For $0<\alpha<1/2$ with no boundary zeros one has
\begin{equation}\label{finite:identity}
 W_\chi(f)=R_\chi(f)+G_{\alpha,\chi}(f)
             -\Delta_{\alpha,L_F(\cdot,\chi)}(f).
\end{equation}
In particular, by Theorem~\ref{nf:main},
\[
 W_\chi(f)=R_\chi(f)+G_{\alpha,\chi}(f)\qquad(0<\alpha<1/2).
\]
The formula extends by linearity to finite sums of these components.
\end{theorem}

For $F=\Q$ and $\chi=1$ we have $V_\Q=1$ and $W_1(f)=W_{\rm rad}(f)$.
For admissible $\alpha$, \eqref{finite:identity} then recovers
\eqref{eq:correct} on positive log support and the limiting identity
of Corollary~\ref{cor:analytic} on two-sided tests.

\begin{proof}
At a finite place, $f(0)=0$ removes the unit shell. For
$x=\varpi_v^{\pm j}y$ with $j>0$, $y\in\mathcal O_v^\times$,
the orbital density is $q_v^{-j/2}$. The unit average kills
ramified characters. With $\chi(v)=\chi_v(\varpi_v)$ at unramified
places this gives
\[
 W_{\chi,\mathrm{fin}}(f)=
 \sum_{v\nmid\infty,\ \chi_v\ {\rm unramified}}\log q_v
 \sum_{j\ge1}q_v^{-j/2}
 \left(\chi(v)^jf(j\log q_v)+
              \overline{\chi(v)}^{\,j} f(-j\log q_v)\right).
\]
Indeed, for $x=\varpi_v^{-j}y$ at an unramified place,
\[
 \log|x|_v=j\log q_v,\qquad
 \overline{\chi_v(x)}=\chi(v)^j,\qquad
 L_v(s,\chi)=(1-\chi(v)q_v^{-s})^{-1}
\]
as in \cite[(3.2.1.1)]{Masullo}. Compact support makes the sum finite.

At a real place let $\chi_v=\operatorname{sgn}^{a_v}$,
$a_v\in\{0,1\}$. At a complex place $\chi_v=1$. For $u>0$ set
\[
 K_v(u)=
 \begin{cases}
 e^{-(1/2+a_v)u}/(1-e^{-2u})&v\text{ real},\\
 e^{-u/2}/(1-e^{-u})&v\text{ complex}.
 \end{cases}
 \qquad
 W_{\chi,\infty}(f)=
 \sum_{v\mid\infty}\int_0^\infty K_v(u)(f(u)+f(-u))\,du.
\]
Indeed at $x=\pm r$ the two denominators give
$\tfrac12(|1-r|^{-1}+(-1)^{a_v}(1+r)^{-1})$ before multiplying
by $r^{1/2}$. At $x=re^{i\theta}$ use
\[
 d\mu_v=2\,dr\,d\theta/r,\qquad \log|x|_v=2\log r,\qquad
 \frac1{2\pi}\int_0^{2\pi}\frac{d\theta}{|1-re^{i\theta}|^2}
    =\frac1{|1-r^2|}\quad(r\ne1).
\]
The local integrals converge absolutely because $f(u)=O(|u|)$ at zero.

For the completion defined before \eqref{finite:abelian}, put
\[
 \Lambda_\chi(s)=\Lambda_F(s,\chi),\qquad
 D_\chi(z)=(\Lambda_\chi'/\Lambda_\chi)(1/2+z).
\]
The functional equation gives $D_\chi(-z)=-D_{\bar\chi}(z)$.
Our $\Gamma_\C(s)$ is twice the factor in
\cite[(B.1.1.8)]{Masullo} for the trivial complex character.
The constant disappears upon logarithmic differentiation.

To choose the same horizontal edges for both characters, realize $\chi$ and $\bar\chi$ over
an abelian extension $E/F$ and take its Galois closure $K/\Q$.
For $J=\operatorname{Gal}(K/E)$, \eqref{finite:abelian} and
the order formula \eqref{nf:descent} for $\zeta_{K^J}$ give
in the open strip
\[
 n_\rho\le\ord_\rho\zeta_E
   \le \sum_{\theta\in G} c_J(\theta)|a_\theta(\rho)|
   \le \ord_\rho\zeta_K,\qquad
 \sum_{\theta\in G} c_J(\theta)=d
\]
by transitivity. The same holds for $\bar\chi$.

At $s=1$ the trivial factor accounts for the simple pole of $\zeta_E$.
At other points of $\Re s=1$, nonvanishing of $\zeta_E$ implies
that of every factor. Reflection gives the assertion at
$\Re s=0$ for the completions, with the trivial pole at zero.

For $\eta=\chi,\bar\chi$, apply the logarithmic derivative argument
in the proof of Lemma~\ref{ef} to the entire function of order at most one
$[s(s-1)]^{\epsilon_\eta}\Lambda_\eta(s)$. At the common heights
$\pm R$ chosen there for $\zeta_K$, for $1/2<\sigma<1$,
\[
 \max_{|x|\le\sigma}|D_\eta(x\pm iR)|\ll_{F,\chi}\log^2 R,\qquad
 \max_{|x|\le\sigma}|m_f(x\pm iR)|\ll_{f,A} R^{-A}\quad(A>0).
\]
Shifting to $-\sigma$ and substituting $z\mapsto-z$ on the left edge gives
\[
 \sum_\rho n_\rho m_f(\lambda_\rho)-R_\chi(f)
 =\int_{(\sigma)}
 \bigl(m_f(z)D_\chi(z)+m_f(-z)D_{\bar\chi}(z)\bigr)
 \frac{dz}{2\pi i}.
\]

For $u=j\log q_v>0$, inversion gives
\[
 \int_{(\sigma)}m_f(\pm z)e^{-uz}\frac{dz}{2\pi i}=f(\pm u).
\]
Thus the two absolutely convergent Euler series contribute
$-W_{\chi,\mathrm{fin}}(f)$.
The conductor contributes $(\log Q_\chi)f(0)=0$.

All other constant terms also vanish. In the digamma
series the nonconstant terms have the form $-1/(z+c)$ with
$c=1/2+a_v+2j$ or $1/2+j$, $j\ge0$. For either sign,
\[
 \int_{(\sigma)}\frac{m_f(\pm z)}{z+c}\frac{dz}{2\pi i}
       =\int_0^\infty e^{-cu} f(\pm u)\,du .
\]
Indeed insert the Laplace integral before inversion. The partial
sums with the digamma subtraction constants are
$O_\sigma(\log(2+|\Im z|))$, by splitting at $j=1+|\Im z|$
and summing $O((1+|\Im z|)/j^2)$ beyond it. Rapid decay permits
passage to the limit. The resulting real integrals sum absolutely
and yield $-W_{\chi,\infty}(f)$. Thus for every such test,
\begin{equation}\label{finite:fullscalar}
 W_\chi(f)=R_\chi(f)-\sum_\rho n_\rho m_f(\lambda_\rho).
\end{equation}
Splitting the sum at $|\Re\lambda_\rho|=\alpha$ gives
\eqref{finite:identity}. Only the removal of $\Delta$ uses
Theorem~\ref{nf:main}. Orthogonality gives the assertion for finite sums.
\end{proof}

\paragraph{Comparison with Masullo's measures.}
For $I=[-\alpha,\alpha]$ as on p.~520 of \cite{Masullo},
the Mellin transform printed below (12.5.1.3) on p.~519 satisfies
\[
 M(\phi)(\chi|\cdot|^z)=V_F M^0(\phi)(\chi|\cdot|^z)=V_F m_f(z).
\]
Hence the right side of (12.5.1.3) is $V_F(R_\chi(f)+G_{\alpha,\chi}(f))$.
The global terms in \cite[(B.4.4.16)]{Masullo} include the divisor $V_F$.

Let $I_v$ be the ordinary integral in $W_\chi$ before multiplication
by $c_v$. We read $|1-g_v|$ at infinity as the local module.
The primes in \cite[(12.5.1.1)--(12.5.1.2)]{Masullo} have no
character subscript. We use the explicit subscripts of
\cite[(12.4.1.25)--(12.4.1.27)]{Masullo}. Write $I'_v$ for the
primed integral defined by
\cite[(B.4.4.1)--(B.4.4.2)]{Masullo}, taken literally as a Fourier
pairing. Put
\[
 b_v(x)=\overline{\chi_v(x)}f(\log|x|_v),\qquad
 h(y)=b_v(1+y)|1+y|_v^{-1/2}.
\]
Extend $h$ by zero near $-1$. It is Schwartz--Bruhat
with $h(0)=0$. With $d\nu_v$ self-dual for the trace character,
\[
 I'_v=
 \begin{cases}
 -\langle\widehat{\log|\cdot|_v},h\rangle&v\mid\infty,\\
 -\mu_v(\mathcal O_v^\times)
      \langle\widehat{\log|\cdot|_v/\log q_v},h\rangle&v\nmid\infty.
 \end{cases}
\]
We claim that on these tests
\begin{equation}\label{audit:prime}
 I'_v=I_v/M_v\quad(v\mid\infty),\qquad
 M_{\R}=2,\quad M_{\C}=2\pi,\qquad
 I'_v=I_v\quad(v\nmid\infty).
\end{equation}

Masullo flags the factors $2$ and $2\pi$ for verification
\cite[p.~619, n.~16]{Masullo}. For $v\mid\infty$ write
$d=[F_v:\R]$, $r$ for ordinary
Euclidean radius and $dx$ for Lebesgue measure on $\R^d$. Then
$|x|_v=r^d$, $d\nu_v=d^{d/2}dx$ and $d\mu_v=d\nu_v/|x|_v$.
For the trace pairing of \cite[Definition A.3.1.2 and Example A.3.1.5]{Masullo},
\[
 \widehat{e^{-\pi dt r^2}}(y)=t^{-d/2}e^{-\pi d|y|_{\rm usual}^2/t},
 \qquad
 \log|x|_v=\frac d2\int_0^\infty
       (e^{-\pi dt}-e^{-\pi dt r^2})\,\frac{dt}{t}.
\]

Pair with $\widehat h$. The constant integrates to zero since
$h(0)=0$. The difference before transformation has integrable
absolute value against $|\widehat h|\,d\nu_v\,dt/t$ by the
logarithm identity. After transformation $h(y)=O(|y|_{\rm usual})$
gives absolute integrability. Thus
\[
 I'_v=\frac{d\Gamma(d/2)}{2(\pi d)^{d/2}}
        \int h(y)\frac{d\nu_v(y)}{|y|_v}
     =\frac{I_v}{M_v}
\]
by $x=1+y$. This verifies the factor away from the singularity
without using any assertion about the terms proportional to $h(0)$.
In particular the off-origin densities in
\cite[(B.4.3.13)--(B.4.3.14)]{Masullo} require the factor $M_v^{-1}$.

For a finite $v$ write $\mathfrak p$ for its maximal ideal,
$q=q_v$, $\mathfrak p^D$ for the different and
$c=\nu_v(\mathcal O_v)=\mu_v(\mathcal O_v^\times)=q^{-D/2}$.
The negative of the function inside the second Fourier transform
is $\ord_v$. Expand it as
$\sum_{k\in\Z}(\one_{\mathfrak p^k}(x)-\one_{k\le0})$.
The constant terms pair to zero. The ball transforms are
$cq^{-k}\one_{\mathfrak p^{-D-k}}$, and for $y\ne0$ their sum is
\[
 \sum_{k\ge-D-\ord_v(y)} c q^{-k}
       =\frac{1}{c(1-q^{-1})|y|_v}.
\]
The expansion is integrable against $|\widehat h|$ after the
indicated subtractions, and $h$ vanishes near zero. By
\cite[(A.3.2.2)--(A.3.2.3)]{Masullo},
\[
 c\langle\widehat{\ord_v},h\rangle
 =\int_{F_v^\times}h(y)\frac{d\nu_v(y)}{(1-q^{-1})|y|_v}
 =\int_{F_v^\times} h(y)\,d\mu_v(y)=I_v ,
\]
in agreement with \cite[(B.4.4.5)]{Masullo}.

Inversion preserves $d\mu_v$ and
$|x|_v^{1/2}/|1-x|_v=|x^{-1}|_v^{1/2}/|1-x^{-1}|_v$.
Thus replacing $\phi(x^{-1})$ by $\phi(x)$ in
\cite[(12.4.1.25)--(12.4.1.27)]{Masullo} preserves these integrals.
By \eqref{audit:prime},
\[
 W_\chi(f)=\sum_v c_v I_v
 =\sum_{v\mid\infty} I'_v+\sum_{v\nmid\infty}c_v I'_v .
\]
With the Fourier definition, the extra $1/M_v$ outside the
archimedean primes in \cite[(B.4.4.16)]{Masullo} would therefore
divide the archimedean terms twice.
In particular the real factor $1/2$ agrees with the direct
Fourier calculation in Proposition~\ref{prop:local}. The convention matters even
when $V_F=1$.

Both corollaries use admissible tests for
\cite[Theorem 12.5.1.1, pp.~519--520]{Masullo}. Indeed, for
$f\in C_c^\infty((0,\infty))$ and $T\ge0$ put
\[
 f_T(u)=f(u-T),\qquad \phi_T(g)=f_T(\log|g|).
\]
Since $C_F^1$ is compact, $\phi_T\in\mathcal D(C_F)$ and
$\phi_T|_{C_F^1}=0$.

\begin{corollary}\label{audit:real}
Over $\Q$ the literal Fourier definition of the prime together
with the additional real prefactor in \cite[(12.5.1.1)]{Masullo} cannot
give the stated identity for all radial tests at any fixed
$0<\alpha<1/2$.
\end{corollary}
\begin{proof}
For $\chi=1$ the resulting left side is
$W_1(f)-W_{1,\infty}(f)/2$. If the identity held, the full
formula \eqref{finite:fullscalar} would give
\[
 \sum_{|\Re\lambda_\rho|\ge\alpha}n_\rho m_f(\lambda_\rho)
            =-W_{1,\infty}(f)/2.
\]
The weak inequality includes zeros on the boundary of the open
strip. Replace $f$ by $f_T$. Then
\[
 m_{f_T}(\lambda_\rho)=e^{T\lambda_\rho}m_f(\lambda_\rho),
 \qquad W_{1,\infty}(f_T)=O_f(e^{-T/2}).
\]
The Laplace transform of the right side is holomorphic for $\Re z>-1/2$.
For $\Re z>1/2$ the transform of the left side is
\[
 \sum_{|\Re\lambda_\rho|\ge\alpha}
       \frac{n_\rho m_f(\lambda_\rho)}{z-\lambda_\rho}.
\]
Rapid decay gives normal convergence away from the poles.
Since $\Re\lambda_\rho>-1/2$, each residue must vanish.
For each omitted zero we can choose a bump with
$m_f(\lambda_\rho)\ne0$, so there are no such zeros. This would force
$W_{1,\infty}(f)=0$ for all such $f$, impossible for a nonzero
nonnegative bump in $(0,\log 2)$.
\end{proof}

\begin{corollary}\label{finite:volume}
With the measure $d\bar\mu$ in the printed Mellin transform,
\cite[(12.5.1.1)--(12.5.1.3)]{Masullo} fails already on the trivial
component of $\Q(i)$ for each fixed $0<\alpha<1/2$.
With that transform the corrected local side is $V_F W_\chi(f)$
when the omitted sum vanishes.
\end{corollary}
\begin{proof}
Take $0\le f\in C_c^\infty((0,\infty))$ nonzero and
$f_T(u)=f(u-T)$. For every open-strip zero,
\[
 e^{-T/2}m_{f_T}(\lambda_\rho)=
       e^{T(\rho-1)}m_f(\lambda_\rho)\longrightarrow0.
\]
The summable majorant $n_\rho|m_f(\lambda_\rho)|$ applies to the
full sum and every subsum. By \eqref{finite:fullscalar},
\[
 \begin{aligned}
 \lim_{T\to\infty}e^{-T/2}W_1(f_T)&=m_f(1/2)>0,\\
 \lim_{T\to\infty}e^{-T/2}V_F(R_1(f_T)+G_{\alpha,1}(f_T))
 &=V_Fm_f(1/2).
 \end{aligned}
\]
Since $W_{1,\infty}(f_T)=O_f(e^{-T/2})$, the first limit is unchanged
under either interpretation of the primes. Equality would force
$V_F=1$, whereas $V_{\Q(i)}=2\pi/(2\cdot4)=\pi/4$.
\end{proof}

For $\chi_t=\chi|\cdot|^{it}$ and $\phi_t(g)=\overline{\chi_t(g)}f(u)$,
\[
 M^0(\phi_t)(\chi|\cdot|^z)=m_f(z-it),\qquad
 M^0(\phi_t)(\chi_t|\cdot|^z)=m_f(z).
\]
Since $L_F(s,\chi_t)=L_F(s+it,\chi)$, a zero $\rho$ of $L_F(s,\chi)$
contributes the value $m_f(\lambda_\rho-it)$ in either parametrization.
For $\chi=1$ the completed function has poles at $-it$ and $1-it$.

\subsection{Realization by the global theta projection}\label{finite:projector}

\sectionopening{In this subsection, we realize the sum
$G_{\alpha,\chi}(f)$ of Section~\ref{finite:scalar} as a projected
trace. We extend the argument of Sections~\ref{sec:trace}
and~\ref{sec:chi} to the finite-order components of $C_F$.}

Keep $\chi,\phi,f$ as in Section~\ref{finite:scalar} and fix
$0<\alpha<1/2$. Write $\mathcal Mv(z)=\int_\R v(u)e^{zu}\,du$.
Take $\tau(e^u)$ with every infinite coordinate $e^{u/n}$
and every finite coordinate $1$. Put
\[
 H_j=L^2(\R,e^{2\alpha|u|}(1+u^2)^{j/2}\,du),\qquad j=0,4 .
\]
For a Schwartz--Bruhat function $\Phi$ on $\mathbb A_F$ satisfying
$\Phi(0)=\widehat\Phi(0)=0$ define
\[
 \Theta_\Phi(g)=|g|^{1/2}\sum_{a\in F^\times}\Phi(ag),\qquad
 v_{\Phi,\chi}(u)=\int_{C_F^1}\chi(k)\Theta_\Phi(k\tau(e^u))\,dk .
\]
For Poisson summation take the self-dual measure for
\[
 \psi_F=\psi_\Q\circ\operatorname{Tr}_{F/\Q},\qquad
 \psi_\Q(x)=\exp\!\left(2\pi i\left(x_\infty-\sum_p\{x_p\}_p\right)\right),
\]
where $\{x_p\}_p$ represents $x_p\bmod\Z_p$ in $\Z[1/p]\cap[0,1)$.
The opposite signs make $\psi_\Q$ trivial on $\Q$. Taking both
signs positive in the product of the local characters of
\cite[Examples A.3.1.5--A.3.1.9]{Masullo} would give $e^{4\pi i/3}$
at $1/3$. Changing a local sign preserves its self-dual measure
and the transform of the even logarithm in \eqref{audit:prime}.

Denote the closure
of these coefficients in $H_j$ by $V_{j,\chi}$ and the orthogonal
projection onto $V_{4,\chi}$ by $P_\chi^{\rm geom}$. For an idèle $a$, put
$\Phi_a(x)=|a|^{-1/2}\Phi(a^{-1}x)$. Then
\[
 \Phi_a(0)=\widehat\Phi_a(0)=0,\qquad
 \Theta_{\Phi_a}(g)=\Theta_\Phi(a^{-1}g).
\]
Thus the closed theta space is invariant under $C_F^1$. Its orthogonal
projection onto the $\bar\chi$ component has image
$\bar\chi\otimes V_{4,\chi}$, since character projection is bounded and
\[
 (\Pi_{\bar\chi}\Theta_\Phi)(k\tau(e^u))
 =\bar\chi(k)v_{\Phi,\chi}(u).
\]
Convolution by $\phi$ for $dk\,du$ kills the other
components and acts on this one by $A_f v=f*v$.

The Hilbert weight and projection are as in
\cite[Definitions 9.2.2.9, 10.1.1.1 and 10.4.1.1]{Masullo}, with
$a=1/2$, Sobolev degree four, and interval $[-\alpha,\alpha]$.
Rescaling Haar measure by $V_F^{-1}$ leaves the orthogonal projection
unchanged and scales convolution by $V_F^{-1}$. Let $M_L$ multiply
by a measurable function of $u$ in $[0,1]$, equal to one on $|u|\le L-\delta_L$
and zero on $|u|>L+\delta_L$, where $\delta_L\ge0$ tends to zero.
As in Section~\ref{sec:trace}, for the original cutoffs take
\[
 L=\log\Lambda,\qquad
 \delta_L=-\log(1-\varepsilon/\Lambda)\ll\Lambda^{-2}
 \qquad(0<\varepsilon<\Lambda^{-1}).
\]

\begin{theorem}\label{finite:global}
Suppose that for every open-strip zero
\[
 \big|\,|\Re\lambda_\rho|-\alpha\,\big|
        \ge c_\alpha(1+|\Im\rho|)^{-2},\qquad c_\alpha>0 .
\]
For either $D=P_\chi^{\rm geom} A_f$ or $D=A_f P_\chi^{\rm geom}$,
$M_LD$ is trace class and
\[
 \operatorname{Tr}(M_LD)=G_{\alpha,\chi}(f)
                       +O_{F,\chi,\alpha,f}((1+L)^{-2}).
\]
In particular, by Theorem~\ref{nf:main},
for every $0<\alpha<1/2$,
\[
 \lim_{L\to\infty}\operatorname{Tr}(M_LD)=W_\chi(f)-R_\chi(f).
\]
\end{theorem}

\begin{proof}
\proofstep{The theta coefficients}
We verify the field-dependent steps in the proofs of
Theorems~\ref{thm:main} and~\ref{thm:chiglobal}.
Represent $k$ in a compact subset of the norm-one idèles,
using compactness of the quotient and a finite cover by images of
relatively compact open sets. At the finite places the support
condition puts $a$ in a fixed fractional ideal, uniformly in
these representatives. At infinity its nonzero lattice points
are dilated by $e^{u/n}$ up to bounded invertible maps. Schwartz
decay gives $O_N(e^{-Nu})$ for every $N>0$ as $u\to+\infty$.
Adelic Poisson summation \cite[Theorem 5.7]{TateNotes} gives
\[
 \sum_{a\in F}\Phi(ag)=|g|^{-1}\sum_{a\in F}\widehat\Phi(a/g).
\]
Since $\Phi(0)=\widehat\Phi(0)=0$, we obtain
\[
 \Theta_\Phi(g)=\Theta_{\widehat\Phi}(g^{-1}),\qquad
 v_{\Phi,\chi}(u)=v_{\widehat\Phi,\bar\chi}(-u)
                 \ll_{\Phi,N}e^{-N|u|}\qquad(N>0).
\]
Thus $\mathcal Mv_{\Phi,\chi}$ is entire. Dilation of $\Phi$
preserves the space of coefficients under translation.

For $(T_a v)(u)=v(u-a)$ the $H_4$ weight satisfies
\[
 \frac{w(u+a)}{w(u)}\le4e^{2\alpha|a|}(1+a^2)^2,\qquad
 \|T_a\|_{H_4\to H_4}\le2e^{\alpha|a|}(1+a^2).
\]
Density gives strong continuity of $T_a$, and the norm bound
gives boundedness of $A_f=\int_\R f(a)T_a\,da$.

With $s=1/2+z$, unfolding for $\Re s>1$ gives
\[
 \mathcal Mv_{\Phi,\chi}(z)=
 V_F^{-1}\int_{\mathbb A_F^\times}\Phi(x)\chi(x)|x|^s\,d^\times x,
\]
where the product measure induces $d\bar\mu$ with counting measure
on $F^\times$ by \cite[Definition A.3.2.1 and Lemma A.3.2.4]{Masullo}.

Write $\Phi$ as a
finite sum of products of a joint Schwartz function $\Phi_\infty$
on $F_\infty$ and finite-place tensors. For $\Re s>0$ the integral
\[
 \int_{F_\infty^\times}\Phi_\infty(x)
          \prod_{v\mid\infty}\chi_v(x_v)|x_v|_v^s\,d\mu_v(x_v)
\]
is holomorphic by rapid decay and local integrability in each
radius $r_v$ with weight $r_v^{[F_v:\R]\Re s-1}$. At finite places
the local integral has finitely many initial shells followed by a
geometric series or zero. Dividing by the local $L$-factor gives a
Laurent polynomial in $q_v^{-s}$, equal to one at almost all places
\cite[Theorem 4.18 and Lemma 4.20]{TateNotes}. Thus the transform is $L_F(s,\chi)$
times a function holomorphic on $\Re s>0$, by continuation.
This proves vanishing to order at least $n_\rho$ at each $\lambda_\rho$.

For the opposite inclusion use the following local factors.
\[
 \Phi_v(x)=
 \begin{cases}
 \one_{\mathcal O_v}(x)&v\text{ finite unramified for }\chi,\\
 \bar\chi_v(x)\one_{\mathcal O_v^\times}(x)&v\text{ finite ramified for }\chi,\\
 x^{a_v}e^{-\pi x^2}&v\text{ real},\\
 e^{-2\pi |x|_{\rm usual}^2}&v\text{ complex}.
 \end{cases}
\]
Before differentiation, for $\Re s>1$ and different exponent $D_v'$
at a finite place, we have
\[
 \int_{F_v^\times}\Phi_v(x)\chi_v(x)|x|_v^s\,d\mu_v(x)
 =\begin{cases}
 q_v^{-D_v'/2}L_v(s,\chi)&v\text{ finite},\\
 \Gamma_\R(s+a_v)&v\text{ real},\\
 \pi\Gamma_\C(s)&v\text{ complex}.
 \end{cases}
\]
Indeed the ramified integral is the unit volume, and the complex
integral is $4\pi\int_0^\infty e^{-2\pi r^2}r^{2s-1}\,dr$.

At one infinite place of real dimension $d_v$, apply $(D_v+1)D_v$
to this factor, $D_v=r\partial_r/d_v$ in the ordinary radius.
Its value at zero vanishes, and $\int D_v h=-\int h$ for additive
measure, so its integral vanishes too. In the local zeta integral
$D_v$ acts by $-s$, since the character is constant in radius.
Since $\prod_{v\nmid\infty}q_v^{D_v'}=|d_F|$, the modified tensor
$\Phi^*$ gives
\[
 \mathcal M v_{\Phi^*,\chi}(z)
 =\frac{\pi^{r_2}}{V_F\sqrt{|d_F|}}X_\chi(z),
\]
where
\[
 X_\chi(z)=s(s-1)L_F(s,\chi)
 \prod_{v\ {\rm real}}\Gamma_{\R}(s+a_v)
 \prod_{v\ {\rm complex}}\Gamma_{\C}(s).
\]
This works also for everywhere unramified class characters.
Indeed $X_\chi(z)=s(s-1)Q_\chi^{-s/2}\Lambda_\chi(s)$.
For $\chi=1$ the polynomial cancels both poles. Otherwise its two
zeros $z=\pm1/2$ lie outside $|\Re z|\le\alpha+\delta$ for
$0<\delta<(1/2-\alpha)/2$.

\proofstep{Hardy spaces and division}
Let $S=\{|\Re z|<\alpha\}$. Write $\mathcal H_j=\mathcal M H_j$.
For $\mathcal H_0$ use the equivalent boundary norm
\[
 \|U\|_\partial^2=\frac1{2\pi}\sum_{\pm}\int_\R
            |U(\pm\alpha+iy)|^2\,dy
  =\int_\R |v(u)|^2\,2\cosh(2\alpha u)\,du,\qquad U=\mathcal Mv.
\]
This identifies $\mathcal H_0$ with the holomorphic functions
having uniformly bounded $L^2$ norms on vertical lines in $S$.
Indeed, with forward kernel $e^{iyu}$, the inverse Fourier
transform $v_x$ on the line $x+i\R$ satisfies
$\partial_x v_x=u v_x$ by the Cauchy--Riemann equations.
Thus $v_x=e^{xu}v_0$, first in distributions for bounded $u$.
Fatou's lemma at the two edges, followed by dominated convergence,
gives $v_0\in H_0$ and the asserted boundary values. The converse
is Plancherel.
For $\mathcal H_4$ require also the first two weak
$y$-derivatives on both edges in $L^2$, by applying Plancherel to
$u^j v$ for $0\le j\le2$. All projections in $H_4$ use its original
weighted inner product.

List the interior zeros with repetitions as $\lambda_k=x_k+i\gamma_k$.
For $\kappa=\pi/(4\alpha)$ the map $\tan(\kappa z)$ takes $S$
onto the disk. The unit-interval count in the proof of Theorem~\ref{finite:trace} gives
$\sum_k(1-|\tan(\kappa\lambda_k)|)<\infty$, since the summands
are $O_\alpha(e^{-2\kappa|\gamma_k|})$. Write $\mathcal B_\alpha$
for the Blaschke product and $B_k$ for its first $k$ factors,
$B_0=1$. For $w=\tan(\kappa z)$ and $a=\tan(\kappa\lambda)$ take
\[
 b_\lambda(z)=\frac{|a|}{a}\frac{a-w}{1-\bar a w},\qquad
 1-b_\lambda(z)=(1-|a|)\frac{1+(\bar a/|a|)w}{1-\bar a w}
 \quad(a\ne0),
\]
and $b_0(z)=w$. The only possible limit points of the $a$ are
$\pm i$. Near each finite edge point the denominators are therefore
bounded away from zero after shrinking the neighborhood, so the
product converges locally uniformly there. For some $|\omega_\lambda|=1$,
\[
 b_\lambda(z)=\omega_\lambda
 \frac{\sin(\kappa(z-\lambda))}{\cos(\kappa(z+\bar\lambda))},\qquad
 |b'_\lambda(z)|=\frac{\kappa\cos(2\kappa\Re\lambda)}
 {|\cos(\kappa(z+\bar\lambda))|^2}.
\]
On either edge $|b_\lambda|=1$.
Within $|y-\gamma_k|\le1$ the reciprocal cosine for $\lambda_k$
is $O((1+|\gamma_k|)^2)$ by the width hypothesis. Outside this
interval it is $O(e^{-\kappa|y-\gamma_k|})$. Put $Y=1+|y|$.
For $|y-\gamma_k|\le1$ we obtain
$|b'_{\lambda_k}|\ll Y^4$ and $|b''_{\lambda_k}|\ll Y^6$.
Both derivatives decay exponentially in $|y-\gamma_k|$ outside this
range. By the unit-interval count, for $B=B_k$ or $\mathcal B_\alpha$,
\[
 |B'|\le\sum_j|b'_{\lambda_j}|\ll Y^5,\qquad
 |B''|\le\sum_j|b''_{\lambda_j}|+
 \left(\sum_j|b'_{\lambda_j}|\right)^2\ll Y^{10}.
\]

Interior evaluations of all jets are continuous by Cauchy--Schwarz
in the weighted transform. A function with the prescribed zeros
can be divided by each $B_k$ in $\mathcal H_0$ without changing
its boundary norm. Indeed the singularities are removable and
$|B_k|$ is bounded below off a compact subset of $S$ for fixed $k$.
For an infinite product take a weakly convergent subsequence of
$U/B_k$, where $U$ has the prescribed zeros. Evaluation off the
zeros identifies its limit with $U/\mathcal B_\alpha$.
Since $|\mathcal B_\alpha|=1$ on both edges,
\[
 U/\mathcal B_\alpha\in\mathcal H_0,\qquad
 \|U/\mathcal B_\alpha\|_\partial=\|U\|_\partial .
\]
Thus
$\mathcal M V_{j,\chi}\subseteq\mathcal H_j\cap
\mathcal B_\alpha\mathcal H_0$ for both $j$.

The function $X_\chi$ and its first two derivatives are bounded on the
closed strip by the theta integral. Comparing logarithmic derivatives
at $s$ and $2+iy$, $y=\Im s$, as in Lemma~\ref{ef}, gives for
large $|y|$ on the horizontal segment from the slightly enlarged
left edge $\Re z=-\alpha-\delta$ to $s=2+iy$,
\[
 \frac{X_\chi'}{X_\chi}(z)=
 \sum_{|\Im\rho-y|\le1}\frac{n_\rho}{z-\lambda_\rho}
       +O_{F,\chi}(\log(2+|y|)).
\]
At $s=2+iy$ Stirling and absolute Euler convergence bound
the inverse by $\exp(O_{F,\chi}(1+|y|))$. Subtract the local
pole terms before integrating horizontally. Taking real parts
and restoring the logarithms gives, away from the zeros,
\[
 |X_\chi(z)|^{-1}\le e^{C(1+|y|)}
 \prod_{|\Im\rho-y|\le1}
 \left(\frac{3}{|z-\lambda_\rho|}\right)^{n_\rho}.
\]

For an edge center $\pm\alpha+iy$ put $Y=1+|y|$ and take $0<c<\min(\delta,c_\alpha/18)$. If
$|z-(\pm\alpha+iy)|\le cY^{-2}$ and $|\Im\rho-y|\le2$, then
\[
 |z-\lambda_\rho|\ge c_\alpha(1+|\Im\rho|)^{-2}-cY^{-2}
 \ge (c_\alpha/18)Y^{-2}.
\]
On the horizontal segments $|\Re z|\le\alpha$ at heights $\pm R$
chosen in Lemma~\ref{ef}, Theorem~\ref{finite:trace} gives separation
$\gg_K1/\log R$ from every $\lambda_\rho$ by comparison with
$\zeta_K$. Hence on these segments and the edge disks,
\[
 |X_\chi(z)|^{-1}\le
 \exp O_{F,\chi,\alpha}(1+|\Im z|+\log^2(2+|\Im z|)).
\]
For bounded edge heights use compactness. Cauchy's estimates give
the same type of bound for the first two inverse derivatives on the edges.

The resulting closed space is
\[
 \mathcal M V_{j,\chi}=\mathcal H_j\cap\mathcal B_\alpha\mathcal H_0 .
\]
For $v\in C_c^\infty(\R)$, strong continuity of translation gives
\[
 \int_\R v(a)v_{\Phi^*,\chi}(\,\cdot-a)\,da\in V_{j,\chi},
 \qquad X_\chi\mathcal Mv\in\mathcal M V_{j,\chi},
\]
by taking the transform and dividing by the nonzero constant above.
The bounded edge derivatives through order two give
$\|X_\chi U\|_{\mathcal H_j}\ll\|U\|_{\mathcal H_j}$.
Density in $H_j$ now gives
$X_\chi\mathcal H_j\subset\mathcal M V_{j,\chi}$.

For $F_0$ in the intersection and $\varepsilon>0$ use
\[
 e^{\varepsilon z^2}F_0
 =X_\chi\left(\frac{e^{\varepsilon z^2}\mathcal B_\alpha}{X_\chi}
                         \frac{F_0}{\mathcal B_\alpha}\right).
\]
The interior singularities of $\mathcal B_\alpha/X_\chi$ are removable
by equality of multiplicities. On the horizontal sides at heights
$\pm R$ of Lemma~\ref{ef},
\[
 \left|e^{\varepsilon z^2}\mathcal B_\alpha(z)/X_\chi(z)\right|
 \le \exp\{-\varepsilon R^2+O_{F,\chi,\alpha,\varepsilon}
 (1+R+\log^2(2+R))\}\longrightarrow0 .
\]
The vertical bounds and the maximum principle give boundedness throughout
$S$. Hence the expression in parentheses belongs to $\mathcal H_0$.
For $j=4$ we need no derivative estimates for $F_0/\mathcal B_\alpha$.
On each compact edge segment the boundary value of the expression
in parentheses is $(e^{\varepsilon z^2}/X_\chi)F_0$, since $X_\chi$
is nonzero there. The inverse estimates bound this multiplier and
its first two derivatives on the entire edges for fixed $\varepsilon$.
The weak product rule gives membership in $\mathcal H_4$.

For $z=\pm\alpha+iy$, $0<\varepsilon\le1$ and $0\le l\le2$,
\[
 |\partial_y^l e^{\varepsilon z^2}|
 \ll_\alpha \varepsilon^{l/2}(1+\sqrt\varepsilon |y|)^l e^{-\varepsilon y^2}.
\]
The weak product rule and dominated convergence on both edges give
$e^{\varepsilon z^2}F_0\to F_0$ in $\mathcal H_j$.

\proofstep{Trace on the quotient}
For $j=0,4$ let $\mathcal Q_j=\mathcal H_j/\mathcal M V_{j,\chi}$
and denote quotient multiplication by $Q_j(m)$ when defined.
The natural map $J:\mathcal Q_4\to\mathcal Q_0$ is bounded and
injective by the closed-space identity. In the boundary norm identify
$\mathcal Q_0$ with $\mathcal H_0\ominus\mathcal B_\alpha\mathcal H_0$.
Use the quotient of the original $H_4$ norm for $\mathcal Q_4$.
The reproducing kernel of $\mathcal H_0$ and an orthonormal basis
of the complement are
\[
 K_\lambda(z)=\int_\R\frac{e^{(z+\bar\lambda)u}}{2\cosh(2\alpha u)}\,du
  =\frac{\kappa}{\cos(\kappa(z+\bar\lambda))},\qquad
 e_k=\frac{B_{k-1}K_{\lambda_k}}{\sqrt{K_{\lambda_k}(\lambda_k)}}.
\]
The kernel integral follows by substituting $e^{4\alpha u}$.
Single-factor division and reproduction give
\[
 B_{k-1}\mathcal H_0=\C e_k\oplus B_k\mathcal H_0,\qquad
 \bigcap_k B_k\mathcal H_0=\mathcal B_\alpha\mathcal H_0 ,
\]
where the intersection starts at $k=0$ and the second identity follows
from division above. This proves completeness also for repeated zeros.
On either edge $z=\pm\alpha+iy$, for $0\le l\le2$, the reciprocal
cosine bound and $K_{\lambda_k}(\lambda_k)\ge\kappa$ give
\[
 |\partial_y^l K_{\lambda_k}(z)|\ll Y^{2+2l}e^{-\kappa|y-\gamma_k|},
 \qquad
 |\partial_y^l e_k(z)|\ll Y^{12}e^{-\kappa|y-\gamma_k|}.
\]

Put $m=m_f$. Its derivatives decay faster than any power on the
closed strip by integration by parts. Since
$1+|\gamma_k|\le(1+|y|)(1+|y-\gamma_k|)$, the edge bounds give
\[
 \|m e_k\|_{\mathcal H_4}\ll_B(1+|\gamma_k|)^{-B}\qquad(B>0).
\]
Write $[\,\cdot\,]_j$ for the quotient class. By the zero count,
\[
 L_m=\sum_k\langle\,\cdot\,,e_k\rangle_\partial [m e_k]_4
 :\mathcal Q_0\longrightarrow\mathcal Q_4
\]
converges in trace norm and $JL_m=Q_0(m)$.
Multiplication by $m$ preserves each closed space by the product
rule and the zero conditions. Intertwining and injectivity give
$Q_4(m)=L_mJ$. By cyclicity, cancellation of $B_{k-1}$ on the
edges and reproduction,
\[
 \operatorname{Tr}Q_4(m)
  =\operatorname{Tr}Q_0(m)
  =\sum_k\langle m e_k,e_k\rangle_\partial=\sum_k m(\lambda_k).
\]
This argument uses no symmetry of the zero set.

\proofstep{The two cutoff orders}
Put $P=1-P_\chi^{\rm geom}$. For the auxiliary symbol
$r(z)=(b_*^2-z^2)^{-N}$, take $b_*>\alpha$ and $N=7$.
On both edges, for $0\le l\le2$,
\[
 |\partial_y^l r|\ll Y^{-14},\qquad
 |\partial_y^l(r e_k)|\ll Y^{-2}e^{-\kappa|y-\gamma_k|}
 \ll (1+|\gamma_k|)^{-2}e^{-\kappa|y-\gamma_k|/2}.
\]
Thus $\sum_k\|r e_k\|_{\mathcal H_4}<\infty$, and the construction
of $L_m$ gives a trace class map $L_r$ with $JL_r=Q_0(r)$.

For a smooth $v$ supported in a fixed compact interval and $a\in\Z$
put
\[
 I_a v(u)=\frac{v(u-a)}{e^{\alpha|a|}(1+a^2)} .
\]
Its $H_4$ norm is uniformly comparable with $\|v\|_2$.
For $F_a=\mathcal M(I_a v)$,
\[
 F_a/r=\mathcal M\big((b_*^2-\partial_u^2)^N I_a v\big)\in\mathcal H_0,
 \qquad JL_r[F_a/r]_0=[F_a]_0=J[F_a]_4 .
\]
Since $J$ is injective, quotient distance gives
\[
 \|P I_a v\|_{H_4}
  =\|L_r[F_a/r]_0\|_{\mathcal Q_4}
  \ll (1+a^2)^{-1}\|v\|_{H^{2N}(\R)} .
\]
Indeed, on the two edges,
\[
 \frac{\mathcal M(I_a v)(z)}{r(z)}
 =\frac{e^{az-\alpha|a|}}{1+a^2}
      (b_*^2-z^2)^N\mathcal Mv(z),\qquad
 |e^{az-\alpha|a|}|\le1 .
\]
Apply Plancherel to the first $2N$ derivatives of
$e^{\pm\alpha u}v(u)$ and to the function itself.

Let $\psi_a$ be a smooth partition of unity by integer translates
of a compactly supported bump. For $D_0=A_f,A_f^*$ the kernels
of $D_0\psi_a$ are supported in rectangles of fixed size about
$(a,a)$. In the original coordinates the adjoint kernel before
localization, relative to $dy$, is
\[
 \overline{f(y-x)}\,w(y)/w(x),\qquad
 w(u)=e^{2\alpha|u|}(1+u^2)^2.
\]
Write $\psi_a(a+y)=\psi(y)$ and put
\[
 h_a(t)=\frac{w(a+t)}{e^{2\alpha|a|}(1+a^2)^2}.
\]
In translated coordinates,
$\langle\,\cdot\,, I_a v\rangle I_a u$ has kernel
$u(x)\overline{v(y)}h_a(y)$ relative to $dy$. Thus the two functions
to expand for $A_f\psi_a$ and $A_f^*\psi_a$, respectively, are
\[
 \frac{f(x-y)\psi(y)}{h_a(y)},\qquad
 \frac{\overline{f(y-x)}\psi(y)}{h_a(x)} .
\]
For $|a|$ large, $h_a$ and its reciprocal have uniformly bounded
derivatives of every order on the fixed interval. Expanding on
a larger torus and cutting the two factors off inside its chart
gives, with the inner product linear in the first variable,
\[
 D_0\psi_a=\sum_l\langle\,\cdot\,, I_a v_l\rangle I_a u_l,\qquad
 \sum_l\|v_l\|_{H^{2N}}\|u_l\|_{H^{2N}}\ll1 .
\]

The functions may depend on $a$. The estimate follows since the
Fourier coefficients have uniform rapid decay whereas the cut-off
exponentials have polynomial Sobolev norms. On the finitely many
central rectangles the smooth unweighted kernel is trace class
by the same expansion in $L^2$, and the weight multipliers are
bounded there.

It follows that $PD_0$ is trace class, with
\[
 \|PD_0\psi_a\|_1\ll(1+a^2)^{-1},\qquad
 |\operatorname{Tr}(PD_0\psi_a)|\ll(1+a^2)^{-2}.
\]
For the second bound use
$\langle P I_a u_l,I_a v_l\rangle=\langle P I_a u_l,P I_a v_l\rangle$.
The finite-overlap partition sums converge strongly to one, so
the trace-norm sum of $PD_0\psi_a$ is $PD_0$. In particular
$PA_f$ and $A_fP=(PA_f^*)^*$ are trace class.
Under the isometry $PH_4\to\mathcal Q_4$, $v\mapsto[\mathcal Mv]_4$,
the compression $PA_f|_{PH_4}$ represents $Q_4(m)$.
The diagonal block on $(1-P)H_4$ vanishes in either order, so
\[
 \operatorname{Tr}(PA_f)=\operatorname{Tr}(A_fP)
 =\operatorname{Tr}Q_4(m).
\]

In the trace of $PD_0(1-M_L)$ the rectangles wholly in the tail
contribute
\[
 \ll\sum_{|a|\ge L-O(1)}(1+a^2)^{-2}\ll (1+L)^{-3}.
\]
Only boundedly many rectangles meet the transitions. On each,
\[
 |\operatorname{Tr}(PD_0\psi_a(1-M_L))|
 \le\|PD_0\psi_a\|_1\|1-M_L\|\ll(1+L)^{-2}.
\]
Since $M_L=M_L^*$,
\[
 \operatorname{Tr}(M_LPA_f)=\operatorname{Tr}(PA_f M_L),\qquad
 \operatorname{Tr}(M_L A_fP)=
 \overline{\operatorname{Tr}(P A_f^* M_L)} .
\]
Thus the scalar error holds in both orders without differentiating
$M_L$ or commuting it with $P$.

Finally $M_L A_f$ is supported on a bounded rectangle. Expanding
the smooth convolution kernel there before multiplying by $M_L$
gives trace $f(0)\int_\R M_L(u)\,du=0$, since the weight factors
cancel on the diagonal. For either order, subtraction gives
\[
 \operatorname{Tr}(M_LD)=-\operatorname{Tr} Q_4(m)+O((1+L)^{-2})
 =-\sum_k m_f(\lambda_k)+O((1+L)^{-2})
\]
independently of the arithmetic estimates.

Theorem~\ref{nf:main} supplies the width condition with $c_\alpha=\alpha$
and Theorem~\ref{finite:trace} gives the last equality.
\end{proof}

This compares the limiting global trace with the sum of the local
orbital integrals. It bypasses the identification in
\cite[p.~520]{Masullo} of an inherited global $S$-part with a separately
constructed local operator. No equality of their kernels is asserted.

For the extension to finite sums, let $H=C_F^1/U$ for an open subgroup $U$ of $C_F^1$. For
$\phi\in C_c^\infty(H\times\R)$ with $\phi(k,0)=0$, Fourier inversion gives
\[
 \phi(k,u)=\sum_{\chi\in\widehat H}\overline{\chi(k)}f_\chi(u),\qquad
 f_\chi(u)=\frac1{|H|}\sum_{h\in H}\chi(h)\phi(h,u),\qquad f_\chi(0)=0 .
\]
Inflating each $\chi$ to $C_F^1$ and extending it trivially over
$\tau$ gives the trace comparison for $\phi$ by Theorem~\ref{finite:global}.

\subsection{A converse using one fixed test}\label{finite:criterion}

\sectionopening{In this subsection, we deduce a converse to
Theorem~\ref{finite:global} from the explicit formula of
Section~\ref{finite:scalar}. We use only translates of one test
on the trivial component and require no tensor estimates.}

\begin{theorem}\label{finite:equivalence}
There is a nonnegative $f_*\in C_c^\infty(\R)$ supported in $[1,2]$,
independent of the number field $F$, with the following properties.
For $T\ge0$ put
$f_T(u)=f_*(u-T)$ and
\[
 H_F(T)=R_1(f_T)-W_1(f_T),\qquad
 \eta_F=\sup\big(\{0\}\cup
 \{\Re\rho-1/2:\zeta_F(\rho)=0,\ 0<\Re\rho<1\}\big).
\]
Then
\begin{equation}\label{finite:growth}
 \limsup_{T\to\infty}T^{-1}\log(1+|H_F(T)|)=\eta_F .
\end{equation}
Write $P_{\chi,\alpha}^{\rm geom}$ for the projection of
Section~\ref{finite:projector} at width $\alpha$.
The following assertions are equivalent.
\begin{enumerate}
\item For every finite Galois $F/\Q$, $H_F(T)=O_{F,\varepsilon}
(e^{\varepsilon T})$ for each $\varepsilon>0$.
\item Every Dedekind zeta function satisfies the critical-line assertion.
\item All finite-order Hecke characters over all number fields
satisfy the critical-line assertion.
\item For every number field $F$, finite-order $\chi$ of $C_F$,
$f$ as in Section~\ref{finite:scalar}, $0<\alpha<1/2$ and cutoff
family $M_L$ of Section~\ref{finite:projector},
\[
 \lim_{L\to\infty}\operatorname{Tr}(M_L D)=W_\chi(f)-R_\chi(f)
 \quad\text{for each }D\in
 \{P_{\chi,\alpha}^{\rm geom}A_f,A_fP_{\chi,\alpha}^{\rm geom}\}.
\]
\item For every finite Galois $F/\Q$, $0<\alpha<1/2$ and $T\ge0$,
\[
 \lim_{L\to\infty}
 \operatorname{Tr}\bigl(\one_{[-L,L]}P_{1,\alpha}^{\rm geom} A_{f_T}\bigr)
 =-H_F(T).
\]
\end{enumerate}
In (1) one may equivalently require $H_F(T)=O_F(1)$.
In (5) it suffices, for each $F$, to use a sequence of widths
$\alpha_j\downarrow0$ satisfying the separation hypothesis of
Theorem~\ref{finite:global} for $\chi=1$.
\end{theorem}

\begin{proof}
\proofstep{Construction of the test}
Let $\mu$ be the infinite convolution of the probability measures
\[
 \delta_1,\qquad 2^j\one_{[0,2^{-j}]}(u)\,du\quad(j\ge1).
\]
The partial convolutions converge weakly since the factors after
the $N$th translate points by at most $\sum_{j>N}2^{-j}=2^{-N}$.
Thus $\supp\mu\subset[1,2]$. For every $N\ge1$,
\[
 \left|\int e^{iyu}\,d\mu(u)\right|
 \le\prod_{j=1}^N\min\{1,2^{j+1}/|y|\}
 \ll_N (1+|y|)^{-N}\qquad(y\ne0).
\]
Fourier inversion gives $d\mu=h(u)\,du$ with $h\ge0$ smooth. Set
$f_*(u)=e^u h(u)$. For $|\Re z|\le1/2$,
\[
 m_{f_*}(z)=e^{z+1}\prod_{j\ge1}
       \frac{\exp(2^{-j}(z+1))-1}{2^{-j}(z+1)}\ne0 .
\]
Indeed $\Re(z+1)\ge1/2$, so no factor vanishes. Each factor is
$1+O_K(2^{-j})$ uniformly on compact subsets $K$ of this strip.

\proofstep{Growth of the translated sum}
Sum over distinct open-strip zeros of $\zeta_F$ and put
\[
 b_\rho=n_\rho m_{f_*}(\lambda_\rho)\ne0,\qquad
 B_F=\sum_\rho |b_\rho|<\infty .
\]
The convergence follows from rapid decay and the unit-interval
zero count in Section~\ref{finite:scalar}. Since $f_T(0)=0$,
\eqref{finite:fullscalar} gives
\[
 H_F(T)=\sum_\rho b_\rho e^{T\lambda_\rho},\qquad
 |H_F(T)|\le B_F e^{\eta_F T}.
\]
The series converges locally uniformly for $T\ge0$. This proves the
upper bound in \eqref{finite:growth}, with equality if $\eta_F=0$.

Suppose the limsup is less than $\beta<\eta_F$. Then the Laplace
transform of $H_F$ is holomorphic for $\Re z>\beta$. For $\Re z>1/2$,
\[
 \int_0^\infty e^{-zT}H_F(T)\,dT
 =\sum_\rho\frac{b_\rho}{z-\lambda_\rho},\qquad
 \sum_\rho\int_0^\infty |b_\rho e^{(\lambda_\rho-z)T}|\,dT
 \le\frac{B_F}{\Re z-1/2}.
\]
For each compact set $K$ disjoint from the discrete set
$\mathcal Z=\{\lambda_\rho\}$,
\[
 \sum_\rho\sup_{z\in K}\left|\frac{b_\rho}{z-\lambda_\rho}\right|
 \le\frac{B_F}{\operatorname{dist}(K,\mathcal Z)}<\infty .
\]
Choose $\rho_0$ with $\Re\lambda_{\rho_0}>\beta$.
By meromorphic continuation,
\[
 0=\operatorname{Res}_{z=\lambda_{\rho_0}}
       \int_0^\infty e^{-zT}H_F(T)\,dT
   =b_{\rho_0}\ne0 .
\]
This contradiction proves \eqref{finite:growth} without assuming
that the supremum is attained.

\proofstep{From growth to the trace comparison}
Assume (1). For the Galois closure $K/\Q$ of any number field $F$,
\eqref{finite:growth} gives $\eta_K=0$. The functional equation
reflects the open-strip zeros of $\zeta_K$ about the critical line.
Thus for $0<\Re\rho<1$, $\Re\rho\ne1/2$, \eqref{nf:descent} gives
\[
 0\le\ord_\rho\zeta_F\le\ord_\rho\zeta_K=0 .
\]
This proves (2). Given (2), take the abelian extension $E/F$
corresponding to $\ker\chi$ and put $A=\operatorname{Gal}(E/F)$.
By reciprocity, open-strip holomorphy and \eqref{finite:abelian},
\[
 0\le\ord_\rho L_F(\cdot,\chi)
 \le\sum_{\psi\in\widehat A}\ord_\rho L_F(\cdot,\psi)
 =\ord_\rho\zeta_E=0
\]
whenever $0<\Re\rho<1$ and $\Re\rho\ne1/2$. This proves (3).

Under (3) the separation hypothesis holds with $c_\alpha=\alpha$.
The first assertion of Theorem~\ref{finite:global} and
\eqref{finite:fullscalar} give, in both orders,
\[
 \lim_{L\to\infty}\operatorname{Tr}(M_LD)
 =G_{\alpha,\chi}(f)=-\sum_\rho n_\rho m_f(\lambda_\rho)
 =W_\chi(f)-R_\chi(f).
\]
Thus (3) implies (4). Restrict to $\chi=1$, $f=f_T$ and the sharp
cutoff in the first order to obtain (5).

\proofstep{From the restricted trace to boundedness}
Fix a finite Galois $F/\Q$. Put
\[
 u_\rho=(1+|\Im\rho|)^{-2},\qquad
 C_F'=\sum_\rho n_\rho u_\rho<\infty,\qquad
 c_j=\frac{2^{-j-4}}{1+C_F'}\quad(j\ge1).
\]
For $I_j=(2^{-j-1},2^{-j})$, the exceptional set
\[
 E_j=\bigcup_\rho
 [|\Re\lambda_\rho|-c_j u_\rho,\,|\Re\lambda_\rho|+c_j u_\rho]
 \quad\text{satisfies}\quad
 |E_j|\le2c_jC_F'<|I_j|.
\]
Choose $\alpha_j\in I_j\setminus E_j$ independently of $T$.
Then
\[
 \alpha_j\downarrow0,\qquad
 \inf_\rho (1+|\Im\rho|)^2
 \big|\,|\Re\lambda_\rho|-\alpha_j\,\big|\ge c_j>0 .
\]

Assume (5) only along such a sequence. At fixed $j,T$ let
$L\to\infty$. The first assertion of Theorem~\ref{finite:global}
gives
\[
 H_F(T)=-G_{\alpha_j,1}(f_T)
 =\sum_{|\Re\lambda_\rho|<\alpha_j} b_\rho e^{T\lambda_\rho}.
\]
At fixed $T$, the difference from the critical-line sum satisfies
\[
 \left|H_F(T)-\sum_{\Re\rho=1/2} b_\rho e^{iT\Im\rho}\right|
 \le e^{T/2}\!\!\sum_{0<|\Re\lambda_\rho|<\alpha_j}|b_\rho|
 \longrightarrow0
\]
by absolute summability. Hence
\[
 H_F(T)=\sum_{\Re\rho=1/2} b_\rho e^{iT\Im\rho},
 \qquad |H_F(T)|\le B_F\quad(T\ge0).
\]
This proves the bounded form of (1), hence (1) itself. No uniform
cutoff estimate in $j$ or $T$ is required.
\end{proof}

\Needspace{6\baselineskip}
\appendix
\section{The modular plane and the one-dimensional estimates}\label{app:plane}
In this appendix, we record supplementary estimates for the
one-dimensional construction in \cite[\S\S9--15]{TensorGeom}.
For the role of \cite[Theorem~5.8, $d=2$]{TensorGeom}
in the adelic comparison of Section~\ref{powmasksec},
see \cite[Lemma~A.5]{ACH}. We retain
the notation of \cite[\S\S9--15]{TensorGeom} for compression
and routing. All logarithms in this appendix are binary.

\subsection{Coordinates and a uniform margin for the distance tests}

In this subsection, we derive one-dimensional coordinates
from the distance inequalities in \cite[\S12]{TensorGeom}.
We obtain a positive lower bound independent of $g$ for use
in Section~\ref{app:verification}.

Suppose there is no modular plane. By
\cite[Proposition~5.7]{TensorGeom} the six pairwise distances
among the four corners of a unit square cannot be approached simultaneously in complete
geodesic modular spectral spaces. This excludes squares of
any positive side in their pointed limits, by rescaling.

In the tests of \cite[\S12]{TensorGeom} with $k=1$, a column
has a center and two ends at distances $M$ from it and $2M$
from each other. Each tile links corresponding points at distance
at most one. A join has bound zero. Consider the finitely many
patterns for one path or chain of the prescribed bounded length.

Take a sequence with $M\to\infty$ and ball discrepancies tending
to zero. Extend the realizing spaces by
\cite[Proposition~5.7]{TensorGeom}, identifying points at distance
zero. Each center-to-end distance lies in
$[M-2\varepsilon,M+\varepsilon]$ at discrepancy $\varepsilon$,
by the opposite-end constraint. The centers remain at bounded
distance from the first center.

On the segment between the two ends, the midpoint is within
$O(\sqrt{M\varepsilon+\varepsilon^2})$ of its center by squared
distance comparison if the discrepancy is $\varepsilon$.
In proving existence of a tolerance for every sufficiently large
$M$, we may require $\varepsilon\le M^{-3}$ along a putative
sequence of failures, since the tolerance may depend on $M$.

Pass to a fixed pattern and a pointed ultralimit based at the
first center. The oriented segments give
unit-speed lines. Synchronized points on adjacent lines remain
within one by convexity of distance, and agree across joins.
For any two such lines $p,q$ and fixed $a$, the function
$t\mapsto d(p(t),q(t+a))$ is convex and bounded on $\R$, hence
constant.

Put $F(a)=d(p(0),q(a))^2$. The midpoint inequality and
the quadrilateral inequality give
\[
 2F(a)+2h^2\le F(a+h)+F(a-h)\le 2F(a)+2h^2 .
\]
For the second inequality take the vertices
$p(0),p(h),q(a+h),q(a)$ in that order. The sum of the squared
diagonals is bounded by the sum of the squared sides by applying
the midpoint inequality twice at the midpoint of one diagonal.
Thus $F(a)-a^2$ is affine by continuity, and
$F(a)=(a-b)^2+c^2$ with $c\ge0$. If $c>0$, the four points
$p(0),p(c),q(b+c),q(b)$ form a square. Hence $q(t+b)=p(t)$.
All the centers have coordinates $z_b$ on one oriented line.

For a unit-speed segment $q$ from the midpoint toward either
end, put $D=d(x,q(0))$, $E_r=d(x,q(r))-r$. For $0<r<R$
the triangle inequality gives $E_r\ge E_R$ and $|E_R|\le D$.
Squared distance comparison yields
\[
 0\le 2r(E_r-E_R)\le
 (1-r/R)D^2+(r/R)E_R^2-E_r^2\le D^2.
\]
Here $R=M+O(\varepsilon)$ at the end. Use the adjacent center
for $x$, pass to the limit at fixed $r$, then let $r\to\infty$.
For the signed distance $x_i$ from the center of $b$ to the
$\alpha$ end of $c$, $\alpha=\pm1$, this gives
\[
 v_i=(x_i-M)_+=(\alpha(z_c-z_b))_++o(1).
\]
The distances between endpoints and the bounds on the lengths
of the auxiliary edges pass to the limit directly.
Use the same coordinate at both ends of every join or fixed
identification, since their limiting distance is zero.
A sequence violating a fixed positive tolerance
would therefore admit the required coordinates, a contradiction.

\proofstep{Uniformity in $g$}
In \cite[\S\S12--13]{TensorGeom} fix $0<\kappa<1$,
rational $1<p_0<1+\kappa/2$, then a sufficiently large
integer $W$ with $Wp_0$ integral. Put
\[
 t=2^{-W},\quad N=18(t^{-1}-1)+1,\quad T_0=t^2,\quad
 H_0=\lceil32/T_0\rceil,\quad \eta=T_0/100 .
\]
Choose $\delta$ in the estimate for the auxiliary graph below,
then $M$ as above. Let $\varepsilon_M>0$ be a ball
tolerance giving coordinate errors at most $\eta$.
There are $n=2^g$ paths of $N$ tiles. For $0<s\le1$ put
\[
 f(x)=c_0\|x\|^2+\frac{W^{-4}}{nN}\sum_{i\ {\rm signed}}(v_i/T_0)^2,
 \qquad j(s)=W^{-2}\min(s^{-1},t^{-8}),
\]
where $\|x\|^2=n^{-1}\sum_i x_i^2$ and we choose rational
$c_0>0$ with $c_0(N^2+2N(M+1)^2)\le W^{-4}$.
Thus the first term is at most $W^{-4}$ throughout the box.
The original distances lie in $[0,N]$ and the signed ones in $[0,M+1]$.

Assume the sum of core discrepancies divided by $n$ is at most
$\varepsilon_M/(4N)$. If $f(x)>j(s)$ or if $s=1$ and the
mean of the original distances exceeds one, then
\[
 s\sum_{i\ {\rm signed}}(v_i/T_0)^2\ge nN .
\]
Indeed $v_i\le1$ rules out $f(x)>j(s)$ for $s<t^8$.
Otherwise failure gives $sf(x)\le2W^{-4}<sj(s)$ for $s\ge t^8$.

At $s=1$ at most $n/(4N)$ paths exceed the tolerance at the
initial vertex. Their distances are at most $N$. On each remaining
path the absolute displacement on a tile $j$ is bounded by
$(v_{j,+}^2+v_{j,-}^2)^{1/2}+\sqrt2\eta$. If
$\sum_{i\ {\rm signed}}v_i^2<nNT_0^2$, Cauchy--Schwarz bounds
the mean of the original distances by
\[
 \frac14+\eta+\sqrt2 N\eta+
 \frac{\sqrt{nN}}{n}\Big(\sum_{i\ {\rm signed}}v_i^2\Big)^{1/2}
 <\frac14+\eta+N(T_0+\sqrt2\eta)<1.
\]

Mark one sign per eligible tile with $s(v_i/T_0)^2\ge1/4$.
Unmarked tiles contribute at most $nN/2$ in total and each
marked tile at most $2/T_0^2$. Thus at least $T_0^2 nN/4$
tiles are marked. In each group take a maximal family of
tile-disjoint chains of $H_0$ tiles with the same mark, joining
successive tiles by zero-length links. The estimate
$4H_0\delta C_W<T_0^2/8$ in \cite[\S12]{TensorGeom}
leaves fewer than $T_0^2 nN/8$ unused for all large $g$.
Thus the number $C$ of disjoint chains satisfies
$C\ge T_0^2 nN/(8H_0)$.

Join the endpoints of each chain by an auxiliary edge of length one.
If the new sum of discrepancies divided by $n$ is at most
$\varepsilon_M T_0^2 N/(32H_0)$, at most $C/4$ starting
vertices exceed the tolerance, since the initial vertices are
distinct. On every other chain some marked $v_i$ must decrease
by at least half. Otherwise the new signed displacements would
each exceed $T_0/4-\eta$, and summation would give an endpoint
distance greater than $H_0(T_0/4-\eta)>1+\eta$.

Put $\mathcal D_f(x',x)=f(x')-f(x)-\langle\nabla f(x),x'-x\rangle$.
For $v_i'=(x_i'-M)_+\le v_i/2$ on a marked tile,
\[
 (v_i')^2-v_i^2-2v_i(x_i'-x_i)
 \ge (v_i'-v_i)^2\ge v_i^2/4.
\]
Its contribution to $(s/2)\mathcal D_f$ is therefore at least
$sW^{-4}v_i^2/(8nNT_0^2)\ge d_0:=W^{-4}/(32nN)$.
Since $N=O(t^{-1})$, the choice of $W$ ensures
$t^{p_0}/n<d_0/2$. The sum $P$ of the rounding allowances for these edges then satisfies
\[
 \frac s2\mathcal D_f(x',x)-P
 \ge \frac34 Cd_0-\frac12 Cd_0
 \ge \frac{W^{-4}T_0^2}{1024H_0}.
\]
This lower bound is independent of $g$.

In the normalized norm
\[
 \operatorname{Lip}(\nabla f)\le 2c_0+2W^{-4}/(NT_0^2),\qquad
 \|\bar x-x\|\le\sqrt{1+2N}\,g^{-2}
\]
for rounding to the grid. The box has bounded diameter for fixed
$M,W$. Thus replacing the rounded $\bar x$ by $x$ in the
remainder changes it by $O_{M,W}(g^{-2})$ for fixed auxiliary edges.

\subsection{Verification of the compression and routing choices}\label{app:verification}

In this subsection, we count the auxiliary indices in
\cite[\S\S10--15]{TensorGeom} for the matrix estimate of
Section~\ref{powmasksec}. We retain the multiplicity of each
summand in a signed sum. Each admissible choice must extend
uniquely to the auxiliary indices, and an inadmissible choice
must have no extension. We also bound the number of extensions
when the contractions are omitted.

\proofstep{Uniformity of compression}
In \cite[\S\S9--11]{TensorGeom} the common auxiliary data may depend
on $h$. A basic power $h^r$ has exponent independent of $K,A$
and the fixed precision ratios. Its implied constant and the
threshold for $h$ may depend on them. Write $V=2^h$, $H=h^K$,
$S_i=Hs_i$ for the size bound of graph block $i$, $S=\sum_i S_i$,
and $X_*=C_SS2^{-N}$ after $N$ rounds. Here $N$ counts
compression rounds, independently of the tile count above.

Fix $L>1$ bounding the one-round growth factors
for the initial count, maximum load, number of preceding
positions that can contribute to a given position, and reciprocal
proportion of remaining high coordinates.
Use $0<a<0.001$ with $a\log L<0.002$. For $N\le a\log h$,
$L^N\le h^{0.002}$, leaving at least $h^{0.048}$ high indices
for large $h$ since $a\log L<0.002$. For a fixed bound $c_z$ on
the precision ratio, take the path-count constant $b\ge2c_z$
of \cite[\S10]{TensorGeom} before fixing the precision of the
approximations and their common multiplicity. This multiplicity is eventually
below the initial sequence length $\asymp h^{1/4}$. For a fixed number of types, each multiplicity requires
$O(\log h)$ binary digits, uniformly in the number of iterations.

The total width of the cuts and the number of binary digits specifying
the multiplicities and levels, each divided by $X_*$, are
\[
 O(h^{a-0.046}\log h),\qquad
 O(h^{a-1/4}(\log h)^2).
\]
Indeed the cut exponent before division by $X_*/S$ is
$-0.05+2(0.002)$. The number of binary digits for auxiliary indices per $S_i$, excluding
the construction of the varying function tables, is
$O(h^{r-K}+h^{-0.148}\operatorname{polylog}h)$, since the
candidate count contributes $h^{0.10}\operatorname{polylog}h$
and $0.002-1/4+0.10=-0.148$.

\proofstep{Changes of coordinates and lengths of binary sequences}
Write the change of coordinates in \cite[\S10]{TensorGeom}
as $\Psi(u,v)=(Au+B,v+Mu)$, with $A$ invertible on the high
coordinates and $M$ binary linear. For an old displacement
$(a,b)$, addition being binary, one has
\[
 \Psi^{-1}\big(\Psi(u,v)+(a,b)\big)
       =(u+A^{-1}a,v+b+MA^{-1}a).
\]
Thus a common change gives a fixed displacement on every arc.
After fixing the high coordinates already used, each compatible pair of
slices still has this translation on the remaining coordinates.
The low coordinates associated with a fixed high index undergo
one translation. Thus an interval retains its order until this
translation is applied.

At the final transpose of
\cite[\S15]{TensorGeom}, step $i$ reads position $(j,l)$ if
$j_i=l_i$, and $(j\oplus 2^i,l\oplus 2^i)$ otherwise. It therefore
interchanges the $i$th binary digits of $j$ and $l$ by a permutation
independent of the entries.

Fix the bounds on lengths and the number of operations in advance.
For each shared binary sequence require both occurrences to have
the same prescribed length. Exclude lengths above the bound before
introducing any variables. Sum once over the sequence, using the
same value at both occurrences.

In \cite[\S13]{TensorGeom}, prescribed multiplicities $(a_i)$ of
$J$ substitutions give $J!/\prod_i a_i!$ ordered sequences.
The contraction already sums over these sequences. For successive
widths $b_1,\ldots,b_J$ the starting positions are
$\sum_{k<j}b_k$, and the total width depends only on $(a_i)$.
Use an indicator for each correction, take the corrections in
order from a separate list, and set unused entries to zero.
This accounts for the multinomial factor exactly once.

\proofstep{Finite approximations}
For the potential in \cite[\S13]{TensorGeom}, let $wz_i$
be the given integer coefficient, $a_i$ the upper distance bound,
$\mu=2c_0$ and $\beta_i=2W^{-4}/(NT_0^2)$ on signed pairs,
zero otherwise. The maximizing coordinate is
\[
 x_i=\min(a_i,y_i),\qquad y_i=
 \begin{cases}
 z_i/(s\mu),&z_i\le s\mu M,\\
 (z_i/s+\beta_iM)/(\mu+\beta_i),&z_i>s\mu M .
 \end{cases}
\]
This follows from the derivative $\mu x_i+\beta_i(x_i-M)_+$
in the normalized inner product. With rational mesh parameters
and bounded coefficients, each fixed $s$ and coordinate type needs
$O(w)$ entries. The possible denominators divide a fixed
integer times $w$, so the entries need $O(\log g)$ binary digits.
For an integer total $D$ and mesh $0=\alpha_0<\cdots<\alpha_k=1$,
restore $d_j=\lfloor\alpha_jD\rfloor-\lfloor\alpha_{j-1}D\rfloor$
at step $j$. Then
\[
 \sum_{j=1}^k d_j=D,\qquad
 0\le \frac{\alpha_iD}{w}-\frac1w\sum_{j=1}^i d_j<\frac1w.
\]

For a required mean discrepancy $\tau>0$, bound the number
of balls by $C n$, $C\ge1$. Approximate each discrepancy to
$\tau/(16C)$, including mesh error, using the finite ball
formats of \cite[\S12]{TensorGeom}. Write $d_B,\widetilde d_B$ for the true and estimated
discrepancies and $\mathcal B_+=\{B:\widetilde d_B>\tau/(4C)\}$.
Then
\[
 \begin{aligned}
 \sum_B\widetilde d_B\le n\tau/2
 &\Longrightarrow \sum_B d_B\le 9n\tau/16,\\
 \sum_B\widetilde d_B> n\tau/2
 &\Longrightarrow \sum_{B\in\mathcal B_+}\widetilde d_B>n\tau/4,\\
 B\in\mathcal B_+&\Longrightarrow d_B>3\tau/(16C)>\tau/(8C).
 \end{aligned}
\]
In the second case bounded discrepancies and bounded overlap
give $\Omega(n)$ disjoint balls in $\mathcal B_+$.

Refine the finite mesh on
the closed region of discrepancy at least $\tau/(8C)$ so that each relevant
cell lies in a neighborhood of one fixed valid substitution,
using the strict margins of \cite[\S13]{TensorGeom}.
Thus one can fix the finite auxiliary data at this tolerance.

Shrink the finitely many neighborhoods before fixing their
tables so that $x_i\ge a_*>0$ on the pairs of positive
distance used as inputs to the substitution. No such lower
bound is needed on the output pairs. On $s\ge s_0/2>0$ box optimality gives
$z_i\ge s\mu x_i\ge s_0\mu a_*/2$ on these pairs. For
$F_s(z)=\max_x(\langle z,x\rangle-sf(x))$ on the box, put
$D=\|\Delta z\|+\sup_x\|\nabla f(x)\|\,|\Delta s|$.
Adding the two optimality inequalities and then evaluating
each maximum at the other maximizer gives
\[
 \|\Delta x\|\le\frac{2D}{\mu s_0},\qquad
 0\le\Delta F-\langle x,\Delta z\rangle+f(x)\Delta s
 \le D\|\Delta x\|.
\]
On $\Omega(n)$ disjoint balls use $\lfloor\alpha w/b\rfloor$
copies of a substitution of width $b$. Before the correction term,
the decrease is at least
\[
 c_1\alpha-C_2\alpha^2-O(b_{\max}/w),\qquad
 0\le\alpha-\frac bw\lfloor\alpha w/b\rfloor<\frac bw.
\]
Here $c_1>0$ comes from the minimum decrease per unit
width after the ordinary substitutions, and the normalized change in $z$
is $O(\alpha)$. First choose $0<\alpha<s_0\mu a_*/4$
with $C_2\alpha<c_1/2$. The resulting
positive lower bound fixes the number of iterations of \cite[\S13]{TensorGeom}
before numerical precision fixes the largest width $b_{\max}$.
Only the threshold for $g$ must then absorb $b_{\max}/w$.

\proofstep{Uniqueness of the auxiliary indices}
Order the recorded operations by time, including initialization,
retrieval of instructions and access to the fixed auxiliary data.
The latter occupy separate positions and remain unchanged after
initialization. At each position let $u_j,v_j$ be the values before and
after its $j$th operation in chronological order. Then
\[
 u_1=0,\qquad u_{j+1}=v_j,\qquad
 v_j=u_j\quad\text{for a read}.
\]
For fixed summation variables, induction on time gives uniqueness
of the sequence satisfying the transition equations.

Give the supplementary entries distinct indices and set unused
binary digits to zero. All parts of a subdivided entry retain the same
original index under sorting.

In \cite[\S11]{TensorGeom} the larger computation uses one common
table. Each short sequence of operations records the start and
length of an argument, the value of each binary digit, and
the resulting value. The larger computation verifies these values
and forms the product of the signs.

Choose a power of two $t\asymp h/\log h$ so that $t$ consecutive
entries occupy at most $h/100$ binary digits. Each argument
of length $\le h^{0.8}$ together with its indices then meets
at most two consecutive blocks. At each stage of bitonic sorting,
changing one binary digit pairs entries within a block or pairs
two entire blocks. Two blocks, the initial values and $O(\log h)$
digits for the indices have total length $\le h/4$. Thus the
verification tables require at most $2^{h/4}h^{O(1)}<2^{h/2}$
binary digits.

The tables for these blocks are separate from the common table
of size $V^{o(1)}$ binary digits. A trace
of length $L'\le Hh^{O(1)}$ uses $O(1+L'/t)$ blocks over
$O_K((\log h)^2)$ layers. For a basic exponent $r$ covering
preparation and initialization, $K>r+2$ and $S_i\ge V^{0.9}$ give
\[
 \frac{s_i h^r+V^{0.6}}{S_i h^{-1.04}}
 \le h^{1.04+r-K}+h^{1.04}V^{-0.3}=o(1).
\]
Thus initialization satisfies the bound even in the smallest block.

For each admissible choice $\omega$ of the auxiliary data, let
$L_i(\omega)$ be the bounds for the $I$ blocks. Choose one
power of two $d_b$ for all choices, with
\[
 \sum_i L_i(\omega)\le L_{\rm tot},\qquad
 \sup_\omega\frac{I\max_i L_i(\omega)}{L_{\rm tot}}
 \le d_b\le h^{O(1)}
\]
by \cite[\S11]{TensorGeom}. It divides $I$
since $\log I=(\log h)^4-O((\log h)^2)$ and $I$ is dyadic.
For fixed $\omega$ write $L_i=L_i(\omega)$ and assign the decreasing list cyclically to $I/d_b$ groups.
Each entry after the first is at most the mean of the preceding
complete cycle. Thus the sum in any group is at most
$\max_i L_i+d_bL_{\rm tot}/I\le2d_bL_{\rm tot}/I$.

\proofstep{Stable sorting with gaps}
Use $n=2^g$, $w(g)=\lceil g^{1+\kappa}\rceil$, $R=nw(g)$
and the delayed height $l\asymp g^{1-d}$ in
\cite[\S13]{TensorGeom}. For the lifting exponent $C_0$ of
\cite[\S10]{TensorGeom}, take
\[
 0<d\le\min\{1/20,\kappa/(2(C_0+3+\kappa))\},
 \qquad b'=2^{\lfloor d(C_0+2)\log g\rfloor}.
\]
Then $b'g=o(w(l))$. Include current positions in the keys
to break ties, distinguishing empty positions from temporary boundary markers.
Start with at least $n$ positions, adding empty positions, and
complete the last block at each pass. After stably sorting
each block of $2^{l-1}$ positions by the current digit in base $2^{\lfloor l/3\rfloor}$, put the original empty positions last as one run.
Assign destinations $a_0=0$ and
\[
 a_j=\begin{cases}
 a_{j-1}+1,&\text{same run},\\
 b'\lceil(a_{j-1}+1)/b'\rceil,&\text{new run}.
 \end{cases}
\]
For large $g$ the common padded length
$2^{l-1}+b'(2^{\lfloor l/3\rfloor}+1)$ is a multiple of
$b'$ below $2^l$. Under the inverse permutation the
original positions have indices $a_j$. Assign the zero sequence
to every remaining position. Its indices, in increasing order,
are uniquely determined by the complement of $\{a_j\}$.
Retain the initial interval of the prescribed length. All
discarded positions are empty. The nonempty positions in
each group of $b'$ now have a common digit.

Order the groups by digit, breaking ties by position and
placing empty groups last. This preserves the order of equal
digits at each step, beginning with the least significant digit.
Over $O(g/l)$ passes the multiplicative growth and additive
padding are bounded, respectively, by
\[
 \exp\!\big(O(g^d b'2^{-2l/3})\big)=1+o(1),\qquad
 O(g^d2^l)=o(n).
\]
For current length $L=O_c(n\operatorname{polylog}g)$
we have $L/b'>2^l$ for large $g$. The number of bottom positions
per pass is therefore
\[
 O\big(L+(L/b')(1+\log(L)/l)^{C_0}\big)=O(L).
\]
Determining each position requires $O(g)$ gates per entry.
Combining and checking the ordering and destination indices
requires $O(w(l))$ gates per position at the lowest level.
The total delayed volume is $O_c(Rg^{-d\kappa}\operatorname{polylog}g)=o(R)$.

\proofstep{Reordering indices and omitting contractions}
In \cite[\S\S13--14]{TensorGeom} number the active source
and destination positions separately by deterministic sparse
compaction. The permutation indices pair the unused positions
in increasing order, with zero sequences. An inactive permutation acts identically on
zero sequences.

When blocks are combined, a permutation of the previously
disjoint blocks permutes their parameters and external indices.
Inside each cell apply the same permutation to both families
of sequences and their destination indices. Each unused block
has zero sequences and the identity permutation, so its tensor
entry is one. For fixed indicators the product of the active
entries is unchanged, with no extra multiplicity.

\Needspace{10\baselineskip}
The sum of the indicators in each cell is checked by trivalent
gates, independently of the verification sort.
When omitting the contractions, count even the sequences of
operations that violate the transition equations.
For $m$ blocks the control and delayed verification contribute
at most
\[
 O_c\big(mng\operatorname{polylog}g+
          mR g^{-d\kappa}\operatorname{polylog}g\big)=o(mR)
\]
binary digits at fixed accuracy $c$. The remaining free ports and buffers
have at most $C mR$ binary digits with $C$ independent of $c$ by the
width estimates in \cite[\S13]{TensorGeom}. Once these and the
control digits are given, the wide circuits are deterministic.
Hence the number of surviving assignments is at most
$2^{(C+1)mR}$ for sufficiently large $g$ depending on $c$.
This is the order of choices needed for the numerical error
estimate in \cite[\S14]{TensorGeom}.

\proofstep{Accumulation over heights}
In \cite[\S14]{TensorGeom} choose the routing ratio $t$ with
$13/\log(1/t)<\kappa$. Write $G=(\log h)^2$ and iterate
$g_{i+1}=\lfloor tg_i\rfloor-b_0$ from $g_0=h-(A+10)\log h$
until $g_J<G$. For each $i<J$ use the first later height at
most $g_i^{1-d}$ for verification, or $\lfloor g_i^{1-d}\rfloor$
if there is none through $J$. Uniformly,
\[
 (t/2)g_i^{1-d}\le l\le g_i^{1-d},\qquad
 \frac{b'g_i}{w(l)}\ll_t g_i^{-\kappa/2}.
\]
Indeed the first crossing gives $l\ge tg_i^{1-d}-1-b_0$,
and $d(C_0+3+\kappa)\le\kappa/2$. A height outside the list
is below $G$ and is evaluated exactly.

For a stage of size bound $Y$, put $D_0=Yh^{-a}+e$,
$\mathcal W_i=2^{13i}\lceil D_0h^{2\kappa}\rceil$ and let
$U_i\in[\mathcal W_i,2\mathcal W_i]$ be the padded block
volume. Since $J\le1+\log h/\log(1/t)$,
$\mathcal W_J=O(D_0h^{3\kappa})$. At fixed precision $c$ the
delayed fraction is bounded throughout by
\[
 \eta_c(h)=C_c\sup_{g\ge G}g^{-d\kappa}(1+\log g)^B
 =O_c((\log h)^{-d\kappa})
\]
for a fixed $B$, absorbing logarithms into half the power.
Even if all earlier deferred terms occur at $i$, the total volume
required there for $1\le i<J$ is at most
\[
 100U_{i-1}+\eta_c(h)\sum_{j<i}U_j
 \le\left(\frac{200}{2^{13}}+
            \frac{2\eta_c(h)}{2^{13}-1}\right)\mathcal W_i
 <\mathcal W_i/16 .
\]
The same geometric sum for the logarithms of the assignment
counts gives a structural bound $C_1\mathcal W_i$.
First fix $C_1$ using the structural widths and unit allowance
for each vanishing fraction, then $c>C_1+5000$, then $h$.
With $E=e/128$ retain exponents
\[
 -2048E-(C_1+2)\mathcal W_i\le j<2048E .
\]
Below this range the absolute sum is at most
$2^{-2048E-2\mathcal W_i}$ by the assignment count.
Above it the integral terms are divisible by $2^{2048E}$.
Since $U_i\ge\mathcal W_i\ge e$, the retained terms satisfy
\[
 cU_i+j\ge2048E,\qquad C_1\mathcal W_i+j-cU_i\le-2048E .
\]

Bitonic sorting uses $O(G^2)$ gates per binary digit for the exact
remainder. Thus the total size is eventually at most $D_0h^{4\kappa}$.
For $\kappa<\min(a/10,\epsilon/8)$ the successive size bounds satisfy
\[
 Y_0=eh^A,\qquad
 Y_{i+1}/e\le h^{-(a-4\kappa)}Y_i/e+h^{4\kappa}.
\]
For fixed $j>A/(a-4\kappa)$ this bounds $Y_j/e$ by
\[
 h^{A-j(a-4\kappa)}+
 \frac{h^{4\kappa}}{1-h^{-(a-4\kappa)}}=o(h^{\epsilon/2}).
\]
One can stop earlier upon reaching $h^{\epsilon/2}$.
Only finitely many thresholds for the descents are required.

\subsection{Lengths of the parallel lines and verification of the coefficients}

In this subsection, we apply the estimates of
Section~\ref{app:verification} to the signed tensor sum in
\cite[\S\S14--15]{TensorGeom}. We verify the divisibility and
error bounds for the matrix in Section~\ref{powmasksec}.

\proofstep{The discarded terms}
Use the layers of \cite[\S14]{TensorGeom}. In a layer with
$r$ cells and $m$ blocks per cell, write $U=rmR$ for their
total volume. Each block uses $N_c=O(R)$ auxiliary identity
tensors. Choose the grid size $q$ and length $L$ with
\[
 (q-1)E/r\ge mN_c,\qquad q\asymp U/E,\qquad L=L_0q .
\]
Take $L_0$ fixed and large enough to fit the centers at spacing three
in $[-L,L]$, with the old pins at the centers and the auxiliary
ports one unit on either side.

For an ordinary spectral functional $J$ on the real line,
$J_L(T;x)=LJ(T;x/L)$ is again such a functional by rescaling.
Translate it to each cell center. Compose the auxiliary identity
tensors along each line in increasing order. There is no transverse
displacement, so the connecting length is $2LE-2rmN_c$.

For a discarded
term $T$ after closing the ports and fixing the indices off these lines,
the estimate of \cite[\S13]{TensorGeom} gives
\[
 L J(T;\{-1,1\})\le
 (2LE-2rmN_c)+(2rmN_c-U/(2M)),
 \qquad J(T;\{-1,1\})\le 2E-\frac{U}{2ML_0q}.
\]
The decrease is bounded below by a fixed positive multiple of $E$.

\proofstep{Signs and multiplicities}
For \cite[\S15]{TensorGeom} restrict the deterministic controller
to unsigned computations, rejecting guess and sign instructions.
This agrees with the positive sign required in its verification
trace. The integer exponent $j_d$ may still be negative.
The elementary factors executing the tasks remain signed.
The controller specifies and verifies the sequence of operations.
At initialization it copies the fixed program $u$ without executing it.

Write $T=2^{(\log h)^4}$ for the number of factors and
$P=2^h/h^A$ for the pins per factor, with $A$ fixed and $h$
a large power of two. For $e=TP$, take $p=P/128$, $E=e/128$
and $\lambda=\sigma e$
with $\sigma$ a fixed negative power of two smaller than
$\min(1/12800,d_*/1024)$, where the acceleration saving is
$d_*E$. The selector length bound $m$ in this step satisfies
$m=o(E)$. For the two terminals the width is two, hence
\[
 \lambda<E/100,\qquad
 2(m+1+\lambda)<d_*E/2
\]
for large $h$. This covers all selectors and shared binary sequences
in the sum for $Z(u)-\widehat Z(u)$. Multiplying by
$2^{j_d}$ with $|j_d|\le100E$ leaves divisibility by
$2^{900E}$ and total small error at most $2^{-900E+m+1+\lambda}$.

\Needspace{6\baselineskip}
\proofstep{The second compression}
Fix $\sigma$ after obtaining $d_*$ and before compressing the
verification graph. With $S$ its size bound and $C_S$ the
constant of \cite[\S10]{TensorGeom}, the choice
\[
 N=\lceil\log(256 C_S S/\lambda)\rceil,\qquad X_*=C_S S/2^N
 \quad\Longrightarrow\quad
 \lambda/512<X_*\le\lambda/256,\quad
 \frac{20E}{X_*}<\frac{80}{\sigma}
\]
uses a fixed precision ratio. The binary sequence of length at most
$\lambda$ is summed inside the graph. The exterior choices at
a fixed exponent have at most $m+1+V^{o(1)}=o(X_*)$ binary digits,
where $V=2^h$. By the path count the absolute contribution from exponents below
$-30E$ is at most
\[
 2^{-30E+X_*+o(X_*)}\le 2^{-21E}.
\]
Exponents at least $20E$ contribute multiples of $2^{20E}$.

\proofstep{Verification time and multiplicity}
With $H=h^K$ and $Q=H/2^{\lfloor0.05\log h\rfloor}$, denote
the bounds on the auxiliary data, output and number of steps of the controller by
\[
 D=e h^{-K+c},\qquad B=e h^{-K+10c},\qquad m=e h^{-K+20c}.
\]
Here $c$ is the controller overhead parameter, independent
of the routing precision. Take $0<\epsilon<a/10$ and a basic
exponent $r$ covering the combined overheads in
\cite[\S15]{TensorGeom}. Choose $c>r+2\epsilon+1$ also larger
than the factor exponent $c_0$ in $L_{\rm fac}=\lfloor V/h^{c_0}\rfloor$,
then $K>100c$ sufficiently large and $A>10c$ sufficiently large.
With $S=H\lceil eh^{2\epsilon}/H\rceil$, $s=S/H$, the
auxiliary data and the separate sequence of operations satisfy
\[
 \frac{s h^r}{D}=O(h^{2\epsilon+r-c}),\qquad
 \frac{m h^r}{\lambda}=\sigma^{-1}h^{-K+20c+r}.
\]
The universal circuit and its acceleration are independent
of $u$ and of the selectors. Fix unused binary digits locally.
Transmit only the prescribed control digits. Check the length
of each selector against the prescribed bound before using it. The time and per-factor bounds follow from
\begin{align*}
 \frac{(D+B)h^r}{m}&=O(h^{r-10c}),&
 \frac{(D/T+P/Q)h^r}{B/T}&=O(h^{r-9c}+h^{r+0.05-10c}),\\
 \frac{(S/T+P)h^r}{L_{\rm fac}}&=O(h^{2\epsilon+r+c_0-A}),&
 \frac{T^2Q}{\lambda}&=\frac{TQ}{\sigma P}=o(1).
\end{align*}
All these ratios vanish for fixed $\sigma$. The additive
$V^{0.8}$ per factor is negligible since $B/T$ and
$L_{\rm fac}$ are $V^{1+o(1)}$.

The individual computations verify the earlier sequence of
operations. The new controller specifies only the corresponding
ranges and pairings. Indeed the $m h^{O(1)}$ records, including
the auxiliary operations, split into at most $V^{0.6+o(1)}$
blocks of $2^{\lfloor0.4h\rfloor}$ records each. The bitonic
permutations pair whole blocks or act within individual blocks.
Thus each block requires $V^{0.4+o(1)}$ operations and binary digits on incident edges.

At a fixed compressed setting $v=(j_0,\xi,\tau_1)$, the
verification trace records the earlier selector $d$ and
descriptor $\theta$ separately. Each valid pair has one trace
with canonical padding, even if several pairs give the same
pins. The two copies of each binary sequence must agree. Thus the
contribution for the binary indices $r$ on the lines is
\[
 2^{j'_v}\!
 \sum_{\substack{d,\theta\ {\rm valid}\\j_d+j(\theta)=j_0}}
      N'_v(r,b_{u,d,\theta}).
\]
For the identity there is one selector and no choice of transmitted digits.
Summing gives $Z(u)=I+F(u)$. By \cite[\S15]{TensorGeom},
$F(u)-\widehat Z(u)$ is entrywise in
$2^{20E}\Z+[-2^{-19E},2^{-19E}]$. Thus the dyadic part $C$ of $Z(u)-\widehat Z(u)$ satisfies, entrywise,
\[
 I-C=(Z(u)-\widehat Z(u)-C)-(F(u)-\widehat Z(u))
 \ \in\ 2^{20E}\Z+[-2^{-18E},2^{-18E}] .
\]

\phantomsection

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\\
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}